\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{array}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Feigenbaum fixed point at the ends of its parameters}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{cat}[lemma]{Computer-assisted proposition}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\RR}{\mathcal R}
\newcommand{\eul}{\mathrm e}

\newcommand{\Ranexp}{\mathbb R_{\mathrm{an},\exp}}
\newcommand{\cCEL}{c_{\mathrm{CEL}}}
\newcommand{\ECEL}{E_{\mathrm{CEL}}}
\newcommand{\ECELi}[1]{E_{\mathrm{CEL},#1}}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Cat}{Cat}

\title[The Feigenbaum fixed point at the ends of its parameters]{The Feigenbaum fixed point\\ at the ends of its parameters}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{January 1, 2027}

\begin{document}
\begin{abstract}
We study the Feigenbaum fixed point of unimodal renormalization as a function of its two parameters, the critical order \(d\) and the return period \(p\).
The doubling fixed points form a real analytic curve over \((1,\infty)\) in the order, and the curve has two degenerate ends.
As \(d\downarrow1\), the logarithm of the spatial scale and the eigenvalue are convergent series in \(c=\mathrm{e}^{-1-u}\), \(u=W(1/(\mathrm{e}(d-1)))\), with coefficients rational in \(w=1/u\) whose exact denominators we determine.
On the slice of order exactly one the responses of the constants are governed by the generating function of binary partitions.
From this we prove that \(\delta(d)\) and \(\alpha(d)\) are differentially algebraically independent over \(\mathbb C(d)\).
As \(d\to\infty\), the constants have Gevrey-one expansions in \(1/d\), and their Borel transforms have a first singularity at \(\pi^2/(-\log q_\infty)\), so the series are not Borel summable in the positive direction.
The graphs of \(\delta\), \(q=|\alpha|^{-d}\), \(1/q\) and \(|\alpha|\) contain \(O(H^\eta)\) algebraic points of bounded degree and height at most \(H\), and polylogarithmically many near order one.
At quadratic order the \(RL^{p-2}\) returns give convergent series in \(4^{-p}\) and \(p4^{-p}\), with exact radii for large periods and for periods two, three and four.
Continued to complex orders around \(d=1\), the scale and the eigenvalue have square-root branch points over resonances of every even degree.
An integer defined from the chord \((f(t)-f(1))/(t-1)\) organizes the sheets near the tent map, and it can change only when a solution of \(f(t)=f(1)\) crosses \((0,1)\) or the scale crosses \((-\infty,-1]\).
Several steps are computer-assisted verifications of explicit inequalities in exact or ball arithmetic.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{se:intro}

\subsection{The problem and the results}\label{su:results}

Consider even unimodal maps \(\varphi(x)=f(|x|^d)\) with a critical point of order \(d>1\), normalized by \(f(0)=1\).
A period-\(p\) renormalization fixed point satisfies
\begin{equation}\label{eq:introreturn}
 \varphi^{\circ p}(ax)=a\varphi(x),\qquad a=\varphi^{\circ p}(0),
\end{equation}
with a restrictive interval whose first \(p\) images follow a prescribed itinerary.
It carries two constants, the spatial scale \(\alpha=1/a\) and the expanding eigenvalue \(\delta\) of renormalization.
For quadratic period doubling these are Feigenbaum's constants \cite{F78,F79,CT}, and Lanford proved their existence and hyperbolicity \cite{Lanford}.
The problem has two parameters, the critical order \(d\) and the return.
Our object is the doubling slice \(p=2\) over all real orders, together with the degenerations of the equation at the ends of both parameters.

\emph{The curve of doubling fixed points.}
The companion paper \cite[Theorem~A]{Curve} proves that for every real \(d>1\) there is exactly one doubling Epstein fixed point, and that these fixed points form a real analytic curve \(\mathcal M\) over \((1,\infty)\) along which \(\alpha\) and \(\delta\) are real analytic functions of the order.
The curve has two degenerate ends.
As \(d\downarrow1\) the fixed point tends to the tent map and \(\delta\to2\).
As \(d\to\infty\) it tends to a flat map with a parabolic squared return.
Each end has its own analytic structure, and each yields a global statement about \(\mathcal M\).
The first gives differential independence of the constants on every interval of orders.
The second gives transcendence of the formal series at infinity.
Together they bound the number of algebraic points on the whole image.
The returns \(RL^{p-2}\) as \(p\to\infty\) form a third, transverse end, described after the two ends of \(\mathcal M\).

\emph{Order near one.}
Put \(\varepsilon=d-1\), \(u=W(1/(\eul\varepsilon))\), \(w=1/u\) and \(c=\varepsilon u=\eul^{-1-u}\), with \(W\) the Lambert function.
Treating \(c\) and \(w\) as independent variables, following Collet, Eckmann and Lanford \cite{CEL}, we prove joint analyticity (Theorem~\ref{th:cel}).
Along the physical curve,
\[
 \log|\alpha|=1+u+\sum_{n\ge1}c^nA_n(w),\qquad \delta=2+w+\sum_{n\ge1}c^n\lambda_n(w),
\]
convergent, with \(A_1=-(1+w+w^2)/(2(1+w))\) and \(\lambda_1=-w^3/(2(1+w))\).
In reduced form the denominators of \(A_n\) and \(\lambda_n\) are exactly \((1+w)^{2n-1}\) and \((1+w)^{2n-1}(2+w)^{n-1}\), the numerator degrees are \(3n-1\) and \(4n-1\), and the least integer clearing the numerators through order \(N\) is \(\prod_pp^{k_p+v_p(k_p!)}\) with \(k_p=\lfloor N/(p-1)\rfloor\) (Theorem~\ref{th:denoms}).
For a transverse primitive tent center of period \(p\ge3\), the branch has a different law, \(\delta\sim\sigma rD\,\varepsilon/h\) with \(h\) of order \(r^{-(p-1)/\varepsilon}\) (Theorem~\ref{th:tent}).
All doubling Epstein solutions near order one lie on this chart \cite[Theorem~4.5]{Curve}.
As germs at \(d=1\), \(\delta(d)\) and \(\alpha(d)\) are differentially algebraically independent over \(\C(d)\): no nonzero polynomial relation over \(\C(d)\) holds among their derivatives of any orders (Theorem~\ref{th:diffindep}).
The proof restricts a relation to the slice of order exactly one, where the responses of the constants are governed by the generating function of binary partitions.
A relation on any interval of orders propagates along \(\mathcal M\) to the germ at order one, so the independence holds on every interval of orders, including the final branch (Corollary~\ref{co:diffjoin}).
Near order one the curves \((d,\delta)\), \((d,\alpha)\) and \((\delta,\alpha)\) are definable in \(\Ranexp\) with empty algebraic part (Theorem~\ref{th:countone}).
No open arc of them is definable in the real exponential field, in its expansion by the restricted elementary functions, or as a restricted sub-Pfaffian set (Theorem~\ref{th:nondef}).
So the polylogarithmic counting theorems for those structures do not apply.
Working directly from the chart of Theorem~\ref{th:cel}, we prove that for fixed \(k\) the curves carry \(O((1+\log H)^3(1+\log(1+\log H))^2)\) algebraic points of degree at most \(k\) and height at most \(H\) (Theorem~\ref{th:polylog}).

\emph{Order near infinity.}
Put \(\nu=1/d\), \(q=|\alpha|^{-d}\) and \(L=-\log q\), and let \(G\) be the scaled return map of Section~\ref{su:coords}.
Levin and \'Swi\k atek proved that the normalized fixed points converge to a limit with a flat critical point and a parabolic squared return \cite{LS}.
We prove that the marked eigenvalue converges to the cone eigenvalue \(\delta_\infty\) of the limiting operator, with \(\delta_\infty>2\) and \(1-q<q\delta_\infty<1\) (Proposition~\ref{pr:cone}).
The first-order coefficients \(q_1\) and \(\delta_1\) are determined by a linear matching problem with a unique solution, by an infinitesimal rigidity argument, and \(\delta_1\) is a dual evaluation (Theorem~\ref{th:first}).
To all orders,
\[
 \Bigl\|f(\nu)-\sum_{j<N}f_j\nu^j\Bigr\|\le CD^NN!\,\nu^N
\]
for \(f=q,q^{-1},|\alpha|,G,\delta\) and for the profile on compact parts of its two analytic wings and in each \(C^k[0,1]\) (Theorem~\ref{th:allorders}).
The profile series in the uniform norm diverges with exact Gevrey order one (Theorem~\ref{th:diverge}).
Near the critical point, at \(x=c_d\pm y\sqrt\nu\), the scaled logarithm of the profile has an expansion in \(\sqrt\nu\) with single logarithms multiplying \(\nu,\nu^2,\dots\), a nonzero half-power term and a negative first logarithmic coefficient (Theorem~\ref{th:inner}).
The leading inner term is \(-\tfrac12\log(1+2L/(by^2))\), with the positive parabolic coefficient \(b\) of Proposition~\ref{pr:limit}. Theorem~\ref{th:layer} also gives a positive lower bound for the scaled \(C^1\) size of \(G_d-G\).
In no fixed \(C^k\) norm and no direction \(|\theta|<\pi/2\) does the profile series have an ordinary directional Borel sum, even to a function other than the profile: evaluated at a point, a sum would continue into the complex inner layer and grow there at points approaching the limiting critical point (Theorem~\ref{th:profilesum}).
For \(\delta,q,q^{-1}\), the inverse Laplace distribution is supported on the nonnegative axis, agrees with the Borel germ near zero, and has unbounded support (Theorem~\ref{th:borel}).
Put \(L_\infty=-\log q_\infty\) and \(t_*=\pi^2/L_\infty\), with \(2.9030240959<t_*<2.9030240961\).
The Borel transforms of \(q\), \(q^{-1}\) and \(\delta\) in \(\nu\) have radius exactly \(t_*\).
At \(t_*\) each has a nonzero simple pole, negative for \(q\) and positive for \(q^{-1}\) and \(\delta\), together with a nonzero logarithmic branch.
So none of the three series is Borel summable in the positive direction, and each has exact Gevrey order one (Theorem~\ref{th:stokes}).
The Borel transform of \(|\alpha|\) also has radius exactly \(t_*\), with the logarithmic divergence \(-R_q\log(t_*-t)/q_\infty\) as \(t\uparrow t_*\), where \(R_q<0\) is the residue for \(q\), so it is not Borel summable in the positive direction either (Corollary~\ref{co:alphaborel}).
Along both banks of the positive axis the four transforms are holomorphic between consecutive positive multiples of \(t_*\). At \(nt_*\) the leading term is an explicit pole of order \(n\) for \(q,q^{-1},\delta\), and of order \(n-1\) for \(|\alpha|\) when \(n\ge2\). The scale has a logarithmic singularity at \(t_*\) (Proposition~\ref{pr:banks}).
The logarithmic germs at \(t_*\) satisfy \(B_q(0)<0\), \(B_{q^{-1}}(0)>0\) and \(B_\delta(0)>0\) (Theorem~\ref{th:stokes}), and every polar and logarithmic coefficient on the banks is given by Lagrange inversion of the order equation in the lateral exponential (Theorem~\ref{th:bankcoef}).
For \(q\), \(q^{-1}\) and \(|\alpha|\) the transforms continue along every path in the plane avoiding \(t_*\Z\), every point of \(t_*\Z\setminus\{0\}\) is singular on every sheet, and the pole order is the total variation of the winding sequence for \(q\) and \(q^{-1}\), and one less for \(|\alpha|\), where order zero means a logarithmic singularity alone (Theorem~\ref{th:sheets}).
For \(\delta\), with \(t_\delta=\pi\log\delta_\infty/L_\infty\), the transform has a simple pole and a logarithm at \(\pm it_\delta\) on direct approach, and the points that are singular on some determination form exactly the lattice \(t_*\Z+it_\delta\Z\) (Theorem~\ref{th:lattice}).
The branch extends to \(\Re d>C\log(2+|d|)\) (Theorem~\ref{th:logdomain}).
At large modulus the edge of continuation is \(\Re d=t_*^{-1}\log|d|+\Delta_*\) for an explicit constant \(\Delta_*\): the functions extend beyond \(\Re d=t_*^{-1}\log|d|+\Delta_*+\epsilon\), and conjugate sequences of square-root branch points on the physical determination lie at \(\Re d=t_*^{-1}\log|d|+\Delta_*+o(1)\) (Theorem~\ref{th:sharpdomain}).
Along \(\mathcal M\), the formal series of \(\delta\), \(q\), \(q^{-1}\) and \(|\alpha|\) at infinity diverge and are transcendental, by Theorem~\ref{th:stokes} (Corollary~\ref{co:formaltrans}).
Combined with the chart at order one, this gives for each of these ordinates \(O(H^\eta)\) algebraic points of degree at most \(k\) and height at most \(H\) on the whole image of \(\mathcal M\), for every \(\eta>0\) (Theorem~\ref{th:countjoin}).
Regularity at the ends alone, without this transcendence, does not give such a bound (Propositions~\ref{pr:counter} and~\ref{pr:sharp}).

\emph{Long returns.}
The equation \eqref{eq:introreturn} degenerates in a third way, transverse to \(\mathcal M\): at fixed order, as the period of the return grows.
For the itineraries \(RL^{p-2}\) the fixed point tends to the full-branch map \(1-2|x|^d\), and the constants grow like powers of \(4\) at \(d=2\).
This end is not joined to the doubling curve by a global theorem, but the long-return chart reaches the tent maps at \(d=1\), where the transverse tent centers of Theorem~\ref{th:tent} sit.
It adds what the doubling slice cannot show: an end at which the constants are convergent series in an exponentially small parameter, with the radius of convergence fixed by a fold of the parameter map, and a family of fixed periods on which that radius can be computed exactly.
For the returns \(RL^{p-2}\) a chart in Koenigs coordinates at the repelling fixed point is uniform in \(1<d\le D\) and reaches the tent maps at \(d=1\) (Theorem~\ref{th:jointchart}).
At \(d=2\), with \(\varrho=4^{-p}\), the quantities \(2\pi|\alpha_p|\varrho\) and \(6\pi^2\delta_p\varrho^2\) are convergent series in \(\varrho\) and \(p\varrho\), with exact linear and quadratic coefficients, an exact relation between the three intercepts, and an expansion of the nearest center to \(-2\) (Theorem~\ref{th:quad}).
For sufficiently large \(p\), the derivative of this quadratic fixed point has exactly one eigenvalue outside the unit disk (Theorem~\ref{th:quad}).
For large periods the radius in \(\varrho\) on a fixed-period slice is that of one real simple fold, common to the scale and the eigenvalue (Theorem~\ref{th:radius}).
At every fixed period \(p=m+2\) both radii strictly exceed \(.0206\,\theta_m3.65^{m+1}/(16\cdot4^m)\), \(\theta_m=\min(1,3/(m+1))\), so both series converge absolutely at the physical parameter for every \(p\ge4\) (Proposition~\ref{pr:smallperiodlower}).
At periods three and four both radii equal the value at an isolated real simple fold of the free-scale map, about \(.0401265\) and \(.0267903\) (Theorem~\ref{th:smallperiods}).
Since \(.0401265>4^{-3}\), both series also converge absolutely at the physical parameter of period three, hence for every \(p\ge3\).
At period two both radii equal \(|s_f|/16\), within \(10^{-16}\) of \(.06160144069823652\), and each readout has exactly two singularities on its circle of convergence, a conjugate pair of square roots at \(s_f/16\) and \(\overline{s_f}/16\), where \(s_f\) is an explicitly enclosed critical value (Theorem~\ref{th:smallperiods} and Proposition~\ref{pr:localfold}).
Since \(|s_f|/16<1/16\), the series of period two diverge at the physical parameter, along whose real segment both readouts nevertheless continue analytically.

\emph{Complex orders near one.}
The last group of results concerns the analytic continuation of the doubling germ in a complex order around \(d=1\).
The paper already works with complex orders at the other end, where the Borel variable is dual to \(1/d\) and Theorem~\ref{th:sharpdomain} locates the edge of the complex domain at large order.
Near \(d=1\) the same question is forced by the variable \(c\) itself, since the Lambert function \(W\) has infinitely many branches over a punctured neighborhood of \(d=1\).
The germ has unboundedly many distinct determinations over shrinking punctured neighborhoods of \(d=1\) (Proposition~\ref{pr:celcont}).
At \(w=0\) the auxiliary operator has the eigenvalue one exactly at \(c=\pm c_m\), one pair for every even \(m\), where \(l_m^m+(l_m/(1+l_m))^m=1\) and \(c_m=\log(1+l_m)\).
Each of these resonances unfolds into pairs of simple square-root branch points of the scale and of the eigenvalue, at \(d=1+c_0\zeta_n\pm C_{c_0}\zeta_n^{3/2}+O(\zeta_n^2)\), \(c_0=\pm c_m\), \(\zeta_n=(2\pi\mathrm in)^{-1}\), on determinations reached inside every punctured neighborhood of \(d=1\) (Theorem~\ref{th:folds}).
On the sheets at \(c_m\) the signed root has a singularity within distance about \(2^{-m}/m\) of the endpoint \(t=1\), so no complex neighborhood of \([0,1]\) carries all the physical elements near \(d=1\) (Corollary~\ref{co:escape}).
Near the tent map the equations have a sheet for every integer \(j\), and the physical real branch is the sheet \(j=0\) (Proposition~\ref{pr:sheets}).
An integer \(\nu\), defined from the chord \((f(t)-f(1))/(t-1)\) without any spatial chart, equals \(j\) on the \(j\)th sheet.
Along a path it changes by \(W_d+W_\lambda-N\), where \(W_d\) and \(W_\lambda\) count crossings of \((-\infty,0]\) by \(d\) and by \(1+\lambda\), and \(N\) counts solutions of \(f(t)=f(1)\) swept across \((0,1)\) (Theorem~\ref{th:degree}).
A single element with an odd number of such solutions in \((0,1)\) and \(\lambda\notin(-\infty,-1]\) forces a nonzero integer nearby (Proposition~\ref{pr:parity}).
No change of \(\nu\) can be enclosed in a compact part of the continuation (Proposition~\ref{pr:hull}), and the physical continuation is separated from an explicit family \((1+\eul^{\pi\mathrm iNd}t)^{1/d}\) that carries every integer (Theorem~\ref{th:separation}).
Whether the physical continuation reaches a nonzero sheet is open (Section~\ref{se:open}).

Nothing in this paper bears on the arithmetic of \(\delta\) or \(\alpha\) at a fixed order or period.

\subsection{Earlier work}\label{su:literature}

Critical order as a perturbation parameter goes back to the physics literature on universality.
Derrida, Gervois and Pomeau \cite{DGP} and Hauser, Tsallis and Curado \cite[(11)--(13)]{HTC} derived leading models near order one, in which the Lambert root and \(\delta\approx2+1/u\) appear.
Their parameter gaps are control-parameter quantities, distinct from the spatial scale.
Hu and Mao \cite{HuMao} gave second-order renormalization-group estimates for the dependence of \(\delta\) on the order.
Van der Weele, Capel and Kluiving studied the scaling factors as functions of the order \cite{WCK86,WCK87}, gave the bounds \(|\alpha|^d-|\alpha|<\delta<|\alpha|^d\), and their spatial-polynomial equations imply the constant correction to the scale when re-expanded.
Collet, Eckmann and Lanford \cite{CEL} proved existence and uniqueness of the fixed point near order one, its simple eigenvalue tending to \(2\), and analytic dependence on logarithmic coordinates \cite[Proposition~4.4]{CEL}.
They introduced the variable \(c\) and the local complex auxiliary family with \(c\) and \(w\) independent \cite[p.~229]{CEL}.
Na \cite[Appendix~B]{Na} recorded, as a sketch, the leading asymptotics \(|\alpha|=c^{-1}-\tfrac12+O(1/u)\) and \(\delta=2+1/u+O(\varepsilon)\) in the physical normalization.
Na's main result gives convergent tree series for the quadratic constants at a fixed value of the auxiliary parameter, with a computer-assisted continuation.
Theorem~\ref{th:cel} is the joint analyticity that makes the CEL device rigorous: it gives the joint complex chart, and \cite[Theorem~4.5]{Curve} identifies all nearby doubling Epstein solutions with it.
The higher coefficients, their exact denominators, the change of combinatorics, and the continuation to complex orders are new.
We know of no earlier study of the fixed point as a function of a complex critical order.
Cruz and Smania \cite{CS} and Gorbovickis and Yampolsky \cite{GY} build families of renormalization operators that depend analytically on a real order, and Levin and \'Swi\k atek study complex extensions of the fixed points of even integer order and their limit as the order tends to infinity \cite{LS,LSDrift}.
In these works the order is real (in Levin and \'Swi\k atek an even integer).

For large order, Eckmann and Wittwer constructed the singular fixed point at \(d=\infty\) by a computer-assisted argument \cite[\S5]{EW}.
They then obtained the doubling fixed points at large finite order by perturbing it, with the spatial multiplier as the independent parameter in place of the order, and this step uses no further computer estimates \cite[\S6.1]{EW}.
It is the device we use in Section~\ref{su:time}, where the parameter \(A\) is treated as independent.
Their use of \'Ecalle's theory and of Borel summation concerns the spatial Abel equation at the parabolic endpoint \cite[\S\S2.1 and 5.1]{EW}.
Our comparison with \cite{EW} rests on its \S\S1, 2.1, 5.1 and 6.1.
Levin and \'Swi\k atek \cite{LS} proved convergence of the normalized fixed points, analytic convergence of the return, the parabolic form of its square, rigidity of the limit and the spatial expansion at the critical point.
Levin and Przytycki \cite{LP} used this limit to study the Hausdorff dimension of the Feigenbaum-like attractors as the critical order tends to infinity along the even integers, proving that its lower limit exceeds \(2/3\) and, for orientation-reversing combinatorics such as doubling, that it converges to the dimension of the attractor of the limiting map \cite[Theorems~1 and~2]{LP}.
Eckmann and Epstein \cite[Lemmas~3.4 and~4.1]{EckmannEpstein} introduced the cone of positive decreasing functions for the tangent operator at finite order and compared the limiting eigenvalue with computer-assisted bounds.
Briggs, Dixon and Szekeres \cite{BDS} computed \(q\approx0.0333810598\) and \(\delta_\infty\approx29.576303\) numerically and studied spatial Abel--Schr\"oder resummation, and Thompson and McGuire \cite{TM} used singular Schr\"oder matching at the critical point.
Both concern the limit \(d=\infty\) and its spatial variable.
The leading term \(L/d\) of the scale and the spatial flatness of the limit are due to Levin and \'Swi\k atek.
The following are new: the first-order coefficients \(q_1\) and \(\delta_1\), the expansion of the scalars and the profile in \(1/d\) to all orders with Gevrey-one remainders, the divergence of the profile series, the inner logarithm, the logarithmic complex domain and its edge at large modulus, the sharp parameter estimates, the nonexistence of fixed-norm directional Borel sums of the profile series, the location, type and nonvanishing of the first Borel singularity of \(q\), \(q^{-1}\) and \(\delta\), the values of the logarithmic germs there, all singular coefficients on the banks of the positive axis, the singular sets on all sheets, and the vertical singularities of \(\delta\) with their lattice.
The finite Abel cylinders of Section~\ref{se:borel} are sectorial normalizations of a parabolic unfolding in the multiplier, a mechanism studied in Rib\'{o}n's work on the parameter multisummability of Fatou coordinates and extensions of the \'{E}calle--Voronin invariants \cite{Ribon}.
For a fixed simple parabolic germ, Dudko and Sauzin prove spatial Borel continuation of the Fatou coordinates and relate the lattice singularities to the horn invariants \cite{DudkoSauzinFatou,DudkoSauzinInvariants}. For general Borel germs with a discrete additive singular set, see Sauzin's convolution estimates \cite{SauzinConvolution}. Here the Borel variable is dual to inverse critical order, and the transfer through the two arms identifies the normalized scalar responses.
What is specific here is the two-arm transfer through the vertical period, the eigenvalue of the two-branch operator as a readout, and the quantitative proof that the first coefficient does not vanish.
The use of a quasiconformal vector field for infinitesimal rigidity parallels the quadratic horizontal-space argument of Smania \cite[\S3]{SmaniaInfinitesimal}.

For long returns, Eckmann, Epstein and Wittwer \cite[Theorem~2.4 and Eq.~(2.7)]{EEW} proved existence, hyperbolicity and the leading constants \(|\alpha_p|\sim4^p/(2\pi)\), \(\delta_p\sim16^p/(6\pi^2)\), and the leading quartic correction of the profile.
Avila and Lyubich \cite[\S4.1]{AL08} proved qualitative convergence and complex bounds for the same combinatorics.
Delbourgo, Hart and Kenny \cite{DHK} reported the leading ratio numerically.
Validated values at small periods are in \cite{BGM}, for returns whose itineraries agree with \(RL^{p-2}\) at \(p=2,3,4\).
The leading term of the nearest center to \(-2\) follows from the critical-preperiodicity scaling of Eckmann and Epstein \cite{EEmand}.
The convergent two-variable series, the exact first relative corrections, the intercept relation, the radius at large periods, the exact radii at periods two, three and four, and the lower bounds at small periods are new.

For the intermediate orders, Epstein \cite{Epstein,EpsteinP} proved existence of doubling fixed points for every real order, in the class of maps whose inverse has the Pick property.
Martens proved existence of a fixed point of smooth unimodal renormalization for every unimodal permutation and every fixed real critical exponent greater than one \cite[Theorem~2.2]{MartensPreprint}, published as \cite{Martens}.
Our long-return chart gives uniform analytic control down to the tent endpoint.
Cruz and Smania \cite{CS} and Gorbovickis and Yampolsky \cite{GY} proved real analytic dependence and hyperbolicity near each even order, Borzenkov validates, by computer, a locally unique hyperbolic branch on \([2,4]\) \cite{Borzenkov}, and Avila and Lyubich \cite{AL11} treated all fixed even orders.
The companion paper \cite[Theorems~A--C]{Curve} proves uniqueness and hyperbolicity of the doubling Epstein fixed point at every real order, and the monotonicity of \(|\alpha|\) and \(\delta\) in the order, and compares these results with the literature on the intermediate orders.
For counting we use the theorems of Pila and Wilkie \cite{PW} and Pila \cite{Pila09}, o-minimality of \(\Ranexp\) \cite{vdDM}, and the interpolation theorem of Binyamini, Carmon and Novikov \cite[Theorem~C]{BCN}, which covers the points of bounded degree and height on an \(\Ranexp\)-definable set by few algebraic hypersurfaces, here algebraic curves.
Polylogarithmic counts of algebraic points on graphs of analytic functions outside the Pfaffian setting were obtained by an auxiliary integer polynomial through the counted points, interpolation on short intervals and a zero estimate polynomial in the degree.
Masser \cite{Masser} did this for the Riemann zeta function on \((2,3)\), Boxall and Jones \cite{BJ} for a class of analytic functions, and Boxall, Jones and Schmidt \cite{BJS} for functions analytic on the unit disk with prescribed decay.
Theorem~\ref{th:polylog} follows this scheme, and Lemma~\ref{le:zerocount} supplies the curve-specific intersection bound.
For nondefinability we use the implicit descriptions of definable functions due to Jones and Wilkie \cite[Theorem~4.1 and Corollary~4.2]{JW} and to Binyamini, Novikov and Zak \cite{BNZ}, and the complement theorem of Binyamini, Carmon and Novikov \cite[Definition~2.20 and Theorem~2.21]{BCN}.
Two statements rest on it: the covering by algebraic curves in Theorem~\ref{th:countone}, and the case of \(\R^{\mathrm{RE}}_{\exp}\) in Theorem~\ref{th:nondef}.
The other parts of these results do not use it.
The proof of Theorem~\ref{th:diffindep} meets a classical Mahler function.
The binary product \(\mathsf Q(y)\) of Section~\ref{su:binary} is the generating function \(\prod_{j\ge0}(1-x^{2^j})^{-1}\) of binary partitions at \(x=\eul^{-y}\), times a factor holomorphic and nonzero at \(y=0\).
Its hypertranscendence over \(\C(x)\) follows from the work of Dreyfus, Hardouin and Roques on Mahler equations of order one \cite[Proposition~3.1]{DHR}, and from the theorem of Adamczewski, Dreyfus and Hardouin on linear Mahler equations \cite[Theorem~1.2]{ADH}.
Adamczewski, Dreyfus, Hardouin and Wibmer \cite{ADHW} proved algebraic independence of Mahler functions for multiplicatively independent exponents.
For additive same-base Mahler equations over the rational-function field, see Bundschuh and V\"a\"an\"anen \cite[\S3]{BundschuhVaananen2015} and the rational summability criteria of Arreche and Zhang \cite{ArrecheZhangResidues,ArrecheZhangTwisted}.
These results concern relations whose coefficients are rational functions of \(x\), or of a root of \(x\).
What we need is the joint independence of the binary products at \(y\) and \(3y\) over germs at the boundary point \(x=1\), and this does not follow from them (Section~\ref{su:binary}).
Theorem~\ref{th:diffindep}, the reduction of the responses of the constants to the two binary products, their independence over the boundary germs, and the use of the theorem as the input to Theorem~\ref{th:nondef} are new.
The author's companion papers study period doubling: its hypertranscendence and the dependence of its free-scale family on the scale and the order \cite{Hyper}, the poles of the resolvent of its linearization \cite{Resolvent}, and how many renormalization levels determine the quadratic fixed point \cite{Inverse}.
The same equation over the \(p\)-adic numbers, in integer critical orders \(d\ge2\), is the subject of \cite{Padic}.
The free-scale family of \cite[Section~8]{Hyper} is the family of Collet, Eckmann and Lanford with the scalar free: its physical curve is \(E=a^{d-1}\) there, which is \(\ECEL=\lambda^{\varepsilon}\) here.
Theorems~3 and~5 and Corollary~1.1 of \cite{Hyper} prove algebraic independence of the derivatives in \(a\) of the scalar \(E(d,a)\) and of the profile, and of the mixed derivatives of \(E\) in \(a\) and \(d\), near \(a=0\).
They are the nearest earlier statements to Theorem~\ref{th:diffindep}, and they concern the free family at scale zero, not the physical curve.

\subsection{What is needed, and the new ideas}\label{su:needed}\label{su:ideas}

For each end we say what the existing methods do not give, and then list the new ideas that supply it.
The ideas are numbered consecutively.

\emph{Order near one.}
The variable \(c\) is flat in \(w\), so the expansion in \(\varepsilon\) hides a two-variable structure.
For differential independence the coefficients \(A_n,\lambda_n\) are rational, so no finite part of the expansion detects transcendence.
The information must come from the global behavior of the slice of order exactly one.

\begin{enumerate}
\item \emph{Independent auxiliary parameters.} We prove that the CEL operator is jointly holomorphic in \((c,w)\), with a constant-valued limit at \(c=0\). Its two resolvents produce exactly the poles at \(w=-1,-2\), and a split of the operator isolates all dependence on \(w\) in one scalar term.
\item \emph{Divided powers for the denominators.} The coefficient ring with denominators \(\prod_pp^{k_p+v_p(k_p!)}\) is closed under the operations of the fixed-point equation, and exponentials of the series at \(u=0\) attain it at every prime.
\item \emph{Lifting to the slice of order one.} A differential relation in \(d\) lifts to the two-variable chart, because \(c\) is flat in \(w\), and restricts to the slice \(w=0\). There the first responses of the constants are linear responses of the affine iterated function system \(t\mapsto1-at\), \(t\mapsto at/(1+a)\), meromorphic in the scale \(a\).
\item \emph{Amplitudes between resonances.} Near \(a=1\), between two consecutive resonances, the high derivatives are Laplace integrals with two densities, which converge after normalization to explicit functions built from the binary product. The recurrence for their moments and the zeta functional equation give the amplitude, a Fourier multiplier applied to the binary product. An explicit adjoint mode, with a two-by-two determinant computed in closed form, separates the amplitudes at \(\tau\) and \(\tau/3\). Rotating \(\tau\) to \(\pm\mathrm i\tau\) removes the multiplier, and a variation of single binary digits shows that the two binary products are differentially independent over the constants. A scaling by powers of \(2\) toward \(y=0\) then gives independence over the germs meromorphic at \(y=0\). The binary product is a holomorphic multiple of the generating function of binary partitions, whose hypertranscendence over \(\C(x)\) is known \cite{DHR,ADH}. The new points are the reduction of the responses to the two binary products and their joint independence over the germs at the boundary point.
\end{enumerate}

\emph{Order near infinity.}
The limit has a neutral fixed point, so no compact holomorphic disk through the critical point is invariant (Remark~\ref{re:schwarz}), and the standard implicit function theorem fails.
The local data at the critical point do not determine the response, as local flow models show.
Factorial bounds and logarithmic continuation alone do not locate any singularity of the formal Borel germ.
An exponentially small addition can change the inverse Laplace distribution while preserving every formal coefficient (Section~\ref{su:borel}).
To find the first singularity one must continue the Borel transform up to it and prove that one coefficient of the limiting problem does not vanish, and finite data from the series cannot do this.
Beyond it, a leading pole determines no Taylor coefficient of the logarithmic germ, windings can cancel leading terms, and the eigenvalue carries a second family of resonances, from the twisted equation, whose excitation must be proved.

\begin{enumerate}\setcounter{enumi}{4}
\item \emph{Relative time with exponentially small error.} We replace the return near the critical point by the flow of a vector field built from the logarithm of the substitution operator, with error exponentially small in the number of steps. This gives analytic approximants on disks of radius of order \(1/n\) whose differences decay exponentially, and summing them produces Gevrey-one remainders. As in the large-order construction of Eckmann and Wittwer \cite[\S6.1]{EW}, the multiplier of the return, not the order, is the independent parameter. The new point is the relative time, which controls the expansion in \(1/d\) to every order.
\item \emph{Infinitesimal rigidity from line fields.} Uniqueness of the first-order response follows by building a quasiconformal vector field from a hypothetical homogeneous solution and applying the theorem of Levin and \'Swi\k atek on invariant line fields.
\item \emph{A connection coefficient.} The first scale coefficient is the slope at \(1\) of an eigenfunction of the limiting operator, after removing an exact power-conjugacy direction that the matched pole cannot see.
\item \emph{An energy identity for the inner logarithm.} The sign of the first logarithmic coefficient is the Dirichlet energy of a harmonic function on the half-plane, and vanishing energy would force an algebraic return.
\item \emph{Harmonic measure for sharpness.} The varying inner rate and the two-constants theorem force a large coefficient in the profile series.
\item \emph{Moving test points against Borel summation.} Evaluated at a fixed point, a hypothetical norm-valued sum of the profile series is a scalar sum built from relative clocks. Along a ray just beyond the imaginary direction it continues into the complex inner layer, where the clock has large negative real part. So the evaluations grow exponentially at points approaching the limiting critical point, against the common norm bound.
\item \emph{Finite Abel cylinders and a transfer through the vertical period.} Relative time is approximated on a quasiconformally straightened cylinder whose height reaches \(\pi/|A|\), and a periodic Fourier comparison makes the approximants exponentially close. This continues the Borel transforms up to \(t_*\). Translating the lateral seam down by the vertical period \(\mathrm i\pi/A\) of the model flow lands on the opposite spatial arm. So the jump is one Fourier coefficient of a transition map times \(\eul^{-2\pi^2/A}\), with its phase fixed by the half-step of the reversing map.
\item \emph{A constrained root, the area theorem and Lagrange inversion in the moving action.} The limiting return is constructed as the zero of an analytic equation near an explicit polynomial in a Wiener algebra, by integer defect estimates, and identified with the limit of Levin and \'Swi\k atek through the Epstein property. The Fourier coefficient is extracted at an ordinary point by the area theorem for the schlicht transition map, after transporting a derivative along an inverse orbit with the Koebe coefficient bound. A cone estimate for the full two-branch eigenvalue response then fixes the signs of the poles. Beyond the first singularity, treating the lateral exponential as an independent variable and solving the order equation by Lagrange inversion gives every bank coefficient. The coefficients of iterated jumps form a class closed under further continuation, on both real rays. Their leading terms are computed exactly, and an identity over descent sets of permutations shows that no integral winding cancels them. The value of the logarithmic germ at \(t_*\) needs one more order of the constrained matching, of the horn coefficient and of the eigenvalue response, which are computed with strict error bounds.
\item \emph{A two-seam transfer and an independent exponential.} At the vertical resonances of the spectral twist, the left twisted solutions are eliminated by a period integral that includes the forcing, which closes the system of inputs. A coboundary subtraction and a gamma-moment computation show that the true limiting forcing excites the neutral mode, and a Fredholm argument shows that the left eigenfunctional detects it. For the edge of the complex domain, the straight clocks are recovered analytically from the lateral ones with \(\eul^{-2\pi^2/A}\) as an independent variable, and a Lambert-type inversion of the order then locates the edge and the square-root points.
\end{enumerate}

\emph{Long returns.}
The order of the return grows, so the problem must be written with the period entering only through a multiplier power.
At small periods there is no large parameter, and the disk of convergence must be controlled by a contraction on a fixed ball.
At period two the nearest singularities are not real and lie beyond the disks on which the earlier constructions are valid, so the marked germs must be continued to them on a whole complex region of the free scale.

\begin{enumerate}\setcounter{enumi}{13}
\item \emph{Koenigs coordinates with the multiplier power as a variable.} Treating \(s=\omega^{-m}\) as independent, with \(\omega\) the repelling multiplier, makes the long-return problem regular, and a Lambert-type equation relates \(s\) to \(4^{-p}\) and produces the fold that fixes the radius.
\item \emph{An inverse-profile chart at small periods.} In the inverse root profile the period enters only through one scalar, and the nonlinearity updates give a holomorphic self-map of one fixed ball, uniformly in the period, with the marked eigenvalue isolated by a scalar Rouch\'e equation. At periods three and four a computer-assisted construction of the marked shape and eigenvector on a whole disk of the free scale, with an inverse bound valid at every point of the disk, excludes interior singularities, and a coefficient test then locates the fold.
\item \emph{A right inverse on a parameter disk from boundary data.} At period two the inverse profile is written on two spatial disks that move with a new parameter, and the derivative is reduced exactly to the identity minus a compact operator on a fixed Hardy space. A rectangular matrix acting on the span of finitely many Blaschke-product columns, tested only on the boundary circle of the parameter disk, gives the inverse at every interior point by the maximum principle. An argument-principle count on one circle then shows that the conjugate folds are the first obstruction for both readouts.
\end{enumerate}

\emph{Complex orders near one.}
On distant windings around \(d=1\) the auxiliary parameter \(c\) leaves the small disk of Theorem~\ref{th:cel}, and the affine family meets a resonance at every even degree.
To show that every resonance produces genuine branch points one needs the signs of three coefficients at every even degree, which no finite computation gives.
The determinations then leave every fixed spatial neighborhood of \([0,1]\) (Corollary~\ref{co:escape}), so an invariant that distinguishes the sheets cannot be attached to a spatial chart.

\begin{enumerate}\setcounter{enumi}{16}
\item \emph{A positive expansion of the resonant kernel.} In the basis of coefficients of \(\cos(uz)/\cos z\) and \(\sin((1-u)z)/\cos z\), the kernel equation at the resonance of degree \(m\) becomes a triangular system with nonnegative coefficients. The weights have explicit binary sizes, which give the signs of the scale, marked and quadratic rows for every even \(m\ge256\). A finite computation in ball arithmetic covers \(m\le254\).
\item \emph{The sheet integer as a degree.} The continuous logarithm of \(\lambda/q\), corrected by the logarithmic increment of the chord \((f(t)-f(1))/(t-1)\) along the segment, is an integer-valued function of the element. Its change along a path is the degree of the chord on the boundary of the parameter square, which counts the solutions of \(f(t)=f(1)\) swept across the segment. No spatial chart is used.
\end{enumerate}

\emph{Counting.}
Near order one the curves are not definable in the structures with polylogarithmic counting theorems, so a polylogarithmic count must use the dynamics.

\begin{enumerate}\setcounter{enumi}{18}
\item \emph{Interpolation at exponential translates.} The auxiliary-polynomial scheme is that of \cite{Masser,BJ,BJS}. The new input is the zero count of Lemma~\ref{le:zerocount}. In the chart of Collet, Eckmann and Lanford the points \(1/(v+2\pi\mathrm ij)\) share the value \(\eul^{-1-v}\) of the exponential variable. Interpolation at them gives a lower bound for a polynomial on the curve, and half-plane Blaschke factors turn it into a zero count polynomial in the degree.
\end{enumerate}

\subsection{Organization}\label{su:organization}

Section~\ref{se:problem} sets up the problem, the coordinates and the cone, recalls the curve \(\mathcal M\) of \cite[Theorem~A]{Curve}, and Table~\ref{ta:notation} there lists the letters whose meaning changes between sections.
Section~\ref{se:small} treats order near one, including the continuation to complex orders in Sections~\ref{su:celcont} and~\ref{su:complexsheets}.
Section~\ref{se:diffindep} proves the differential independence of the two constants near order one by reduction to Proposition~\ref{pr:UF} on the two responses at order one, and propagates it along \(\mathcal M\) in Section~\ref{su:diffjoin}.
Section~\ref{se:large} treats order near infinity.
Section~\ref{se:period} treats long returns, with the radii at small periods in Section~\ref{su:smallperiods}.
Section~\ref{se:borel} studies the Borel plane at large order: the Borel distribution, the profile series, the first singularity of the scalar transforms, the transfer through the vertical period, the singular coefficients and sheets, and the edge of the complex domain.
Section~\ref{se:counting} counts algebraic points on the curve.
Section~\ref{se:open} states the open problem on the complex order.

The appendices contain the longer proofs, in the order of the sections they serve.
Appendix~\ref{ap:rows} proves the signs of the rows at the resonances of large degree.
Appendix~\ref{ap:modes} proves Proposition~\ref{pr:UF} through the limiting resonance profile, the binary product, the Laplace densities and the two adjoint modes.
Appendix~\ref{ap:small} proves the lower bound for the radii at small periods and the exact radii at periods two, three and four, with the shape coordinate, the exact-radius criterion and the folds at period two.
Appendix~\ref{ap:cylinder} constructs the finite Abel cylinders.
Appendix~\ref{ap:root} constructs the limiting return as a constrained root, proves the bounds on the two responses and the horn coefficient, computes the values of the logarithmic germs at \(t_*\), and proves that the vertical mode of the eigenvalue is excited and detected.
Appendix~\ref{ap:applications} proves the lemma on definable functions used for Theorem~\ref{th:nondef} and gives the examples that show what regularity alone cannot give.

Computations accompany the paper.
Each computer-assisted step is stated where it is used, with the inequality it verifies.
These steps are the exact rational evaluation in the proof of Lemma~\ref{le:det}, part of the proof of Theorem~\ref{th:diffindep}; the integer inequalities of Appendix~\ref{ap:root}, part of the proofs of Theorems~\ref{th:stokes} and~\ref{th:lattice}; the ball-arithmetic verification of the rows at the resonances of degree at most \(254\) (Computer-assisted Proposition~\ref{pr:celrows}), part of the proof of Theorem~\ref{th:folds}; the exact rational comparisons and the ball-arithmetic certificates of Appendix~\ref{ap:small}, part of the proofs of Proposition~\ref{pr:smallperiodlower}, Theorem~\ref{th:smallperiods} and Proposition~\ref{pr:localfold}; and the ball-arithmetic verification of Computer-assisted Proposition~\ref{pr:ptcert}, part of the proof of Theorem~\ref{th:smallperiods} at period two.
The programs, with their outputs and a description, are ancillary files, which are also kept in the repository of ancillary files \url{https://github.com/slitsey/catalan-irrationality-measure}.
\section{The renormalization problem with two parameters}\label{se:problem}

This section fixes the equations, the normalizations and the eigenvalue.
It also records the elementary facts on the normalized derivative used at both ends.
The three coordinate systems adapted to the three limits are introduced here and developed in Sections~\ref{se:small}--\ref{se:period}.

Each end has its own literature and its own standard letters, and we keep them.
As a result some letters have different meanings in different parts of the paper.
Table~\ref{ta:notation} lists them, and each local change is also stated where it occurs.

\begin{table}[ht]
\caption{Letters with more than one meaning}\label{ta:notation}
\small
\begin{tabular}{>{\centering\arraybackslash}p{1.1cm}p{8.5cm}p{4.2cm}}
\hline
Letter & Meaning & Where\\
\hline
\(a\) & signed scale \(\varphi^{\circ p}(0)=1/\alpha\); at period two also the free scale & \S\S\ref{se:intro}, \ref{se:problem}, \ref{se:period}, App.~\ref{ap:small}\\
 & positive scale \(\lambda=-\varphi(1)\), contraction of the affine system & \S\ref{se:diffindep}, App.~\ref{ap:modes}\\
\(c\) & auxiliary parameter \(\eul^{-1-u}\) of Collet, Eckmann and Lanford & \S\S\ref{se:intro}, \ref{se:small}, \ref{se:diffindep}, \ref{se:counting}\\
 & zero \(c=c_d\) of the signed root \(E\) and fixed point of the scaled return \(G\), limit \(c_\infty\) & \S\S\ref{se:large}, \ref{se:borel}, App.~\ref{ap:root}\\
 & center \(c_p\) of \(y\mapsto y^2+c\) nearest to \(-2\) & \S\ref{se:period}\\
 & \((1-d)\ell\), a logarithm of \(\lambda/q\) & \S\ref{su:complexsheets}\\
\(s\) & spatial variable of the inverse profile & \S\ref{se:problem}\\
 & \(\sqrt\nu\) in the inner layer & \S\ref{su:inner}\\
 & inverse multiplier power \(\omega^{-m}\) & \S\ref{se:period}, App.~\ref{ap:small}\\
\(\tau\) & scale \(r^{-(p-1)/\varepsilon}\) at a tent center & \S\ref{su:tent}\\
 & dyadic phase of the amplitudes & \S\ref{se:diffindep}, App.~\ref{ap:modes}\\
 & perturbation parameter of the return & \S\ref{se:large}\\
 & \(s/\omega\), the factor in the Koenigs identity & App.~\ref{ap:small}\\
\(T\) & tangent operator \eqref{eq:T} & \S\S\ref{se:problem}, \ref{se:large}, App.~\ref{ap:root}\\
 & operator \(T_{c,w}\) of Collet, Eckmann and Lanford & \S\S\ref{se:small}, \ref{se:diffindep}\\
 & upper endpoint of the interval in the zero count & \S\ref{se:counting}\\
\(L\) & \(-\log q\) & \S\S\ref{se:intro}, \ref{se:large}, \ref{se:borel}\\
 & derivative \(L_w\) at order one & \S\ref{se:small}\\
\(\Lambda\) & eigenvalue \(\Lambda(c,w)\) at order one & \S\S\ref{se:small}, \ref{se:diffindep}, \ref{se:counting}\\
 & relative multiplier variation \(\dot\omega/\omega\) & \S\ref{se:period}\\
 & spectral parameter near \(\delta_\infty\) & \S\S\ref{se:large}, \ref{se:borel}, App.~\ref{ap:root}\\
\(\nu\) & \(1/d\) & \S\S\ref{se:intro}, \ref{se:large}, \ref{se:borel}\\
 & invariant probability at a resonance & \S\ref{su:celcont}\\
 & sheet integer & \S\ref{su:complexsheets}\\
\(q\) & \(|\alpha|^{-d}=\lambda^d\) & \S\S\ref{se:intro}, \ref{se:problem}, \ref{se:large}, \ref{se:borel}, \ref{se:counting}\\
 & \(a^2\) at small periods & App.~\ref{ap:small}\\
\(\ell\) & \(\log\omega\) in the chart at order one & \S\ref{se:small}\\
 & \(\log\lambda\), so that \(c=(1-d)\ell\) & \S\ref{su:complexsheets}\\
 & left functionals \(\ell_2\) & \S\ref{se:small}\\
 & the function \(\ell(s)\) of the large-period radius & \S\ref{se:period}\\
 & the spectral scalar \(q\zeta\) at period two & App.~\ref{ap:small}\\
\(z\) & \(-1-\log(d-1)\) in the continuation near order one & \S\ref{su:celcont}\\
 & variable of the parameter disk at period two & App.~\ref{ap:small}\\
\(\zeta\) & \(\zeta_n=(2\pi\mathrm in)^{-1}\) at the branch points & \S\ref{su:celcont}\\
 & eigenvalue at period two & App.~\ref{ap:small}\\
\(\rho\) & invariant probability density at a resonance & \S\ref{su:celcont}\\
 & scalar of the spectral tuple at period two & App.~\ref{ap:small}\\
\(m\) & even degree of a resonance & \S\ref{su:celcont}, App.~\ref{ap:rows}\\
 & \(p-2\) & \S\ref{se:period}, App.~\ref{ap:small}\\
\(A\) & \(2\nu L\) & \S\S\ref{se:large}, \ref{se:borel}, App.~\ref{ap:cylinder}\\
 & scale polynomial at period two & App.~\ref{ap:small}\\
\(P,Q\) & row objects at a resonance & \S\ref{su:celcont}\\
 & projections of the thin right inverse & App.~\ref{ap:small}\\
\(X,Y\) & \(x_{c_0}\) and \(-l_0\) at a resonance & \S\ref{su:celcont}\\
 & marked readouts & \S\ref{se:period}, App.~\ref{ap:small}\\
\(E\) & signed root & \S\S\ref{se:large}, \ref{se:borel}, \ref{su:celcont}, App.~\ref{ap:root}\\
 & shape component and interpolation error & App.~\ref{ap:small}\\
\hline
\end{tabular}
\end{table}

\subsection{The normalized return equation}\label{su:return}

Let \(d>1\) and let \(f\) be real analytic near \([0,1]\) with \(f(0)=1\) and \(f'<0\).
Put \(\varphi(x)=f(|x|^d)\), an even unimodal map with critical point of order \(d\) at \(0\).
Fix an integer \(p\ge2\).
A \emph{normalized period-\(p\) fixed point} is such a map with a number \(a\ne0\) satisfying
\begin{equation}\label{eq:return}
 \varphi^{\circ p}(ax)=a\varphi(x),\qquad a=\varphi^{\circ p}(0),
\end{equation}
together with a restrictive interval: a symmetric interval \(I\ni0\) with \(\varphi(I)\subset I\), such that \(aI\) returns into itself under \(\varphi^{\circ p}\) and its first \(p\) images have disjoint interiors.
The order in which these images visit the two sides of the critical point is the itinerary of the return.
The signed spatial scale is \(\alpha=1/a\).
The renormalization operator is
\begin{equation}\label{eq:Rp}
 \mathcal R_p\varphi(x)=\frac{\varphi^{\circ p}(ax)}{a},\qquad a=\varphi^{\circ p}(0),
\end{equation}
acting on even maps normalized by \(\varphi(0)=1\).
The scale \(a\) moves with \(\varphi\).
The derivative of \(\mathcal R_p\) at a fixed point is the \emph{normalized derivative}.
Its expanding eigenvalue is the Feigenbaum eigenvalue \(\delta\) of the return.

Period doubling is \(p=2\), with itinerary \(R\) before the return: the single intermediate image lies to the right of the critical point.
This is the case \(p=2\) of the itineraries \(RL^{p-2}\).
Then \(a=\varphi(1)<0\) and \eqref{eq:return} is the Cvitanovi\'c--Feigenbaum equation \(\varphi(\varphi(ax))=a\varphi(x)\) \cite{F78,F79,CT}.
At \(d=2\) the fixed point and its hyperbolicity were proved by Lanford \cite{Lanford}, with \(\delta=4.6692\ldots\) and \(\alpha=-2.5029\ldots\).
For each real \(d>1\) a doubling fixed point exists by Epstein's theorem \cite[\S3, Theorem~1]{EpsteinP}, in the class described in Section~\ref{su:epstein}.
We write \(\delta(d)\) and \(\alpha(d)\) for its two constants when the solution is specified.

The problem therefore carries two parameters, the critical order \(d\) and the return \((p,\text{itinerary})\).
This paper studies three degenerate ends of this problem.
\begin{enumerate}
\item The slice \(p=2\) as \(d\downarrow1\). The map tends to the tent map \(1-2|x|\) and \(\delta\to2\).
\item The slice \(p=2\) as \(d\to\infty\). The map tends to a flat map with an essential singularity at the critical point.
\item The returns with itinerary \(RL^{p-2}\) as \(p\to\infty\), at fixed \(d\). The map tends to the full-branch map \(1-2|x|^d\), the quadratic Chebyshev map when \(d=2\), and \(\delta\) grows like a power of \(2d\).
\end{enumerate}
The first two ends lie on one slice of the problem.
The third end lies on the transverse slices of fixed order.
Section~\ref{se:period} shows that the large-period chart is uniform for \(1<d\le D\) and reaches the tent maps at \(d=1\).
It does not join the two critical-order ends, and no common endpoint or exchange of limits is asserted.
The two critical-order ends are joined along the doubling slice by the curve \(\mathcal M\) of the companion paper \cite[Theorem~A]{Curve}, recalled in Section~\ref{su:fit}.

\subsection{Coordinates for period doubling}\label{su:coords}

For the doubling slice we use the coordinates of Levin and \'Swi\k atek \cite{LS}.
Let \(\varphi\) be a doubling fixed point of order \(d\), with signed scale \(a=\varphi(1)<0\), and let \(\lambda=-a=|\alpha|^{-1}\) be the positive doubling contraction.
On \([0,1]\) define the \emph{signed root} \(E(x)=f(x)\), so that \(\varphi(x)=E(|x|^d)\) and
\[
 E(0)=1,\qquad E(1)=-\lambda .
\]
The function \(E\) is decreasing and has one simple zero \(c\in(0,1)\).
Put
\begin{equation}\label{eq:HqG}
 H=|E|^d,\qquad q=\lambda^d=|\alpha|^{-d},\qquad L=-\log q,\qquad G(x)=H(qx).
\end{equation}
Evaluating \eqref{eq:return} at \(|x|^{1/d}\) and taking the positive inner branch gives
\begin{equation}\label{eq:EHG}
 E(H(qx))=-\lambda E(x),\qquad H(H(qx))=qH(x)\qquad(0\le x\le1).
\end{equation}
Thus \(H\circ G=qH\), with \(H(0)=1\) and \(H(1)=q\).
The map \(G\) fixes \(c\).
Differentiating the first identity in \eqref{eq:EHG} at the simple zero gives
\begin{equation}\label{eq:mult}
 G'(c)=-\lambda=-\eul^{-L/d}.
\end{equation}
The \emph{centered square} is \(F(t)=G^{\circ2}(c+t)-c\).
It has multiplier \(\eul^{-2L/d}\) at \(0\).

\subsection{The Epstein class}\label{su:epstein}

Let \(U\) be the inverse of \(E\) near \([-\lambda,1]\), so that \(U(1)=0\) and \(U(-\lambda)=1\).
Define
\begin{equation}\label{eq:SP}
 S(s)=-\lambda s,\qquad P(s)=E(qU(s)).
\end{equation}
Then \eqref{eq:EHG} becomes
\begin{equation}\label{eq:UP}
 U\circ P=qU,\qquad P(s)=U(-\lambda s)^{1/d},
\end{equation}
with the principal power.
Differentiating \eqref{eq:UP} at \(s=1\) gives \(P'(1)=q\) and \(U'(-\lambda)=-dq/\lambda\).

\begin{definition}\label{de:epstein}
A doubling fixed point of order \(d\) is \emph{Epstein} if \(U\) extends to a holomorphic map of the upper half-plane into the lower half-plane, commuting with complex conjugation, and \(U\) is analytic with \(U'\ne0\) on an open interval containing \(I=[-\lambda,1]\).
\end{definition}

Equivalently \(-U\) is a Pick function, analytic across a neighborhood of \(I\).
This is the class used by Epstein \cite{Epstein,EpsteinP} and, in the limit \(d\to\infty\), by Levin and \'Swi\k atek \cite[Definition~1.2]{LS}.
At \(d=2\), \(U\) is the function \(h\) of \cite[Sections~2 and~3]{Hyper} and \cite[Section~2]{Resolvent}.
For an Epstein solution \(P\) is a Pick map analytic across \(I\), positive there, with \(P(1)=1\) and \(P'(1)=q\).
By \eqref{eq:UP}, \(U\) continues to all of \((-1/\lambda,1)\) as a real analytic decreasing map.
Indeed for \(-1/\lambda<s<-\lambda\) one has \(-\lambda s\in(\lambda^2,1)\), hence \(0<P(s)<1\), and \(q^{-1}U(P(s))\) continues \(U\).

We record the real inequalities of Eckmann and Epstein \cite[Lemma~3.2, Corollary~3.3, \S2]{EckmannEpstein}.
For an Epstein doubling fixed point the function \(H\) is convex on \([0,c]\), and
\begin{equation}\label{eq:EEineq}
 q<\tfrac13,\qquad G(x)>qx,\qquad |G'(x)|>q\qquad(0\le x\le1).
\end{equation}
We also use \(q<c\), \(q<G(1)<c\) and \(H'(1)=1\).
The inequality \(G(1)>q\) is \eqref{eq:EEineq} at \(x=1\).
Since \(G\) decreases and \(c<1\), \(G(1)<G(c)=c\).
The function \(H\) decreases on \([0,c]\) and increases on \([c,1]\) to \(H(1)=q\).
If \(q\ge c\), then \(G(1)=H(q)\le H(1)=q\), a contradiction.
Hence \(q<c\).
Finally \(H'(1)=1\) follows by differentiating \(H\circ G=qH\) at \(0\), since \(G(0)=1\) and \(G'(0)=qH'(0)\ne0\).
All these arguments use only the identities \eqref{eq:EHG}, monotonicity and \(G(1)>q\).
They therefore hold also for the limit at \(d=\infty\), once \(G(1)>q\) is established there (Proposition~\ref{pr:limit}).

\subsection{The normalized derivative and the cone}\label{su:cone}

Write the frozen operator, with the scale fixed, in the signed root:
\[
 \mathcal F(E)(x)=-\lambda^{-1}E\bigl(E(qx)^d\bigr),\qquad \lambda=q^{1/d}.
\]
A variation of \(E\) is written \(E'v\).

\begin{lemma}\label{le:tangent}
At a doubling fixed point the frozen derivative acts on \(v\) by
\begin{equation}\label{eq:T}
 (Tv)(x)=\frac{v(qx)}{q}+\frac{v(G(x))}{G'(x)} .
\end{equation}
The dilation \(E\mapsto sE(\,\cdot\,/s^d)\) commutes with \(\mathcal F\), so \(j=E-dxE'\) is a frozen eigenvector with eigenvalue \(1\).
The normalized derivative is the projection of the frozen derivative along \(j\) onto the tangent space \(\{\dot E(0)=0\}\).
In particular the frozen and the normalized derivative have the same eigenvalues other than \(1\), and their generalized eigenspaces for these eigenvalues correspond under the displayed projection.
The frozen operator at quadratic order also appears in \cite[Section~2]{Resolvent}; the lemma identifies its normalized spectral quotient in the present coordinates.
\end{lemma}

\begin{proof}
Differentiate \(\mathcal F\) at \(E\) in the direction \(E'v\).
The variation of the inner argument contributes \(E'(H(qx))\,dE(qx)^{d-1}E'(qx)v(qx)/(-\lambda)\).
Using \(H'(qx)=dE(qx)^{d-1}E'(qx)\), \(G'(x)=qH'(qx)\) and the derivative of \eqref{eq:EHG}, \(E'(G(x))G'(x)=-\lambda E'(x)\), this equals \(E'(x)v(qx)/q\).
The outer variation contributes \(E'(G(x))v(G(x))/(-\lambda)=E'(x)v(G(x))/G'(x)\).
Dividing by \(E'(x)\) gives \eqref{eq:T}.
The dilation commutes with \(\mathcal F\) by direct substitution, and its derivative at \(s=1\) is \(j\).
The normalized operator replaces \(\lambda\) by \(-E(1)\).
Differentiating \(\lambda\) adds \(j\,\dot E(1)/\lambda\) to the frozen derivative.
On a variation with \(\dot E(0)=0\) the frozen output at \(0\) is \(-\dot E(1)/\lambda\), and \(j(0)=1\).
Hence the correction is exactly the projection along \(j\) onto \(\{\dot E(0)=0\}\).
A projection along an eigenvector of eigenvalue \(1\) leaves all other spectral data unchanged.
\end{proof}

Let \(\Gamma\subset C^1[0,1]\) be the cone of functions with \(v\ge0\) and \(v'\le0\).
Eckmann and Epstein \cite[\S\S3--4, Lemma~4.1]{EckmannEpstein} prove that \(T\) leaves \(\Gamma\) invariant at every finite order and has an analytic eigenvector in \(\Gamma\) with eigenvalue \(\delta(d)>1\).
By Lemma~\ref{le:tangent} this is an eigenvalue of the normalized derivative.
It is the \emph{marked eigenvalue}.
At \(d=2\) it is Feigenbaum's \(\delta\), and \(T\) is the operator \(T\) of \cite[Section~2.2]{Hyper} and \cite[Section~2]{Resolvent}.
For order near one the marked eigenvalue is the simple eigenvalue of Collet, Eckmann and Lanford \cite[Proposition~4.1, Corollary~4.2]{CEL}, which they identify with the physical rate of the cascade \cite[\S3, Propositions~3.1--3.2]{CEL}.
We use that identification as an external input.

Proposition~\ref{pr:cone} proves the following real-space facts at every finite order and at the limit \(d=\infty\) of Section~\ref{se:large}.
Normalize the right eigenvector \(v\) by \(v(0)=1\).
The positive cone eigenvalue is unique, algebraically simple and isolated, and it exceeds \(2\).
Its eigenvector is interior to \(\Gamma\).
There is a unique positive left eigenfunctional \(\ell\) with \(\ell(v)=1\).

\emph{Letters at \(d=2\).}
The companion papers \cite{Hyper,Resolvent,Inverse} write the quadratic fixed point with the letters \(g\) for the fixed point, \(f\) for its profile, \(g(x)=f(x^2)\), \(q=g(1)\), \(a=-q\) and \(Q=q^2\) (with a star in \cite{Inverse}).
Here the fixed point is \(\varphi\), the signed scale is \(a=\varphi(1)\), the positive contraction is \(\lambda=-a\), and \(q=\lambda^d\).
At \(d=2\) the dictionary is the following.
The scale \(a\) here is \(q\) there, \(\lambda\) here is \(a\) there, and \(q=\lambda^2\) here is \(Q\) there.
The signed root \(E\) is \(f\) in the variable \(t=x^2\), and \(H=E^2\) is \(f^2\).
The map \(G(x)=H(qx)=f(Qx)^2\) is the map \(\sigma\) of \cite{Hyper}, called \(S\) in \cite{Resolvent,Inverse}, and \(U\) is \(h\).
The operator \(T\) of \eqref{eq:T} is the operator \(T\) of those papers.
Lemma~2.1 of \cite{Hyper} proves \eqref{eq:EEineq} at \(d=2\) without \cite{EckmannEpstein}: \(\lambda<11/25\) gives \(q<1/3\), and \(G(1)>q\), \(q<|G'|<1\) on \([0,1]\) give \(G(x)>qx\) and \(|G'|>q\), since \(G\) decreases.

\subsection{How the three ends fit together}\label{su:fit}

Write the normalized return equation \eqref{eq:return} with the itinerary marked.
The critical order is independent of the return combinatorics.
The two critical-order ends lie on the doubling slice \(p=2\).
On that slice the near-one coordinates of Section~\ref{se:small} use the auxiliary parameters of Collet, Eckmann and Lanford, and the large-order coordinates of Section~\ref{se:large} use \(E,H,G,q\).
The large-period end uses the slices of fixed order \(d\) and the itineraries \(RL^{p-2}\), in Koenigs coordinates at the repelling fixed point.
Section~\ref{se:period} proves that the large-period chart is uniform in \(1<d\le D\) and that at \(d=1\) it reaches the tent-map returns of Section~\ref{su:tent}.
The comparison common to all three ends is the signed scale together with the linearized normalized return, written in different coordinates at each end.

\emph{The curve joining the two critical-order ends.}
The companion paper \cite[Theorem~A]{Curve} proves that for every real \(d>1\) there is exactly one doubling Epstein fixed point of order \(d\), that its normalized derivative does not have the eigenvalue \(1\), and that these fixed points form one real analytic curve over \((1,\infty)\) along which \(\alpha\) and \(\delta\) are real analytic functions of the order.
We write \(\mathcal M\) for this curve, with the topology given by the profile on \([0,1]\), the order and the scale.
The order map \(\mathcal M\to(1,\infty)\) is a real analytic diffeomorphism, and the marked eigenvalue is simple and analytic along \(\mathcal M\) \cite[Theorems~A and~4.1]{Curve}.
Near order one \(\mathcal M\) carries the germ of Theorem~\ref{th:cel}, and along it \(q=\cCEL+O(\cCEL^2)\), so that \(q\sim(d-1)\log(1/(d-1))\) \cite[Theorem~4.5]{Curve}.
On a final interval of orders it carries the branch of Theorem~\ref{th:allorders} (Remark~\ref{re:final}).
The two ends of \(\mathcal M\) are the subject of Sections~\ref{se:small}--\ref{se:large}, and Sections~\ref{se:borel} and~\ref{se:counting} use the curve to carry information from one end to the other.
\section{Critical order near one}\label{se:small}

This section treats the doubling slice as \(d\downarrow1\).
We first make the auxiliary parameters of Collet, Eckmann and Lanford independent and prove joint analyticity.
We then compute the first coefficients, determine every pole and denominator, and show that other returns have a different scale law.
In the chart of Collet, Eckmann and Lanford the letters \(Q\), \(g\), \(h\) and \(\ECEL\) are their symbols: \(Q=\lambda t\eta_2\), \(g\) is the correction to the tent map, \(h=1+c-cg\), and \(\ECEL\) is the scalar of \eqref{eq:celaux}.
They are not the square \(Q=q^2\), the fixed point \(g\), the inverse \(h\) and the signed root \(E\) of Section~\ref{se:problem} and of the companion papers \cite{Hyper,Resolvent,Inverse}.

\subsection{The chart of Collet, Eckmann and Lanford}\label{su:celchart}

Put \(\varepsilon=d-1\).
Let \(W\) be the principal branch of the Lambert function on \((0,\infty)\), so that \(u=W(y)\) is the unique positive solution of \(u\eul^u=y\) \cite{Corless}.
Define
\begin{equation}\label{eq:celvars}
 u=W\bigl(1/(\eul\varepsilon)\bigr),\qquad w=1/u,\qquad c=\varepsilon u=\eul^{-1-u}.
\end{equation}
Then \(\varepsilon=cw\) and \(\log c=-1-u=-1-1/w\).
Consequently
\begin{equation}\label{eq:ceps}
 c^\varepsilon=\exp(\varepsilon\log c)=\exp(-c(1+w)).
\end{equation}
As \(\varepsilon\downarrow0\) one has \((c,w)\to(0,0)\), and \(c=\eul^{-1-1/w}\) is flat at \(w=0\).
The variable \(c\) is the one of \cite[p.~223]{CEL}, where \(\varepsilon=-c/(1+\log c)\).
In this section \(c\) always denotes this auxiliary parameter.
Elsewhere, where it could be confused with the zero \(c_d\) of the signed root in Section~\ref{su:coords}, we write it \(\cCEL\).

Following \cite[pp.~223--226]{CEL}, write a fixed point near the tent map as
\begin{equation}\label{eq:celf}
 f(t)=1-t+ct\bigl(g(t)-1\bigr),\qquad \varphi(x)=f(|x|^{1+\varepsilon}),
\end{equation}
with \(g\) in the Banach space \(B\) of bounded holomorphic functions on a bounded open set \(\Omega\supset[0,1]\) containing fixed disks about \(0\) and \(1\), with the supremum norm.
The signed scale of Section~\ref{su:return} is \(a=\varphi(1)=f(1)\), and the positive doubling contraction is \(\lambda=-a=c(1-g(1))\) \cite[p.~226]{CEL}.
Write \(G_0=g(1)\) for the value at \(1\) and \(h=1+c-cg\), so \(f=1-th\) and \(h(1)=1+\lambda\).
Put
\begin{equation}\label{eq:celaux}
\begin{gathered}
 \ECEL=\exp(-c(1+w))(1-G_0)^{cw},\qquad x=\lambda \ECEL,\qquad \eta_1=\ECEL\bigl[1+c-cg(xt)\bigr],\\
 \Phi(r)=\frac{1-(1-r)^{1+cw}}{r},\qquad r=\lambda t\eta_1,\qquad \eta_2=\eta_1\Phi(r),\qquad Q=\lambda t\eta_2 .
\end{gathered}
\end{equation}
On the physical curve \(\ECEL=\lambda^\varepsilon\) by \eqref{eq:ceps}.

\begin{lemma}\label{le:celformula}
On the physical curve the renormalization \(f\mapsto-\lambda^{-1}f(f(\lambda^{1+\varepsilon}t)^{1+\varepsilon})\) acts on \(g\) by
\begin{equation}\label{eq:celT}
 (T_{c,w}g)(t)=G_0+\frac{(1+\lambda)(1-\eta_2)}{c}+(1-Q)\eta_2\,\mathcal D g(t),\qquad \mathcal Dg(t)=\frac{g(1)-g(1-Q)}{Q}.
\end{equation}
\end{lemma}

\begin{proof}
One has \(f(\lambda^dt)=1-\lambda^dt\,h(\lambda^dt)=1-\lambda t\eta_1\) since \(\lambda^d=\lambda \ECEL\).
Then \(f(\lambda^dt)^d=(1-r)^{1+\varepsilon}=1-Q\).
Write \(s=1-Q\) and \(\Delta=(h(s)-h(1))/(s-1)\).
The image \(-\lambda^{-1}f(s)=1-th'(t)\) has \(th'=\lambda^{-1}(1+\lambda-sh(s))\).
Since \(1+\lambda=h(1)\) and \(1-s=\lambda t\eta_2\), this gives \(h'=\eta_2(h(s)+\Delta)=\eta_2((1+\lambda)+s\Delta)\), which is \cite[(4.1)]{CEL}.
Now \(\Delta=-c\,\mathcal Dg\) and \(g'=(1+c-h')/c\).
Using \(c-\lambda=cG_0\) we obtain \eqref{eq:celT}.
\end{proof}

We now regard \(c\) and \(w\) as independent complex variables in \eqref{eq:celaux}--\eqref{eq:celT}.
This device is due to Collet, Eckmann and Lanford \cite[p.~229]{CEL}, who treat the pair heuristically.
We prove the joint analyticity needed below.

\begin{theorem}\label{th:cel}
Let \(K\subset\C\setminus\{-1\}\) be compact.
There is \(c_0>0\) such that \((c,w,g)\mapsto T_{c,w}(g)\) is holomorphic, with values in \(B\), on a neighborhood of \(\{|c|<c_0\}\times K\times\{\|g\|<1/2\}\), with estimates uniform for \(w\in K\), and
\begin{equation}\label{eq:T0}
 T_{0,w}(g)=g(0)+g(1)+g'(1)-w\log(1-g(1))\quad\text{(a constant function)}.
\end{equation}
There is a unique holomorphic family of fixed points \(g_{c,w}\) with \(g_{0,w}=0\).
Write \(g_{c,w}(1)=\sum_{n\ge1}c^n\Gamma_n(w)\) and \(-\log(1-g_{c,w}(1))=\sum_{n\ge1}c^nA_n(w)\).
If also \(K\cap\{-2\}=\emptyset\), the derivative \(DT_{c,w}(g_{c,w})\) has a simple eigenvalue \(\Lambda(c,w)\), holomorphic, with \(\Lambda(0,w)=2+w\), and we write \(\Lambda=2+w+\sum_{n\ge1}c^n\lambda_n(w)\).
These series converge uniformly for \(w\in K\) and \(|c|\) small, and the remainder after order \(N\) is \(O(c^{N+1})\) uniformly in \(w\in K\), for the eigenvalue series under the condition \(K\cap\{-2\}=\emptyset\).
Now take \(K\) to contain a small closed disk about \(w=0\).
For \(\varepsilon\) small the physical point \((c,w)\) of \eqref{eq:celvars} lies in this domain, \(g_{c,w}\) is the fixed point of \cite[Proposition~4.1]{CEL}, \(\Lambda(c,w)=\delta(1+\varepsilon)\), and
\begin{equation}\label{eq:celexp}
 \log|\alpha|=1+u+\sum_{n\ge1}c^nA_n(w),\qquad \delta=2+w+\sum_{n\ge1}c^n\lambda_n(w).
\end{equation}
\end{theorem}

The coefficients are functions of \(w\) alone.
The expansion in \(\varepsilon\) is a relabeling along the physical curve \(\varepsilon=\eul^{-1-u}/u\): with \(C_n(u)=u^nA_n(1/u)\) one has \(c^nA_n(w)=\varepsilon^nC_n(u)\).
In particular the term of order \(\varepsilon^0\) in \(\log|\alpha|\) is exactly \(1+u\), and that in \(\delta\) is exactly \(2+1/u\), with no further powers of \(1/u\).

\begin{proof}
Fix \(K\).
Choose \(c_0\) so small that for \(|c|<c_0\), \(w\in K\) and \(\|g\|<1/2\) one has \(|r|<1\), \(x\Omega\subset\Omega\), and \(1-Q(t)\) stays in the disk about \(1\) contained in \(\Omega\) for \(t\in\Omega\).
This is possible since \(\lambda,x,r,Q\) are \(O(c)\) uniformly, \(\Omega\) is bounded and \(|cw|\) is small.
The maps \(\ECEL,\lambda,x\) are holomorphic in \((c,w,G_0)\) with \(|G_0|<1/2\).
The composition \(g(xt)\) is holomorphic into \(B\), and \(\Phi\) is holomorphic for \(|r|<1\).
The divided difference \(\mathcal Dg\) is holomorphic in \(g\), with \(\|\mathcal Dg\|\le\|g\|/\operatorname{dist}\) by Cauchy's estimate on the disk about \(1\).
At \(c=0\) one has \(\lambda=r=Q=0\), \(\ECEL=1\), \(\eta_1=1\), \(\Phi=1\), hence \(\eta_2=1\).
So \(1-\eta_2\) is a bounded holomorphic function of \(c\) with values in \(B\) vanishing at \(c=0\).
By the Schwarz lemma applied to each bounded linear functional, \((1-\eta_2)/c\) is holomorphic with a uniform bound.
To first order, \(\ECEL=1-c(1+w)+cw\log(1-G_0)+O(c^2)\) and \(g(xt)=g(0)+O(c)\), so
\(\eta_1=1-c\,(w+g(0)-w\log(1-G_0))+O(c^2)\).
Also \(\Phi=1+cw+O(c)\,r\), hence \(\eta_2=1-c\,(g(0)-w\log(1-G_0))+O(c^2)\), and \(\mathcal Dg\to g'(1)\).
This gives \eqref{eq:T0}.

The map \eqref{eq:T0} fixes \(g=0\).
Its derivative is \(L_wv=v(0)+(1+w)v(1)+v'(1)\), a constant function.
Thus \(L_w=(2+w)\Pi_w\) where \(\Pi_wv=L_wv/(2+w)\) is a rank-one projection onto constants, for \(w\ne-2\).
Solving \(v-L_wv=k\) with \(v=k+\beta\) gives \(\beta=-L_wk/(1+w)\), so
\begin{equation}\label{eq:IminusL}
 (I-L_w)^{-1}k=k-\frac{k(0)+(1+w)k(1)+k'(1)}{1+w}
\end{equation}
for every \(w\ne-1\), including \(w=-2\).
The analytic implicit function theorem at each \((0,w_0)\), \(w_0\in K\), gives a local holomorphic branch \(g_{c,w}\) with \(g_{0,w}=0\).
Local uniqueness glues these branches over the compact set \(K\) after decreasing \(c_0\).
For \(w\ne-2\) the eigenvalue \(2+w\) of \(L_w\) is simple and separated from the rest of its spectrum \(\{0\}\).
Analytic perturbation theory \cite[Chapter~VII]{Kato} gives the holomorphic simple eigenvalue \(\Lambda(c,w)\).

On the physical curve \(T_{c,w}\) is the operator \(T_\varepsilon\) of \cite[p.~223]{CEL}, by Lemma~\ref{le:celformula} and \eqref{eq:ceps}.
For small \(\varepsilon\), \(\|g_{c,w}\|<1/2\), so by the uniqueness in \cite[Proposition~4.1, Corollary~4.2(1)]{CEL} the two fixed points coincide.
By \cite[Corollary~4.2(3)]{CEL} the spectrum of the derivative outside a disk of radius \(\rho<1\) is one simple eigenvalue tending to \(2\).
Hence it equals \(\Lambda(c,w)\).
Finally \(\log|\alpha|=-\log\lambda=-\log c-\log(1-g(1))=1+u-\log(1-g(1))\).
The uniform remainder bounds follow from Cauchy's estimates on a slightly larger \(c\)-disk.
\end{proof}

Since \(g_{0,w}=0\), the fixed point and the log-scale correction are \(O(c)\), exponentially small in \(u\).
The leading terms \(\log|\alpha|=1+u+O(c)\) and \(\delta=2+1/u+O(\varepsilon u)\) are already implied by the analysis of \cite[\S4]{CEL}.
In the form \(|\alpha|=c^{-1}-\tfrac12+O(1/u)\) and \(\delta=2+1/u+O(\varepsilon)\) they appear in Na's Appendix~B \cite{Na} as a sketch.

\subsection{The first coefficients}\label{su:firstcoef}

\begin{proposition}\label{pr:firstcoef}
The first coefficients in \eqref{eq:celexp} are
\[
\begin{aligned}
 A_1&=-\frac{1+w+w^2}{2(1+w)},&
 A_2&=\frac{8w^5+25w^4+6w^3-23w^2-16w-1}{24(1+w)^3},\\
 \lambda_1&=-\frac{w^3}{2(1+w)},&
 \lambda_2&=\frac{w(11w^6+56w^5+57w^4-134w^3-335w^2-260w-68)}{24(1+w)^3(2+w)}.
\end{aligned}
\]
Equivalently, in powers of \(\varepsilon\) along the physical curve,
\[
 \log|\alpha|=1+u-\varepsilon\Bigl(\frac u2+\frac1{2(u+1)}\Bigr)
 +\varepsilon^2\frac{-u^5-16u^4-23u^3+6u^2+25u+8}{24(u+1)^3}+O(\varepsilon^3u^3)
\]
and \(\delta=2+u^{-1}-\varepsilon/(2u(u+1))+\varepsilon^2u^2\lambda_2(1/u)+O(\varepsilon^3u^3)\).
\end{proposition}

\begin{proof}
We expand \eqref{eq:celT} in \(c\) on series \(g=\sum_m c^mg_m(t)\) with \(g_m\) a polynomial of degree at most \(m\).
Such series are preserved by \(T_{c,w}\), since each positive power of \(t\) in \eqref{eq:celT} is accompanied by at least the same power of \(c\).
Their jets satisfy \(g^{(j)}(0),g^{(j)}(1)=O(c^j)\) for \(j\ge1\).
Write \(A=g(0)\), \(G_0=g(1)\), \(c\alpha_1=g'(0)\), \(c\gamma_1=g'(1)\), \(\omega=1-G_0\), \(\ell=\log\omega\), \(\theta=w\ell-A\) and \(\sigma=1+w-w\ell\).
Then \(\mathcal Dg=c\gamma_1+O(c^3)\), \(g(xt)=A+c^2\alpha_1\omega t+O(c^3)\) and \(\ECEL=\eul^{-c\sigma}\).
Expanding \(\Phi\) and \(\eta_1\) gives \(\eta_2=1+c\theta+c^2E_2+c^3E_3+O(c^4)\) with
\[
\begin{gathered}
 E_2=-\tfrac12\sigma^2+\sigma(w-\theta)+w\theta-w^2-\tfrac12w\omega t,\\
 E_3=E_3^0+\omega\bigl(-\alpha_1-w\theta+\tfrac12w^2\bigr)t-\tfrac16w\omega^2t^2,\qquad
 E_3^0=\tfrac13\sigma^3+\tfrac12\sigma^2\theta-w\sigma^2-w\sigma\theta+w^2\sigma .
\end{gathered}
\]
Substituting in \eqref{eq:celT} gives \(T_{c,w}g=Y_0+cY_1+c^2Y_2+O(c^3)\) with
\[
 Y_0=A+G_0-w\ell,\qquad Y_1=\gamma_1-E_2-\omega\theta,\qquad Y_2=\gamma_1(\theta-\omega t)-E_3-\omega E_2 .
\]
Write the image jets with primes.
To the orders needed,
\begin{equation}\label{eq:jets}
\begin{aligned}
 A'&=Y_0+cY_1(0)+c^2Y_2(0)+O(c^3),\\
 G_0'-A'&=\tfrac12cw\omega+c^2\omega\bigl[\alpha_1-\gamma_1+w\theta-\tfrac12w^2+\tfrac23w\omega\bigr]+O(c^3),\\
 \alpha_1'&=\tfrac12w\omega+c\,\omega\bigl[\alpha_1-\gamma_1+w\theta-\tfrac12w^2+\tfrac12w\omega\bigr]+O(c^2),\qquad
 \gamma_1'=\alpha_1'+\tfrac13cw\omega^2+O(c^2).
\end{aligned}
\end{equation}
Higher jets of \(g\) enter \(A'\) and \(G_0'\) only at order \(c^3\), and so they do not affect the coefficients computed here.

For the fixed point write \(G_0=c\Gamma_1+c^2\Gamma_2\), \(A=ca_1+c^2a_2\), \(\alpha_1=w/2+cp_1\), \(\gamma_1=w/2+cq_1\).
The last two rows of \eqref{eq:jets} give \(p_1=-w\Gamma_1/2+(w-w^2)/2\) and \(q_1=p_1+w/3\).
The second row gives \(\Gamma_1-a_1=w/2\) and \(\Gamma_2-a_2=-w\Gamma_1/2-w^2/2+2w/3\).
The first row, \(A'=A\), reads \(G_0-w\log(1-G_0)+cY_1(0)+c^2Y_2(0)=O(c^3)\).
Here \(Y_1(0)=(1+w+w^2)/2+c(q_1+w\Gamma_1)+O(c^2)\) and \(Y_2(0)=-(1+w^3)/3+(1+w^2)/2+O(c)\).
Since \(G_0-w\log(1-G_0)=(1+w)G_0+wG_0^2/2+O(G_0^3)\), order \(c\) gives \((1+w)\Gamma_1+(1+w+w^2)/2=0\).
Order \(c^2\) gives \((1+w)\Gamma_2=-w\Gamma_1^2/2-w\Gamma_1/2+(2w^3-5w-1)/6\).
Hence
\[
 \Gamma_1=-\frac{1+w+w^2}{2(1+w)},\qquad \Gamma_2=\frac{5w^5+16w^4-9w^3-38w^2-25w-4}{24(1+w)^3}.
\]
Then \(A_1=\Gamma_1\) and \(A_2=\Gamma_2+\Gamma_1^2/2\), which are the stated values.

For the eigenvalue linearize \eqref{eq:jets} at the fixed point in the jets \((a,b,s,r)=(\dot A,\dot G_0,\dot\alpha_1,\dot\gamma_1)\) of a variation \(v\).
One finds, with \(\nu_1=w(1+\Gamma_1)\) and \(\nu_2=w(\Gamma_2+\Gamma_1^2)+w(2+w)/2\),
\[
\begin{gathered}
 \dot A'=a+\bigl[(1+w)+c\nu_1+c^2\nu_2\bigr]b+cr+O(c^3),\\
 \dot G_0'-\dot A'=-\tfrac12cwb+c^2\bigl[-wa-(\tfrac12w^2+\tfrac43w)b\bigr]+O(c^3),\\
 \Lambda s=-\tfrac12wb+c\bigl[-wa-(\tfrac12w^2+w)b\bigr]+O(c^2),\qquad \Lambda(r-s)=-\tfrac23cwb+O(c^2).
\end{gathered}
\]
The eigen-equations are \(\Lambda a=\dot A'\) and \(\Lambda(b-a)=\dot G_0'-\dot A'\).
Normalize \(a=1\) and expand \(b=1+cb_1+c^2b_2\), \(s=s_0+cs_1\), \(r=s_0+cr_1\), \(\Lambda=L_0+c\lambda_1+c^2\lambda_2\).
Order zero gives \(L_0=2+w\) and \(b_1=s_0=-w/(2(2+w))\).
Order one gives \(\lambda_1=L_0s_0+\nu_1=-w^3/(2(1+w))\).
Order two gives \(\lambda_2=(1+w)b_2+\nu_1b_1+\nu_2+r_1\), where
\[
 L_0b_2=-\lambda_1b_1-\tfrac12wb_1-\tfrac12w^2-\tfrac73w,\qquad
 L_0s_1=-\lambda_1s_0-\tfrac12wb_1-2w-\tfrac12w^2,\qquad r_1=s_1-\frac{2w}{3L_0}.
\]
Collecting terms gives the stated \(\lambda_2\).
The conversion to \(\varepsilon\) uses \(c^nA_n(w)=\varepsilon^nu^nA_n(1/u)\).
\end{proof}

\subsection{Poles and denominators}\label{su:poles}

The rational structure of all coefficients is governed by the two resolvents in the proof of Theorem~\ref{th:cel}.
We now determine it exactly.

\begin{theorem}\label{th:denoms}
For every \(n\ge1\) the coefficients of \eqref{eq:celexp} have reduced forms over \(\Q\)
\[
 A_n=\frac{P_n(w)}{(1+w)^{2n-1}},\qquad \lambda_n=\frac{Q_n(w)}{(1+w)^{2n-1}(2+w)^{n-1}},
\]
with \(\deg P_n=3n-1\) and \(\deg Q_n=4n-1\).
At \(w=-1\) one has \(P_n(-1)=\Cat_{n-1}(-1)^n/2^{2n-1}\) and \(Q_n(-1)=-P_n(-1)\), where \(\Cat_j=\binom{2j}{j}/(j+1)\).
The pole of \(\lambda_n\) at \(w=-2\) has exact order \(n-1\).
For either list \(P_1,\dots,P_N\) or \(Q_1,\dots,Q_N\), the least positive integer clearing all coefficients is
\[
 D_N=\prod_{p\le N+1}p^{\,k_p+v_p(k_p!)},\qquad k_p=\lfloor N/(p-1)\rfloor .
\]
In particular \(\log D_N=N\log N+O(N)\).
In the variable \(u\), \(C_n(u)=u^nA_n(1/u)\) has its only finite pole at \(u=-1\), of order \(2n-1\), and \(C_n(0)=(-1)^n/(n+1)\).
The function \(D_n(u)=u^n\lambda_n(1/u)\) has poles only at \(u=0,-1,-\tfrac12\), the first of them simple.
\end{theorem}

The proof occupies the rest of this subsection.
We first describe the eigenvalue through a split of the operator.

\begin{lemma}\label{le:split}
Let \(\rho(\varepsilon,G_0)=1-(1+\varepsilon)\eul^{-\varepsilon}(1-G_0)^{\varepsilon}\).
Then \(Z=T_{c,w}-G_0-\rho/c\) is holomorphic in \((c,\varepsilon,g)\), with \(\varepsilon=cw\) treated as an independent variable, and contains no other dependence on \(w\).
Writing \(Kv=v(1)\mathbf 1\) and \(\Omega_0=(1+\varepsilon)\eul^{-\varepsilon}(1-G_0)^{\varepsilon-1}\),
\begin{equation}\label{eq:DTsplit}
 DT_{c,w}=DZ+(1+w\Omega_0)K,\qquad DZ_0v=v(0)+v'(1)\quad\text{at }c=0 .
\end{equation}
The eigenvalue \(\Lambda\) is the solution near \(2+w\) of
\begin{equation}\label{eq:eigeq}
 1=(1+w\Omega_0)\bigl[(\Lambda-DZ)^{-1}\mathbf 1\bigr](1).
\end{equation}
Moreover the fixed point satisfies the exact identity
\begin{equation}\label{eq:logid}
 \log|\alpha|=u+\frac{\log(1+\varepsilon)}{\varepsilon}-\frac1\varepsilon\log\bigl(1+cZ(1)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
With \(\varepsilon\) independent, \(\ECEL=\eul^{-c}\eul^{-\varepsilon}(1-G_0)^\varepsilon\), and \(\Phi\) depends on \(\varepsilon\) only.
At \(c=0\) with \(\varepsilon,g\) fixed, \(\eta_2=(1+\varepsilon)\eul^{-\varepsilon}(1-G_0)^\varepsilon\).
Thus \(1-\eta_2-\rho\) vanishes at \(c=0\) and is divisible holomorphically by \(c\).
With \(\eta_2(0,\varepsilon,g)\) substituted above,
\[
 Z=\frac{(1+\lambda)(1-\eta_2-\rho)}c+\frac\lambda c\,\rho+(1-Q)\eta_2\,\mathcal Dg ,
\]
where \(\lambda/c=1-G_0\).
Every term is holomorphic in \((c,\varepsilon,g)\) and free of \(w\).
Differentiating \(\rho/c\) in \(G_0\) gives \(\varepsilon\Omega_0/c=w\Omega_0\), whence \eqref{eq:DTsplit}.
At \(c=\varepsilon=0\), \(Z=g(0)+g'(1)\) by \eqref{eq:T0}.
An eigenvector with \(v(1)=1\) satisfies \((\Lambda-DZ)v=(1+w\Omega_0)\mathbf 1\), which gives \eqref{eq:eigeq}.
Evaluating \(g=T_{c,w}g\) at \(t=1\) gives \(\rho/c=-Z(1)\), that is \((1+\varepsilon)\eul^{-\varepsilon}(1-G_0)^\varepsilon=1+cZ(1)\).
Taking logarithms gives \(\varepsilon\log(1-G_0)=\varepsilon-\log(1+\varepsilon)+\log(1+cZ(1))\).
Combined with \(\log|\alpha|=1+u-\log(1-G_0)\) this is \eqref{eq:logid}.
\end{proof}

The denominators are controlled by a ring of divided-power type.
Put \(\RR=\Z[w,(1+w)^{-1},(2+w)^{-1}]\), and for \(n\ge0\) let \(D_n\) be the integer of Theorem~\ref{th:denoms}, with \(D_0=1\).
For a prime \(p\) write \(k_p(n)=\lfloor n/(p-1)\rfloor\), so that \(v_p(D_n)=k_p(n)+v_p(k_p(n)!)\).
Let \(S\) be \(\RR\) or the ring \(\RR[\tau]/(\tau^2)\) of dual numbers over \(\RR\), and let \(t\) be an indeterminate.
Write \(\mathcal B_S\) for the set of formal series \(\sum_{n\ge0}F_nt^n\) with \(F_n\in D_n^{-1}S\).
We say that such a series \emph{satisfies the bound}.

\begin{lemma}\label{le:divpow}
\textup{(1)} \(\mathcal B_S\) is a ring.

\textup{(2)} If \(F\in\mathcal B_S\) has \(F_0=0\), then \(F^r/r!\in\mathcal B_S\) for every \(r\ge1\), and \(\exp F\in\mathcal B_S\).

\textup{(3)} The series \(\sum_{j\ge0}t^j/(j+1)!=(\eul^t-1)/t\) and \(\sum_{j\ge0}(-1)^jt^j/(j+1)=\log(1+t)/t\) lie in \(\mathcal B_\RR\).
\end{lemma}

\begin{proof}
For (1) it suffices that \(D_iD_j\mid D_{i+j}\).
At a prime \(p\), floors are superadditive, so \(k_p(i)+k_p(j)\le k_p(i+j)\).
Also \(k_p(i)!\,k_p(j)!\) divides \((k_p(i)+k_p(j))!\), which divides \(k_p(i+j)!\).

For (2), the coefficient of \(t^n\) in \(F^r/r!\) is the sum, over multiplicity lists \((m_i)_{i\ge1}\) with \(\sum m_i=r\) and \(\sum im_i=n\), of \(\prod_iF_i^{m_i}/m_i!\).
So it suffices that \(\prod_iD_i^{m_i}m_i!\) divides \(D_n\) for every such list.
Fix \(p\) and put \(k_i=k_p(i)\).
If \(k_i>0\), put \(K_i=m_ik_i\).
The integer \((m_ik_i)!/((k_i!)^{m_i}m_i!)\) counts the partitions of \(m_ik_i\) labels into \(m_i\) unordered blocks of size \(k_i\).
Hence \(v_p(D_i^{m_i}m_i!)\le K_i+v_p(K_i!)\).
If \(k_i=0\), put \(K_i=\lfloor im_i/(p-1)\rfloor\).
Then \(v_p(D_i^{m_i}m_i!)=v_p(m_i!)\le\lfloor m_i/(p-1)\rfloor\le K_i\), by Legendre's formula.
In both cases \(K_i\le\lfloor im_i/(p-1)\rfloor\), so \(\sum_iK_i\le k_p(n)\).
Summing, and using \(\prod_iK_i!\mid(\sum_iK_i)!\), gives \(v_p(\prod_iD_i^{m_i}m_i!)\le k_p(n)+v_p(k_p(n)!)\).
Only \(r\le n\) contributes to \(t^n\) in \(\exp F=\sum_rF^r/r!\), so (1) gives \(\exp F\in\mathcal B_S\).

For (3), Legendre's formula gives \(v_p((j+1)!)=(j+1-s_p(j+1))/(p-1)\le j/(p-1)\), where \(s_p\) is the sum of the base-\(p\) digits.
So \(v_p((j+1)!)\le k_p(j)\le v_p(D_j)\), and a fortiori \(v_p(j+1)\le v_p(D_j)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:denoms}]
\emph{Rationality and pole locations.}
All \(c\)-coefficients of \(\ECEL\), \(\Phi\) and \(\log(1-G_0)\) lie in \(\Q[w]\).
At order \(m\) the fixed-point equation reads \((I-L_w)g_m=F_m\), where \(F_m\) is a polynomial in \(w\) and in the jets of \(g_j\), \(j<m\).
Indeed \(g_m\) enters order \(m\) only through \(L_w\), since the nonlinear terms of \(T_{0,w}\) involve at least two positive-order factors, and the remaining operator terms carry a factor \(c\).
By \eqref{eq:IminusL} every jet of \(g_m\) lies in \(\Q[w,(1+w)^{-1}]\).
We claim every jet of \(g_m\) has pole order at most \(2m-1\) at \(-1\).
A term of \(F_m\) linear in one \(g_j\) carries a factor \(c^k\) with \(k\ge1\), so its pole order is at most \(2(m-k)-1\).
A product of \(b\ge2\) factors \(g_{j_i}\) with \(\sum j_i\le m\) has pole order at most \(\sum(2j_i-1)\le2m-2\).
The inverse \eqref{eq:IminusL} adds at most one.
This proves the claim, and the same bound holds for \(A_m\).
For the eigenvalue, the resolvent of \(DZ_0\), a projection onto constants, is \(k\mapsto k/L+(k(0)+k'(1))/(L(L-1))\).
At \(L=2+w\) its only poles are at \(w=-2\) and \(w=-1\).
At \(c=0\), \eqref{eq:eigeq} reads \(1=(1+w)/(\Lambda-1)\), whose \(\Lambda\)-derivative at \(2+w\) is \(-1/(1+w)\).
Solving \eqref{eq:eigeq} order by order therefore keeps \(\lambda_n\) in \(\Q[w,(1+w)^{-1},(2+w)^{-1}]\).
There is no pole at \(w=0\), since \(\Lambda\) is holomorphic there.

\emph{Behavior at \(w=\infty\).}
Let \(\RR_0\) be the ring of series \(\sum_mc^mr_m(w)\) with \(r_m\in\Q(w)\) and \(r_m=O(w^m)\) at infinity.
Equivalently these are series \(\sum\varepsilon^m\tilde r_m(u)\) with \(\tilde r_m\) regular at \(u=0\).
It contains \(\varepsilon=cw\), \(u=1/w\), \((1+w)^{-1}\) and \((1+u)^{-1}=w/(1+w)\).
The function \(Z\) is a series in \(c^i\varepsilon^j\) with coefficients polynomial in the jets.
So if the jets lie in \(\RR_0\), so does \(Z\).
The fixed point is the unique formal solution of \(g=G_0+Z(t)-Z(1)\) together with \eqref{eq:logid}.
At order \(m\) the linear term of \eqref{eq:logid} is \((1+u)G_{0,m}\) up to lower orders, and \((1+u)^{-1}\in\RR_0\).
Hence all jets lie in \(\RR_0\).
In \eqref{eq:logid}, \(\varepsilon^{-1}c^jZ(1)^j=\varepsilon^{j-1}u^jZ(1)^j\) has every \(\varepsilon\)-coefficient divisible by \(u\) and regular at \(u=0\).
Therefore \(\log|\alpha|-1-u=[\log(1+\varepsilon)/\varepsilon-1]+u\cdot(\text{regular})\), and \(C_n(0)=(-1)^n/(n+1)\).
Since \(C_n\) is a polynomial of degree at most \(n\) plus a polar part at \(-1\), this shows \(\deg P_n=3n-1\), with leading coefficient \((-1)^n/(n+1)\).
For the eigenvalue, expand \eqref{eq:eigeq} as \(\Lambda=(1+w\Omega_0)(1+\sum_{k\ge1}[DZ^k\mathbf 1](1)\Lambda^{-k})\).
Since \(\Lambda^{-1}=O(w^{-1})\) and \(DZ\) is free of \(w\), \(\Lambda-w\Omega_0\in\RR_0\).
So each \(D_n\) has at most a simple pole at \(u=0\).
At \(u=0\) the identity \((1+\varepsilon)\eul^{-\varepsilon}(1-G_0)^\varepsilon=1\) holds to leading order in \(u\), so \(\Omega_0|_{u=0}=\eul^{H_0}\) with \(H_0(\varepsilon)=\log(1+\varepsilon)/\varepsilon-1\).
Hence \([u^{-1}]\Lambda=\eul^{H_0}\).
The coefficient of \(\varepsilon^n\) in \(\eul^{H_0}\) has \(2\)-adic valuation exactly \(-(n+v_2(n!))\).
Indeed the term using \(n\) copies of the linear coefficient \(-1/2\) of \(H_0\) contributes \((-1/2)^n/n!\).
Every other multiplicity list has strictly smaller \(2\)-denominator, because \(v_2(j+1)<j\) for \(j>1\) and products of multiplicity factorials divide \(n!\).
So the simple pole of \(D_n\) at \(u=0\) is present for every \(n\), and \(\deg Q_n=4n-1\).

\emph{The pole at \(-1\).}
By the pole count above, the coefficient of \((1+w)^{-(2n-1)}\) in \(g_n\) is a constant in \(t\), say \(\kappa_n\).
For \(n=1\), \(\kappa_1=-1/2\) by Proposition~\ref{pr:firstcoef}.
For \(n>1\), the only contribution of order \(2n-2\) to \(F_n\) is the quadratic term \(wG_0^2/2\) of \(-w\log(1-G_0)\), since a product of \(b\) inputs costs at most \(2m-b\).
On constants the inverse \eqref{eq:IminusL} is multiplication by \(-1/(1+w)\), and \(w=-1\) there.
Hence \(\kappa_n=\frac12\sum_{i=1}^{n-1}\kappa_i\kappa_{n-i}\), and the generating function solves a quadratic equation.
This gives \(\kappa_n=(-1)^n\Cat_{n-1}/2^{2n-1}\), and the same value for \(A_n\).
For the eigenvalue write \(M_i=[c^i]DT\) at the fixed point, so that \(M_0=L_w\).
By the same count as for \(g\), \(M_i\) has pole order at most \(2i-1\) for \(i\ge1\), and its top polar term is \(v\mapsto-\kappa_iv(1)\mathbf 1\), from differentiating \eqref{eq:T0}.
Normalize the eigenvector by \(v(1)=1\), \(v_0=1\), and expand \(v=\sum c^nv_n\).
We prove simultaneously that \(v_n\) has pole order at most \(2n-2\) and \(\lambda_n\) at most \(2n-1\), for \(n\ge1\).
At order \(n\) the difference equation \(\Lambda(v(t)-1)=(DTv)(t)-(DTv)(1)\) reads
\[
 (2+w)\bigl(v_n(t)-v_n(1)\bigr)=\sum_{\substack{i+j=n\\ i\ge1}}\Bigl[(M_iv_j)(t)-(M_iv_j)(1)-\lambda_i\bigl(v_j(t)-v_j(1)\bigr)\Bigr],
\]
since \(M_0\) has constant output.
The difference \((M_iv_j)(t)-(M_iv_j)(1)\) kills the highest constant output term, so it has pole order at most \(2i-2\) for \(j=0\) and at most \((2i-2)+(2j-2)\) for \(j\ge1\).
The products \(\lambda_i(v_j(t)-v_j(1))\) with \(i,j\ge1\) have pole order at most \((2i-1)+(2j-2)\le2n-3\).
So every product of two positive-order factors on the right has pole order at most \(2n-2\), and \(2+w\) is a unit at \(-1\), which gives the bound for \(v_n\).
Then \(\lambda_n=\sum_{i+j=n}(M_iv_j)(1)\), and only the term \(M_nv_0\) reaches order \(2n-1\).
Hence the top polar coefficient of \(\lambda_n\) is \(-\kappa_n\).
Since \(2+w=1\) at \(w=-1\), \(Q_n(-1)=-P_n(-1)\).
None of these vanish, so the poles have exact order \(2n-1\).
Since \(v_2(\Cat_{n-1})=s_2(n)-1\) with \(s_2\) the binary digit sum, \(-v_2(\kappa_n)=n+v_2(n!)\).

\emph{The pole at \(-2\).}
Put \(\rho_2=w+2\) and \(c=\rho_2 s\).
The coefficients \(M_j=[c^j]DT\) are regular at \(\rho_2=0\).
For an affine input \(v=a_0+bt\) with \(B=v(1)\),
\[
 M_0v=(2+w)B,\qquad M_1v=w(1+\Gamma_1)B-\tfrac12wBt,\qquad [t^2]M_2v=-\tfrac13wB .
\]
These follow from the first variation \(-c(wB+a_0)+c^2(-wB\Gamma_1-bt+a_0+\tfrac12wBt)\) of \(\eta_2\) and the contribution \(b(1-ct)\) of \((1-Q)\eta_2\mathcal Dg\).
At order \(c^2t^2\) only the variation of \(-cw(\lambda t\eta_1)^2/6\) inside \(\eta_2\) contributes.
More generally \(M_j\) maps polynomials into polynomials of degree at most \(j\) for \(j\le2\).
Write a polynomial jet as \(v+\rho_2k\) with \(v\) affine and \(k\in t^2\Q[t]\).
After this scaling, division of the operator by \(\rho_2\) leaves coefficients regular at \(\rho_2=0\).
At \(\rho_2=0\) the rescaled operator is
\[
 (v,k)\longmapsto\bigl(B(1-5s+st)+\ell_2(k),\ \tfrac23s^2Bt^2\bigr),\qquad \ell_2(k)=k(0)-k(1)+k'(1).
\]
At \(s=0\) it is a rank-one projection onto constants.
Its eigenvalue near \(1\) is \(\Lambda(\rho_2s,\rho_2-2)/\rho_2\) and has a regular recursion in \(s\) over the local ring at \(\rho_2=0\).
Since \(\ell_2(t^2)=1\), the specialization \(L(s)\) satisfies \(L^2-(1-4s)L-\tfrac23s^2=0\) with \(L(0)=1\).
Thus \(\lambda_n\) has pole order at most \(n-1\) at \(-2\), with top coefficient \([s^n]L\).
By the quadratic formula, for \(n\ge2\),
\[
 [s^n]L=\sum_{j=0}^{\lfloor(n-2)/2\rfloor}(-1)^j\Cat_j\Bigl(\frac23\Bigr)^{j+1}\binom{n-2}{2j}4^{n-2-2j}.
\]
The last summand, \(j=J\), has odd binomial coefficient.
For \(j=J-e<J\) its \(2\)-adic valuation exceeds that of the last summand by at least \(3e-s_2(e)>0\), since \(s_2(J+1)\le s_2(j+1)+s_2(e)\).
Hence \([s^n]L\ne0\) and the pole has exact order \(n-1\).

\emph{Denominators.}
We use Lemma~\ref{le:divpow} with \(t=c\).
In \eqref{eq:celT} use the coordinates \(H=-\log(1-G_0)\) and \(U=g-G_0\), so \(g=1-\eul^{-H}+U\), and solve
\[
 (T_{c,w}g)(1)-G_0=0,\qquad U(t)=(T_{c,w}g)(t)-(T_{c,w}g)(1).
\]
Then \(\lambda=c\eul^{-H}\), \(\ECEL=\exp[-c(1+w+wH)]\) and \(x=\lambda \ECEL\).
All substitutions into polynomial jets, including \(\mathcal Dg\), are integral operations.
The quotient \((1-\ECEL)/c\) uses \(c^j/(j+1)!\), by Lemma~\ref{le:divpow}(3), and so does \((1-\eta_1)/c\).
In \((\Phi-1)/c\) the term with \(r^j\), \(j\ge1\), carries the factor \(cw\) from \(\binom{1+cw}{j+1}\), so after division by \(c\) its cost fits \(c^j/(j+1)!\).
Thus the right sides satisfy the bound when the inputs do.
At each order the second equation determines \(U_n\), since the zero-order operator has constant output.
The first then determines \(H_n=A_n\) with multiplier \(1+w\).
By induction every \(A_n\) satisfies the bound.
For the eigenvalue apply the same operations over the dual numbers, with input \(H+\tau\eul^Hv(1)\), \(U+\tau(v-v(1))\), \(\tau^2=0\).
Before applying Lemma~\ref{le:divpow}(2) to an exponential, factor \(\exp(\tau b)=1+\tau b\) for each pure dual constant \(\tau b\).
Normalize \(v(1)=1\), \(v_0=1\).
The difference \(\Lambda(v(t)-1)=(DTv)(t)-(DTv)(1)\) determines \(v_n\) after division by \(2+w\), and \(\Lambda=(DTv)(1)\) determines \(\lambda_n\).
After clearing the monic pole factors, every coefficient of \(P_n\) and \(Q_n\) lies in \(D_n^{-1}\Z\).

For the lower bound fix a prime \(p\).
At \(p=2\) the valuation \(-v_2(\kappa_n)=n+v_2(n!)\) at \(w=-1\) attains the bound for every \(n\).
At an odd prime take \(n=k(p-1)\).
By \eqref{eq:logid} and the computation of \(Z\) at \(u=0\), which gives \(Z(1)|_{u=0}=G_0+b_\ast\) with \(b_\ast=\varepsilon(1-G_0)/(2(1+\varepsilon))\), one finds
\[
 [u]\,H=-1+\eul^{-H_0}\frac{2+\varepsilon}{2(1+\varepsilon)},\qquad [u^{-1}]\Lambda=\eul^{H_0}.
\]
Here \(b_\ast\) arises because at \(u=0\), \(\eta_2=1+c(-g(0)-b_\ast t)+O(c^2)\), so \(Z(t)=g(0)+b_\ast t+g'(1)\) and the difference equation gives \(U=b_\ast(t-1)\).
The coefficient of \(\varepsilon^n\) in \(\eul^{\pm H_0}\) has \(p\)-adic valuation exactly \(-k-v_p(k!)\).
The term with \(k\) parts of size \(p-1\) has this valuation.
A term with \(k-e\) such parts, \(e\ge1\), has remaining parts of total size \(e(p-1)\) costing at most \(v_p((e(p-1))!)\le e-1\).
This uses \(v_p(j+1)\le v_p(j!)\) for \(j\ne p-1\) and divisibility of multiplicity products.
The prefactor \((2+\varepsilon)/(2(1+\varepsilon))\) has constant term \(1\) and \(p\)-integral coefficients for odd \(p\). For \(j<n\), Lemma~\ref{le:divpow} with \(t=\varepsilon\) bounds the denominator exponent of \([\varepsilon^j]\eul^{-H_0}\) by \(k_p(j)+v_p(k_p(j)!)<k+v_p(k!)\). Hence multiplication by the prefactor preserves the valuation of the coefficient at order \(n\).
Each coefficient of the expansion at infinity of a rational function with monic denominator is an integral combination of its numerator coefficients.
So the bound \(D_N\) is attained at every prime through \(N\), for both lists.
Finally \(N!\mid D_N\) and \(\log D_N-\log N!\le\sum_{p\le N+1}(1+N/(p(p-1))+N/(p-1)^2)\log p=O(N)\).
\end{proof}

\begin{remark}\label{re:Na}
Na \cite{Na} gives absolutely convergent tree series for the quadratic constants by evaluating an auxiliary analytic family at the fixed value \(w=1/W(1/\eul)\) of the auxiliary parameter.
His series concerns that fixed slice and identifies its endpoint with the classical fixed point by a computer-assisted continuation.
Theorem~\ref{th:cel} instead varies the physical order, and it says nothing about convergence at \(d=2\).
\end{remark}

\subsection{Other returns near order one}\label{su:tent}

The doubling chart rests on the fact that the limiting operator \eqref{eq:T0} is constant-valued.
For other returns the limiting dynamics is a tent map with a longer orbit, and the scale law changes.

Let \(T_r(x)=1-r|x|\) with \(1<r<2\).
Suppose that \(0\) has exact period \(p\ge3\) for \(T_r\) and that \(D=\partial_rT_r^{\circ p}(0)\ne0\).
Put \(\sigma=\operatorname{sign}(T_r^{\circ(p-1)})'(1)\).

\begin{theorem}\label{th:tent}
For each such transverse primitive tent center there is a locally unique marked return branch of \eqref{eq:return} with \(\varphi\) tending to \(T_r\), for small \(\varepsilon=d-1>0\).
Write \(a=\sigma h\) with \(h>0\) and put \(\tau=r^{-(p-1)/\varepsilon}\).
Then \(h/\tau\), the profile \(f\) and the scaled eigenvalue \(h\delta/\varepsilon\) are convergent germs in \((\varepsilon,\tau,\tau/\varepsilon)\).
The limit of \(h/\tau\) is positive, and
\[
 \lim_{\varepsilon\downarrow0}\frac{h\delta}{\varepsilon}=\sigma rD .
\]
The remaining spectrum of the normalized derivative tends to \(0\).
For the itineraries \(RL^{p-2}\) the center is the unique simple root \(r_p\in(1,2)\) of \((2-r)r^{p-1}=1\) above the maximum of the left side, and all hypotheses hold.
\end{theorem}

Thus \(\delta\) grows like \(\varepsilon r^{(p-1)/\varepsilon}\) for these returns, whereas for doubling \(\delta\to2\).
The doubling chart cannot be extended verbatim to other periods.

\begin{proof}
Work with analytic \(f\) on a bounded stadium about \([0,1]\), \(f(0)=1\), near \(1-rz\).
Near \(1\) write \(P=\varphi^{\circ(p-1)}\), using the fixed signs of the intermediate orbit, and let \(D_f=P'(1)\) denote spatial differentiation.
All evaluations of \(f\) stay in interior disks.
Write \(\vartheta=h^\varepsilon\).
It plays for this return the role of the scalar \(\ECEL=\lambda^\varepsilon\) of \eqref{eq:celaux}, but it is a different quantity.
Treat \(\vartheta\) as an independent unknown and solve
\[
 P(1)=\sigma h,\qquad \sigma\vartheta D_f=1,\qquad f(z)=1+\sigma\,\frac{P(f(h\vartheta z))-P(1)}{h}
\]
in the components of degree at least two of the last equation, the slope being enforced by the second.
At \(h=\varepsilon=0\) the higher rows have identity derivative, the first equation fixes the slope through \(D\ne0\), and the second gives \(\vartheta_0=r^{1-p}\).
By the implicit function theorem \(f\) and \(\vartheta\) are analytic in \((\varepsilon,h)\).
Write \(\log(\vartheta/\vartheta_0)=\varepsilon U(\varepsilon)+hV(\varepsilon,h)\).
The physical condition \(\vartheta=h^\varepsilon\) becomes, for \(k=h/\tau\),
\(k=\exp\bigl(U+(\tau/\varepsilon)kV(\varepsilon,\tau k)\bigr)\).
This is regular at \(k=\exp U(0)\) in the variables \((\varepsilon,\tau,\tau/\varepsilon)\).
This proves existence, local uniqueness and the analyticity of \(h/\tau\) and \(f\).

Let \(\mathcal R(f,h,\vartheta)\) be the right side of the profile equation with \(h,\vartheta\) free.
Differentiating the normalized return gives
\[
 D\mathcal R_p=\mathcal R_f+\sigma\Bigl(\mathcal R_h+\frac\varepsilon h\vartheta\mathcal R_{\vartheta}\Bigr)\otimes d_f[P(1)] .
\]
After multiplication by \(h/\varepsilon\) this is analytic in the stated variables and tends to \(\sigma(-rz)\otimes d_f[P(1)]\), whose nonzero eigenvalue is \(\sigma rD\).
Split the space into the slope direction and the kernel of \(d_f[P(1)]\).
The large column remains transverse after scaling.
In these coordinates the derivative is a large diagonal rank-one term plus a bounded operator whose lower row tends to zero, because \(\mathcal R_f\) has only slope output at the limit.
The Schur complement off the large eigenvalue gives the assertion on the remaining spectrum.
On bounded annuli the inverse top entry tends to zero, and outside a fixed disk one uses the resolvent of a rank-one operator.

The maps are unimodal because \(f'\) is close to \(-r\).
The interval \([-1,1]\) is invariant since \(r<2\).
Its \(h\)-scaled copy has disjoint first \(p\) images, by distinctness of the limiting orbit, and returns into itself by the equation.
For \(RL^{p-2}\) iterate \(x\mapsto1+rx\) on the negative side: the center equation is \((2-r)r^{p-1}=1\).
The left side increases from \(1\) at \(r=1\), has a unique interior maximum on \((1,2)\) exceeding \(1\), and decreases to \(0\).
Hence it crosses \(1\) at exactly one simple root above the maximum, so \(D\ne0\).
The negative iterates increase up to zero by backward iteration from zero, which gives the itinerary and the prime period.
\end{proof}

\subsection{Continuation around order one}\label{su:celcont}

The physical germ at \(d=1\) continues along paths that wind around \(d=1\).
In the variables \((c,w)\) such paths first stay near \(c=0\), where Theorem~\ref{th:cel} applies.
On distant windings \(w\) is small while \(c\) can grow, and at \(w=0\) the fixed points of \eqref{eq:celT} are constant functions.
Their derivative acquires the eigenvalue one at a sequence of real values \(\pm c_m\) of \(c\), one pair for every even \(m\), and unfolding each of these resonances produces branch points.
For an even integer \(m\ge2\) let \(l_m\) be the root in \((0,1)\) of
\[
 l_m^m+\Bigl(\frac{l_m}{1+l_m}\Bigr)^m=1,
\]
and put \(x_m=l_m/(1+l_m)\) and \(c_m=\log(1+l_m)\).
The left side increases strictly with \(l\) and decreases strictly with \(m\) for fixed \(0<l<1\), so \(c_m\) increases strictly with \(m\), and \(c_m\to\log2\).
The first value is \(c_2=0.6329\ldots\), with \(l_2=0.8832\ldots\) a root of \(l^4+2l^3+l^2-2l-1\).

\begin{proposition}\label{pr:celcont}
Write \(z=-1-\log(d-1)\), with any determination of the logarithm.
For \(M\) large and \(h_0>0\) small, the contraction \(\lambda\) and the eigenvalue \(\delta\) continue from real \(d\) slightly above \(1\) to holomorphic functions of \(z\) on the connected domain \(\mathcal U=\{\Re z>M,\ \eul^{-1-\Re z}|z|<h_0\}\).
Distinct points of \(\mathcal U\) over the same \(d\) give distinct values of \(\lambda\) and distinct values of \(\delta\).
There are \(\asymp1/|d-1|\) such points as \(d\to1\).
\end{proposition}

\begin{theorem}\label{th:folds}
Let \(m\ge2\) be even and \(c_0\in\{c_m,-c_m\}\).
There is \(C_{c_0}\ne0\) such that, for every integer \(n\) with \(|n|\) large and \(\zeta_n=(2\pi\mathrm in)^{-1}\), the two points
\[
 d=1+c_0\zeta_n\pm C_{c_0}\zeta_n^{3/2}+O(\zeta_n^2)
\]
are simple square-root branch points of both \(\lambda\) and \(\delta\), on determinations of the physical germ reached along paths in any prescribed punctured neighborhood of \(d=1\).
The marked eigenvalue is simple on a neighborhood of these points.
\end{theorem}

So the number of determinations over shrinking punctured neighborhoods of \(d=1\) is unbounded, and no finite-sheeted local model accounts for these continuations.
The branch points accumulate at \(d=1\) along the rays \(\arg(d-1)=\pm\pi/2\), in pairs whose two members differ by a term of order \(|n|^{-3/2}\), and for each even \(m\) their distances from \(d=1\) are \(c_m/(2\pi|n|)+O(|n|^{-3/2})\).
Theorem~\ref{th:folds} does not determine a maximal domain of the physical branch.
The small complex auxiliary family is that of Collet, Eckmann and Lanford \cite[p.~229]{CEL}, made rigorous in Theorem~\ref{th:cel}, and the Lambert coordinate and the local square-root mechanism are standard.

\begin{proof}[Proof of Proposition~\ref{pr:celcont}]
For \(\Re z>M\) the disk \(|u-z|\le2(\log|z|+\pi)\) misses \((-\infty,0]\), whose distance from \(z\) is at least \(|z|\).
With the principal logarithm, \(u\mapsto z-\log u\) maps this disk into itself with derivative \(O(1/|z|)\).
Its fixed point \(u(z)\) is holomorphic and solves \(u+\log u=z\), and for real \(z\) it is \(u=W(1/(\eul\varepsilon))\) of \eqref{eq:celvars}.
Put \(\varepsilon=\eul^{-1-z}\), \(c=\varepsilon u=\eul^{-1-u}\) and \(w=1/u\).
On \(\mathcal U\), \(|c|\le2\eul^{-1-\Re z}|z|<2h_0\) and \(|w|\le2/M\), so \((c,w)\) lies in the domain of Theorem~\ref{th:cel}.
There \(\lambda=c(1-g_{c,w}(1))\) and \(\delta=\Lambda(c,w)\) are holomorphic in \(z\).
The domain \(\mathcal U\) is connected by vertical segments to the real axis, so these functions continue the physical germ.

Two points of \(\mathcal U\) over the same \(d\) differ by a nonzero multiple of \(2\pi i\), so their values \(u_1,u_2\) differ.
Label them with \(|u_2|\le|u_1|=U\).
Since \(g_{c,w}=O(c)\), \(\lambda=c+c^2f(c,w)\) with \(f\) holomorphic.
Write \(c_1^2f(c_1,w_1)-c_2^2f(c_2,w_2)=(c_1^2-c_2^2)f(c_1,w_1)+c_2^2(f(c_1,w_1)-f(c_2,w_2))\) and use \(c_i=\varepsilon u_i\) and \(|w_1-w_2|=|u_1-u_2|/|u_1u_2|\).
This gives \(\lambda(c_1,w_1)-\lambda(c_2,w_2)=\varepsilon(u_1-u_2)(1+O(|\varepsilon|U+|\varepsilon|))\), which is nonzero since \(|\varepsilon|U=O(h_0)\).
For \(\delta\) we use the identity \(\Lambda(c,0)=2\), proved in the next paragraph.
With \(\Lambda(0,w)=2+w\) it shows that \(\delta-2-w\) vanishes on both coordinate axes, so \(\delta=2+w+\varepsilon g_1(c,w)\) with \(g_1\) holomorphic.
Since \(|c_1-c_2|\le|\varepsilon|U^2|w_1-w_2|\), this gives \(\delta(c_1,w_1)-\delta(c_2,w_2)=(w_1-w_2)(1+O(|\varepsilon|^2U^2+|\varepsilon|))\ne0\).
The points over \(d\) are \(z+2\pi ik\) with \(|z+2\pi ik|<h_0/|\varepsilon|\), and there are \(\asymp h_0/|\varepsilon|\) of them.

\emph{The constant family.}
At \(w=0\), \(\ECEL=\eul^{-c}\) and \(\Phi\equiv1\), so \(\eta_2=\eta_1\).
On constant functions \(g=G\) the divided difference vanishes, and \eqref{eq:celT} becomes \(G\mapsto G+(1+\lambda)(1-\eul^{-c}(1+\lambda))/c\) with \(\lambda=c(1-G)\).
Its fixed point is \(\bar G_c=1-(\eul^c-1)/c\), which is \(g_{c,0}\) by uniqueness, with \(\lambda_c=\eul^c-1\).
Its derivative there is \(2\eul^{-c}(1+\lambda_c)=2\), so \(2\) is an eigenvalue of \(DT_{c,0}(\bar G_c)\) with a constant eigenvector, and \(\Lambda(c,0)=2\) by simplicity.
\end{proof}

The proof of Theorem~\ref{th:folds} follows the affine family \(\bar G_c\) from \(c=0\) to a resonance and unfolds the resonance there.
Three inputs are needed: the spectrum of the derivative along the affine family, the coefficients of the reduced equation at a resonance, and the signs of three numbers attached to the resonance.
We take them in turn.

\emph{The derivative along the affine family.}
For real \(c\) with \(|c|<\log2\) put \(\lambda_c=\eul^c-1\) and \(x_c=\lambda_c/(1+\lambda_c)=1-\eul^{-c}\).
Both have modulus less than one.
Let \(J_c=[0,1]\) for \(c\ge0\), and for \(c<0\) let \(J_c\) be the image of \([0,1]\) under \(t\mapsto\beta-\beta^2t\), \(\beta=\eul^{-c}\).
The maps \(t\mapsto x_ct\) and \(t\mapsto1-\lambda_ct\) send \(J_c\) into itself with slopes of modulus less than one, and \(1-\lambda_ct>0\) on \(J_c\).
This is clear for \(c\ge0\).
For \(c<0\) put \(l=\beta-1\).
Then \(J_c=[-\beta l,\beta]\), \(x_c=-l\) and \(-\lambda_c=l/\beta\), the two images are \([-\beta l,\beta l^2]\) and \([1-l^2,\beta]\), and \(1-\lambda_ct\ge1-l^2\) on \(J_c\).
So a thin stadium \(\Omega_c\) about \(J_c\) is mapped by both into a thinner stadium about \(J_c\), hence into itself with closure, and \(1-\lambda_ct\) has no zero on \(\overline{\Omega_c}\).
These strict inclusions persist for complex \(c'\) near \(c\), with the same stadium.

\begin{lemma}\label{le:affine}
Let \(c\) be real with \(|c|<\log2\), let \(B_c\) be the algebra of functions holomorphic on \(\Omega_c\) and continuous on its closure, and let \(c'\) be complex and close to \(c\).
Then \((c',w,g)\mapsto T_{c',w}(g)\) is holomorphic into \(B_c\) near \((c',0,\bar G_{c'})\), and its derivative in \(g\) at \((c',0,\bar G_{c'})\) is the compact operator
\[
 T_{c'}h(t)=h(1)+h(x_{c'}t)+(1-\lambda_{c'}t)\,\frac{h(1)-h(1-\lambda_{c'}t)}{\lambda_{c'}t} .
\]
Its nonzero eigenvalues, with multiplicities, are the nonzero entries of \(2\) and \(x_{c'}^j+(-\lambda_{c'})^j\), \(j\ge1\).
For real \(c\) the value \(1\) occurs exactly when \(c=\pm c_m\) for some even \(m\ge2\), and then only for \(j=m\), with multiplicity one.
The eigenvalue \(2\) is simple for every \(c'\) near the real interval \((-\log2,\log2)\).
\end{lemma}

\begin{proof}
At \(w=0\) and \(g=\bar G_{c'}\) one has \(\eta_1=1\) and \(Q=\lambda_{c'}t\), so \(T_{c',w}(g)\) is holomorphic near these data by interior evaluation and analytic division, using the strict inclusions.
The derivative is the displayed operator, which is compact on \(B_c\) by restriction from a larger stadium.
It maps polynomials of degree at most \(j\) to themselves, with \(T_{c'}1=2\) and
\[
 T_{c'}t^j=1+x_{c'}^jt^j+\sum_{i=1}^j(1-\lambda_{c'}t)^i\qquad(j\ge1).
\]
A Riesz projection at an isolated nonzero eigenvalue maps each space of polynomials into itself, and polynomials are dense in \(B_c\) by Runge's theorem, since \(\Omega_c\) is simply connected.
So its finite-dimensional range is spanned by polynomials, and the nonzero eigenvalues are the nonzero diagonal entries \(2\) and \(x_{c'}^j+(-\lambda_{c'})^j\), with their triangular multiplicities.
Since \(|x_{c'}|+|\lambda_{c'}|<2\), the eigenvalue \(2\) is simple.
For real \(c\ge0\) and odd \(j\) the diagonal entry is \(x_c^j-\lambda_c^j<1\).
For even \(j\) it is \(x_c^j+\lambda_c^j\), which increases strictly with \(c\) and decreases strictly with \(j\), and equals \(1\) exactly at \(c=c_j\).
For \(c<0\) one has \(|x_c|=\eul^{-c}-1\) and \(|\lambda_c|=1-\eul^{c}\), which are the values \(\lambda_{-c}\) and \(x_{-c}\), so the entry for even \(j\) equals its value at \(-c\), and for odd \(j\) it is \(|\lambda_c|^j-|x_c|^j<1\).
\end{proof}

\emph{The reduced equation at a resonance.}
Fix \(c_0\in\{c_m,-c_m\}\), put \(b_0=\eul^{c_0}\) and \(l_0=b_0-1=\lambda_{c_0}\), and write \(X=x_{c_0}\), \(Y=-l_0\).
Both \(X^m\) and \(Y^m\) are positive, and \(X^m+Y^m=1\).
The two affine arguments of \(T_{c_0}\) are \(A(t)=Xt\) and \(B(t)=1+Yt\), and by Lemma~\ref{le:affine} the eigenvalue \(1\) of \(T_{c_0}\) is simple, with a polynomial eigenvector \(\psi\) of degree \(m\), normalized to be monic.
A direct computation from the formula for \(T_{c'}\) gives
\begin{equation}\label{eq:tTderiv}
 \bigl(t\,T_{c_0}h\bigr)'=(th)'\circ A+(th)'\circ B,
\end{equation}
where on the right the derivative of \(th\) is taken before evaluation.
Differentiating \(m\) more times, \((tT_{c_0}h)^{(m+1)}=X^m(th)^{(m+1)}\circ A+Y^m(th)^{(m+1)}\circ B\).
Let \(\nu\) be the invariant probability of the pair \(A,B\) with weights \(X^m,Y^m\).
It is supported on the real invariant interval \(J_{c_0}\), and the functional
\[
 \mathsf m(h)=\frac1{(m+1)!}\int(th)^{(m+1)}\,d\nu
\]
satisfies \(\mathsf m\circ T_{c_0}=\mathsf m\), vanishes on polynomials of degree less than \(m\), and has \(\mathsf m(\psi)=1\).
So \(\mathsf m\) is the left eigenfunctional of \(T_{c_0}\) at \(1\) with this normalization.

Choose the logarithm of \(c\) with imaginary part \(0\) near \(c_m\) and \(\pi\) near \(-c_m\).
For an integer \(n\) with \(|n|\) large put \(\zeta=\zeta_n\) and
\[
 u=-1-\log c+2\pi\mathrm in,\qquad w=\frac1u=\frac\zeta{1-\zeta(1+\log c)},\qquad d=1+\frac cu .
\]
These are the substitutions \eqref{eq:celvars} along the corresponding determination, and we also let \(\zeta\) vary in a small disk about \(0\).
Write \(g=\bar G_c+s\psi+y\) with \(\mathsf m(y)=0\), and solve the component of \(T_{c,w}(g)-g\) in \(\ker\mathsf m\) for \(y\) by the implicit function theorem.
At \(\zeta=s=0\) one has \(y=0\) for all \(c\), and \(\partial_sy=0\) at the center.
Applying \(\mathsf m\) to the residual leaves
\begin{equation}\label{eq:celreduced}
 0=k_1(c-c_0)s+k_2s^2+k_3\zeta+O\bigl((|c-c_0|+|s|)^3+|\zeta|(|c-c_0|+|s|)+|\zeta|^2\bigr).
\end{equation}
Here \(k_1=\frac{d}{dc}(x_c^m+\lambda_c^m)|_{c_0}\) is the derivative of the simple eigenvalue along the affine family.
It is positive at \(c_m\) and negative at \(-c_m\), since \(x_c^m+\lambda_c^m\) is even in \(c\) and increases with \(|c|\).
Next \(k_2=\frac12\mathsf m(D_g^2T_{c_0,0}(\bar G_{c_0})[\psi,\psi])\).
Finally \(k_3=\mathsf m(\partial_wT_{c_0,0}(\bar G_{c_0}))\), since \(w=\zeta+O(\zeta^2)\).
Terms from the eliminated component vanish at these orders after applying \(\mathsf m\).

\emph{The forcing.}
At constant input the derivative of \(\eta_1\) in \(w\) is constant, and \(\partial_w\Phi=-c(1-r)\log(1-r)/r\) at \(w=0\), with \(r=\lambda_{c_0}t\).
So modulo constants \(\partial_wT_{c_0,0}(\bar G_{c_0})=b_0(1-l_0t)\log(1-l_0t)/(l_0t)\), and the constants are annihilated by \(\mathsf m\).
The function \(\phi(t)=(1-l_0t)\log(1-l_0t)\) has \(\phi^{(j)}(t)=l_0^j(j-2)!\,(1-l_0t)^{1-j}\) for \(j\ge2\).
Hence
\begin{equation}\label{eq:k3}
 k_3=\frac{b_0}{l_0(m+1)!}\int\phi^{(m+1)}\,d\nu=\frac{b_0\,l_0^m}{m(m+1)}\int(1-l_0t)^{-m}\,d\nu(t)>0 ,
\end{equation}
since \(m\) is even and \(1-l_0t>0\) on \(J_{c_0}\).

\emph{The rows.}
The sign of \(k_2\) and the derivatives of the two readouts along \(\psi\) are best computed in the logarithmic derivative of the signed root.
Put \(b=1+l_m\), \(x=x_m\) and \(y=-l_m\), and let
\[
 \mathsf C(u)=1+xu,\qquad \mathsf B(u)=yu .
\]
There is a polynomial \(P\) of degree \(m\) with \(P=P\circ\mathsf C+P\circ\mathsf B\) and \([u^m]P=(-1)^{m/2}\), unique by triangularity.
Let \(\rho\) and \(\mu\) be the invariant probabilities of the pair \((\mathsf C,\mathsf B)\) with weights \((1/2,1/2)\) and \((x^m,l_m^m)\), both supported on \([-bl_m,b]\).
Put
\begin{equation}\label{eq:rows}
\begin{gathered}
 I=\int_0^1P(u)\,du,\qquad M=\int\Bigl(\frac1{l_m}-xu\Bigr)P'(\mathsf C(u))\,d\rho(u),\\
 Q=\frac{m\,(x^{m-1}-by^{m-1})\,I}b+b\int\frac{(\mathsf F\mathsf D)^{(m)}(u)}{P^{(m)}}\,d\mu(u),\\
 \mathsf F(u)=\int_{\mathsf C(u)}^bP(v)\,dv,\qquad \mathsf D(u)=P'(yu).
\end{gathered}
\end{equation}

\begin{lemma}\label{le:celrows}
At \(c_0=c_m\) the derivative \(\partial_s\lambda\) at the center is a nonzero multiple of \(I\), the derivative \(\partial_s\Lambda\) is a nonzero multiple of \(M\), and \(k_2\) is a nonzero multiple of \(Q\).
At \(c_0=-c_m\) the same holds for \(\partial_s\lambda\) and \(\partial_s\Lambda\), and \(k_2\ne0\) if \(k_2\ne0\) at \(c_m\).
\end{lemma}

\begin{proposition}\label{pr:rows}
For every even \(m\ge2\), \(I>0\), \(M<0\) and \(Q>0\).
\end{proposition}

For \(m\le254\) Proposition~\ref{pr:rows} is a finite computation, stated as Computer-assisted Proposition~\ref{pr:celrows} below, and for \(m\ge256\) it is proved by hand in Appendix~\ref{ap:rows}.
We first finish the proof of Theorem~\ref{th:folds}, then prove Lemma~\ref{le:celrows}.

\begin{proof}[Proof of Theorem~\ref{th:folds}]
\emph{Access.}
Fix \(r_0>0\) smaller than the radius of the disk about \(c_0\) used below, and let \(\Gamma\) be the path in the \(c\)-plane that runs along the real axis from a small \(c\) of the sign of \(c_0\) to \(c_0\), except that it passes around each \(\pm c_{m'}\) with \(m'<m\) on the upper semicircle of radius \(r_0\), and stops at distance \(r_0\) before \(c_0\).
By Lemma~\ref{le:affine}, for \(r_0\) small, the operator \(T_c\) does not have the eigenvalue \(1\) at any point of \(\Gamma\).
Indeed only finitely many diagonal entries can equal \(1\) on the compact set \(\Gamma\), since \(|x_c|,|\lambda_c|\le\kappa<1\) there, and each of them has only isolated zeros near the real axis.
So the implicit function theorem, applied on finitely many stadiums \(\Omega_c\) and glued by local uniqueness on overlaps, continues \(g_{c,w}\) and the simple eigenvalue \(\Lambda(c,w)\) holomorphically to a neighborhood of \(\Gamma\times\{0\}\).
Since \(\Gamma\) is an arc, this gluing has no monodromy, and the semicircles lie in the upper half-plane for both signs of \(c_0\).
Along \(\Gamma\), with \(w=1/u\) as above, \(|w|\le(2\pi|n|-C)^{-1}\), which lies in this neighborhood for \(|n|\) large.
For small \(c\) the point lies in \(\mathcal U\), since \(z=u+\log u\) and \(\eul^{-1-\Re z}|z|\sim|c|\), so \(\lambda\) and \(\Lambda\) continue the physical germ along \(\Gamma\).
The order is \(d=1+c/u\), with \(d'(c)=(u+1)/u^2\ne0\), and along \(\Gamma\) one has \(|d-1|=O(1/|n|)\), which is inside any prescribed punctured neighborhood of \(1\) for \(|n|\) large.

\emph{The branch points.}
Along \(\Gamma\) and near \(c_0\) the elements are uniformly close on \([0,1]\) to the affine maps \(f_c=1-\eul^ct\), whose chord is the constant \(-\eul^c\), and \(|\lambda|<1\) and \(d\) is close to \(1\).
So the continuation stays in the set \(U\) of Section~\ref{su:complexsheets}, and the sheet integer is \(0\) on the determinations reached here, by Theorem~\ref{th:degree}(1).
By \eqref{eq:k3}, Lemma~\ref{le:celrows} and Proposition~\ref{pr:rows}, the coefficients \(k_1,k_2,k_3\) of \eqref{eq:celreduced} are nonzero, and both readouts have nonzero \(s\)-derivatives at the center.
Weierstrass preparation in \(s\) gives a monic quadratic with discriminant
\[
 (k_1/k_2)^2(c-c_0)^2-4(k_3/k_2)\zeta+O\bigl(|c-c_0|^3+|\zeta||c-c_0|+|\zeta|^2\bigr).
\]
Indeed at \(\zeta=0\) one root vanishes identically and the other has slope \(-k_1/k_2\), and at \(c=c_0\) the constant term has \(\zeta\)-derivative \(k_3/k_2\).
After scaling \(c-c_0=\zeta^{1/2}\tau\), its zeros are \(c_\pm=c_0\pm C'\zeta^{1/2}+O(\zeta)\), \(C'=2\sqrt{k_2k_3}/k_1\), and by Rouch\'e's theorem they are its only zeros in a fixed small disk.
The continuation along \(\Gamma\) enters this disk on the root that vanishes at \(\zeta=0\), by uniqueness of the implicit solution near the affine family.
It continues to either zero along paths in the disk that avoid the other zero, and there \(s\) has a simple square-root branch point in \(c\).
The order \(d=1+cw\) has \(\partial_cd=\zeta+O(\zeta^2)\) uniformly, so it is injective on a smaller convex disk, and the square root persists in \(d\).
The readouts \(\lambda\) and \(\delta=\Lambda\) have nonzero \(s\)-derivatives at the center, hence near it.
They have genuine square-root terms in \(d-d_\pm\), where \(d_\pm=1+c_\pm w(c_\pm)=1+c_0\zeta\pm C'\zeta^{3/2}+O(\zeta^2)\), since \(w=\zeta+O(\zeta^2)\).
This is the assertion with \(C_{c_0}=C'\).
The eigenvalue near \(2\) stays simple on the disk, by Lemma~\ref{le:affine} and continuity.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{le:celrows}]
At \(w=0\) the map \(T_{c,0}\) is the renormalization \(f\mapsto-\lambda^{-1}f(f(at))\), \(\lambda=-f(1)\), \(a=\lambda\eul^{-c}\), written in the variable \(g\) of \eqref{eq:celf}, as the proof of Lemma~\ref{le:celformula} shows with \(\ECEL=\eul^{-c}\) and \(\Phi\equiv1\).
Near \(f_c=1-\eul^ct\) put \(p=\log(-f'/\eul^c)\), so that \(f=1-\eul^c\int_0^t\eul^p\).
Since \(a/\lambda=\eul^{-c}\), the renormalization acts by
\[
 \mathcal R_c(p)(t)=p(at)+p\bigl(f(at)\bigr),\qquad \lambda=\eul^c\int_0^1\eul^p-1,\qquad a=\lambda\eul^{-c} .
\]
On a stadium about \(J_c\) this is a holomorphic map of \(p\) near \(0\), with derivative \(\mathcal L_ch=h\circ A+h\circ B\) at \(p=0\), by the strict inclusions.
The two maps \(g\mapsto p\) and \(p\mapsto g\) are holomorphic between germs on slightly different stadiums, and they carry fixed points to fixed points, with the same scale \(\lambda=-f(1)\).
At a fixed point their derivatives conjugate the two derivatives of renormalization, so they carry the affine family to the affine family, the simple eigenvalue \(1\) at \(c_0\) to the simple eigenvalue \(1\), and the marked eigenvalue to the marked eigenvalue.
The image of \(\psi\) is \(-(c_0/b_0)(t\psi)'\), an eigenvector of \(\mathcal L_{c_0}\) for the eigenvalue \(1\), hence a nonzero multiple of the polynomial \(H\) with \(\mathcal L_{c_0}H=H\) described below.

At \(w=0\) the fixed points near the center consist of the affine family \(\{s=0\}\) and, since \eqref{eq:celreduced} at \(\zeta=0\) is divisible by \(s\), of one further curve \(k_1(c-c_0)+k_2s+O(|c-c_0|^2+s^2)=0\), the secondary branch.
The order \(c\) is a local coordinate on the secondary branch exactly when \(k_2\ne0\).
This description does not depend on the coordinates, so \(k_2\ne0\) if and only if the quadratic coefficient of the reduced equation of \(\mathcal R_c\) is nonzero.
The scale \(\lambda=-f(1)\) is the same function in both coordinates, so \(\partial_s\lambda\) at the center is a nonzero multiple of its derivative along \(H\).
The marked eigenvalue equals \(2\) along the affine family, so \(\partial_s\Lambda\) at the center is its derivative along the secondary branch in the parameter \(s\), which the conjugacy preserves.
It is therefore a nonzero multiple of the derivative of the marked eigenvalue of \(\mathcal L\) along \(H\) at fixed \(c\), for the same reason.

At the positive center \(c_0=c_m\) one has \(b_0=b\), \(X=x\), \(Y=y\), and \(\varphi(t)=b-b^2t\) conjugates \(A\) to \(\mathsf C\) and \(B\) to \(\mathsf B\), mapping \([0,1]\) onto \([-bl_m,b]\).
So \(H=P\circ\varphi\).
At the negative center \(b_0=1/b\), \(X=y\) and \(Y=x\), so \(A=\mathsf B\), \(B=\mathsf C\) and \(H=P\).
The scale derivative along \(H\) is \(b_0\int_0^1H\).
At the negative center this is \(I/b\).
At the positive center it is \(b^{-1}\int_{-bl_m}^bP\).
Integrating \(P=P\circ\mathsf C+P\circ\mathsf B\) over \([0,b]\) and using \(1/x=b/l_m\) gives \(\int_{-bl_m}^bP=bI\), so the derivative is \(I\).

The derivative of the simple eigenvalue \(2\) of \(\mathcal L\) along \(H\) is \(\ell_2(D^2\mathcal R_{c_0}[H,1])\), where \(1\) is the eigenvector and \(\ell_2(h)=\int h\,d\rho_t\) is the left eigenfunctional, with \(\rho_t\) the invariant probability of \(A,B\) with equal weights.
The constant direction moves \(a\) by \(1\) and \(f(at)\) by \(-b_0(1+X)t\), so \(D^2\mathcal R_{c_0}[H,1]=tH'(A)-b_0(1+X)tH'(B)\).
At the positive center \(H'=-b^2P'\circ\varphi\), \(b(1+x)=1+2l_m\) and \(-b^2t=u-b\), so in the variable \(u=\varphi(t)\) this is \((u-b)[P'(\mathsf C)-(1+2l_m)P'(\mathsf B)]\).
At the negative center it is \(u[P'(\mathsf B)-(1-l_m)b^{-1}P'(\mathsf C)]\).
Put \(\mathsf h=\int P'(\mathsf C)\,d\rho\) and \(\mathsf k=\int uP'(\mathsf C)\,d\rho\).
Differentiating \(P=P\circ\mathsf C+P\circ\mathsf B\) gives \(P'=xP'\circ\mathsf C-l_mP'\circ\mathsf B\).
Integrating this against \(\rho\), and integrating \(P'\) against \(\rho\) by invariance, gives \((1+2l_m)\int P'(\mathsf B)\,d\rho=(2x-1)\mathsf h\).
Multiplying by \(u\) and using invariance for \(uP'(u)\) in the same way gives \(l_m\int uP'(\mathsf B)\,d\rho=x\mathsf k-\mathsf h\).
Substituting, the two derivatives are \(\mathsf h/l_m-x\mathsf k=M\) and \(x\mathsf k-\mathsf h/l_m=-M\).

For \(k_2\) it suffices by the inversion below to work at the positive center.
Along \(p=sH\) the scale moves by \(sI\), so \(a\) moves by \(sI/b\) and \(f\) by \(-sb\int_0^tH\).
Expanding \(\mathcal R_{c_0}(sH)\) to second order gives \(s\mathcal L H+s^2\mathcal Q+O(s^3)\) with
\[
 \mathcal Q(t)=\frac Ib\,t\bigl[H'(A)-bH'(B)\bigr]-b\,\mathcal W(A(t))\,H'(B(t)),\qquad \mathcal W(t)=\int_0^tH .
\]
The left eigenfunctional of \(\mathcal L_{c_0}\) at \(1\) is \(h\mapsto\int h^{(m)}d\mu_t/H^{(m)}\), where \(\mu_t\) is the invariant probability of \(A,B\) with weights \(X^m,Y^m\), because \((\mathcal Lh)^{(m)}=X^mh^{(m)}\circ A+Y^mh^{(m)}\circ B\).
The first term of \(\mathcal Q\) is a polynomial of degree \(m\) whose leading coefficient is \(m(x^{m-1}-by^{m-1})I/b\) times that of \(H\).
In the second term \(\mathcal W(A(t))=b^{-2}\mathsf F(\varphi(t))\) and \(H'(B(t))=-b^2\mathsf D(\varphi(t))\).
So the second term is \(b\,(\mathsf F\mathsf D)\circ\varphi\), and its projection is \(b\int(\mathsf F\mathsf D)^{(m)}d\mu/P^{(m)}\), the factors \((-b^2)^m\) cancelling.
Hence the quadratic coefficient of the reduced equation of \(\mathcal R_{c_m}\) is \(Q\).

\emph{Inversion.}
Let \(f\) be a fixed point at \(w=0\) near \(f_c\), let \(a_0\) be its unique zero near \(\eul^{-c}\), and put \(f_*(t)=f^{-1}(a_0t)/a_0\).
Evaluating \(f(f(at))=-\lambda f(t)\) at \(t=a_0\) shows that \(f(aa_0)\) is a zero of \(f\) near \(\eul^{-c}\), so \(f(aa_0)=a_0\).
From these two identities one obtains \(f_*(f_*(-\lambda t))=af_*(t)\) and \(f_*(1)=a\).
So \(f_*\) is a fixed point at \(w=0\) with scale \(\lambda_*=-a\) and \(a_*=-\lambda=\lambda_*\eul^{c}\), that is, at the parameter \(-c\), and \((f_c)_*=f_{-c}\).
The map \(f\mapsto f_*\) is holomorphic between germs near the affine fixed points.
It carries the fixed points near \(f_{c_m}\) to those near \(f_{-c_m}\), the affine family to the affine family, and so the secondary branch to the secondary branch, reversing the sign of \(c\).
So \(c\) is a coordinate on one secondary branch if and only if it is a coordinate on the other, which gives the assertion on \(k_2\) at \(-c_m\).
\end{proof}

\begin{cat}\label{pr:celrows}
For every even \(m\) with \(2\le m\le254\), the numbers \eqref{eq:rows} satisfy \(I>0\), \(M<0\) and \(Q>0\).
\end{cat}

The verification isolates \(l_m\) in ball arithmetic at \(1600\) bits, by the two strict signs of \(l^m+(l/(1+l))^m-1\) at the ends of an interval of radius \(2^{-1350}\) and monotonicity.
On the enclosing ball it computes the coefficients \(p_j\) of \(P\) and the moments \(T_j=\int u^j\) of \(\mu\) and \(\rho\) from the exact recurrences
\[
 (1-x^j-y^j)p_j=x^j\sum_{i>j}\binom ijp_i,\qquad (1-rx^j-(1-r)y^j)T_j=r\sum_{i<j}\binom jix^iT_i,\quad T_0=1,
\]
with \(r=x^m\) for \(\mu\) and \(r=1/2\) for \(\rho\), which follow by applying the invariance to the monomials.
The integral in \(Q\) is \(\sum_{j=0}^m\binom{m+j}m[u^{m+j}](\mathsf F\mathsf D)\,T_j/p_m\), and \(M\) uses \([u^i]P'(\mathsf C)=(i+1)p_{i+1}(1-y^{i+1})/x\).
The comparisons are made in ball arithmetic, by a program described in the ancillary files.
\begin{proof}[Proof of Proposition~\ref{pr:rows}]
For \(m\le254\) this is Computer-assisted Proposition~\ref{pr:celrows}, and for \(m\ge256\) it is Proposition~\ref{pr:rowslarge} of Appendix~\ref{ap:rows}.
\end{proof}

\emph{Escape from every fixed neighborhood.}
The determinations of Theorem~\ref{th:folds} at the resonances \(c_m\) with large \(m\) leave every fixed neighborhood of \([0,1]\).
This follows from a singularity of the signed root that every such element carries.
In the rest of this section we use the notation of Section~\ref{su:coords} for a complex order: \(f\) is the signed root, \(f(0)=1\), \(\lambda=-f(1)\), \(\lambda=\eul^{\ell}\), \(q=\eul^{d\ell}\), and \(G(t)=f(qt)^d\) with the power equal to \(1\) at \(t=0\), so that the return equation reads
\begin{equation}\label{eq:Scomplex}
 f(G(t))=-\lambda f(t)
\end{equation}
as germs at \(t=0\), with the germ of \(f\) at \(1\) on the left.

\begin{lemma}\label{le:aq}
Let \(\Re d>0\) and \(\lambda q\ne0\), and let \(f\) satisfy \eqref{eq:Scomplex}, with \(f-1\) vanishing to order exactly \(r\ge1\) at \(0\).
Suppose \(f\) extends to a single-valued holomorphic function on a domain \(\Omega\) containing \(0\) and \(1\), and let \(\tau\) be a segment from \(0\) to a point \(t_1\in\Omega\) such that \(q\tau\subset\Omega\), \(f(q\tau(s))\ne0\) for \(s<1\), and \(a=qt_1\) is a zero of \(f\) of multiplicity \(k\).
If \(G\), continued along \(\tau\), maps \(\tau\setminus\{t_1\}\) into \(\Omega\), then \(rkd\) is a positive integer.
\end{lemma}

\begin{proof}
For \(s<1\) the function \(f(q\,\cdot)\) is holomorphic and zero-free near \(\tau(s)\), so \(G\) continues along \(\tau\) on \([0,1)\) and stays in \(\Omega\).
Hence both sides of \eqref{eq:Scomplex} continue along \(\tau\) on \([0,1)\), and they agree.
Near \(a\) write \(f(x)=(x-a)^k\upsilon(x)\) with \(\upsilon(a)\ne0\), and put \(v(t)=(qt-a)\upsilon(qt)^{1/k}\), so that \(v(t_1)=0\), \(v'(t_1)\ne0\) and \(f(qt)=v^k\).
On the tail of \(\tau\), \(\log f(qt)=k\log v+2\pi\mathrm im_0\) for a continuous branch of \(\log v\) and an integer \(m_0\), so \(G=\kappa\exp(kd\log v)\) with \(\kappa=\eul^{2\pi\mathrm im_0d}\).
Since \(\tau\) is a segment and \(v'(t_1)\ne0\), the argument of \(v\) is bounded on the tail, and \(\Re(kd)>0\) gives \(G(\tau(s))\to0\).
The function \(\Psi(v)=-\lambda f(t(v))\) is holomorphic near \(v=0\), because \(t_1\in\Omega\).
Write \(f(x)=1+\sum_{n\ge r}f_nx^n\) near \(0\), with \(f_r\ne0\), and \(\Psi(v)=\sum_{j\ge0}\psi_jv^j\).
With \(\theta=\log v\), on the tail
\[
 1+\sum_{n\ge r}f_n\kappa^n\eul^{nkd\theta}=\sum_{j\ge0}\psi_j\eul^{j\theta} .
\]
The left side is holomorphic on a half-plane \(\Re(kd\theta)<C_1\), the right side on \(\Re\theta<C_2\), and their intersection is convex and contains the tail of the curve \(\theta(s)\), so the identity holds on it.
Since \(\Re(kd)>0\), the intersection contains a half-line \(\theta_0-x\), \(x\ge0\).
There
\[
 1+\sum_{n\ge r}\alpha_n\eul^{-nkdx}=\sum_{j\ge0}\beta_j\eul^{-jx}\qquad(x\ge0),
\]
with absolutely summable coefficients and \(\alpha_r\ne0\).
An absolutely summable exponential sum \(\sum a_i\eul^{-\mu_ix}\) with distinct exponents, \(\Re\mu_i\to\infty\), that vanishes on \([0,\infty)\) has all coefficients zero: at the least real part the finitely many terms form a trigonometric sum with distinct frequencies that tends to zero, so its coefficients vanish.
So the term \(\alpha_r\eul^{-rkdx}\) must be cancelled by a term on the right, which gives \(rkd=j\) for an integer \(j\ge1\).
\end{proof}

\begin{corollary}\label{co:escape}
Let \(m\ge2\) be even.
On the determinations of Theorem~\ref{th:folds} at \(c_m\), for \(|n|\) large and on a neighborhood of the two branch points, the signed root is not holomorphic on any disk about \(t=1\) of radius greater than \(|1-a/q|\), where \(a\) is its zero near \(1/(1+l_m)\), and \(|1-a/q|\to(1-l_m)/l_m\) as \(|n|\to\infty\).
In particular no complex neighborhood of \([0,1]\) carries the signed roots of all physical elements over any punctured neighborhood of \(d=1\).
\end{corollary}

\begin{proof}
On these determinations \(f=1-t+ct(g-1)\) with \(g\) near \(\bar G_{c_m}\), on a fixed thin stadium \(\Omega_{c_m}\) about \([0,1]\), and \(w\to0\) as \(|n|\to\infty\).
So \(f\) tends to \(1-b\,t\) uniformly there, with \(b=1+l_m\), and \(q=\lambda\ECEL\) tends to \(l_me^{-c_m}=x_m\).
The zero \(a\) tends to \(1/b\) and \(a/q\) tends to \(1/(bx_m)=1/l_m>1\).
The order \(d=1+cw\) is not real, since \(cw=c_m\zeta_n(1+o(1))\) and \(\zeta_n\) is imaginary.
Suppose \(f\) were holomorphic on a disk \(D\) about \(1\) of radius greater than \(|1-a/q|\).
The stadium \(\Omega_{c_m}\) is convex, so \(\Omega=\Omega_{c_m}\cup D\) is a domain on which \(f\) is single valued.
Take \(\tau=[0,a/q]\), which lies in \(\Omega\).
Then \(q\tau=[0,a]\) lies in the stadium, \(f\ne0\) on \([0,a)\), and \(G(\tau(s))=f(sa)^d\) stays in a small neighborhood of \([0,1]\) for \(s<1\) and \(|n|\) large, because \(f(sa)\) is uniformly close to \(1-s\), \(|f^d|\le|f|^{\Re d}\eul^{\pi|\Im d|}\) near the zero, and \(|d-1|=O(1/|n|)\).
By Lemma~\ref{le:aq} with \(r=k=1\), \(d\) would be a positive integer, a contradiction.
\end{proof}

The elements of Corollary~\ref{co:escape} have the marked eigenvalue simple and near \(2\), their order is within \(O(1/|n|)\) of \(1\), and their scale is bounded away from \(0\).
What fails is only the size of a common spatial domain: at the resonance of degree \(m\) the signed root is not holomorphic on any disk about the endpoint \(t=1\) of radius greater than about \((1-l_m)/l_m\sim2^{-m}/m\).

\subsection{The sheets near order one}\label{su:complexsheets}

Theorem~\ref{th:folds} shows that the physical continuation has unboundedly many determinations near \(d=1\).
This subsection describes how these determinations are organized.
Near the tent map the equation has, besides the physical branch, a family of further solution sheets indexed by an integer \(j\).
We attach to every element an integer \(\nu\), defined without any spatial chart, which equals \(j\) on the \(j\)th sheet and \(0\) on the physical real branch.
The integer changes along a path only in three ways: the order crosses \((-\infty,0]\), the scale crosses \((-\infty,-1]\), or a solution of \(f(t)=f(1)\) crosses the segment \((0,1)\).
We then give a pointwise test that detects a change of \(\nu\) near a single element, show that no change can be enclosed in a compact region, and separate the physical continuation from an explicit family that carries every integer.
Whether the physical continuation reaches a nonzero sheet is left open (Section~\ref{se:open}).

\emph{Joint elements.}
We use the notation of \eqref{eq:Scomplex}.
A \emph{joint element} is a triple \(E=(f,\ell,d)\) with \(d\in\C\setminus\{0\}\) and \(f\) holomorphic on a neighborhood of \([0,1]\), such that \(f(0)=1\), \(\lambda=-f(1)=\eul^\ell\), \(q=\eul^{d\ell}\), the return equation \eqref{eq:Scomplex} holds as germs at \(0\), and
\begin{equation}\label{eq:jointderiv}
 d\,q\,f'(1)=-\lambda .
\end{equation}
Differentiating \eqref{eq:Scomplex} at \(0\) gives \(dqf'(1)f'(0)=-\lambda f'(0)\), so \eqref{eq:jointderiv} holds whenever \(f'(0)\ne0\).
A \emph{path} of joint elements is a map \(s\mapsto E(s)\), \(s\in[0,1]\), with \(d\) and \(\ell\) continuous and \((s,t)\mapsto f_s(t)\) continuous on a neighborhood of \([0,1]\times[0,1]\).
The real doubling fixed points of Section~\ref{su:fit}, with \(\ell=\log\lambda\) real, are joint elements.
Analytic continuation of their joint germ in the order, through regular points and through finite ramifications in local uniformizers, defines a connected Riemann surface \(\mathcal S\), the \emph{physical continuation}.
On \(\mathcal S\) the functions \(d\) and \(\ell\) are holomorphic, \(d\) is not constant, and \(f_E(t)\) is holomorphic in \((E,t)\) for \(t\) near \([0,1]\), locally on \(\mathcal S\).
Identity \eqref{eq:jointderiv} holds on \(\mathcal S\), since it holds at the real germ and continues analytically.
Every point of \(\mathcal S\) is a joint element, every path in \(\mathcal S\) is a path of joint elements, and the determinations of Proposition~\ref{pr:celcont} and Theorem~\ref{th:folds} are points of \(\mathcal S\).

\begin{lemma}\label{le:firstjet}
At every point of \(\mathcal S\), \(f'(0)\ne0\).
\end{lemma}

\begin{proof}
Put \(V(w)=-f(w^d)/\lambda\) for \(w\) near \(1\), with the power equal to \(1\) at \(w=1\).
By \eqref{eq:Scomplex}, \(V(f(s))=f(s/q)\) as germs at \(s=0\), and \(V(1)=1\), \(V'(1)=-df'(1)/\lambda=1/q\) by \eqref{eq:jointderiv}.
Let \(k\ge1\) be the least degree of a nonconstant term of \(f\) at \(0\).
Comparing the terms of degree \(k\) in \(V(f(s))=f(s/q)\) gives \(q^{k-1}=1\).
If \(q=1\), then \(V(f(s))=f(s)\) and \(f\) is open, so \(V(w)=w\), that is \(f(t)=-\lambda t^{1/d}\) near \(t=1\).
Then \(dtf'(t)=f(t)\) near \(t=1\), hence on a neighborhood of \([0,1]\), and \(t=0\) gives \(f(0)=0\), a contradiction.
So suppose \(q^M=1\) with \(M\ge2\) at a point \(E_0\), and let \(\zeta\) be a local uniformizer centered at \(E_0\).
The function \(\mathsf b=q^{-M}-1\) vanishes at \(\zeta=0\) to a finite order \(e\), because \(q\) is not constant on \(\mathcal S\).
Put \(\Delta(\zeta,w)=V^{\circ M}(w)-w\).
Then \(\Delta(\zeta,f_\zeta(s))=f_\zeta((1+\mathsf b)s)-f_\zeta(s)\), which is \(\mathsf b\) times a holomorphic function of \((\zeta,s)\).
If \(\Delta=\sum_i\zeta^i\Delta_i(w)\) had a nonzero \(\Delta_i\) with \(i<e\), the least such \(i\) would give \(\Delta(\zeta,f_\zeta(s))=\zeta^i(\Delta_i(f_0(s))+O(\zeta))\) with \(\Delta_i\circ f_0\ne0\), since \(f_0\) is not constant.
This contradicts divisibility by \(\zeta^e\).
So \(\Delta=\mathsf b\,\mathcal J\) with \(\mathcal J\) holomorphic, and at \(\zeta=0\)
\[
 \mathcal J(1)=0,\qquad \mathcal J'(1)=1,\qquad \mathcal J(f_0(s))=sf_0'(s),
\]
the middle identity because \((V^{\circ M})'(1)=q^{-M}=1+\mathsf b\).
Comparing the terms of degree \(k\) in the last identity gives \(k=1\).
\end{proof}

Put \(c=(1-d)\ell\).
By \eqref{eq:jointderiv},
\begin{equation}\label{eq:cw}
 \eul^c=\frac\lambda q=-d\,f'(1),
\end{equation}
so \(f'(1)\ne0\) at every joint element.
The \emph{chord function} of \(E\) is
\[
 k_E(t)=\frac{f(t)-f(1)}{t-1},\qquad k_E(1)=f'(1),\qquad k_E(0)=-(1+\lambda) .
\]
Its zeros are the points \(t\ne1\) with \(f(t)=f(1)\).
Let \(U_0\) be the set of joint elements with \(k_E\ne0\) on \([0,1]\), and for \(E\in U_0\) put
\[
 I(E)=\int_0^1\frac{k_E'(t)}{k_E(t)}\,dt,\qquad \chi(E)=c-I(E) .
\]
Let \(U\) be the set of \(E\in U_0\) with \(d\notin(-\infty,0]\) and \(\lambda\notin(-\infty,-1]\), and on \(U\) put
\[
 \nu(E)=\frac{\chi(E)-\operatorname{Log}d-\operatorname{Log}(1+\lambda)}{2\pi\mathrm i},
\]
with principal logarithms.
We call \(\nu\) the \emph{sheet integer}, and the next theorem justifies the name.

\begin{theorem}\label{th:degree}
\begin{enumerate}
\item On \(U_0\) one has \(\eul^{\chi}=d(1+\lambda)\).
So \(\nu\) is an integer on \(U\), and it is constant along every path in \(U\).
At every real doubling fixed point \(\nu=0\).
\item Let \(E(s)\) be a path of joint elements with \(\lambda_s\ne-1\) for all \(s\) and \(E(0),E(1)\in U\).
Then \(\Psi(s,t)=k_{E(s)}(t)\) is continuous on \([0,1]^2\) and has no zero on its boundary.
Let \(N\) be the winding number of \(\Psi\) about \(0\) along the boundary of the square, oriented counterclockwise in the coordinates \((s,t)\).
Then
\begin{equation}\label{eq:degree}
 \nu(E(1))-\nu(E(0))=W_d+W_\lambda-N,
\end{equation}
where \(W_d\) is the net number of crossings of \((-\infty,0]\) by \(d(s)\), counted \(+1\) when the crossing goes from the upper to the lower half-plane, and \(W_\lambda\) is the same number for \(1+\lambda_s\).
If the zeros of \(\Psi\) in the open square are finitely many simple zeros \(t_*(s)\) of \(k_{E(s)}\) crossing \((0,1)\) transversally, then \(N\) is the number of crossings with increasing imaginary part minus the number with decreasing imaginary part.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1).}
The function \(k_E\) is continuous and nonzero on \([0,1]\), so \(I(E)\) is a logarithm of \(k_E(1)/k_E(0)=f'(1)/(-(1+\lambda))\).
By \eqref{eq:cw} this quotient is \(\eul^c/(d(1+\lambda))\), so \(\eul^{\chi}=d(1+\lambda)\) and \(\nu\) is an integer.
Along a path in \(U\) the three terms \(\chi\), \(\operatorname{Log}d\) and \(\operatorname{Log}(1+\lambda)\) are continuous: \(I(E(s))\) is continuous because \(k\) and \(k'\) are jointly continuous and \(k\) does not vanish on the compact segment.
So \(\nu\) is constant along the path.
At a real doubling fixed point \(f\) is the signed root \(E\), which decreases strictly on \([0,1]\), so \(k_E<0\) on \([0,1]\) and \(I\) is real.
Also \(c=(1-d)\ell\) is real, \(d>0\) and \(1+\lambda>0\), so \(2\pi\mathrm i\nu\) is real, and \(\nu=0\).

\emph{(2).}
The function \(\Psi\) is continuous on the square, also at \(t=1\), by the integral form \(k_s(t)=\int_0^1f_s'(1+v(t-1))\,dv\).
On the side \(t=1\) it equals \(f_s'(1)\ne0\), on the side \(t=0\) it equals \(-(1+\lambda_s)\ne0\), and on the sides \(s=0,1\) it is nonzero because \(E(0),E(1)\in U_0\).
Follow a continuous logarithm of \(\Psi\) along the boundary in the order \((0,0)\to(1,0)\to(1,1)\to(0,1)\to(0,0)\).
Its total change is \(2\pi\mathrm iN\).
On the side \(t=0\) the change is \([\log(1+\lambda)]_0^1\), the change of a continuous logarithm of \(1+\lambda_s\).
On the side \(s=1\) it is \(I(E(1))\).
On the side \(t=1\) it is minus the change of \(\log f_s'(1)=\log(-\eul^c/d)\), which is \(-(c(1)-c(0))+[\log d]_0^1\), because \(c\) is a continuous logarithm of \(\eul^c\).
On the side \(s=0\) it is \(-I(E(0))\).
So
\[
 c(1)-c(0)=[\log d]_0^1+[\log(1+\lambda)]_0^1+I(E(1))-I(E(0))-2\pi\mathrm iN .
\]
A continuous logarithm exceeds the principal one by \(2\pi\mathrm i\) after each crossing of the negative axis from the upper to the lower half-plane, so \([\log d]_0^1=\operatorname{Log}d(1)-\operatorname{Log}d(0)+2\pi\mathrm iW_d\), and likewise for \(1+\lambda\).
Inserting this in the definition of \(\nu\) gives \eqref{eq:degree}.
If the zeros of \(\Psi\) in the open square are isolated, \(N\) is the sum of their local degrees.
Near a simple zero \(t_*(s_*)\) of \(k_{s_*}\) one has \(\Psi=(t-t_*(s))\) times a nonvanishing factor, and when \(t_*\) is differentiable with \(\Im t_*'(s_*)\ne0\) the local degree is the sign of \(\Im t_*'(s_*)\), the Jacobian determinant of \((s,t)\mapsto(t-\Re t_*(s),-\Im t_*(s))\).
\end{proof}

\begin{corollary}\label{co:access}
Every path of joint elements from a real doubling fixed point to an element of \(U\) with \(\nu\ne0\) contains an element at which \(d\in(-\infty,0]\), or \(\lambda\in(-\infty,-1]\), or \(f(t_*)=f(1)\) for some \(t_*\in[0,1)\).
If no element of the path is of the first two kinds, the integer at the end of the path is \(-N\).
\end{corollary}

\begin{proof}
If no element of the path is of any of the three kinds, the path lies in \(U\), and \(\nu\) is constant by Theorem~\ref{th:degree}(1), equal to \(0\) at the start.
If only the third kind occurs, then \(\lambda_s\ne-1\), since \(\lambda=-1\) is a zero of \(k\) at \(t=0\), and \(W_d=W_\lambda=0\).
So Theorem~\ref{th:degree}(2) gives the value \(-N\).
\end{proof}

So on a path that stays in \(\Re d>0\) and keeps \(\lambda\) off \((-\infty,-1]\), the sheet integer is the number of solutions of \(f(t)=f(1)\) swept across the open segment \((0,1)\), counted with orientation.
The three mechanisms are different in kind.
A crossing of \((-\infty,0]\) by the order requires a real negative order.
A crossing of the cut of \(1+\lambda\) requires \(|\lambda|\ge1\).
A chord zero on the segment is a failure of injectivity of \(f\) on \([0,1]\) itself.

\emph{The sheets near the tent.}
The nonzero sheets are solutions of the same equations near the tent map.
Let \(X_2\) be the Banach space of functions holomorphic on \(|t|<2\) and continuous on its closure.
For independent \(d\) and \(q\), the \emph{unconstrained equation} of order \(d\) is \eqref{eq:Scomplex} with \(\lambda\) and \(q\) treated as independent nonzero numbers.

\begin{lemma}\label{le:tent}
There are \(q_0,r>0\) such that for every \(d\) with \(|d-1|\le1/2\) and every \(q\) with \(0<|q|<q_0\) there is exactly one pair \((f,\mu)\in X_2\times\C\) with \(\|f-(1-t)\|<r\) and \(|\mu-1/d|<r\) such that \((f,q,\lambda=q/\mu)\) solves the unconstrained equation of order \(d\) on \(|t|<2\).
The solution \(f=f_{d,q}\) and the function \(\mathsf h(d,q)=1/(d\mu)\) extend holomorphically to \(q=0\), with \(f_{d,0}=1-t\) and \(\mathsf h(d,0)=1\), so that \(\lambda=dq\,\mathsf h(d,q)\).
\end{lemma}

\begin{proof}
For \(f\) near \(1-t\) with \(f(0)=1\) write \(f(qt)=1+qt\phi(t)\), \(\phi(t)=\int_0^1f'(vqt)\,dv\), and \(f(qt)^d=1+dq\gamma(t)\), \(\gamma=t\phi\,\psi(d,qt\phi)\), where \(\psi(d,y)=((1+y)^d-1)/(dy)\).
Write \(f(1+x)=f(1)+f'(1)x+x^2\varrho_f(x)\) with \(\varrho_f(x)=\int_0^1(1-v)f''(1+vx)\,dv\).
Multiplying \eqref{eq:Scomplex} by \(-\mu/q\), with \(\lambda=q/\mu\), and separating the value at \(t=0\), the equation is equivalent to
\[
 \Phi=f-1+d\mu f'(1)\gamma+d^2q\mu\gamma^2\varrho_f(dq\gamma)=0,\qquad \Psi=\mu f(1)+q=0 ,
\]
with \(\Phi\) in the subspace of \(X_2\) vanishing at \(0\).
These maps are holomorphic in \((f,\mu,q,d)\) near \((1-t,1/d,0,d)\), by Cauchy's estimates for the compositions, and at \(q=0\) they are \(\Phi=f-1+d\mu f'(1)f'(0)t\) and \(\Psi=\mu f(1)\), which vanish at \((1-t,1/d)\).
The derivative there in the direction \((v,\mathsf m)\), \(v(0)=0\), is \((v-(v'(1)+v'(0))t+d\mathsf mt,\ v(1)/d)\).
It is a bijection: given \((g,\sigma)\) with \(g(0)=0\), the solution is \(v=g+\kappa t\) with \(\kappa=d\sigma-g(1)\) and \(\mathsf m=(\kappa+g'(1)+g'(0))/d\).
The implicit function theorem with parameters \((q,d)\), and compactness of the disk of orders, give the assertion.
\end{proof}

At \(d=1\) the solutions are the affine maps \(f=1-(1+\lambda)t\) with \(q=\lambda/(1+\lambda)\), and \(\mathsf h(1,q)=1/(1-q)\).
A joint element near the tent with order \(d\) is a point \((f_{d,q},\ell,d)\) with \(q=\eul^{d\ell}\) and \(\eul^{\ell}=dq\,\mathsf h\), that is, with \(\eul^{(1-d)\ell}=d\,\mathsf h(d,\eul^{d\ell})\).
Taking logarithms gives one equation for each integer \(j\):
\begin{equation}\label{eq:Cj}
 (d-1)\ell=-2\pi\mathrm ij-\log\bigl(d\,\mathsf h(d,\eul^{d\ell})\bigr),
\end{equation}
with the logarithm that vanishes at \(d=1\), \(q=0\).

\begin{proposition}\label{pr:sheets}
There is \(C>0\) such that for every integer \(j\) and every \(\ell\) with \(\Re\ell\le-C(1+|j|)\) equation \eqref{eq:Cj} has exactly one solution \(d=1+\varepsilon_j(\ell)\) with \(|\varepsilon_j(\ell)|\le2(2\pi|j|+C)/|\ell|\), and \(\varepsilon_j\) is holomorphic in \(\ell\).
The elements \(E_j(\ell)=(f_{d,q},\ell,d)\), \(d=1+\varepsilon_j(\ell)\), \(q=\eul^{d\ell}\), are joint elements, they lie in \(U\), and \(\nu(E_j(\ell))=j\).
As \(\Re\ell\to-\infty\) they tend to the tent map: \(d\to1\), \(\lambda,q\to0\) and \(f\to1-t\) in \(X_2\).
For real \(\ell\), \(\varepsilon_0(\ell)\) is real and positive, and the real doubling fixed points of orders slightly above \(1\) are the elements \(E_0(\ell)\) with \(\ell=\log\lambda\).
\end{proposition}

We call \(\{E_j(\ell)\}\) the \emph{\(j\)th sheet near the tent}.
The physical continuation contains the sheet \(j=0\).

\begin{proof}
Decreasing \(q_0\) and \(r\) in Lemma~\ref{le:tent}, we may assume that \(|\log(d\mathsf h)|\le C_1\) and \(|q\,\partial_q\log\mathsf h|\le C_1|q|\) for \(|d-1|\le1/2\) and \(|q|\le q_0\), that \(|\lambda|<1/4\), and that \(\|f_{d,q}-(1-t)\|\) is so small that \(|I|<\pi/4\) and \(k\) has no zero on \([0,1]\).
Put \(\rho=2(2\pi|j|+C_1)/|\ell|\) and consider
\[
 \Theta(\varepsilon)=-\frac{2\pi\mathrm ij+\log\bigl((1+\varepsilon)\mathsf h(1+\varepsilon,\eul^{(1+\varepsilon)\ell})\bigr)}\ell
\]
on \(|\varepsilon|\le\rho\).
If \(\Re\ell\le-C(1+|j|)\) with \(C\) large, then \(\rho\le1/2\) and \(|\eul^{(1+\varepsilon)\ell}|\le\eul^{\Re\ell+\rho|\ell|}\le q_0\), so \(\Theta\) is defined and \(|\Theta|\le\rho/2\).
Its derivative is \(-\ell^{-1}\bigl(\partial_d\log(d\mathsf h)+\ell q\,\partial_q\log\mathsf h\bigr)\), which is at most \(C_2/|\ell|+C_1|q|<1/2\).
So \(\Theta\) is a contraction of the disk, and its unique fixed point \(\varepsilon_j(\ell)\) depends holomorphically on \(\ell\).
By construction \(\eul^{(1-d)\ell}=d\mathsf h(d,q)\), so \(\lambda=\eul^\ell=dq\mathsf h\) is the scale of \(f_{d,q}\), and \(E_j(\ell)\) satisfies \eqref{eq:Scomplex}.
Its derivative at \(0\) is near \(-1\), so \eqref{eq:jointderiv} holds and \(E_j(\ell)\) is a joint element.
Since \(|d-1|\le1/2\), \(|\lambda|<1/4\) and \(k\) has no zero on \([0,1]\), it lies in \(U\).
By \eqref{eq:cw} and the construction, \(c=(1-d)\ell=\operatorname{Log}d+2\pi\mathrm ij+\log\mathsf h\), where \(\log\mathsf h\) is small.
By Theorem~\ref{th:degree}(1), \(\mathsf h=\eul^c/d=(1+\lambda)\eul^{I}\), and \(\operatorname{Log}(1+\lambda)+I\) and \(\log\mathsf h\) are two logarithms of \(\mathsf h\) of modulus less than \(\pi\), so they agree.
Hence \(2\pi\mathrm i\nu=c-I-\operatorname{Log}d-\operatorname{Log}(1+\lambda)=2\pi\mathrm ij\).
As \(\Re\ell\to-\infty\), \(\rho\to0\) and \(q\to0\), which gives the limit.
For real \(\ell\) the map \(\Theta\) preserves real \(\varepsilon\) when \(j=0\), so \(\varepsilon_0(\ell)\) is real, and \(\log(d\mathsf h)=\varepsilon+q+O(\varepsilon^2+q^2)\) gives \(\varepsilon_0(\ell)=q/(|\ell|-1)\,(1+o(1))>0\).
The real doubling fixed point of order \(d=1+\varepsilon\) near \(1\) is the fixed point of Theorem~\ref{th:cel} (Section~\ref{su:fit}), which, with \(\Omega\) a disk of radius \(3\) in Theorem~\ref{th:cel}, is within \(O(\cCEL)\) of \(1-t\) on \(|t|\le2\), with \(\mu=q/\lambda=\ECEL\) near \(1\).
So by uniqueness in Lemma~\ref{le:tent} it is \(f_{d,q}\), and its real logarithm \(\ell=\log\lambda\) satisfies \eqref{eq:Cj} with \(j=0\), both sides being real, with \(|\varepsilon|\le2C_1/|\ell|\) since \(\varepsilon=O(q/|\ell|)\).
By the uniqueness of the fixed point of \(\Theta\), \(\varepsilon=\varepsilon_0(\ell)\).
\end{proof}

The sheets with \(j\ne0\) consist of joint elements over orders tending to \(1\), near the same tent map as the physical branch, but with \(\nu=j\).
By Corollary~\ref{co:access}, a path from the physical branch to one of them must pass an element at which the order is real and nonpositive, the scale lies on \((-\infty,-1]\), or \(f(t_*)=f(1)\) for some \(t_*\in[0,1)\).

\emph{A pointwise test.}
The next result detects a change of the sheet integer at a single element of the physical continuation, including at elements where several of the three events occur at once.

\begin{proposition}\label{pr:parity}
Let \(E_0\in\mathcal S\) with \(d_0\notin(-\infty,0]\), and let \(r\) be the total multiplicity of the zeros of \(k_{E_0}\) in \((0,1)\).
Suppose that one of the following holds:
\begin{itemize}
\item \(\lambda_0\notin(-\infty,-1]\) and \(r\) is odd,
\item \(\lambda_0\in(-\infty,-1)\) and \(r\) is even, or
\item \(\lambda_0=-1\) and \((-1)^rf_0'(0)\notin(0,\infty)\).
\end{itemize}
Then every neighborhood of \(E_0\) in \(\mathcal S\) contains two points of \(U\) with different values of \(\nu\).
\end{proposition}

\begin{proof}
Use a local uniformizer \(\zeta\) on \(\mathcal S\) centered at \(E_0\), and write \(f_\zeta\), \(\lambda(\zeta)\), \(u=-\lambda\).
Take disjoint small disks about the zeros of \(k_0=k_{E_0}\) in \((0,1)\), and at \(\lambda_0=-1\) also about \(0\), where \(k_0'(0)=-f_0'(0)\ne0\) by Lemma~\ref{le:firstjet}.
No other zeros of \(k_\zeta\) meet a neighborhood of the segment for small \(\zeta\).
After a substitution \(\zeta=\xi^a\), the zeros in these disks are given by holomorphic functions \(z_1(\xi),\dots,z_r(\xi)\) and, at \(\lambda_0=-1\), \(z_0(\xi)\), by Weierstrass preparation and the convergent Puiseux theorem.
None of the \(z_i\) with \(i\ge1\) is constant.
Indeed \(f_\zeta(t)=f_\zeta(1)\) identically at a fixed \(t\in(0,1)\) would continue along \(\mathcal S\) to the real germ, where \(f\) decreases strictly.
For the same reason \(\lambda\) is not constant near \(E_0\).
At \(\lambda_0=-1\), \(f(z_0)=u\) gives \(z_0/(u-1)\to1/f_0'(0)\).

Let \(r_+(\xi)\) be the number of \(z_i(\xi)\), \(1\le i\le r\), in the upper half-plane.
Divide \(k_\xi\) by the factors \(t-z_i(\xi)\), including \(i=0\) when \(\lambda_0=-1\).
The quotient is a holomorphic unit near the segment, so its logarithmic derivative contributes a holomorphic function of \(\xi\) to \(I\).
Each factor contributes \(\operatorname{Log}(1-z_i)-\operatorname{Log}(-z_i)\), and for \(i\ge1\), \(\operatorname{Log}(-z_i)=\operatorname{Log}z_i+\mathrm i\pi-2\pi\mathrm i\,\mathbf 1_{\Im z_i>0}\).
Near \(E_0\) the term \(\operatorname{Log}d\) is holomorphic.
So at the points of \(U\) near \(E_0\)
\[
 \nu=C_0+J-r_+,\qquad 2\pi\mathrm iJ=\begin{cases}\log(1+\lambda)-\operatorname{Log}(1+\lambda),&\lambda_0\ne-1,\\ \operatorname{Log}(-z_0)-\operatorname{Log}(1+\lambda)-\log\bigl(z_0/(u-1)\bigr),&\lambda_0=-1,\end{cases}
\]
with a single integer \(C_0\) and local holomorphic logarithms denoted \(\log\).
Indeed \(\nu-J+r_+\) extends holomorphically to a punctured neighborhood and is integer valued on a nonempty open set.

Now average over small circles \(|\xi|=\varrho\).
Each \(z_i\), \(i\ge1\), has a nonconstant Taylor term of least degree, so it lies in the upper half-plane for a proportion of angles tending to \(1/2\), and the mean of \(r_+\) tends to \(r/2\).
If \(\nu\) were constant at the points of \(U\) near \(E_0\), the limiting mean of \(J-r_+\) would be an integer.
If \(\lambda_0\notin(-\infty,-1]\), \(J\) is constant near \(E_0\), so the limiting mean of \(J-r_+\) is an integer minus \(r/2\), and \(r\) is even.
If \(\lambda_0<-1\), the local logarithm has imaginary part near an odd multiple of \(\pi\) while the principal argument takes the values near \(\pm\pi\) in equal proportions, so the mean of \(J\) is a half-integer and \(r\) is odd.
If \(\lambda_0=-1\), both \(-z_0\) and \(1+\lambda\) vanish to finite order at the center, so their principal arguments have limiting mean \(0\), and the mean of \(J\) is \(-\arg\bigl(1/f_0'(0)\bigr)/(2\pi)=\arg f_0'(0)/(2\pi)\) modulo integers.
Together with the mean \(r/2\) of \(r_+\) this forces \(\arg f_0'(0)\equiv\pi r\) modulo \(2\pi\), that is \((-1)^rf_0'(0)>0\).
So under each of the three hypotheses \(\nu\) is not constant near \(E_0\), and since it is integer valued its values in any neighborhood include two different integers.
\end{proof}

\emph{No enclosed event.}
A change of the sheet integer cannot be confined to a compact part of the physical continuation.

\begin{proposition}\label{pr:hull}
Let \(\Omega\) be a relatively compact domain in \(\mathcal S\).
If no point of \(\partial\Omega\) has \(d\in(-\infty,0]\), \(\lambda\in(-\infty,-1]\) or a zero of \(k_E\) on \([0,1]\), then no point of \(\Omega\) has any of these properties, and \(\nu\) is constant on \(\overline\Omega\).
\end{proposition}

\begin{proof}
By compactness there is one neighborhood \(W\) of \([0,1]\) such that \(f_E\) is holomorphic on \(W\) for every \(E\) in a neighborhood of \(\overline\Omega\), jointly holomorphically in local uniformizers.
For \(t\in[0,1]\) the function \(h_t(E)=k_E(t)\) is holomorphic near \(\overline\Omega\) and has no zero on \(\partial\Omega\).
By Hurwitz's theorem the number of its zeros in \(\Omega\) is finite and locally constant in \(t\), hence constant on \([0,1]\).
At \(t=1\), \(h_1=f'(1)=-\eul^c/d\) has no zeros, so \(h_t\) has no zero in \(\Omega\) for any \(t\in[0,1]\).
The same argument applies to \(E\mapsto1+\sigma\lambda(E)\) and to \(E\mapsto1+\sigma(d(E)-1)\) for \(\sigma\in[0,1]\), which have no zeros at \(\sigma=0\) and vanish exactly when \(\lambda\in(-\infty,-1]\), respectively \(d\in(-\infty,0]\), for some \(\sigma\).
So \(\overline\Omega\subset U\), and \(\nu\) is constant on the connected set \(\overline\Omega\) by Theorem~\ref{th:degree}(1).
\end{proof}

In particular no isolated point of \(\mathcal S\) can carry a change of \(\nu\): a change of the sheet integer along the physical continuation, if it occurs, occurs on a set that reaches the boundary of every compact region containing it.

\emph{An explicit family carrying every integer.}
There is an explicit family of joint elements through every sheet integer.
For an odd integer \(N\) and \(d\) with \(b=\eul^{\pi\mathrm iNd}\notin(-\infty,-1]\) put
\begin{equation}\label{eq:powerfamily}
 f(t)=(1+bt)^{1/d},\qquad \ell=\frac{\operatorname{Log}(1+b)}d-\pi\mathrm iN,
\end{equation}
with the power continued from \(t=0\) along \([0,1]\).
Then \(\lambda=-f(1)=\eul^\ell\), \(q=\eul^{d\ell}=1+1/b\), and \(G(t)=f(qt)^d=1+(1+b)t\) is affine, so \(f(G(t))=(1+b)^{1/d}f(t)=-\lambda f(t)\).
Also \(f'(0)=b/d\ne0\).
So these are joint elements, holomorphic in \(d\) on each connected component of the allowed set.
As \(d\to1\), \(b\to-1\), \(q\to0\) and \(f\to1-t\): the family reaches the same tent map as the sheets of Proposition~\ref{pr:sheets}.

\begin{proposition}\label{pr:powerfamily}
For every odd \(N\) and every integer \(j\) the family \eqref{eq:powerfamily} contains elements of \(U\) with \(0<|d-1|<1\) and \(\nu=j\).
\end{proposition}

\begin{proof}
Put \(1/d=X+\mathrm iY_j\) with \(Y_j=(2\pi j+\pi N/2)/\log2\) and \(X\to+\infty\).
Then \(d\to0\), \(|d-1|<1\) and \(d\notin(-\infty,0]\).
With \(L=\operatorname{Log}(1+b)\) one has \(L/d=(X+\mathrm iY_j)\log2+\pi\mathrm iN/2+O(1/X)\), \(\ell=L/d-\pi\mathrm iN\) and \(q\to2\).
Since \(b\to1\), \(\Re\bigl(b/(d(1+bt))\bigr)=X/(1+t)+O(1)>0\) on \([0,1]\), so \(|f|\) increases strictly along the segment and \(k(t)/u=(1-f(t)/u)/(1-t)\), \(u=-\lambda\), lies in the right half-plane, also at \(t=1\), where it equals \(1/(dq)\).
So \(k\) has no zero on \([0,1]\).
Also \(\Im\ell=Y_j\log2+\pi N/2-\pi N+O(1/X)=2\pi j+O(1/X)\) and \(\Re\ell\to+\infty\), so \(\lambda\) lies near the positive real axis, far from \((-\infty,-1]\).
The increment of \(\log k\) is \(\operatorname{Log}(1/(dq))-\operatorname{Log}(1-1/u)\), and \(d\ell=L-\pi\mathrm iNd=\operatorname{Log}q\) with small arguments of \(d\) and \(q\), so
\[
 2\pi\mathrm i\nu=\ell+\operatorname{Log}(1-1/u)-\operatorname{Log}(1-u) .
\]
Here \(1-u=1+\lambda\) has argument tending to \(0\) and \(\operatorname{Log}(1-1/u)\to0\), while \(\Im\ell\to2\pi j\), so \(\nu=j\) for \(X\) large.
\end{proof}

\begin{theorem}\label{th:separation}
No germ of the physical continuation coincides with a germ of the family \eqref{eq:powerfamily}, for any odd \(N\), even after a finite reparametrization.
Already the germs of the scale \(\lambda\) as functions of the order are different.
\end{theorem}

\begin{proof}
On the family \(q=1+\eul^{-\pi\mathrm iNd}\), so \(S_N=q-1-\eul^{-\pi\mathrm iNd}\) vanishes identically there.
If a germ of \(\mathcal S\) coincided with a germ of the family, the identity theorem along \(\mathcal S\) would give \(S_N=0\) on all of \(\mathcal S\), in particular at the real doubling fixed points, where \(d\) is real and \(0<q<1\), so that \(|q-1|<1=|\eul^{-\pi\mathrm iNd}|\).
This is a contradiction.
If only the germs of \(\lambda\) agreed, the two logarithms \(\ell\) would differ by a constant \(2\pi\mathrm im\), and then \(q=\eul^{2\pi\mathrm imd}(1+\eul^{-\pi\mathrm iNd})\) on all of \(\mathcal S\).
Along the real branch as \(d=1+\varepsilon\downarrow1\) the right side is \(O_N(\varepsilon)\), whereas \(q=\lambda^{1+\varepsilon}\sim\cCEL=\varepsilon u\) with \(u\to\infty\), by Theorem~\ref{th:cel}.
This is again a contradiction.
\end{proof}

The family \eqref{eq:powerfamily} is not a path by which the physical continuation could reach a nonzero sheet: an analytic continuation that coincided with it on an open set would coincide with it identically.
\section{Differential independence in the order}\label{se:diffindep}

In this section we prove that the two constants of the doubling branch near order one satisfy no algebraic differential equation in the order, separately or jointly.
The statement concerns the germs of \(\delta\) and \(\alpha\) as functions of \(d\).
It says nothing about their values at a fixed order.

\begin{theorem}\label{th:diffindep}
Let \(\varepsilon_1>0\) be such that for \(1<d<1+\varepsilon_1\) the physical point \eqref{eq:celvars} lies in the domain of Theorem~\ref{th:cel}, and let \(\delta(d)\) and \(\alpha(d)\) be the constants of the doubling branch there.
They are differentially algebraically independent over \(\C(d)\).
That is, if \(P\in\C(d)[X_0,\dots,X_n,Y_0,\dots,Y_n]\) and
\[
 P\bigl(\delta,\delta',\dots,\delta^{(n)},\alpha,\alpha',\dots,\alpha^{(n)}\bigr)=0
\]
on a nonempty open subinterval, then \(P=0\).
In particular each of \(\delta\) and \(\alpha\) is differentially transcendental over \(\C(d)\).
\end{theorem}

The proof has two parts.
The first is algebraic.
The chart of Theorem~\ref{th:cel} carries a holomorphic vector field that restricts to \((d-1)\,d/dd\) on the physical curve, and a holomorphic identity on that curve holds on the whole chart, because \(c\) is flat in \(w\).
A relation between the constants therefore survives restriction to the slice \(w=0\), where the problem has critical order exactly one and the fixed point is affine.
The first \(w\)-derivatives of the two constants on that slice are linear responses \(U\) and \(F\) of an explicit affine iterated function system, and the theorem reduces to the joint differential independence of \(U\) and \(F\) as functions of the scale \(a\) (Proposition~\ref{pr:UF}).

The second part proves Proposition~\ref{pr:UF} by analysis near \(a=1\).
There the responses have infinitely many resonances, at which the linear problem fails to be invertible.
Between two consecutive resonances we write the high derivatives of the response as Laplace integrals with two exponential waves.
The normalized Laplace densities converge to explicit functions built from the binary product.
The recurrence for their moments and the zeta functional equation then give the amplitude \(\mathcal A(\xi,\tau)\).
Here \(\xi\) is the position between the resonances and \(\tau\) is a dyadic phase.
The amplitude is built from the binary product \(\mathsf Q(y)=\prod_{j\ge0}(1-\eul^{-2^jy})^{-1}\prod_{j<0}2^jy/(1-\eul^{-2^jy})\) by a Fourier multiplier coming from the functional equation of the Riemann zeta function.
The first response sees the amplitude at \(\tau\), and a combination of the two responses that cancels the first adjoint mode sees it at \(\tau/3\).
The cancellation is possible because of an explicit pair of adjoint modes, whose two-by-two determinant we compute in closed form.
Rotating \(\tau\) to \(\pm\mathrm i\tau\) removes the multiplier and exposes \(\mathsf Q(y)\) and \(\mathsf Q(3y)\), which are differentially independent by a dyadic address argument.

\subsection*{Notation}
Throughout this section \(\varepsilon=d-1\), and \(c,w,u\) are the variables of \eqref{eq:celvars}.
The parameter \(a\in(0,1)\) is the positive contraction of the slice \(w=0\).
In this section \(a\) denotes the positive number \(\lambda\) of Section~\ref{su:coords}, that is \(\lambda=-\varphi(1)\); in Sections~\ref{su:return} and~\ref{su:coords} the letter \(a\) denotes the signed scale \(\varphi(1)<0\), so that this \(a\) is the number \(\lambda=-a\) there.
It is also the letter \(a\) of the free-scale family of \cite[Section~8]{Hyper}, where \(f(1)=-a\) and the slice of order one is \cite[Remark~8.2]{Hyper}.
We put
\[
 b=\frac a{1+a},\qquad \varpi=1-a,\qquad \phi_a(t)=1-at,\qquad \psi_a(t)=bt .
\]
Auxiliary sequences and functions specific to this section are written in sans-serif type.

\subsection{Lifting to the chart}

Fix a polydisk \(\Delta=\{|c|<c_1,\ |w|<w_1\}\) on which \(g_{c,w}\), \(G_0=g_{c,w}(1)\), \(\lambda=c(1-G_0)\) and \(\Lambda\) are holomorphic, as in Theorem~\ref{th:cel}, with \(1+\lambda\ne0\).
Along the physical curve \(c=\eul^{-1-1/w}\), \(w>0\), one has \(\delta=\Lambda(c,w)\) and \(\alpha=-1/\lambda(c,w)\), and \(\varepsilon=cw\).

\begin{lemma}\label{le:lift}
\textup{(1)} If \(H\) is holomorphic on \(\Delta\) and \(H(\eul^{-1-1/w},w)=0\) for all small \(w>0\), then \(H=0\).

\textup{(2)} Put \(\mathcal E=(1+w)^{-1}(c\,\partial_c+w^2\partial_w)\).
For \(H\) holomorphic on \(\Delta\setminus\{c=0\}\), the function \(h(d)=H(c,w)\) on the physical curve satisfies \(\varepsilon h'(d)=(\mathcal EH)(c,w)\).
Moreover \(\mathcal E(cw)=cw\), and \((\mathcal E^jH)(c,0)=(c\partial_c)^j\bigl(H(c,0)\bigr)\) for \(0<|c|<c_1\) and all \(j\ge0\).
\end{lemma}

\begin{proof}
For (1), write \(H=\sum_{n\ge0}c^nH_n(w)\) with \(H_n\) holomorphic on \(|w|<w_1\).
If \(H\ne0\), let \(n\) be the least index with \(H_n\ne0\) and write \(H_n(w)=w^m(h_0+O(w))\) with \(h_0\ne0\).
Cauchy's estimate bounds the remaining sum by \(O(c^{n+1})\) uniformly for small \(|w|\).
Along \(c=\eul^{-1-1/w}\) one has \(c/w^{m+1}\to0\), so \(H=c^nw^m(h_0+o(1))\ne0\) for small \(w>0\).

For (2), along the curve \(dc/dw=c/w^2\) and \(d\varepsilon/dw=c(1+w)/w\).
Hence \(\varepsilon\,d/d\varepsilon=\frac{w^2}{1+w}\bigl(\partial_w+\frac c{w^2}\partial_c\bigr)=\mathcal E\).
The identity \(\mathcal E(cw)=cw\) is direct.
At \(w=0\) the coefficient of \(\partial_w\) vanishes and \((1+w)^{-1}=1\), so \((\mathcal EH)(c,0)=c\partial_c(H(c,0))\), and induction on \(j\) gives the last claim.
\end{proof}

\subsection{The slice of order exactly one}

At \(w=0\) the critical order is one and the horizontal scale in \eqref{eq:celaux} is free.
We now describe this slice and the first \(w\)-derivatives of the constants on it.

The proof of Lemma~\ref{le:celformula} uses the physical curve only through \(\lambda^d=\lambda \ECEL\).
For independent \((c,w)\) it therefore shows that \(T_{c,w}\) is the operator
\begin{equation}\label{eq:freeop}
 f\longmapsto\mathcal T_{h,\ECEL}(f)(t)=-\lambda_f^{-1}f\bigl(f(\lambda_f\ECEL t)^{1+h}\bigr),\qquad \lambda_f=-f(1),
\end{equation}
written in the coordinate \(f=1-t+ct(g-1)\), with \(h=cw\) and \(\ECEL=\bar E_{\mathrm{CEL}}(c,w,f)=\eul^{-c(1+w)}(\lambda_f/c)^{cw}\), since \(1-G_0=\lambda_f/c\).
For \(c\ne0\) the map \(v\mapsto ctv\) is a linear isomorphism from \(B\) onto the space \(X_0\) of bounded holomorphic functions on \(\Omega\) vanishing at \(0\).
So \(DT_{c,w}(g_{c,w})\) is conjugate to the derivative \(M_{c,w}\) of \(f\mapsto\mathcal T_{cw,\bar E_{\mathrm{CEL}}(c,w,f)}(f)\) at \(f_{c,w}=1-t+ct(g_{c,w}-1)\), acting on \(X_0\).

For \(0<a<1\) let \(\mathcal L_a\) be the operator \(q\mapsto q\circ\phi_a+q\circ\psi_a\).
Let \(\mu_a\) be the invariant probability measure of the iterated function system \(\{\phi_a,\psi_a\}\) on \([0,1]\) with equal weights, so that \(\int q\circ\phi_a\,d\mu_a+\int q\circ\psi_a\,d\mu_a=2\int q\,d\mu_a\).
We write \(\mu_a(q)=\int q\,d\mu_a\).
Put
\begin{equation}\label{eq:sourcea}
 s_a(t)=\frac{1+a}a(1-at)\log(1-at),\qquad s_a'(t)=-(1+a)\bigl(1+\log(1-at)\bigr),
\end{equation}
and let \(\mathsf q_a\) be the solution of
\begin{equation}\label{eq:qa}
 \mathsf q_a-\mathcal L_a\mathsf q_a=s_a' .
\end{equation}
Define
\begin{equation}\label{eq:UF}
\begin{gathered}
 U(a)=-\int_0^1\mathsf q_a(t)\,dt,\qquad F(a)=F^{\mathrm e}(a)-\mathcal J_a(\mathsf q_a),\\
 \mathcal J_a(q)=\int t\Bigl[-(1+b)\,q'(\phi_at)+\frac{q'(\psi_at)}{1+a}\Bigr]d\mu_a(t),\qquad
 F^{\mathrm e}(a)=\frac{1+a}a+\mu_a\Bigl(R_a'+\frac{2s_a'}{1+a}\Bigr),
\end{gathered}
\end{equation}
where
\[
 R_a(t)=\frac{(1-at)\log(1-at)}{a^2}+\frac{1+2a}a\,t\bigl(1+\log(1-at)\bigr).
\]

\begin{lemma}\label{le:slice}
For \(0<|c|<c_1\) one has \(g_{c,0}=1-(\eul^c-1)/c\), a constant, so \(\lambda(c,0)=\eul^c-1\), and \(\Lambda(c,0)=2\).
For real \(0<c<c_1\), with \(a=\eul^c-1\) and \(\ell_c=\log\bigl((\eul^c-1)/c\bigr)\),
\begin{equation}\label{eq:slicederiv}
 \partial_w\lambda(c,0)=cU(a)+c\eul^c(1-\ell_c),\qquad \partial_w\Lambda(c,0)=cF(a).
\end{equation}
\end{lemma}

\begin{proof}
At \(w=0\) one has \(\Phi=1\) and \(\ECEL=\eul^{-c}\) in \eqref{eq:celaux}.
For a constant \(g=G\), \(\mathcal Dg=0\) and \(\eta_2=\eul^{-c}(1+\lambda)\) with \(\lambda=c(1-G)\), so \eqref{eq:celT} gives the constant \(G+(1+\lambda)(1-\eul^{-c}(1+\lambda))/c\).
For \(G\) near zero and \(c\) near zero, \(1+\lambda\) is nonzero, so the constant is a fixed point exactly when \(1+\lambda=\eul^c\).
The constant \(G=1-(\eul^c-1)/c\) is holomorphic and vanishes at \(c=0\), so it is the fixed point \(g_{c,0}\) by uniqueness in Theorem~\ref{th:cel}.
Along constants \(G+\sigma\) one has \(d\lambda/d\sigma=-c\), and at \(\sigma=0\), \(1-\eul^{-c}(1+\lambda)=0\) and \(1+\lambda=\eul^c\).
So the derivative of \(T_{c,0}\) along constants at \(G\) is \(1+\eul^c\cdot\eul^{-c}c/c=2\).
So \(2\) is an eigenvalue of \(DT_{c,0}(g_{c,0})\) with constant eigenvector, and \(\Lambda(c,0)=2\) since \(\Lambda(0,0)=2\) is simple.

Now fix real \(c\in(0,c_1)\) and put \(K=\eul^c=1+a\), \(\ECELi{0}=\eul^{-c}\) and \(f_0=1-Kt\).
For an affine \(f_k=1-kt\) and any \(\ECEL\), \(\mathcal T_{0,\ECEL}(f_k)=1-k^2\ECEL t\), and a direct computation of the variation, in which the terms from \(\delta\lambda=-p(1)\) cancel except for a constant, gives
\begin{equation}\label{eq:affinederiv}
\begin{gathered}
 \bigl(D\mathcal T_{0,\ECEL}(f_k)p\bigr)'(t)=k\ECEL\bigl[p'(1-k(k-1)\ECEL t)+p'((k-1)\ECEL t)\bigr],\\
 \bigl(D\mathcal T_{0,\ECEL}(f_k)p\bigr)(0)=0 .
\end{gathered}
\end{equation}
At \(k=K\), \(\ECEL=\ECELi{0}\) one has \(k\ECEL=1\), \(k(k-1)\ECEL=a\) and \((k-1)\ECEL=b\).
So \(L=D\mathcal T_{0,\ECELi{0}}(f_0)\) acts on derivatives by \(\mathcal L_a\).
In particular \(Lt=2t\), and \(\ell(p)=\mu_a(p')\) satisfies \(\ell\circ L=2\ell\) and \(\ell(t)=1\).
At \(w=0\) the derivative of \(\bar E_{\mathrm{CEL}}\) in \(f\) vanishes, so \(M_{c,0}=L\).

Differentiate the fixed point equation \(f_{c,w}=\mathcal T_{cw,\bar E_{\mathrm{CEL}}(c,w,f_{c,w})}(f_{c,w})\) at \(w=0\).
With \(\varphi_1=\partial_wf_{c,w}|_{w=0}\) and \(\ECELi{1}=\partial_w\bar E_{\mathrm{CEL}}(c,w,f_{c,w})|_{w=0}=-c\ECELi{0}(1-\ell_c)\),
\[
\begin{gathered}
 (I-L)\varphi_1=c\,s+\ECELi{1}\,\partial_{\ECEL}\mathcal T_{0,\ECELi{0}}(f_0),\\
 s=\partial_h\mathcal T_{h,\ECELi{0}}(f_0)\big|_{h=0}=\frac Ka(1-at)\log(1-at)=s_a .
\end{gathered}
\]
Here \(\partial_{\ECEL}\mathcal T_{0,\ECEL}(f_0)=-K^2t\) and \((I-L)t=-t\).
Since \(I-L\) is invertible for small \(c\), \(\varphi_1=cv+\ECELi{1}K^2t\), where \(v\) is the solution of \((I-L)v=s_a\) in \(X_0\), so that \(v'=\mathsf q_a\).
Hence \(\partial_w\lambda=-\varphi_1(1)=-cv(1)-\ECELi{1}K^2\), which is the first formula in \eqref{eq:slicederiv}.

For the eigenvalue, the first-order perturbation formula for a simple eigenvalue \cite[Chapter~II]{Kato} gives \(\partial_w\Lambda(c,0)=\ell(\partial_wM_{c,w}|_{w=0}\,t)\).
Write
\[
 M_{c,w}=D\mathcal T_{cw,\ECEL}(f_{c,w})+\partial_{\ECEL}\mathcal T_{cw,\ECEL}(f_{c,w})\otimes D_f\bar E_{\mathrm{CEL}},\qquad \ECEL=\bar E_{\mathrm{CEL}}(c,w,f_{c,w}),
\]
with \(D_f\bar E_{\mathrm{CEL}}\,p=-\bar E_{\mathrm{CEL}}\,cw\,p(1)/\lambda_f\).
Then
\[
\begin{gathered}
 \partial_wM_{c,w}\big|_{w=0}t=c\,\partial_hD\mathcal T_{h,\ECELi{0}}(f_0)t+\ECELi{1}\partial_{\ECEL}D\mathcal T_{0,\ECEL}(f_0)t\\
 {}+D^2\mathcal T_{0,\ECELi{0}}(f_0)(\varphi_1,t)+\frac{cK}a\,t .
\end{gathered}
\]
Along the affine family \(\ECEL\mapsto f_{1/\ECEL}\) the operator \(D\mathcal T_{0,\ECEL}(f_{1/\ECEL})\) has the simple eigenvalue \(2\) with eigenvector \(t\), by \eqref{eq:affinederiv} with \(k\ECEL=1\).
Differentiating in \(\ECEL\) at \(\ECELi{0}\), with \(df_{1/\ECEL}/d\ECEL=K^2t\), gives \(\ell\bigl(\partial_{\ECEL}D\mathcal T\,t+K^2D^2\mathcal T(t,t)\bigr)=0\).
This removes the \(\ECELi{1}\)-terms, and
\[
 \partial_w\Lambda(c,0)=c\Bigl[\frac Ka+\ell\bigl(\partial_hD\mathcal T_{h,\ECELi{0}}(f_0)t\bigr)+\ell\bigl(D^2\mathcal T_{0,\ECELi{0}}(f_0)(v,t)\bigr)\Bigr].
\]
Differentiating \eqref{eq:freeop} at \(f_0\) in the direction \(t\) and then in \(h\) gives \(\partial_hD\mathcal T_{h,\ECELi{0}}(f_0)t=R_a\).
Since \(f_0+\sigma t=f_{K-\sigma}\), \(D^2\mathcal T_{0,\ECELi{0}}(f_0)(v,t)=-\partial_kD\mathcal T_{0,\ECELi{0}}(f_k)v|_{k=K}\), and \eqref{eq:affinederiv} gives
\[
 \ell\bigl(D^2\mathcal T(v,t)\bigr)=-\frac{\mu_a(\mathcal L_a\mathsf q_a)}{1+a}-\mathcal J_a(\mathsf q_a),
\]
using \(\partial_k(k\ECEL)=\ECELi{0}=1/(1+a)\), \(\partial_k(k(k-1)\ECEL)=1+b\) and \(\partial_k((k-1)\ECEL)=1/(1+a)\).
Integrating \eqref{eq:qa} against \(\mu_a\) gives \(\mu_a(\mathsf q_a)=-\mu_a(s_a')\), so \(\mu_a(\mathcal L_a\mathsf q_a)=-2\mu_a(s_a')\).
This is the second formula in \eqref{eq:slicederiv}.
\end{proof}

\subsection{Continuation in the scale}

The responses \(U\) and \(F\) are defined above only for small \(a\).
They continue along the whole interval \(0<a<1\).
For \(\rho>0\) let \(S_\rho=\{t\in\C:\operatorname{dist}(t,[0,1])<\rho\}\) and let \(A(S_\rho)\) be the Banach space of functions holomorphic on \(S_\rho\) and continuous on its closure \(\bar S_\rho\), with the supremum norm.

\begin{lemma}\label{le:continuation}
There is a connected open set \(\mathcal U_0\subset\C\) containing \((0,1)\) such that \(U\) and \(F\) extend meromorphically to \(\mathcal U_0\).
On \((0,1)\) their only possible poles are the points \(a_k\), \(k\ge2\) even, where \(a_k\) is the unique root in \((0,1)\) of \(a^k+b^k=1\).
\end{lemma}

\begin{proof}
Let \(J\subset(0,1)\) be a compact interval and choose \(\rho>0\) with \(\rho<1/\max J-1\).
For \(a\) in a small complex neighborhood of \(J\) one has \(\phi_a(\bar S_\rho)\cup\psi_a(\bar S_\rho)\subset\bar S_{\rho'}\) for some \(\rho'<\rho\), since \(|\phi_a(t)-\phi_a(t_0)|=|a||t-t_0|\), \(\phi_a([0,1])\) is within \(|\Im a|\) of \([0,1]\), and similarly for \(\psi_a\).
So the two images of the closed stadium lie in the compact subset \(\bar S_{\rho'}\) of \(S_\rho\).
A bounded sequence in \(A(S_\rho)\) has, by Montel's theorem, a subsequence converging uniformly on \(\bar S_{\rho'}\), and then its compositions with \(\phi_a\) and \(\psi_a\) converge uniformly on \(\bar S_\rho\).
Hence \(\mathcal L_a\) is a compact operator on \(A(S_\rho)\), holomorphic in \(a\), and \(s_a'\) is holomorphic in \((a,t)\).
The complement of the compact set \(\bar S_\rho\) is connected, so by Mergelyan's theorem polynomials are dense in \(A(S_\rho)\).

The operator \(\mathcal L_a\) maps polynomials of degree at most \(n\) to themselves, with triangular matrix in the monomial basis and diagonal entries \(d_j=(-a)^j+b^j\).
Let \(\mu\ne0\) be different from every \(d_j\).
Then \(\mathcal L_a-\mu\) is invertible on each space of polynomials, so its range contains all polynomials and is dense in \(A(S_\rho)\).
Being Fredholm of index zero with dense, hence closed and full, range, it is invertible.
For \(\mu=d_j\ne0\), the Riesz projection of \(\mu\) maps each invariant polynomial space onto its generalized eigenspace there, whose dimension is the number of \(i\le n\) with \(d_i=\mu\).
Since the projection is continuous and polynomials are dense in \(A(S_\rho)\), its range lies in the closure of the increasing union of these spaces.
That range is the finite-dimensional generalized eigenspace of \(\mu\) on \(A(S_\rho)\), so it equals the largest of them.
So the algebraic multiplicity of \(\mu\) equals the number of indices \(j\) with \(d_j=\mu\).

For \(|a|<1\) and \(|b|<1\), \(|d_j|<2=d_0\) for \(j\ge1\), so \(2\) is a simple eigenvalue with eigenvector \(1\).
Its left eigenvector \(\hat\ell_a\), normalized by \(\hat\ell_a(1)=1\), is holomorphic in \(a\), and for real \(a\) it is \(\mu_a\), since both are left eigenvectors of \(\mathcal L_a\) for the eigenvalue \(2\).
By the analytic Fredholm theorem \((I-\mathcal L_a)^{-1}\) is meromorphic in \(a\), with poles only where some \(d_j=1\).
For real \(a\in(0,1)\) and odd \(j\), \(d_j=b^j-a^j<0\).
For even \(j\ge2\) the function \(a^j+b^j\) increases from \(0\) to \(1+2^{-j}\), so \(d_j=1\) only at \(a_j\).
Defining \(U\) and \(F\) by \eqref{eq:UF} with \(\mu_a\) replaced by \(\hat\ell_a\) gives meromorphic functions near \(J\).
For \(\rho''<\rho\), restriction to \(S_{\rho''}\) intertwines the operators, so these local continuations agree on overlaps.
The union over \(J\) of the neighborhoods is \(\mathcal U_0\).
\end{proof}

\subsection{Reduction to the two responses}

\begin{proposition}\label{pr:UF}
The functions \(U\) and \(F\) of Lemma~\ref{le:continuation} are differentially algebraically independent over \(\C(a)\).
\end{proposition}

The proof of Proposition~\ref{pr:UF} is given in Appendix~\ref{ap:modes}.
We first derive Theorem~\ref{th:diffindep} from it.
We need two facts from differential algebra.
In both, differential fields consist of meromorphic germs at a point of an interval, with derivation \(\partial\).

\begin{lemma}\label{le:dtdeg}
\textup{(1)} Let \(K\subset L\) be differential fields, with \(L\) finitely generated over \(K\) as a field.
If \(f_1,\dots,f_k\) are differentially algebraically independent over \(K\), they are differentially algebraically independent over \(L\).

\textup{(2)} Let \(f_1,f_2\) be differentially algebraically independent over \(L\), and let \(y=\sum_{i=0}^r\gamma_i\partial^if_1+\gamma_{-1}\) with \(\gamma_i\in L\) and \(\gamma_r\ne0\).
Then \(y,f_2\) are differentially algebraically independent over \(L\).
\end{lemma}

\begin{proof}
For (1) let \(J_n\) be the set of derivatives of order at most \(n\) of the \(f_i\), and let \(m\) be the transcendence degree of \(L\) over \(K\).
Suppose a nonzero polynomial over \(L\) vanishes on finitely many derivatives.
Among such relations choose one whose highest variable, ordered first by derivative order and then by index, is least, and whose degree in that variable is least.
Its derivative in that variable does not vanish on the \(f_i\), by minimality.
Differentiating the relation then expresses the next derivative of the corresponding \(f_i\) rationally over \(L\) in lower derivatives, and so on for all higher derivatives.
If the relation has order \(r\), this gives \(\operatorname{trdeg}_LL(J_n)\le k(n+1)-(n-r)\).
On the other hand \(k(n+1)=\operatorname{trdeg}_KK(J_n)\le m+\operatorname{trdeg}_LL(J_n)\).
For large \(n\) this is a contradiction.

For (2) the substitution \(Y_j\mapsto\partial^j\bigl(\sum\gamma_i\partial^iX+\gamma_{-1}\bigr)\) sends the jet variables \(Y_0,\dots,Y_n\) to polynomials whose highest variables \(X_{r},\dots,X_{r+n}\) are distinct and appear linearly with coefficient \(\gamma_r\).
So it is injective on polynomials over \(L\), and a relation for \(y,f_2\) gives one for \(f_1,f_2\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:diffindep}, assuming Proposition~\ref{pr:UF}]
Suppose \(P\ne0\) as in the statement.
Clearing denominators we may take the coefficients in \(\C[d]\).
The functions \(\delta\) and \(\alpha\) are real analytic on \((1,1+\varepsilon_1)\), so the relation holds on the whole interval, and in particular for \(d\) near \(1\).
Since \(\varepsilon^jd^j/d\varepsilon^j=\vartheta_E(\vartheta_E-1)\cdots(\vartheta_E-j+1)\) with \(\vartheta_E=\varepsilon\,d/d\varepsilon\), a triangular substitution and multiplication by a power of \(\varepsilon\) give a nonzero polynomial \(P_1\in\C[\varepsilon,X_0,\dots,X_n,Y_0,\dots,Y_n]\) with \(P_1(\varepsilon,\vartheta_E^j\delta,\vartheta_E^j\alpha)=0\).

Introduce the functions on \(\Delta\setminus\{c=0\}\)
\[
 \mathsf S=\frac{\Lambda-2}{cw},\qquad \mathsf B=\frac{\mathcal E\lambda}{1+\lambda},\qquad \mathsf R_0=\frac{\mathcal E\mathsf B-\mathsf B}{cw},\qquad \mathsf R_j=\mathcal E^j\mathsf R_0,\quad \mathsf S_j=\mathcal E^j\mathsf S .
\]
They are holomorphic there.
For \(\mathsf S\) this holds because \(\Lambda(c,0)=2\).
For \(\mathsf R_0\) it holds because \(\mathsf B(c,0)=c\) by Lemma~\ref{le:slice} and Lemma~\ref{le:lift}(2), so that \(\mathcal E\mathsf B-\mathsf B\) vanishes at \(w=0\).
By Lemma~\ref{le:lift}(2), on the physical curve
\[
\begin{gathered}
 \vartheta_E^j\delta=2\delta_{j0}+\varepsilon(1+\mathcal E)^j\mathsf S,\qquad \vartheta_E\lambda=(1+\lambda)\mathsf B,\\
 \vartheta_E^{j+2}\lambda=(1+\lambda)\varepsilon\mathsf R_j+\Phi_j(\varepsilon,\lambda,\mathsf B,\mathsf R_0,\dots,\mathsf R_{j-1}),
\end{gathered}
\]
with \(\Phi_j\) polynomials, and \(\alpha=-1/\lambda\).
Substituting these expressions into \(P_1\) defines a homomorphism from \(\C[\varepsilon,X,Y]\) to \(\C[\varepsilon,\lambda^{\pm1},\mathsf B,\mathsf R_0,\dots,\mathsf R_{n-2},\mathsf S_0,\dots,\mathsf S_n]\), with all these symbols independent indeterminates.
The images of the \(2n+2\) variables are triangular in the new variables with nonzero leading coefficients, so they are algebraically independent over \(\C(\varepsilon)\) and the homomorphism is injective.
After multiplication by a power of \(\lambda\) we obtain a nonzero polynomial \(P_2\) in \(\varepsilon\) and the new variables which vanishes when the new variables are replaced by the functions above and \(\varepsilon\) by \(cw\), on the physical curve.

The function \(c^NP_2(cw,\lambda,\mathsf B,\mathsf R_j,\mathsf S_j)\) is holomorphic on \(\Delta\) for large \(N\).
By Lemma~\ref{le:lift}(1) it vanishes identically.
Write \(P_2=\sum_i\varepsilon^iP_{2,i}\), and let \(i_0\) be the least index with \(P_{2,i_0}\ne0\).
Divide by \((cw)^{i_0}\) for \(w\ne0\) and let \(w\to0\).
By Lemma~\ref{le:slice} and Lemma~\ref{le:lift}(2) the specialized functions are
\[
 \lambda\mapsto a,\qquad \mathsf B\mapsto c,\qquad \mathsf R_j\mapsto(c\partial_c)^j\mathsf Y,\qquad \mathsf S_j\mapsto(c\partial_c)^jF,
\]
with \(a=\eul^c-1\) and \(\mathsf Y\) computed from \(\lambda=a+w\,\partial_w\lambda(c,0)+O(w^2)\).
A direct expansion gives \(\mathsf B=c+cw\beta+O(w^2)\) with \(\beta=\eul^{-c}(\partial_c-1)\partial_w\lambda(c,0)-1\), and \(\mathcal E\mathsf B-\mathsf B=cw(c\beta'-1)+O(w^2)\).
So \(\mathsf Y=c\beta'-1\).
By \eqref{eq:slicederiv}, \(\mathsf Y\) is a linear differential expression of order two in \(U\) over the field \(K_0=\C(c,\eul^c,\ell_c)\), with leading coefficient \(c^2\eul^{-c}\).
Thus \(P_{2,i_0}(a,c,(c\partial_c)^j\mathsf Y,(c\partial_c)^jF)=0\) for small \(c>0\).

The field \(K_0\) is closed under \(\partial_c\), since \(\ell_c'=\eul^c/(\eul^c-1)-1/c\), and it is finitely generated over \(\C(a)\), \(a=\eul^c-1\).
Derivations in \(a\) and in \(c\) differ by the factor \(1+a\in K_0\).
By Proposition~\ref{pr:UF} and Lemma~\ref{le:dtdeg}(1), \(U\) and \(F\) are differentially algebraically independent over \(K_0\).
By Lemma~\ref{le:dtdeg}(2) so are \(\mathsf Y\) and \(F\).
Hence the functions \((c\partial_c)^j\mathsf Y\) and \((c\partial_c)^jF\), \(j\ge0\), are algebraically independent over \(K_0\).
Since \(c\) and \(\eul^c\) are algebraically independent over \(\C\), the list \(a,c,(c\partial_c)^j\mathsf Y,(c\partial_c)^jF\) is algebraically independent over \(\C\).
This contradicts \(P_{2,i_0}\ne0\).
The identity on small \(c\) and the independence on \(\mathcal U_0\) refer to the same germs, by Lemma~\ref{le:continuation} and the identity theorem.
\end{proof}

\subsection{Structure of the proof of Proposition~\ref{pr:UF}}

The proof of Proposition~\ref{pr:UF} is given in Appendix~\ref{ap:modes}.
We describe its structure here.
As \(a\to1\) the two maps of the affine system become \(t\mapsto1-t\) and \(t\mapsto t/2\).
The responses \(U\) and \(F\) have resonances at a sequence of scales accumulating at \(a=1\), where the linear problem is not invertible.
Section~\ref{su:limres} studies the limiting linear problem and its two modes, whose two-by-two determinant is evaluated in Lemma~\ref{le:det} by an exact rational computation.
Section~\ref{su:binary} proves that the binary products \(\mathsf Q(y)\) and \(\mathsf Q(3y)\) are differentially algebraically independent over the germs meromorphic at \(y=0\) (Lemma~\ref{le:binary}).
Between two consecutive resonances the high derivatives of the response are Laplace integrals with two exponential waves (Lemma~\ref{le:laplace}).
The normalized densities converge to explicit functions built from the binary product (Lemma~\ref{le:density}), and their moments determine the amplitude \(\mathcal A(\xi,\tau)\) (Lemma~\ref{le:amplitude}).
The amplitudes at \(\tau\) and \(\tau/3\) satisfy no common polynomial relation (Lemma~\ref{le:ampindep}).
The first response sees the amplitude at \(\tau\) (Lemma~\ref{le:long}), and a combination of the two responses that cancels the first adjoint mode sees it at \(\tau/3\) (Lemma~\ref{le:secondmode}).
A scaling argument then turns a relation between \(U\) and \(F\) into a relation between the two amplitudes, which is excluded.

\begin{remark}\label{re:diffindep}
The proof uses no numerical computation beyond the exact rational evaluation in Lemma~\ref{le:det}.
It gives no information about the values of \(\delta\) and \(\alpha\) at any fixed order, and in particular none at \(d=2\).
The responses \(U\) and \(F\) are not differentially algebraic over \(\C(a)\) separately either, by Proposition~\ref{pr:UF}.
\end{remark}

\subsection{Differential independence along the curve}\label{su:diffjoin}

A differential relation in the order on an interval of orders propagates along the curve \(\mathcal M\) of Section~\ref{su:fit} to the germ at order one.
So Theorem~\ref{th:diffindep} holds on every interval of orders, including the final branch.

\begin{corollary}\label{co:diffjoin}
On every open subinterval of \((1,\infty)\) the functions \(\delta(d)\) and \(\alpha(d)\) of the doubling Epstein fixed points are differentially algebraically independent over \(\C(d)\), in the sense of Theorem~\ref{th:diffindep}.
In particular they are differentially algebraically independent over \(\C(d)\) on the final branch \(d\ge d_1\) of Remark~\ref{re:final}, and as germs at \(d=\infty\).
\end{corollary}

\begin{proof}
Suppose a nonzero differential polynomial over \(\C(d)\) vanishes on the jets of \(\delta,\alpha\) on an open subinterval.
Clearing coefficient denominators gives a nonzero polynomial \(P\) over \(\C[d]\) with the same vanishing.
The functions \(\delta\) and \(\alpha\) are real analytic on \((1,\infty)\) \cite[Theorem~A]{Curve}, so \(P\) evaluated on their jets is a real analytic function on \((1,\infty)\).
It vanishes on an open subinterval, hence everywhere by the identity theorem, in particular near order one.
Near order one the doubling Epstein fixed point is the germ of Theorem~\ref{th:cel} \cite[Theorem~4.5]{Curve}, and Theorem~\ref{th:diffindep} gives \(P=0\).
\end{proof}
\section{Critical order near infinity}\label{se:large}

This section treats the doubling slice as \(d\to\infty\).
Throughout, \(\nu=1/d\), and \(E,H,q,L,G,c,F\) are as in Section~\ref{su:coords}, at order \(d\).
A subscript or the absence of one is made explicit when needed.
Unmarked quantities in statements about the limit refer to \(d=\infty\).
Put \(A=2\nu L\), so that \(F'(0)=\eul^{-A}\) by \eqref{eq:mult}.

Sections~\ref{su:limit}--\ref{su:layer} collect the limit and its cone eigenvalue, mostly as background, and prove the leading inner layer.
Sections~\ref{su:time}--\ref{su:first} construct the time coordinate and determine the first-order response.
Section~\ref{su:allorders} proves the expansion to all orders, and the remaining subsections study its sharpness.
The Borel transform of the scalars uses the curve \(\mathcal M\) and is treated in Section~\ref{su:borel}.

\subsection{The limit}\label{su:limit}

Levin and \'Swi\k atek proved that the doubling Epstein fixed points converge as \(d\to\infty\) \cite[Theorems~1, 2, 4, 5 and \S2.6]{LS}.
Their scale \(\tau\) is our \(1/q\).
Eckmann and Wittwer had earlier constructed the singular fixed point at \(d=\infty\) by a computer-assisted argument \cite[\S5]{EW}.
They obtained the fixed points at large finite order by perturbing it, with the spatial multiplier as the independent parameter \cite[\S6.1]{EW}.
Their use of \'Ecalle's theory concerns the spatial Abel equation of the parabolic square at \(d=\infty\) \cite[\S\S2.1 and 5.1]{EW}.
The expansions in \(1/d\) proved below concern instead the moving fixed point, its scalars and its marked eigenvalue.

\begin{proposition}\label{pr:limit}
As \(d\to\infty\), \(q_d\to q\in(0,1)\), \(c_d\to c\), \(H_d\to H\) uniformly on \([0,1]\), and \(G_d\to G\) holomorphically on a common neighborhood of \([0,1]\).
The limit satisfies
\[
 H\circ G=qH,\qquad G(x)=H(qx),\qquad H(0)=1,\qquad H(1)=q,
\]
\(G'(c)=-1\) and \(F(t)=G^{\circ2}(c+t)-c=t-bt^3+O(t^4)\) with \(b>0\).
Moreover \(q<c\), \(q<G(1)<c\), \(H'(1)=1\), \(|G'(0)|>1\), and
\begin{equation}\label{eq:alphad}
 |\alpha(d)|=\eul^{L_d/d}=1+\frac Ld+o\Bigl(\frac1d\Bigr),\qquad
 \lim_{t\to0}t^2\log H(c+t)=-\frac Lb .
\end{equation}
In particular \(H\) vanishes faster than every power at \(c\), is positive on both punctured sides, and is transcendental over \(\C(x)\).
\end{proposition}

\begin{proof}
The convergence statements, the identities and the parabolic form of \(F\) are \cite[Theorems~4--5 and \S2.6]{LS}, transported to our normalization.
The derivative convergence follows from Cauchy's formula.
The multiplier \(-\eul^{-L_d/d}\) tends to \(-1\).
The expansion of \(|\alpha|\) follows from \(|\alpha(d)|=q_d^{-1/d}\) and \(L_d\to L\).

The finite inequalities give \(c\ge q\) in the limit.
If \(c=q\), then \(G(1)=H(q)=0\) and \(1=H(0)=H(G(1))=q^2\), impossible.
So \(q<c\).
If \(G(1)\le q\), evaluate the identities at \(x=1\) and \(x=G(1)/q\) to get \(H(q^2)\le q\), whereas \(q^2<qc\) gives \(H(q^2)>H(qc)=c>q\).
So \(G(1)>q\), and the remaining inequalities follow as in Section~\ref{su:epstein}.
The left branch of \(H\) is convex as a limit of convex functions, and it is not affine since \(F\) has a cubic term.
Being analytic, it is strictly convex, so \(H'\) is strictly increasing on \([0,c]\).
Since \(G'(c)=-1\), strict convexity gives \(|G'(0)|>1\).
Differentiating \(H\circ G=qH\) at \(1\) and using \(G'(1)=qH'(q)\) and \(H'(1)=1\) gives \(H'(G(1))H'(q)=1\).
Both factors are negative, and \(q<G(1)<c\) gives \(H'(q)<H'(G(1))<0\).
Hence \(|H'(q)|>1\) and \(|G'(1)|=q|H'(q)|>q\).

For the flatness law let \(t_j\) be an orbit of \(F\) on either side.
Then \(t_{j+1}^{-2}-t_j^{-2}=2b+O(|t_j|)\), so \(t_j^{-2}\sim2bj\), while \(\log H(c+t_j)=\log H(c+t_0)-2jL\).
Monotonicity of \(H\) on each side and \(t_{j+1}/t_j\to1\) extend the asymptotics between consecutive iterates.
If \(\mathcal P(t,H(c+t))=0\) with \(\mathcal P\ne0\) a polynomial, divide by the largest power of the second variable.
The remaining polynomial has a nonzero constant coefficient \(p_0(t)\), bounded below by a multiple of a fixed power of \(|t|\), while the other terms are \(O(H)\), a contradiction.
\end{proof}

We need the complex structure of the limit near the critical point.
Levin and \'Swi\k atek describe two inverse logarithmic charts \(P_\pm\) with images the left and right \emph{wings} \(U_\pm\) of the limiting map \cite[Definition~1.2, \S2]{LS}.
They are univalent on \(\{\Re w<\log R_0\}\), with images compactly contained with their boundaries in the disk of radius \(R_0>1\).
The closures of the two wings meet only at \(c\).

\begin{lemma}\label{le:wings}
On each wing \(G(P_\pm(w))=P_\mp(w-L)\).
After shrinking the radius slightly, the wings \(U=U_-\cup U_+\) satisfy \(q\overline U\Subset U_-\) and \(G(U_\pm)\subset U_\mp\), and \(G_d\to G\) analytically on a neighborhood of \(\overline U\).
On sectors of half-angle strictly larger than \(\pi/4\) about both real directions at \(c\),
\begin{equation}\label{eq:Jsector}
 J(c+t)=-\frac L{bt^2}+O\Bigl(\frac1t\Bigr),\qquad J'(c+t)=\frac{2L}{bt^3}+O(t^{-2}),\qquad J=\log H .
\end{equation}
The closed wings near \(c\) lie inside these sectors.
\end{lemma}

The proof of Lemma~\ref{le:wings} uses the time coordinate of Section~\ref{su:time} at \(A=0\), and is given there.

\subsection{The cone eigenvalue}\label{su:coneeig}

\begin{proposition}\label{pr:cone}
Let \(T\) be the operator \eqref{eq:T} at finite order or at the limit, acting on \(C^1[0,1]\).
\begin{enumerate}
\item All nonzero eigenvectors of \(T\) in \(\Gamma\) with positive eigenvalue are interior, and their eigenvalues coincide.
Call it \(\delta\), and normalize the eigenvector \(v\) by \(v(0)=1\).
It satisfies \(\delta>2\) and \(1/q+1/G'(0)\le\delta\le1/q\).
At the limit \(1-q<q\delta_\infty<1\).
\item The eigenvalue \(\delta\) is algebraically simple and isolated, the eigenvector is \(C^2\), and there is a unique positive left eigenfunctional \(\ell\) with \(\ell(v)=1\).
\item The marked eigenvalue \(\delta(d)\) converges to \(\delta_\infty\), the eigenvectors \(v_d\) normalized by \(v_d(0)=1\) converge in \(C^1\), and the left eigenfunctionals \(\ell_d\) normalized by \(\ell_d(v_d)=1\) converge weak-star.
\end{enumerate}
\end{proposition}

\begin{proof}
Put \(\kappa=\min_{[0,1]}(1/q+1/G')\).
It is positive, by \eqref{eq:EEineq} at finite order and by Proposition~\ref{pr:limit} at the limit.
For \(v\in\Gamma\), \(Tv\ge\kappa v(qx)\) and
\[
 (Tv)'=v'(qx)+v'(G(x))-\frac{G''(x)}{G'(x)^2}v(G(x))\le0 ,
\]
since \(G''\ge0\).
Repeated use of the lower bound makes \(T^nv\) strictly positive.
For a strictly positive function the derivative inequality is strict where \(G''>0\), which holds on \((0,\eta]\) and near \(1\) by analyticity and nonaffineness.
The \(qx\) branch propagates strict negativity to all of \((0,1]\), and at \(0\) the branch through \(G(0)=1\) supplies it on the next iterate.
So some power of \(T\) maps each nonzero cone element into the interior.
Two interior eigenvectors are bounded by positive multiples of each other in the cone order.
Applying \(T^n\) and evaluating at \(0\) shows that their eigenvalues agree.
Subtracting the largest multiple of one from the other gives a boundary eigenvector, which must vanish.
Evaluating \(Tv=\delta v\), \(v(0)=1\), at \(0\) gives \(\delta=1/q+v(1)/G'(0)\) with \(0<v(1)<1\).
At the limit \(1/q\ge3\) and \(G'(0)<-1\), so \(\delta_\infty>2\), and the two strict bounds on \(q\delta_\infty\) follow.

At finite order we use the derivative equation
\[
 \delta v'(x)=v'(qx)+v'(G(x))-\frac{G''(x)}{G'(x)^2}v(G(x)) .
\]
Let \(x_0\) be a minimizer of \(-v'\), and let \(\mu>0\) be the minimum.
At \(x_0\) the right side gives \(\delta\mu\ge2\mu\), since \(G''\ge0\) and \(v>0\).
Equality forces \(-v'(qx_0)=-v'(G(x_0))=\mu\) and \(G''(x_0)=0\).
Then \(qx_0\) and \(G(x_0)\) are again minimizers, and the minimum propagates.
If \(x_0=0\), the minimizer \(G(0)=1\) is positive.
Starting from a positive minimizer, \(G''\) vanishes at all of its \(q\)-iterates, which accumulate at \(0\).
This contradicts analyticity of \(G\), since \(G\) is not affine.
So \(\delta>2\).

In the coordinates \(u\mapsto(u(1),-u')\) the operator \(T\) is \(0\oplus S_0\) plus a compact operator, where \(S_0w=w(qx)+w(G(x))\) acts on \(C[0,1]\) with norm at most \(2\).
Indeed the scalar row has finite rank and the remaining row factors through the compact inclusion \(C^1\hookrightarrow C\).
So \(T-\delta\) is Fredholm of index zero for \(\delta>2\).
The interior eigenvector defines an equivalent order-unit norm in which \(T/\delta\) is power bounded.
Hence there are no Jordan chains.
The kernel of \(T-\delta\) is one-dimensional.
Indeed let \(u\) be a real eigenvector for \(\delta\) independent of the interior eigenvector \(v\).
Then \(u+tv\in\Gamma\) for \(t\) large, and at the least such \(t\) the eigenvector \(u+tv\) lies on the boundary of \(\Gamma\).
It is nonzero by independence, which contradicts eventual interiority.
A complex eigenvector has real and imaginary parts that are real eigenvectors, since \(T\) commutes with complex conjugation and \(\delta\) is real.
The dual kernel is then one-dimensional.
A positive left eigenfunctional is obtained as a weak-star cluster point of Ces\`aro averages of \((T^*/\delta)^n\) applied to evaluation at \(0\).

For regularity at finite order, the eigenvector is the analytic cone eigenvector of Eckmann and Epstein \cite[Lemma~4.1]{EckmannEpstein}, by uniqueness, so it is \(C^2\).
The following argument applies at \(d=\infty\).
Every word in \(x\mapsto qx\) and \(G\) has derivative at most \(M=|G'(0)|\) on \([0,1]\).
Indeed the Schwarzian of \(G\) is nonpositive \cite[\S2.6]{LS}, so \(((G^{\circ2})')^{-1/2}\) is convex with minimum \(1\) at \(c\), where \(G'(c)=-1\), and \((G^{\circ2})'\le1\).
Runs of even length of \(G\) are nonexpanding, odd runs cost at most \(M\), and each separating contraction pays that factor since \(qM<1\).
Here \(qM<1\) because \((G^{\circ2})'(0)=G'(1)G'(0)\le1\) and \(|G'(1)|>q\).
Hence \(\|S_0^n\|_{C^1\to C^1}\le M2^n\).
The derivative equation \((\delta-S_0)v'=-G''v(G)/(G')^2\) has \(C^1\) forcing, so \(v\in C^2\).

For convergence, \(0\le v_d\le1\) and the derivative equation give
\[
 \|v_d'\|_\infty\le\frac{\|G_d''/(G_d')^2\|_\infty}{\delta(d)-2},
\]
uniformly for large \(d\).
Along a subsequence with \(\delta(d)\to D\), Arzel\`a--Ascoli gives uniform convergence of \(v_d\).
The resolvents \((\delta(d)-S_{0,d})^{-1}\) converge strongly on \(C[0,1]\) by their uniformly summable Neumann series, so \(v_d'\) converges uniformly.
The limit is a cone eigenvector with value \(1\) at \(0\) and eigenvalue \(D\), so \(D=\delta_\infty\).
The left eigenfunctionals normalized by \(\ell_d(v_d)=1\) are bounded in the fixed order-unit norm, and every weak-star cluster point is the unique \(\ell\).
Since \(v_d\to v\) in \(C^1\), also \(\ell_d(v)\to1\).
So renormalizing by \(\ell_d(v)=1\), with \(v\) the limiting eigenvector, changes \(\ell_d\) by a factor tending to one and preserves the convergence.
This harmless renormalization is the one used for differentiation in the proof of Theorem~\ref{th:first}.
\end{proof}

At finite order these cone properties are due to Eckmann and Epstein \cite[\S\S3--4]{EckmannEpstein}, who also compared the limiting value with the computer-assisted bounds at \(d=\infty\).
Briggs, Dixon and Szekeres report \(q\approx0.0333810598\) and \(\delta_\infty\approx29.576303\) as numerical estimates \cite{BDS}.
Van der Weele, Capel and Kluiving gave the finite-order bounds \(|\alpha|^d-|\alpha|<\delta<|\alpha|^d\) \cite{WCK86}.
The convergence of the marked eigenvalue and the strict limiting bounds are the content of Proposition~\ref{pr:cone}.

\begin{remark}\label{re:schwarz}
No bounded simply connected domain \(V\ni c\) can satisfy \(G(\overline V)\Subset V\), because \(|G'(c)|=1\) and the Schwarz lemma would make \(|G'(c)|<1\).
This is why the proof above, and the constructions below, avoid a compact holomorphic disk through the critical point.
\end{remark}

\subsection{The leading inner layer}\label{su:layer}

\begin{theorem}\label{th:layer}
Uniformly on compact subsets of \(y>0\),
\begin{equation}\label{eq:layer}
 \lim_{d\to\infty}\frac1d\log H_d\Bigl(c_d\pm\frac y{\sqrt d}\Bigr)=-\frac12\log\Bigl(1+\frac{2L}{by^2}\Bigr).
\end{equation}
Moreover \(\liminf_{d\to\infty}d\,(\|G_d-G\|_\infty+\|G_d'-G'\|_\infty)\ge L/\max(1,\|G''\|_\infty)\).
\end{theorem}

\begin{proof}
Write \(G_d(c_d+t)-c_d=m_dt+a_dt^2+O(t^3)\) with \(m_d=-\eul^{-\nu L_d}\).
The quadratic coefficient of the centered square \(F_d\) is \(a_dm_d(1+m_d)=O(\nu)\).
Its linear coefficient is \(\eul^{-2\nu L_d}\) and its cubic coefficient tends to \(-b\).
So for \(\sigma=\pm1\) and small \(s>0\), \(s_+=\sigma F_d(\sigma s)\) satisfies
\[
 s-s_+=(2L+o(1))\nu s+(b+o(1))s^3+O(\nu s^2+s^4),
\]
and the decrement is bounded above and below by multiples of \(\nu s+s^3\).
The identity \(H_d\circ G_d^{\circ2}=q_d^2H_d\) subtracts \(2L_d\) from \(\log H_d\) at each step.
Start at a fixed small \(s=\eta\), where \(\nu\log H_d(c_d+\sigma\eta)\to0\).
By the cubic lower bound \(1/s_j^2\) increases by at least a fixed \(k>0\) per step.
Choose \(\eta\) so small that one step decreases \(s\) by a relative amount below \(1/2\).
At the first crossing of \(R\sqrt\nu\) the relative overshoot is \(O_R(\nu)\), and the scaled number of steps down to \(R\sqrt\nu\) is \(O(R^{-2})\) in the limit.
From \(R\sqrt\nu\) to \(y\sqrt\nu\), in the variable \(y=s/\sqrt\nu\), a step is \(y-y_+=\nu(2Ly+by^3+o(1))\).
So the scaled number of steps is a Riemann sum for \(\int_y^Rdu/(2Lu+bu^3)\) with mesh \(O_R(\nu)\).
Monotonicity on the two real arms brackets the exact evaluation between consecutive steps, with log error at most \(2L_d\) before multiplication by \(\nu\).
Letting \(R\to\infty\) and using \(-2L\int_y^\infty du/(2Lu+bu^3)=-\frac12\log(1+2L/(by^2))\) proves \eqref{eq:layer}.

For the movement bound, \(G(x)-x\) has derivative at most \(-1\), so \(|c_d-c|\le\|G_d-G\|_\infty\).
Then \(|G_d'(c_d)-G'(c)|\le\|G_d'-G'\|_\infty+\|G''\|_\infty\|G_d-G\|_\infty\).
Since \(G_d'(c_d)-G'(c)=1-\eul^{-\nu L_d}=\nu L+o(\nu)\), the bound follows.
\end{proof}

In the moving coordinates \(x=c_d\pm y/\sqrt d\) a function of \(\nu\) holomorphic at \(0\) cannot have this nonzero exponential rate.
So the inner amplitude admits no convergent expansion in \(\nu\) in those coordinates.
The outer data behave differently, as Theorem~\ref{th:allorders} shows.
\subsection{A time coordinate for the centered square}\label{su:time}

Near the critical point the return is close to a parabolic map, and at finite order it has a weakly attracting fixed point of multiplier \(\eul^{-A}\).
We replace it by the flow of a polynomial vector field, up to a summable defect.
Since \(H\circ G^{\circ2}=q^2H\), the logarithm of the profile is \(-2L\) times an Abel coordinate of \(F\).

Let the germ of \(F\) vary in a small ball of bounded holomorphic functions on a fixed disk, with
\begin{equation}\label{eq:Fform}
 F(t)=\eul^{-A}t+O(A)t^2+(-b+o(1))t^3+O(t^4),
\end{equation}
where \(A\) is a complex parameter, treated as independent.
This device is due to Eckmann and Wittwer \cite[\S6.1]{EW}, who take the multiplier of the return, rather than the order, as the independent variable at large order and solve for the order afterwards.
Their multiplier corresponds to \(G'(c)=-\eul^{-A/2}\) in \eqref{eq:mult}.
Let \(X\) be the polynomial vector field of degree \(16\) whose time-one map agrees with \(F\) through degree \(16\), with linear coefficient \(-A\).
It depends analytically on the jets: at degree \(k\) the new coefficient enters with the factor \(\eul^{-A}\int_0^1\eul^{-(k-1)As}\,ds\), by variation of constants.
Thus \(X(t)=t[-A+O(A)t+(-b+o(1))t^2+O(t^3)]\), and \(|X(t)|\asymp|t|(|A|+|t|^2)\) on narrow sectors about either real ray when \(A\ge0\).

\begin{lemma}\label{le:abel}
For \(A\ge0\) small, on sectors of half-angle \(\pi/20\) about either real ray, put
\[
 \mathcal D(t)=\int_{t_*}^t\frac{du}{X(u)},\qquad r(t)=\mathcal D(F(t))-\mathcal D(t)-1,\qquad W(t)=\mathcal D(t)+\sum_{n\ge0}r(F^{\circ n}(t)),
\]
with a fixed small signed base point \(t_*\) on that ray.
Then the orbit stays in the sector of half-angle \(\pi/10\), \(|F^{\circ n}(t)|\le C(|t|^{-2}+n)^{-1/2}\), \(|r(t)|\le C|t|^{14}\), the series converges, and \(W\circ F=W+1\).
The defect is differentiable along real smooth interpolations of the data, with \(|\dot r|\le Cm|t|^{12}\) for a bound \(m\) on the speed of the data.
At finite order,
\begin{equation}\label{eq:JW}
 J_d(c_d+t)=-2L_dW_d(t)+C_{d,\pm}
\end{equation}
on each real arm, with constants converging as \(d\to\infty\).
At \(A=0\) the coordinate \(W\) and its linearization extend to sectors of half-angle strictly greater than \(\pi/4\).
\end{lemma}

\begin{proof}
Up to the first exit from the sector, expansion of the modulus shows that \(|t|\) decreases by at least \(k|t|(A+|t|^2)\) per step.
The main factor \(\eul^{-A}-b_dt^2\) turns toward the axis without crossing it, and the other terms cost at most \(C(A|t|+|t|^3)\) in angle per step.
Their total is at most a constant times the initial radius, which excludes exit.
In \(u=t^{-2}\) the step is \(u\mapsto u+2b+O(|u|^{-1/2}+A|u|)\), whence the orbit bound.
The time-one map of \(X\) differs from \(F\) by \(O(t^{17})\).
Integrating \(1/X\) from the time-one image to \(F(t)\) gives \(r(t)\), since the flow integral is \(1\).
On the short joining segment \(|1/X|=O(|t|^{-3})\), which gives \(|r|\le C|t|^{14}\), and Cauchy's estimate in a sector margin gives the derivative bound.
For the differentiated defect, the difference \(O(|t|^{17})\) between the step and the time-one map of its field holds uniformly for complex data on a parameter disk of radius \(k|t|^2\) about the real data, with the center constraint retained.
So \(r=O(|t|^{14})\) on that disk, and Cauchy's estimate in the parameter gives \(|\dot r|\le Cm|t|^{12}\).
Since \(|\dot t_n|\le Cmn\), the differentiated series is dominated by a summable sequence.
The identity \(W\circ F=W+1\) follows by telescoping.

At finite order the difference \(J_d(c_d+t)+2L_dW_d(t)\) is invariant under \(F_d\), since \(J_d\circ F_d=J_d-2L_d\).
It has a finite limit at \(0\): the logarithm of the simple root contributes \(d\log|t|\), the primitive contributes \(-\log|t|/A_d\) with \(A_d=2L_d/d\), and the series tends to zero.
Hence the difference is constant on each arm.
Evaluation at the base points and outer convergence give convergence of the constants.

At \(A=0\), in \(u=t^{-2}\) the dynamics is \(u\mapsto u+2b+O(|u|^{-1/2})\).
For \(|\arg u|\le2\pi/3\) one has \(|u+2bn|\ge k(|u|+n)\), and induction gives cumulative error \(O(n/\sqrt{|u|})\).
So orbits remain in a slightly wider cut sector, whose square root covers half-angle larger than \(\pi/4\).
The defect bounds hold there because \(X\) has a cubic zero, and the series converge normally.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{le:wings}]
On real subintervals the functional equation gives \(G(P_\pm(w))=P_\mp(w-L)\).
In fact \(\log R_0\le L\).
Otherwise on the right wing, increasing \(w\) from \(-L\) to \(L\), the right side decreases to \(0\) with nonzero derivative and equals \(H(qP_+(w))\) while the argument stays left of \(c\).
An earlier contact with \(c\) is impossible by positivity, and at \(w=L\) equality would force contact with zero derivative, contradicting flatness.
The identity continues analytically.
By Lemma~\ref{le:abel} at \(A=0\), \(J(c+t)=-2LW(t)+C_\pm\) on the enlarged sectors.
Since \(W(t)=1/(2bt^2)+O(1/t)\) there, \eqref{eq:Jsector} follows, with the derivative by Cauchy's estimate.
For large \(w\) with \(\Re w\le\log R<\log R_0\) the equation \(J(c+t)=w\) has, by Rouch\'e's theorem on small relative circles, one solution near each real direction, asymptotic to \(c\pm\sqrt{-L/(bw)}\).
These solutions agree with \(P_\pm\) on the negative real tail, hence throughout.
So \(P_\pm(w)\to c\) uniformly as \(|w|\to\infty\) in each smaller half-plane, and near \(c\) the closed wings lie strictly inside the enlarged sectors.
For \(R\) slightly below \(R_0\) put \(U_\pm=P_\pm(\{\Re w<\log R\})\).
The continuation of \(G\) never vanishes on \(U\), since \(\log R<L\), and has modulus less than \(R_0\).
Lifting \(\log G\) on each wing using real values, \(P_-(\log G(z))=qz\) by continuation from the real interval, with real part of the argument below \(\log R\).
This gives \(q\overline U\Subset U_-\) and \(G(U_\pm)\subset U_\mp\).
Analytic convergence of \(G_d\) on a neighborhood of \(\overline U\) follows from the convergence of the finite charts on compact subdomains \cite[\S2]{LS}.
\end{proof}

We also need a quantitative approximation of relative time when \(A\) is a small complex parameter.
Fix compact entry sets sufficiently far down a narrow attracting sector.

\begin{lemma}\label{le:reltime}
There are \(a,\gamma,C>0\) such that the differences \(W(t)-W(t')\) of entry points have holomorphic approximants \(\mathcal W_n(A;t,t')\) on \(|A|<a/n\), uniformly in the other complex data, with
\[
 \|\mathcal W_{n+1}-\mathcal W_n\|\le C\eul^{-\gamma n}
\]
on the smaller disk, and with error at most \(C\eul^{-\gamma n}\) on \(0\le A<a/n\).
The same holds for entry points depending holomorphically on the data.
\end{lemma}

\begin{proof}
After \(n\) steps both arguments have modulus between \(k/\sqrt n\) and \(K_1/\sqrt n\) and lie in a common narrow sector, also for complex \(|A|<a/n\) with \(n\) large.
This follows from the step \(u\mapsto u+2b+O(|u|^{-1/2}+|A||u|)\) in \(u=t^{-2}\), summed while \(|u_j|\le C(|u_0|+j)\).
In the coordinate \(z=\sqrt n\,t\) on a fixed disk, much larger than the orbit bound, write the step as \(f=z+h\) with \(\|h\|\le C/n\).
Put
\[
 X^{[l]}=\sum_{j=1}^l\frac{(-1)^{j+1}}j(C_f-I)^jz,\qquad C_fv=v\circ f,\qquad l=\lfloor\theta n\rfloor .
\]
For \(f_\xi=z+\xi h\) with \(|\xi|\le2\), Cauchy's estimate on \(j\) nested disks of fixed total width bounds the \(j\)-th difference by \((Cj/n)^j\).
For \(\theta\) small the sum is \(h+O(n^{-2})\) at \(\xi=1\), and its flow is defined on a smaller fixed disk.
Formally in \(\xi\), the substitution logarithm is a derivation, because binomial powers of substitution preserve products coefficientwise, by polynomial interpolation from nonnegative integer exponents.
Hence its exponential reproduces substitution through order \(l\) in \(\xi\).
The Schwarz lemma in \(\xi\) then gives an exponentially small time-one error.
Correct degrees one through six of the field by the analytic inverse of the time-one jet map, whose differential is the identity.
This costs exponentially little, and the corrected field \(X_n\) has time-one map within \(O(\eul^{-\gamma n}|z|^7)\) of \(f\).
Its expansion is \(X_n(z)=-Az+O(A/\sqrt n)z^2+(-b_*+O(A))z^3/n+O(n^{-3/2}z^4)\), where \(b_*\) is close to \(b\) and depends on the free return data.
Set \(\mathcal W_n=\int_{z_n'}^{z_n}dz/X_n\) along the narrow annular sector joining the scaled \(n\)-th iterates, where \(|X_n|\ge k/n\).
For consecutive \(n\) both fields are expressed in the same coordinate and differ by an exponentially small amount, since the substitution sums commute with linear scaling.
The endpoints move by one step, and each primitive increases by one up to an exponentially small error.
This gives the difference estimate.
For real \(A\ge0\), along the rest of the orbit \(|X_n|\ge k|z|(A+|z|^2/n)\), and the primitive error per step is at most \(Cn\eul^{-\gamma n}|z|^4\).
The orbit bound makes this summable, at a cost of a further factor \(O(n)\) absorbed by decreasing \(\gamma\).
The corrected primitive plus the forward sum of its one-step errors is an Abel coordinate with the logarithmic normalization of Lemma~\ref{le:abel}.
At \(A=0\) it agrees with the parabolic time up to a constant, since both generators agree through degree six.
\end{proof}

\subsection{The first-order response}\label{su:first}

We now determine the first derivative in \(\nu\) of the scale, the return and the eigenvalue.
The coefficients are characterized by a linear boundary problem at \(d=\infty\).
On the wings put \(J=\log H\), and define
\[
 p=\frac J{J'}-x\log x,\qquad j=\frac1{J'}-x .
\]

\begin{theorem}\label{th:first}
As \(d\to\infty\),
\[
 q_d=q+\frac{q_1}d+o\Bigl(\frac1d\Bigr),\qquad G_d=G+\frac gd+o\Bigl(\frac1d\Bigr),\qquad \delta(d)=\delta_\infty+\frac{\delta_1}d+o\Bigl(\frac1d\Bigr).
\]
The expansion of \(G_d\) holds on compact subsets of a fixed complex neighborhood of \([0,1]\), hence in every \(C^k[0,1]\).
Also \(H_d=H+H'V/d+o(1/d)\) locally uniformly on the two wings, including neighborhoods of the endpoints \(0\) and \(1\).
Here \((V,\varkappa)\) is the unique solution of the linear matching problem
\begin{equation}\label{eq:matching}
 \begin{gathered}
 (T-I)V=\varkappa\,j,\qquad V(0)=0,\qquad V(1)=q\varkappa,\\
 g(x)=G'(x)\Bigl[\frac{V(qx)}q+\varkappa x\Bigr],\qquad g'(c)+\tfrac12G''(c)g(c)=L,
 \end{gathered}
\end{equation}
in the class of real-symmetric holomorphic \(V\) on the wings, extending past their regular boundaries, with
\begin{equation}\label{eq:wingcond}
 V(c+t)=\frac L{2bt}+C_V+O(t)
\end{equation}
on sectors of half-angle larger than \(\pi/4\) about both real directions, with a constant \(C_V\) common to both sectors.
The scale coefficient is \(q_1=q\varkappa\), so \(\varkappa=q_1/q\).
With \(Y=V-\varkappa p/\log q\) one has \(TY=Y\), \(Y(1)=0\) and
\begin{equation}\label{eq:q1}
 q_1=-qY'(1).
\end{equation}
With \(v\) and \(\ell\) as in Proposition~\ref{pr:cone} at \(d=\infty\),
\begin{equation}\label{eq:delta1}
 \delta_1=\ell\Bigl(q_1\Bigl[\frac{xv'(qx)}q-\frac{v(qx)}{q^2}\Bigr]+\frac{v'(G(x))}{G'(x)}g(x)-\frac{v(G(x))}{G'(x)^2}g'(x)\Bigr).
\end{equation}
Consequently \(|\alpha(d)|=1+L/d+(L^2/2-q_1/q)d^{-2}+o(d^{-2})\).
\end{theorem}

\begin{remark}[Numerical values]\label{re:firstnum}
Polynomial extrapolation in \(\nu=1/d\), justified by Theorem~\ref{th:allorders} below, of \(q_d\) and \(\delta(d)\) at the thirteen orders \(d=400/j\), \(4\le j\le16\), gives
\begin{equation}\label{eq:firstnum}
 q\approx0.03338106,\qquad q_1\approx0.521961,\qquad \delta_\infty\approx29.57630,\qquad \delta_1\approx-470.39 .
\end{equation}
The fixed points were computed in the form \eqref{eq:EHG} by Chebyshev collocation and Newton's method in \(512\)-bit floating point, and \(\delta(d)\) as the dominant eigenvalue of a collocation of \eqref{eq:T}.
Successive differences over extrapolation degrees \(6\) to \(12\) suggest an error of at most one unit in the last digit.
The limits agree to these digits with the estimates \(q\approx0.0333810598\) and \(\delta_\infty\approx29.576303\) of Briggs, Dixon and Szekeres \cite{BDS}.
These are numerical values, not enclosures, and no proof uses them.
\end{remark}

The proof has four steps.
Compactness of normalized differences produces candidate responses.
An infinitesimal rigidity statement, deduced from the absence of invariant line fields, shows that there is only one.
The connection formula identifies \(q_1\).
A dual evaluation gives \(\delta_1\).

\emph{Step 1: normalized differences.}
Fix the wings \(U\) of Lemma~\ref{le:wings} and put \(K=\overline U\cup\overline{D(c,\rho)}\) with \(\rho\) so small that \(qK\Subset U_-\).
Along any sequence \(d\to\infty\) pass to a subsequence of the compactness argument of \cite[Theorems~4--5]{LS}.
Normalize by \(M_d=\nu+|q_d-q|+\|G_d-G\|_K\to0\).
Extract limits \(\nu/M_d\to s\), \((q_d-q)/M_d\to q\varkappa\), and, by Montel's theorem, of the return quotients on the interior of \(K\).
The moving center has speed bounded in this normalization, with limiting quotient \(c_*=g(c)/2\) by the simple fixed-point equation.
Differentiating the multiplier gives \(g'(c)+G''(c)c_*=sL\).

No norm escapes to the boundary of \(K\).
To see this, iterate \(0\) a fixed number \(N\) of times by the squared return into the left sector, using \(J_d(0)=0\).
The resulting value of the logarithm is \(-2NL_d\), so Lemma~\ref{le:abel} gives convergence of the normalized difference of the left constant in \eqref{eq:JW}.
Starting at \(1\), with \(J_d(1)=-L_d\), gives the right constant.
On every compact subset of \(U\) the same procedure gives locally uniform convergence of normalized differences of \(J_d\), since iterated log translations take compact sets uniformly into the narrow sectors.
This extends over the regular boundary of each wing before \(\|g\|_K\) is taken.
Indeed the first return maps a neighborhood of that boundary strictly inside the opposite wing, so the one-step identity \(J_d\circ G_d=J_d-L_d\) expresses the normalized difference there through its values on a compact subset of \(U\).
Exponentiating gives the normalized profile variation \(h\), and
\[
 g(z)=h(qz)+q\varkappa\,zH'(qz)
\]
holds uniformly near \(K\) because \(qK\Subset U_-\).
Hence \(s+|q\varkappa|+\|g\|_K=1\).
The two differentiated equations on \(U\) are
\[
 h(G)+H'(G)g=qh+q\varkappa H,\qquad g=H'(q\,\cdot)\bigl[V(q\,\cdot)+q\varkappa\,\cdot\bigr],\qquad V=h/H' .
\]
Dividing by \(qH'=H'(G)G'\) gives \((T-I)V=\varkappa\,j\), and \(H'(1)=1\) gives the endpoint values.
In the moving coordinate the multiplier forces the variation of \(X\) to be \(-2sLt+O(t^2)\).
The most singular part of the variation of \(J_d(c_d+t)\) at fixed \(t\) comes from integrating \(-\dot X/X^2\), and is \(sL^2/(b^2t^4)+C_3/t^3+O(t^{-2})\).
The coefficients of negative powers are equal on both sides, since they come from one meromorphic integrand.
Dividing by \(J'\) and subtracting \(c_*\) gives \(V(c+t)=sL/(2bt)+C_V+O(t)\) with a common constant.
When \(s=0\) the quadratic coefficient of the centered square has zero variation, and then \(C_V=-c_*\).

\emph{Step 2: infinitesimal rigidity.}
We prove that the homogeneous problem, with \(s=0\), has only the zero solution.
Here the multiplier forcing vanishes, the pole vanishes and \(C_V=-c_*\).
We construct a continuous quasiconformal vector field \(\zeta\) on the Riemann sphere, that is, one with bounded distributional \(\bar\partial\)-derivative, such that
\begin{equation}\label{eq:qcfield}
 \zeta(H(z))=h(z)+H'(z)\zeta(z)\quad(z\in U),\qquad \zeta(qz)=q\zeta(z)+q\varkappa\,z .
\end{equation}
We use two standard facts from the preliminaries of Avila, Lyubich and de Melo \cite{ALM}.
The velocity of a holomorphic motion of a subset of the sphere extends to a quasiconformal vector field.
Quasiconformal vector fields vanishing at three fixed points, with uniformly bounded \(\bar\partial\)-derivative, form a compact family in the uniform topology.
Such fields are locally log-Lipschitz.
We normalize at \(0,1,\infty\).

Mark the forward orbit of \(0\) under all finite words in \(Q(z)=qz\) and \(G\).
Realize the prescribed velocities by holomorphic families \(Q_\tau(z)=q(1+\varkappa\tau)z\) and \(G_\tau=G+\tau g+O(\tau^2)\) with \(G_\tau(0)=1\) and a fixed point \(c+\tau c_*\) of multiplier exactly \(-1\).
For the latter add a combination of \(z\) and \(z^2\), which is possible since \(c\ne0\), and the defects are of second order by the homogeneous equations.
On a thin tube about \([0,q]\) the iterates \(G_\tau^{\circ n}\) tend uniformly to \(c+\tau c_*\), by the sector dynamics in \(t^{-2}\).
Combined with \(qM<1\), every block \(G_\tau^{\circ n}Q_\tau\) has derivative bounded by a common number below one on a thin convex tube about \([0,1]\), and maps it into itself.
The two perturbed branch images of the tube are disjoint, and \(G\) is univalent on it.
Cancelling common prefixes shows that the marks move injectively, so the marks define a holomorphic motion, with \(\infty\) as a fixed mark.
Let \(\beta\) be an extending velocity, cut off to have support compactly inside the target disk of radius \(R\) of the wing covering.
Since \(|H|=R\) on the regular boundary of the wings, \(\beta(H)\) vanishes in a collar of that boundary inside \(U\).
On marks \(\beta(Qz)=q\beta(z)+q\varkappa z\) and \(\beta(Gz)=g(z)+G'(z)\beta(z)\).
Since \(H(0)=1\), \(HQ=G\) and \(HG=QH\), the field \(\beta\) also satisfies the first identity of \eqref{eq:qcfield} on marks.
The marks accumulate at \(c\) along \(G^{\circ n}(0)\), so \(\beta(c)=c_*\).

Inside \(U\) define the pullback \(\mathcal P\gamma=\gamma(H)/H'-V\).
It preserves the marked velocities, and its \(\bar\partial\)-derivative is the conformal pullback of that of \(\gamma\).
For a normalized quasiconformal field, \(|\gamma(w)/w|\le C(1+|\log|w||)\) near \(0\).
Since \(1/J'=O(t^3)\) and \(J=O(t^{-2})\), the first term of \(\mathcal P\gamma\) is \(O(|t|)\) at the pinch, and \(\mathcal P\gamma\to c_*\) there.
Choose an initial field equal to \(\mathcal P\beta\) just inside the wing boundaries and to \(-V\), continued, just outside.
Near \(c\) extend \(-V\) outside the wings by the two sectorial continuations, multiplying their differences from \(c_*\) by smooth angular cutoffs equal to one on the closed wing directions and zero outside the enlarged sectors.
The angular derivatives cost \(O(1/|t|)\) against \(O(t)\), so \(\bar\partial\) stays bounded.
The pieces agree across regular arcs, because \(\mathcal P\beta=-V\) in the collar.
At the pinch the distributional \(\bar\partial\) is computed by excising a small circle about \(c\) and letting its length tend to zero, and the boundary term vanishes since the field is bounded.
So the field has bounded \(\bar\partial\) also at \(c\).
Patch with \(\beta\) away from the boundary, taking every initial patch compactly inside the target disk.
Iterate \(\mathcal P\) inside \(U\) keeping this exterior fixed.
Each iterate again equals \(-V\) in the collar, so this boundary trace persists.
The \(\bar\partial\)-norms stay bounded and the normalization persists by marking.
A Ces\`aro limit exists by compactness.
The affine operator \(\mathcal P\) commutes with averaging, and the Ces\`aro average of \(n\) iterates differs from its image under \(\mathcal P\) by the difference of the first and the last iterate divided by \(n\).
The iterates are uniformly bounded, so this residual tends to zero, and the limit satisfies the first identity of \eqref{eq:qcfield}.
On global fields put \(\mathcal S\gamma(z)=\gamma(qz)/q-\varkappa z\).
Applying the first identity at \(qz\) and at \(Gz\) and using \(H'(Gz)H'(qz)=H'(z)\) shows that \(\mathcal S\) preserves it.
A second Ces\`aro limit, with the same commutation and residual argument for the affine operator \(\mathcal S\), satisfies both identities of \eqref{eq:qcfield}.

Now \(\bar\partial\zeta\) is invariant under \(H\) and under rescaling by \(q\), hence under the whole tower.
Where it is nonzero, \(\bar\partial\zeta/|\bar\partial\zeta|\) is an invariant measurable line field.
By the theorem of Levin and \'Swi\k atek \cite[\S4.4, Lemma~4.5 and Proposition~9]{LS} such a line field vanishes almost everywhere.
So \(\zeta\) is holomorphic on the sphere and vanishes at three points, hence \(\zeta=0\).
Then \eqref{eq:qcfield} gives \(\varkappa=0\) and \(h=0\), hence \(g=0\).
This proves rigidity.

\emph{Step 3: existence, uniqueness and the connection formula.}
If \(M_d/\nu\) were unbounded on a subsequence, a further extraction would give \(s=0\), contradicting rigidity and \(s+|q\varkappa|+\|g\|_K=1\).
So all cluster limits of the quotients by \(\nu\) solve \eqref{eq:matching}--\eqref{eq:wingcond} with \(s=1\), and any two differ by a homogeneous solution, hence agree.
The comparison is valid across extractions because the inverse charts agree on the common half-plane.
To obtain one fixed neighborhood, select the complex-bound radii of \cite[\S2]{LS} along a sequence realizing their \(\liminf\).
This gives a limiting radius above one, minimal among the subsequential radii, and every extraction has the same restricted charts.
The convergence of quotients then holds on one neighborhood of \([0,1]\), and \(h\) is analytic at the endpoints.

The power conjugacy \(x\mapsto x^\varsigma\) preserves the normalized equations and the multiplier, and sends \(q\) to \(q^\varsigma\).
Differentiating at \(\varsigma=1\) gives \((T-I)p=(\log q)\,j\).
Hence \(TY=Y\) for \(Y=V-\varkappa p/\log q\).
Since \(H'(1)=1\), \(V(1)=q\varkappa\) and \(p(1)=q\log q\), one has \(Y(1)=0\).
At zero \(p=x-x\log x+O(x^2)\), because \(H(0)=1\) and \(H'(0)\ne0\).
So \(Y(x)=(\varkappa/\log q)x\log x+C_0x+O(x^2)\).
Let \(\widetilde W=Y\circ G/G'\).
From \(TY=Y\) one gets \((Y(qx)-Y(0))/(qx)-(Y(x)-Y(0))/x=-(\widetilde W(x)-\widetilde W(0))/x\).
Let \(x\downarrow0\) in the displayed difference quotient.
Its left side tends to \(\varkappa\), and its right side tends to \(-\widetilde W'(0)=-Y'(1)+G''(0)Y(1)/G'(0)^2=-Y'(1)\).
This proves \eqref{eq:q1}.
The expansion of \(|\alpha|=q_d^{-1/d}=\exp(\nu L_d)\) with \(L_d=L-\nu q_1/q+o(\nu)\) gives the last assertion.

\emph{Step 4: the eigenvalue.}
By Lemma~\ref{le:tangent} the marked eigenvalue is the cone eigenvalue of \(T_d\), the operator \eqref{eq:T} with \(q_d,G_d\).
Normalize the positive left eigenfunctionals by \(\ell_d(v)=1\), where \(v\) is the limiting eigenvector.
Then
\[
 \frac{\delta(d)-\delta_\infty}{\nu}=\ell_d\Bigl(\frac{(T_d-T)v}{\nu}\Bigr).
\]
The functionals \(\ell_d\) are bounded in the order-unit norm and converge weak-star to \(\ell\) by Proposition~\ref{pr:cone}.
The argument converges in \(C^1\) by Step~3 and ordinary differentiation on the fixed \(C^2\) vector \(v\).
Differentiating the scaled argument, the outer composition and the reciprocal derivative gives the three terms of \eqref{eq:delta1}.
This completes the proof of Theorem~\ref{th:first}.

\begin{remark}\label{re:powerdirection}
The matched pole alone does not determine \(q_1\).
The power direction \(p\), with \(\dot q=q\log q\) and \(\dot G=G\log G-G'x\log x\), solves all the linear equations with continuous endpoint values, the multiplier condition and the matched pole, since \(p\) is bounded at \(c\).
Adding it changes \(q_1\) by any multiple of \(q\log q\).
It is excluded only by analyticity at the left endpoint, through the term \(x\log x\).
So \(q_1\) is a connection coefficient between the pole at \(c\) and the logarithm at \(0\), equivalently the slope at \(1\) of the normalized eigenfunction \(Y\) of \(T\) with eigenvalue one.
Singular Schr\"oder matching at the critical point was used by Thompson and McGuire \cite{TM}, spatial Abel--Schr\"oder resummation by Briggs, Dixon and Szekeres \cite{BDS}, and the spatial Fatou-coordinate expansion of the limit is in \cite[\S1.3]{LS}.
Those works concern the spatial variable at \(d=\infty\), not the first order in \(1/d\).
\end{remark}

\begin{remark}[The response is not local]\label{re:outer}
The projection in \eqref{eq:delta1} involves the whole outer return, and no finite amount of inner information can replace it.
Fix \(m\ge3\).
There are real polynomials \(g_m\), vanishing at \(0\) and \(1\) and to order \(m+1\) at \(c\), such that \(G_\tau=G+\tau g_m\) satisfies the cone inequalities of Proposition~\ref{pr:cone} for small \(\tau\ge0\), and the right derivative at \(\tau=0\) of the positive cone eigenvalue of \(T_\tau v=v(qx)/q+v(G_\tau)/G_\tau'\) is strictly positive.
So the first-order spectral response is not a function of \(q\), the endpoint values of the return and any fixed finite jet of the return at \(c\).
The physical response is fixed by the global equation \(G=H(q\,\cdot)\), which these completions violate.

To construct \(g_m\), write \(\ell(f)=\kappa_0f(1)+\int(-f')\,d\mu\) in the coordinates \(u\mapsto(u(1),-u')\), by Riesz representation, with \(\kappa_0\ge0\) and \(\mu\) a positive measure.
The measure \(\mu\) is nonzero, since otherwise the cone function \(1-x\) would contradict the eigen-identity, \(T(1-x)\) being positive at \(1\).
The derivative formula on nonnegative derivative data vanishing at \(1\) gives \(\delta_\infty\mu\ge(x\mapsto qx)_*\mu\), so \(\mu([0,q^n])\ge\delta_\infty^{-n}\mu([0,1])\).
Put \(D_0=(G'/v(G))^2\), and let \(\psi_n\ge0\) be smooth and decreasing with derivative \(-1\) on \([0,q^n]\), support in \([0,2q^n]\) and values \(O(q^n)\).
For a nonnegative bump \(\chi\ne0\) supported in a compact subinterval of \((0,c)\) put \(\widetilde\psi_n=\psi_n-\kappa_n\chi\), with \(\kappa_n=\int_0^1D_0\psi_n/\int_0^1D_0\chi=O(q^{2n})\).
Then \(\ell(\widetilde\psi_n)>0\) for large \(n\), since \(\delta_\infty q^2<1\).
The function \(g(x)=-v(G(x))\int_0^xD_0\widetilde\psi_n\) is \(C^2\), vanishes at \(0\), and vanishes near \(c\) and up to \(1\), since the weighted integral is zero.
With \(g=v(G)k\), the perturbation term in \eqref{eq:delta1} at fixed \(q\) is \(-v(G)^2k'/(G')^2=\widetilde\psi_n\).
At \(0\) the correcting bump vanishes, \(\widetilde\psi_n'(0)=-1\), and \(G''(0)=0\).
Differentiating the weighted primitive twice gives \(g''(0)=G'(0)^2/v(G(0))>0\).
Dividing \(g\) by \((x-c)^{m+1}\), approximating the quotient in \(C^2\) by polynomials with the same endpoint values and multiplying back gives \(g_m\), with a positive projection and \(g_m''(0)>0\).
For small \(\tau\ge0\) the strict inequalities \(G_\tau'<-q\), \(G_\tau(x)>qx\) and convexity persist, using \(G''>0\) on \((0,1]\) and \(g_m''(0)>0\) near \(0\).
The operator \(T_\tau\) is positive with essential radius at most \(2\), below its spectral radius, so by the Krein--Rutman theorem for such operators \cite[\S5.2]{GM} its spectral radius is an eigenvalue with positive right and left eigenvectors.
The order-unit comparison of \(T_\tau v\) with \((\delta_\infty\pm O(\tau))v\) gives \(\delta_\tau=\delta_\infty+O(\tau)\).
Normalize the positive dual functional \(\ell_\tau\) by \(\ell_\tau(v)=1\).
These functionals are bounded in the order-unit norm, and strong convergence of \(T_\tau\) on each fixed vector makes every weak-star limit the functional \(\ell\) of Proposition~\ref{pr:cone}.
Thus the identity \(\delta_\tau-\delta_\infty=\ell_\tau((T_\tau-T)v)\), together with differentiability of \(T_\tau v\) in \(C^1\), gives the right derivative \(\ell(\partial_\tau T_\tau v)>0\).
\end{remark}
\subsection{The expansion to all orders}\label{su:allorders}

The construction of Theorem~\ref{th:first} extends to all orders, with factorial control of the remainders.

\begin{theorem}\label{th:allorders}
Each of the quantities
\[
 q,\quad q^{-1},\quad |\alpha|,\quad c,\quad G,\quad \delta,\quad J=\log H,\quad H
\]
has coefficients \(f_j\) such that, with constants depending on the norm but not on \(N\),
\begin{equation}\label{eq:factorial}
 \Bigl\|f(\nu)-\sum_{j<N}f_j\nu^j\Bigr\|\le CD^NN!\,\nu^N\qquad(0<\nu<\nu_0,\ N\ge1).
\end{equation}
For \(G\) the norm is the supremum on a fixed complex neighborhood of \([0,1]\).
For \(J\) and \(H\) it is the supremum on compact subsets of either open wing, including neighborhoods of the endpoints \(0\) and \(1\).
For \(H\) one may also use any fixed norm of \(C^k[0,1]\), for \(d\) larger than a bound depending on \(k\).
The coefficients involve only integer powers of \(\nu\), with no logarithms.
The functions extend boundedly and holomorphically to a sector \(0<|\nu|<\nu_0\), \(|\arg\nu|<\theta\), with the same estimates on a smaller sector, in the fixed complex norm for \(G\), for the scalars, and in the profile norms on compact subsets of the wings.
The \(C^k\) estimates for \(H\) are asserted on the real parameter interval only.
In particular \(\delta\) is real analytic for large \(d\), and in \(\nu\), \(|\partial_\nu^j\delta|\le CD^j(j!)^2\) on \((0,\nu_0)\).
The coefficients are determined recursively by linear problems of the form \eqref{eq:matching}.
\end{theorem}

The bound \eqref{eq:factorial} is an upper bound of Gevrey order one.
For the profile in the uniform norm it is sharp (Theorem~\ref{th:diverge}).
For the scalars it is sharp as well, by Theorem~\ref{th:stokes}.
Neither \(\nu^{1/2}\) nor \(\log\nu\) occurs in these outer quantities.
Both occur in the moving inner coordinates (Theorem~\ref{th:inner}).

\begin{proof}
\emph{The matching equations.}
Work in the algebra of functions continuous on \(K\) and holomorphic inside, with \(K\) as in Section~\ref{su:first}.
Take as unknowns the return \(G\), constrained by \(G(0)=1\) and \(G'(c)=-\eul^{-A/2}\) at its simple fixed point \(c\), together with \(q\).
These constraints are analytic and split, by interpolation at \(0\) and \(c\).
Denote all unknowns by \(x\), and keep \(A\) as an independent variable.
Reconstruct \(J\) on each wing by relative time.
Iterate the argument and a base point by \(G^{\circ2m}\) for one fixed \(m\) into a common entry sector and set
\[
 J(z)=J(\mathrm{base})-2L\bigl[W(G^{\circ2m}(z)-c)-W(G^{\circ2m}(\mathrm{base})-c)\bigr],
\]
with base \(0\) and value \(0\) on the left wing, base \(1\) and value \(\log q\) on the right wing.
For actual solutions this is exact by \eqref{eq:JW}.
Impose
\begin{equation}\label{eq:system}
 G(z)-\exp J(qz)=0\quad(z\in K),\qquad J(Gz)-J(z)+L=0\quad\text{on a small closed disk about }0 .
\end{equation}
The first row is the identity in \(G\) minus a compact map, since all evaluations after \(qK\) use interior compacta.
By Lemma~\ref{le:reltime} the residual \(\mathcal R\) has bounded analytic approximants \(\mathcal R_n(A,x)\) on \(|A|<a/n\) and a fixed ball in \(x\), with exponentially small successive differences and real-axis errors.

\emph{Injectivity.}
A kernel vector of \(D_x\mathcal R(0,x_0)\) gives the two differentiated identities on \(U\).
The reconstruction gives the two-step log identity on both wings, so the one-step defect at \(Gz\) is the negative of that at \(z\), and vanishing on the left implies vanishing on the right.
At \(A=0\) the centered square has no quadratic term, and the variation of time on the enlarged sectors is \(O(t^{-2})\) by Lemma~\ref{le:abel} and Cauchy's estimate.
Dividing by \(J'\sim2L/(bt^3)\) gives the wing condition with zero pole and constant \(-\dot c\).
Step~2 of the proof of Theorem~\ref{th:first} shows that the kernel is zero.
The first row alone is Fredholm, being a compact perturbation of the inclusion of a finite-codimensional subspace with one extra scalar.
Its kernel is finite-dimensional and its range is closed.
Project onto that closed range and invert the first row on a closed complement of its kernel.
The finite kernel component is then recovered from the second row, by coordinate functionals on the kernel extended to the whole space, since by injectivity the second row is injective on the kernel of the first.
This gives a bounded left inverse \(\mathcal P\) of the combined derivative.
We solve \(\mathcal P\mathcal R=0\).
Injectivity suffices, since actual solutions exist.

\emph{Analytic approximation.}
On \(|A|<a'/n\) with \(a'<a\), the approximants and their \(x\)-derivatives are uniformly close to their values at \(A=0\).
So \(x\mapsto x-\mathcal P\mathcal R_n(A,x)\) contracts a fixed closed ball about \(x_0\) with constant at most \(1/2\) for all large \(n\).
Its fixed points \(x_n(A)\) are analytic, differ successively by \(O(\eul^{-\gamma n})\), and approximate the actual solutions for real \(A\) to the same accuracy.
Solve \(A=2\nu L_n(A)\) on \(|\nu|<a''/n\), using the bound on \(L_n'\) obtained by summing \(Cj\eul^{-\gamma j}\).
This transfers all estimates to \(\nu\).

\emph{Factorial remainders.}
Sum the Taylor coefficients in \(\nu\) of a fixed initial approximant and of the successive differences.
By Cauchy's estimate on the radius \(a''/n\), the coefficient of degree \(j\) of the \(n\)-th difference is at most \(C\eul^{-\gamma n}(Cn)^j\).
For a given \(\nu\) stop at \(n_*=\lfloor a''/(4\nu)\rfloor\).
Up to \(n_*\) the order-\(N\) remainders are bounded by \(2C\eul^{-\gamma n}(Cn)^N\nu^N\).
Beyond \(n_*\) the omitted polynomials through degree \(N-1\) are at most \(CN\eul^{-\gamma n}(C'n\nu)^N\) with \(C'n\nu\ge1\).
The actual error obeys the same bound.
Since \(\sum_nn^N\eul^{-\gamma n}\le CD^NN!\), this proves \eqref{eq:factorial} for \(q\), \(c\), \(G\), and for \(J\) and \(H\) on compact subsets of the wings.
The other scalars follow by analytic operations, using interior Cauchy estimates.
The coefficients are obtained recursively by
\(x_j=-\mathcal P[A^j]\mathcal R(A,x_0+\dots+x_{j-1}A^{j-1})\), which is independent of \(\mathcal P\) since the residual vanishes coefficientwise.
At first order this is the problem \eqref{eq:matching}.

\emph{The eigenvalue.}
For \(\Lambda\) near \(\delta_\infty\) induce on \(w(x)=v(qx)\).
Put \(\mathcal Sv=v(G)/G'\), \(\mathcal Bv=v\circ Q\), and
\[
 \mathcal U_\Lambda w=(\Lambda-\mathcal S)^{-1}w/q,\qquad \mathcal K_\Lambda w=\mathcal B\mathcal U_\Lambda w=\sum_{j\ge0}\frac{w(G^{\circ j}(qx))}{q\Lambda^{j+1}(G^{\circ j})'(qx)} .
\]
On the real interval the series converges in \(C^1\), because all orbits enter a small central interval after finitely many steps, where \(|G'|^{\pm1}\le1+\epsilon\).
On the algebra of a thin convex tube about \([0,1]\) the induced operator is compact, since all words \(G^{\circ j}Q\) map the tube strictly inside itself with a common margin.
For the approximate solutions truncate the sum at \(j=n\).
After a fixed entry time the reciprocal products \(1/(G^{\circ j})'\) are at most \(C(1+\epsilon)^j\), so the omitted tail is \(O(((1+\epsilon)/|\Lambda|)^n)\), geometrically small since \(|\Lambda|>2\).
The truncated operators are compact for the same reason, through \(n\) steps, by Lemma~\ref{le:reltime}.
Cauchy's estimates in the free profile coordinates, taken before the approximate solutions \(x_n\) and \(x_{n+1}\) are inserted, turn their exponentially small difference into an exponentially small difference of the induced operators on the common smaller parameter disk.
At the limit \(I-\mathcal K_{\delta_\infty}\) has a kernel.
Otherwise Fredholm inversion would solve \((I-\mathcal B\mathcal U)w=k\) for every polynomial \(k\).
But \((\delta-T)\mathcal U=(I-\mathcal B\mathcal U)/q\), so the positive functional \(\ell\) annihilates that range, which is dense in \(C^1\), a contradiction.
A kernel vector lifts by \(\mathcal U\) to an eigenvector, so the kernel is simple.
Normalize by \(w(0)=1\).
The eigenvalue column is transverse since \((\delta-T)\partial_\Lambda\mathcal U\,w+\mathcal Uw=-\partial_\Lambda\mathcal K\,w/q\) and \(\ell\mathcal Uw\ne0\).
So the bordered derivative of \(((I-\mathcal K_\Lambda)w,w(0)-1)\) is invertible.
Applying the approximation scheme to this system gives \eqref{eq:factorial} for \(\delta\).
The lifted vector stays interior, and cone uniqueness identifies the eigenvalue with \(\delta(d)\).
Differentiation at first order reproduces \eqref{eq:delta1}.

\emph{The profile in \(C^k\).}
For a real point \(z\) put \(r=|z-c_0|\), where \(c_0\) is fixed at the limiting center.
On either arm with \(nr^2\ge M\), \(M\) a large fixed constant, use the approximation of Lemma~\ref{le:reltime} starting at \(z\).
On a disk \(|\nu|<a_1/n\) one gets \(\Re J_n(z)\le-k/r^2\) and \(|J_n(z)|\le C/r^2\), also on spatial disks of radius \(\eta r\).
For this take the first admissible \(m=\lceil M/r^2\rceil\).
After \(m\) steps the scaled endpoints are in a fixed annulus, and the primitive is \(O(m)\) on the larger parameter disk \(|\nu|<a_1'/m\).
At parameter zero it is compared with \(J_0\), whose real part is at most \(-2k/r^2\).
Cauchy's estimate on the smaller disk then gives the same bounds there, with a cost \(O(1/r)\) in the data.
Telescope from \(m\) to \(n\), comparing the \(m\)- and \(n\)-approximants only on their common smaller disk, with polynomial losses in \(1/r\) absorbed by exponential decay.
Use a smooth cutoff, zero for \(nr^2\le M\) and one for \(nr^2\ge2M\), on \(\exp J_n\).
Successive differences are exponentially small in each fixed \(C^k\).
Inside \(r\le\sqrt{2M/n}\) the actual profile is tiny.
At \(R=C_M/\sqrt n\) it is at most \(\eul^{-k_Mn}\).
In this central region \(W'=1/X+O(|t|)\), by the degree-six defect \(O(t^4)\) and the forward sum \(O(t^2)\), followed by Cauchy's estimate in the spatial variable.
So for \(0<|t|\le R\) the outward radial derivative of \(J\) is at least \(k/(|t|(A+t^2))\), with \(j\)-th derivatives \(O_j(|t|^{-j-2})\).
Integrating gives \(H(c+t)\le\eul^{-k_Mn}(|t|/R)^{k_M'n}\), which absorbs all fixed derivative losses.
The telescoping argument then works in \(C^k\).
No uniform statement for \(J\) at its singular center follows.

\emph{Sectors.}
For complex \(A\) in a small sector about the positive ray, follow the centered orbit until \(|t|\le\kappa\sqrt{|A|}\).
Before this entry the narrow sector estimates hold, since the extra angular drift per step is at most \(|\Im A|\) and the number of steps is at most \(C/(\kappa^2|A|)\).
Inside this disk every direction contracts by \(1-k|A|\), and the time field has the same lower bound by dominance of its linear term.
So the Abel error series converges locally normally, and the primitive differences at the \(n\)-th iterate give holomorphic continuation without choosing a logarithm along a spiraling orbit.
The contraction applies on the sector by comparison with \(n\) of order \(a/(2|A|)\), and the conversion to \(\nu\) is made near \(2L\nu\).
On disks of radius \(\kappa'\nu\) subtract the first \(j\) Taylor terms and apply Cauchy's estimate to the remainder bound \(CD^jj!|\nu|^j\).
This gives \(|\partial_\nu^j\delta|\le CD^j(j!)^2\).
\end{proof}

\begin{remark}[The final branch]\label{re:final}
For every real \(d>1\) there is exactly one doubling Epstein fixed point of order \(d\), and these fixed points form the real analytic curve \(\mathcal M\) of Section~\ref{su:fit} \cite[Theorem~A]{Curve}.
On a final interval \([d_1,\infty)\) they are the solutions of Theorem~\ref{th:allorders}.
Indeed, by Proposition~\ref{pr:limit} the Epstein data approach the limiting solution as \(d\to\infty\).
So for all sufficiently large real \(d\) they lie in the ball of the projected uniqueness argument in the proof of Theorem~\ref{th:allorders}, and they coincide with that branch.
We call the part of \(\mathcal M\) over \([d_1,\infty)\) the final branch.
\end{remark}

\subsection{The inner logarithm}\label{su:inner}

Put \(s=\sqrt\nu\).
The leading term of the next theorem is Theorem~\ref{th:layer}.

\begin{theorem}\label{th:inner}
Uniformly for \(y\) in compact subsets of \((0,\infty)\),
\[
 \nu J\bigl(c\pm sy\bigr)\sim\sum_{j\ge0}a_j^\pm(y)s^j+\log s\sum_{j\ge1}b_js^{2j},\qquad a_0^\pm(y)=-\tfrac12\log\Bigl(1+\frac{2L}{by^2}\Bigr),
\]
in the sense that truncating both sums through \(s^N\) leaves \(O(s^{N+1}(1+|\log s|))\).
Here \(c=c_d\) and \(J=J_d\).
The logarithm multiplies only even powers of \(s\), starting at \(s^2\), and the coefficients \(b_j\) do not depend on the side or on \(y\).
The coefficient \(a_1^\pm\) is not identically zero, and \(b_1<0\).
\end{theorem}

\begin{proof}
Take the centered time-one jet field \(X\) of high degree \(l\).
Integrate \(1/X\) from a fixed signed base to \(\pm sy\), add the difference of the forward defect sums, multiply by \(-2L\nu\), and add the scaled base value of \(J\).
At the moving endpoint the defect sum is \(O(s^{l-4})\) by the orbit estimate.
At the base it has expansions to every finite order when \(l\) is large.
To justify differentiation, interpolate in \(A\) and in the centered nonlinear data along the polynomial jets of Theorem~\ref{th:allorders}, with the quadratic term equal to \(A\) times a bounded coefficient.
On a narrow sector the \(i\)-th parameter derivatives of the defect are \(O_i(|t|^{l-2-2i})\), by integrating from the image of the jet flow to \(F\) and applying Cauchy's estimate on parameter disks of radius \(k|t|^2\).
Along the orbit, parameter derivatives of order \(i\) of the \(j\)-th point are \(O_i((1+j)^i|t_j|)\).
Indeed on parameter disks of radius \(\kappa/(1+j)\) the first \(j\) iterates stay within a small relative error of the unperturbed ones: the linear factor \(tF'(t)/F(t)\) has modulus at most \(1-k|t|^2+CA|t|\), the quadratic error in the relative displacement \(h\) is at most \(C(|t|^2+A|t|)|h|^2\), and \(\sum A|t_i|\le C\).
So the differentiated summands are bounded by \(C_i(1+j)^i|t_j|^{l-2-2i}\), summable for large \(l\).

For the primitive replace the data by long polynomial jets, which costs a fixed power of \(s\) since \(|X|\gtrsim|t|(\nu+t^2)\) along the path.
After the scaling \(t=su\) the three small roots of \(X\) are simple analytic functions of \(s\), tending to \(0\) and \(\pm i\sqrt{2L/b}\).
Subtract their simple fractions.
The remaining part is holomorphic in the spatial disk.
It has a coefficientwise expansion in \(\nu\), obtained by using polynomial parameter jets and then stabilizing each coefficient as the degree of the time-one jet grows.
Each residue is \(O(s^{-2})\), and each primitive of a simple fraction contributes one \(\log s\) plus analytic terms, after factoring \(s\) from the distance to the endpoint.
The total coefficient of \(\log s\) is \(-2L\nu\) times the sum of the three residues, which is \((2\pi i)^{-1}\oint dt/X\) over a fixed small circle.
This contour integral is analytic in \(\nu\), so only \(s^{2j}\) multiplies \(\log s\), and \(b_1=-2L\Res_0(1/X_0)\) for the limiting field \(X_0\).
The leading term is \(-2L\int_y^\infty du/(u(2L+bu^2))=a_0^\pm(y)\).

For the order \(s\) term write \(G(c+t)-c=-t+\mathsf at^2+\dots\) at the limit.
Then \(\mathsf a\ge0\) by convexity, and \(\mathsf a=0\) would make \(c\) an interior zero minimum of \(G''\ge0\).
Then \(G''(c)=0\) would imply \(G'''(c)=0\), and the cubic term of the square would vanish, contrary to \(b>0\).
So \(\mathsf a>0\).
The quadratic coefficient of \(F\) is \(-\mathsf aL\nu+O(\nu^2)\), and its quartic coefficient at \(\nu=0\) is \(\mathsf ab/2\), by comparing \(F\circ G\) with \(G\circ F\).
So the order-\(s\) part of the scaled field is \(-\mathsf aLu^2+\mathsf abu^4/2\), which is not identically zero.
Differentiating the scaled primitive in \(y\) shows \(a_1^\pm\not\equiv0\).

It remains to show \(\Res_0(dt/X_0)>0\).
The limit \(G\) is in the Epstein class of \cite[\S2.6]{LS}, so its inverse exchanges the half-planes univalently and the inverse of the centered square is a univalent self-map of the upper half-plane.
In the coordinate \(z=-1/t\), after a real translation removing the quadratic inverse power, the square is
\(\mathsf g(z)=z+b/z+C/z^3+O(z^{-4})\).
Its time-one generator is \(b/z+(C+b^2/2)/z^3+O(z^{-4})\), and residue invariance gives \(\Res_0(dt/X_0)=(C+b^2/2)/b^2\).
Put \(D_\ast=2C+b^2\).
Let \(\Omega\) be the image of the upper half-plane under \(\mathsf g^{-1}\).
It agrees with the upper half-plane near infinity, and \(\mathsf g\) stays bounded near the finitely many omitted finite points.
Put \(u_1=\Im z^2\) on the whole upper half-plane, and \(v_1=\Im\mathsf g(z)^2\) on \(\Omega\), extended by zero to the rest of the upper half-plane.
On a large semicircle of radius \(R\), \(u_1=R^2\sin2\vartheta\) and \(v_1=u_1-D_\ast R^{-2}\sin2\vartheta+O(R^{-3})\).
The Dirichlet energy of \(v_1\) on the half-disk equals its outer flux \(\int v_1\partial_Rv_1\), by conformal invariance, since the transported function is \(\Im z^2\).
The zero extension has a locally square-integrable weak gradient with no boundary contribution.
This is seen by cutting off below imaginary height \(\eta\) and restoring above \(2\eta\), and letting \(\eta\to0\).
In transported coordinates the function is \(O(\eta)\) in the strip of height \(\eta\), so the cutoff error in the energy tends to zero.
Integration against the harmonic \(u_1\) gives the cross term by outer flux as well.
In \(\int v_1\partial_Rv_1-2\int v_1\partial_Ru_1+\int u_1\partial_Ru_1\) the cross terms cancel up to \(o(1)\), and \(\int(v_1-u_1)\partial_Ru_1\to-\pi D_\ast/2\).
Hence
\[
 \int_{\mathbb H}|\nabla(v_1-u_1)|^2=\pi D_\ast .
\]
If \(D_\ast=0\), then \(v_1=u_1\), so \(\mathsf g(z)^2=z^2+2b\) near infinity.
The transformed \(G\), call it \(\mathsf j\), commutes with \(\mathsf g\) and has leading term \(-z\).
The meromorphic germ \(\mathsf j(z)^2-z^2\) is \(\mathsf g\)-invariant, hence constant, since a first nonconstant Laurent term \(z^k\) would produce a nonzero difference at \(z^{k-2}\) with factor \(kb\).
Then \(G\) would be algebraic.
This is impossible, since \(G(x)=H(qx)\) continues along the left arm to a positive function vanishing faster than every power at \(c/q\), by Proposition~\ref{pr:limit}.
So \(D_\ast>0\) and \(b_1<0\).
\end{proof}

Theorem~\ref{th:inner} cannot follow from the local data at the critical point alone.
For any positive \(L(\nu)\to L\), the negative of the half-time flow of \(\dot t=-2\nu L(\nu)t-bt^3\) has the required multiplier and parabolic square, and its scaled logarithm is exactly the leading expression with \(L(\nu)\) in place of \(L\).
Taking \(L(\nu)=L+\sqrt\nu\) or \(L+\nu\log\nu\) keeps the limit.
The global composition and endpoint constraints exclude these.

\subsection{Divergence of the profile expansion}\label{su:diverge}

\begin{theorem}\label{th:diverge}
Let \(H_j\) be the coefficients of \(H\) on \([0,1]\) given by Theorem~\ref{th:allorders}.
There are \(0<\sigma<1\) and \(h_0>0\) such that for every sufficiently large \(N\) some \(\sigma N\le j<N\) satisfies
\[
 \|H_j\|_\infty\ge h_0^j\,j! .
\]
Consequently the expansion of the profile in the uniform norm, and in every fixed \(C^k[0,1]\) norm, diverges and has Gevrey order exactly one.
\end{theorem}

The statement concerns coefficients, so it holds even if one allows a flat error in summing them.

\begin{proof}
At \(x=c+r\) and \(\nu=r^2z\), Theorem~\ref{th:inner} gives, uniformly on compact positive \(z\)-intervals,
\[
 r^2\log H(\nu,x)\to-p_\ast(z),\qquad p_\ast(z)=\frac{\log(1+2Lz/b)}{2z},
\]
since the moving displacement in units of \(\sqrt\nu\) is \(z^{-1/2}+O(r)\).
The function \(p_\ast\) decreases strictly from \(L/b\).
Take \(r^2=1/N\) and \(P_N(z)=\sum_{j<N}H_j(c+r)(z/N)^j\).
Choose \(s_0>0\) with \(Ds_0<\eul^{-2-L/b}\).
By \eqref{eq:factorial} the truncation error for \(0<z\le s_0\) is at most \(C(Ds_0)^N\), so \(N^{-1}\log|P_N|\to-p_\ast\) uniformly on \([s_0/4,s_0]\).
Put \(I_0=[s_0/4,s_0/2]\).
In the disk of radius \(R\) slit along \(I_0\), the harmonic measure \(\omega_R\) of \(I_0\) at \(s_0\) tends to one as \(R\to\infty\).
This follows from the Green function \(\log|w+\sqrt{w^2-1}|\) of the exterior of \([-1,1]\), after an affine change of variable \cite{Ransford}.
Choose \(R\) with \(\omega_Rp_\ast(s_0/2)>p_\ast(s_0)\).
The two-constants theorem for \(\log|P_N|\) gives
\[
 \liminf_{N\to\infty}N^{-1}\log\max_{|z|=R}|P_N(z)|\ge\frac{\omega_Rp_\ast(s_0/2)-p_\ast(s_0)}{1-\omega_R}>0 .
\]
So some term has modulus at least \(\eul^{\epsilon N}\) on \(|z|=R\).
By \eqref{eq:factorial} the terms with \(j>0\) are at most \(C(DRj/N)^j\), so \(j\ge\sigma N\).
Since \(N^j\ge j!\), the claim follows with \(h_0=1/R\).
\end{proof}

The proof uses only the variation of the inner rate.
It gives no lower bound for an individual scale or the eigenvalue, nor for the return away from the critical point.

\subsection{Continuation to a logarithmic boundary}\label{su:logdomain}

\begin{theorem}\label{th:logdomain}
For a sufficiently large constant \(C\), the functions \(q\), \(G\) and \(\delta\) of the final real branch extend boundedly and holomorphically in the complex order to
\[
 \Re d>C\log(2+|d|),
\]
with \(G\) on a fixed complex neighborhood of \([0,1]\).
There they equal their limits plus \(O(1/|d|)\).
The same holds for \(L\) and for the scale magnitudes continued by their positive-real formulas.
\end{theorem}

The theorem gives a domain of extension and bounds there.
It does not assert that the bounding curve is singular.
The sharp edge at large modulus is determined in Theorem~\ref{th:sharpdomain}.

\begin{proof}
Work with \(A\), \(\rho=|A|\), \(\mathsf r=\Re A\) and \(T_\rho=\log(1/\rho)\), in the region \(\mathsf r>K\rho^2T_\rho\), \(0<\rho<\rho_0\).
Here \(K\) may be chosen large before \(\rho_0\) is decreased.
In centered coordinates remove the powers two and four of the reversing map \(G\) by changes tangent to the identity, which is possible since \(\lambda^j-\lambda\ne0\) at \(\lambda=-1\), \(j=2,4\).
Then the square is \(F(t)=\eul^{-A}t-\beta t^3+O(t^5)\) with \(\beta\) close to \(b\).
In \(u=t^{-2}/(2\beta\eul^A)\),
\[
 u_{j+1}=\mathcal E(u_j+1+\epsilon_j),\qquad \mathcal E=\eul^{2A},\qquad |\epsilon_j|\le C/|u_j| .
\]
Start in the compact entry sets, so that \(u_0\) lies in a narrow positive sector with large bounded modulus.
Put \(S_j=(1-\mathcal E^{-j})/(1-\mathcal E^{-1})\) and \(V_j=u_0+S_j\), so that \(\mathcal E^{-j}u_j=V_j+\sum_{i<j}\mathcal E^{-i}\epsilon_i\).
We claim \(|\mathcal E^{-j}u_j-V_j|\le|V_j|/2\) for all \(j\), with arbitrarily small relative error.
For \(j\le\eta/\rho\), \(|V_j|\gtrsim|u_0|+j\), and the error is \(O(1+\log(1+j/|u_0|))\).
For \(j\ge\eta/\rho\), \(|S_j|\gtrsim\rho^{-1}\min(\mathsf rj,1)\).
In each block of length \(\lceil1/\rho\rceil\) one has \(\sum|\mathcal E|^{-2i}/|V_i|\le CT_\rho\eul^{-4\mathsf ri_{\rm first}}\).
Indeed if \(\mathsf r\ge\rho/2\) the denominator is \(\gtrsim1/\rho\), and otherwise, for \(\mathsf ri\le1\), it is at least a constant times \(\rho^{-1}(\mathsf ri+\operatorname{dist}(i\Im A,\pi\Z))\).
The first summand is at least \(K\eta T_\rho\) after division by \(\rho\), and the second grows linearly away from a bounded number of phase crossings per block.
So the total error through \(j\) is at most \(CT_\rho(1+\min(j\rho,\rho/\mathsf r))\), which is \(O_\eta(1/K+\rho T_\rho)\) relative to \(\rho^{-1}\min(\mathsf rj,1)\).
This closes the induction.

Choose \(n=\lfloor MT_\rho\rfloor\) with \(M\) large, then \(K\) large depending on \(M\).
For \(j\ge n\), \(|u_j|\gtrsim n\eul^{2\mathsf rj}\) and \(|A+\beta t_j^2|\gtrsim\rho+|t_j|^2\).
Use the degree-six corrected field of Lemma~\ref{le:reltime} at scale \(\sqrt n\).
Along the tail it has modulus \(\gtrsim|z|(\rho+|z|^2/n)\), and the comparison of the true and flow steps costs \(Cn\eul^{-\gamma n}|z_j|^4\) per step, with \(\sum|z_j|^4=O(1/\mathsf r)\).
So the exact relative time differs from the \(n\)-step approximant by \(O(\rho^3)\) for \(M\) large.
The local definition is single valued, because the step integrals are short and the starting annular sector is fixed.
By telescoping, the approximant residual differs from that at zero data by \(O(\rho)\), uniformly in the free ball.
The projected contraction of Theorem~\ref{th:allorders} gives a holomorphic solution \(x=x_0+O(\rho)\) throughout this domain, which is the physical one on the positive axis.
For the eigenvalue the late induced images stay close to \(c\), the operator tail past \(n\) is \(O(\rho^3)\), and the bordered solve gives \(\delta=\delta_\infty+O(\rho)\).
Finally write \(\varpi=1/A\).
Then \(d=2\varpi L(1/\varpi)=2L\varpi+O(1)\) on \(\Re\varpi>K\log|\varpi|\) at large modulus.
For \(d\) in the stated domain a disk of large fixed radius about \(d/(2L)\) lies in the \(\varpi\)-domain, and Rouch\'e's theorem gives a unique simple solution there.
These roots glue by local uniqueness.
\end{proof}

A fixed half-plane cannot replace the logarithmic domain in this proof, since the drift budget per turn stays bounded while the absolute error grows logarithmically.
Theorem~\ref{th:sharpdomain} shows that no half-plane is a domain of extension: the physical branch has square-root branch points with \(\Re d=\pi^{-2}L_\infty\log|d|+O(1)\), where \(L_\infty=-\log q_\infty\).
\section{Long returns}\label{se:period}

This section treats the returns with itinerary \(RL^{p-2}\) as \(p\to\infty\).
The limiting map is the full-branch map \(1-2|x|^d\).
Its negative fixed point is repelling, and the return spends \(p-2\) steps near it.
Koenigs coordinates at that fixed point turn the return into a regular implicit problem in the multiplier power.
Eckmann, Epstein and Wittwer proved existence, hyperbolicity and the leading constants for the quadratic family \cite[Theorem~2.4 and \S4]{EEW}.
Avila and Lyubich proved qualitative convergence and complex bounds for the same combinatorics \cite[\S4.1, Lemma~4.1]{AL08}.
In this section \(m=p-2\), and \(s\) denotes the inverse multiplier power, not the variable of Section~\ref{su:inner}.

\subsection{A joint chart in the order and the period}\label{su:jointchart}

Let \(f\) be analytic on a stadium about \([0,1]\) with \(f(0)=1\), near \(1-2z\), and \(\varphi(x)=f(|x|^d)\).
Let \(\beta\) be the negative fixed point of \(\varphi\) and \(\omega=\varphi'(\beta)\) its multiplier.
Let \(\mathcal K\) be the Koenigs coordinate at \(\beta\), with \(\mathcal K(\beta)=0\), \(\mathcal K'(\beta)=1\) and \(\mathcal K\circ\varphi=\omega\mathcal K\), and \(\mathcal H\) its inverse \cite[\S8]{Milnor}.
For the limiting map \(1-2|x|^d\) let \(W_0\) be the argument with \(\mathcal H(W_0)=0\), and put \(J_d=\mathcal H'(W_0)\).

\begin{theorem}\label{th:jointchart}
Fix \(D>2\).
For all sufficiently large \(m\) and all \(1<d\le D\) there is a locally unique marked \(RL^{p-2}\) branch of \eqref{eq:return}, analytic in \(d\) at each interior order.
Write \(a=-h\) and \(s=\omega^{-m}\).
Uniformly as \(m\to\infty\),
\[
 s\sim(2d)^{-m},\qquad \frac{h^{d-1}}s\sim\frac1{2dJ_d},\qquad \frac{hs\,\delta}{d-1}\sim\frac{4dJ_d}{2d-1} .
\]
The rest of the spectrum of the normalized derivative tends to \(0\) uniformly.
Before the final substitution the chart is a convergent implicit germ valid down to the tent maps at \(d=1\).
For each fixed \(p\) in this sufficiently large-period range, as \(d\downarrow1\), it agrees with the branch of Theorem~\ref{th:tent} at the corresponding tent center.
\end{theorem}

\begin{proof}
The negative branch of \(\varphi\) is \(f((-x)^d)\), and its limiting inverse on \([-1,0]\) is \(-((1-x)/2)^{1/d}\), with derivative at most \(2^{-1/d}/d<1\).
For this contracting inverse \(\sigma\) the Koenigs limit \(\omega^j(\sigma^{\circ j}(x)-\beta)\) converges normally on a disk where \(|\omega|\|\sigma'\|^2<1\), by the quadratic Taylor error.
Finite inverse iteration extends \(\mathcal K\) past \(0\) with positive derivative, and \(\mathcal H\) extends by inversion.
These depend analytically on \(f\) and \(d\), locally uniformly.
Only negative inputs separated from zero enter.

Introduce independent unknowns \(h,s\) and \(B=h^{d-1}/s\), and put \(\mathcal P(z)=\mathcal K(f(f(z)^d))\) near \(0\).
Solve
\begin{equation}\label{eq:jointsys}
 \begin{gathered}
 \mathcal P(0)=sW,\qquad \mathcal H(W)=-h,\\
 u_z=W+\frac{\mathcal P(hsBz)-\mathcal P(0)}s,\qquad f(z)=1-\frac{\mathcal H(u_z)-\mathcal H(W)}h .
 \end{gathered}
\end{equation}
For actual parameters \(hsB=h^d\), and \(\varphi^{\circ p}(ax)=\mathcal H(\omega^m\mathcal P(h^d|x|^d))=\mathcal H(u_z)\) with \(z=|x|^d\).
So \eqref{eq:jointsys} is equivalent to \eqref{eq:return}.
All divisions are removable.
At zero parameters \(f=1-2z\), \(\mathcal P'(0)=4d\) and \(B=1/(2dJ_d)\).
The nonlinear powers of the last row have identity derivative in residual form.
The first row fixes the slope, since its variation is \((2d/(2d-1))\dot f(1)\), by differentiating the negative fixed point.
The second row fixes \(W\), and the slope row fixes \(B\).
So the implicit function theorem applies uniformly, including at \(d=1\), and at \(h=0\) the profile is linear for all \(s\).

Put \(t=(2d)^{-m}\) and write \(\log(\omega/(2d))=s\mathcal U+h\mathcal V\) with analytic \(\mathcal U,\mathcal V\).
The condition \(s=\omega^{-m}\) becomes \(s=tR\) with
\(R=\exp(-mtR\,\mathcal U(tR,h)-mh\,\mathcal V(tR,h))\), regular in \((t,mt,h,mh,d)\).
Let \(C=RB(tR,h)\), \(C_*=C|_{h=mh=0}\) and \(h_*=(tC_*)^{1/(d-1)}\).
Write \(\log(C/C_*)=h\mathcal U_1+mh\mathcal V_1\).
Then \(h=h_*k\) with \(k=\exp\bigl(k[h_*\mathcal U_1+mh_*\mathcal V_1]/(d-1)\bigr)\).
This is a convergent implicit germ, because \(mh_*/(d-1)\to0\) uniformly.
To check the last point, let \(\bar C\) be an upper bound for \(C_*\), so that \(tC_*\le\bar Ct<1\) for large \(m\).
Then \(mh_*/(d-1)\le my\exp(-y\log(1/(\bar Ct)))\) with \(y=1/(d-1)\ge1/(D-1)\).
For large \(m\) the supremum of the right side over \(y\) is attained at the lower bound of \(y\), and it tends to zero.
This proves the first two equivalents without raising a relative error to an unbounded power.

At \(d=1\), \(h=0\), the phase equation gives a tent map whose negative orbit returns to zero, since \(\mathcal P(0)=\omega^{-m}\mathcal K(0)\).
Multiplying the \(p-1\) intervening slopes gives \(sB=r^{1-p}\).
By local uniqueness the chart agrees with Theorem~\ref{th:tent} for each fixed \(p\) in this sufficiently large-period range.
For actual parameters the phase arguments after the second step are \(\omega^js(W+O(h))\), \(0\le j\le m\), separated for successive \(j\) and negative until the return.
The profile is decreasing, \(\mathcal K(f(1))=sW>0\) gives \(f(1)>\beta\), and \(\beta<-1\).
So the symmetric interval of radius \(-\beta\) is invariant and its \(h\)-scaled copy is restrictive.

For the derivative put \(y=ms\) and \(\Lambda=\dot\omega/\omega\), with dots at fixed input.
Direct differentiation of the iterate and its normalization gives, on a profile tangent,
\[
 \begin{gathered}
 hs\,D\mathcal R_p=-(M_z+V_zM_0),\qquad V_z=dzf'(z)-f(z),\\
 M_z=s\dot{\mathcal H}(u_z)+\mathcal H'(u_z)\bigl(\dot{\mathcal P}(hsBz)+y\Lambda u_z\bigr),
 \end{gathered}
\]
where the term \(V_z\) comes from \((\varphi^{\circ p})'(ax)=\varphi'(x)\).
At \(h=0\) the operator has rank one, since \(1+V_z=(d-1)f'(0)z\).
After division by \(d-1\) its eigenvalue tends to \(4dJ_d/(2d-1)\) as \(s,y\to0\).
The difference from the operator at \(h=0\) is \(O(h)\), and \(h/(d-1)\to0\) uniformly, so the simple eigenvalue persists with the stated equivalent.
For the rest of the spectrum write \(M_z+V_zM_0=(\mathcal H'(u_z)/\mathcal H'(W)+V_z)M_0+E_z\).
Since \(u_z-W=hC_1z+O(h^2)\), one has \(E_z=h\,O(s+y)z+O(h^2(s+y))\).
Replace \(z\) in the linear error by the rank-one output direction divided by its linear coefficient.
The residual after division by \(hs\) is \(O(h(1+m)/(d-1))=o(1)\), and the rank-one projection stays bounded.
The resolvent of a rank-one operator then confines the rest of the spectrum to a small disk about \(0\).
\end{proof}

At \(d=2\) one has \(\mathcal H(u)=-\cos\sqrt{2u}\), \(W_0=\pi^2/8\) and \(J_2=2/\pi\).
Then \(h/s\to\pi/8\) and \(hs\delta\to16/(3\pi)\), so \(\delta\sim16^p/(6\pi^2)\) and \(|\alpha|\sim4^p/(2\pi)\), the leading laws of \cite[Theorem~2.4]{EEW}.

\subsection{The quadratic slice}\label{su:quadslice}

We now fix \(d=2\) and determine the expansion in \(4^{-p}\).
Write \(\varphi_0(x)=1-2x^2\) for the limiting even map, \(\varrho=4^{-p}\), and
\[
 Y=2\pi|\alpha_p|\varrho,\qquad X=6\pi^2\delta_p\varrho^2,
\]
where \(\alpha_p=1/a\) and \(\delta_p\) are the constants of the \(RL^{p-2}\) return.
Let \(c_p\) be the real center of period \(p\) of \(y\mapsto y^2+c\) closest to \(-2\).

In the even normalization of this subsection we work with the even map itself.
Thus \(\varphi\) is even and holomorphic on a stadium about \([-1,1]\) with \(\varphi(0)=1\), and \(\varphi(x)=f(x^2)\) with \(f\) the root profile of Theorem~\ref{th:jointchart} at \(d=2\).
The fixed point constructed below at the value \(s\) of the inverse multiplier power is denoted \(\varphi_s\).
Put \(\mathcal K_0(x)=\arccos(-x)^2/2\) and \(\mathcal H_0(u)=-\cos\sqrt{2u}\), the Koenigs coordinate and its inverse for \(\varphi_0\) at \(\beta=-1\), so that \(\mathcal H_0(W_0)=0\) and \(\mathcal H_0'(W_0)=2/\pi\) at \(W_0=\pi^2/8\).
For a tangent function \(k\) put \(P_k(x)=D_\varphi\mathcal K_\varphi(x)[k]\) at \(\varphi_0\).
Let \(h_1=\kappa_1x^2+x^4/2\) with \(\kappa_1=3\pi^2/32-1/2\), and \(e_2(x)=x^2\).
For \(\theta_j=2^{-j}\theta\), \(H_k=k(1)\), and \(\mathsf c=1/8\) for \(k=h_1\), \(\mathsf c=0\) for \(k=e_2\), one has the normally convergent representation
\begin{equation}\label{eq:Pk}
 P_k(-\cos\theta)=\frac{H_k}3+\frac{H_k\theta^2}{18}+\sum_{j\ge0}4^j\Bigl[-H_k\Bigl(\frac{\theta_j}2\cot\frac{\theta_j}2-1+\frac{\theta_j^2}{12}\Bigr)+\mathsf c(\theta_j\sin\theta_j-\theta_j^2)\Bigr].
\end{equation}

\begin{theorem}\label{th:quad}
For all sufficiently large \(p\) the following hold.
\begin{enumerate}
\item The \(RL^{p-2}\) fixed point of Theorem~\ref{th:jointchart} at \(d=2\) exists, has a restrictive interval with the stated itinerary, and is the fixed point of \cite[Theorem~2.4]{EEW}.
Its normalized derivative has exactly one eigenvalue outside the unit disk.
\item The quantities \(Y\) and \(X\) are given by absolutely convergent double series in \(\varrho\) and \(p\varrho\), with value \(1\) at \(\varrho=0\).
The coefficient of \(\varrho^n\) is a polynomial of degree at most \(n\) in \(p\).
\item With \(\omega_1=-1-\pi^2/16\), \(r_1=\pi^2/192+2P_{h_1}'(0)/\pi\) and \(u_1\) given by \eqref{eq:u1} below,
\[
\begin{aligned}
 Y&=1+\varrho\bigl[C_\alpha-(4+\tfrac{\pi^2}4)p\bigr]-\tfrac12(4+\tfrac{\pi^2}4)^2p^2\varrho^2+O(p\varrho^2),\qquad C_\alpha=-8\omega_1-16r_1,\\
 X&=1+\varrho\bigl[C_\delta-(8+\tfrac{3\pi^2}4)p\bigr]+(\pi^2+\tfrac{\pi^4}{16})p^2\varrho^2+O(p\varrho^2),\qquad C_\delta=2(8+\tfrac{3\pi^2}4)+16u_1 .
\end{aligned}
\]
\item The nearest center satisfies \(c_p+2=\tfrac32\pi^2\varrho\bigl[1+\varrho\bigl(\tfrac{\pi^2}4p+C_c\bigr)+O(p^2\varrho^2)\bigr]\) with \(C_c=12P_{e_2}(0)-\pi^2\).
\item The intercepts satisfy the exact relation
\begin{equation}\label{eq:intercept}
 C_\delta=2C_\alpha-C_c+\frac43-\frac{\pi^2}6 .
\end{equation}
\end{enumerate}
\end{theorem}

Here \(P_{h_1}'(0)\) is the derivative of \eqref{eq:Pk} in \(\theta\) at \(\theta=\pi/2\), since \(\frac{d}{dx}=\frac1{\sin\theta}\frac d{d\theta}\) there, and \(P_{e_2}(0)\) is its value at \(\pi/2\).
Evaluating these series gives \(C_\alpha\approx13.959671714466\), \(C_\delta\approx31.690366162172\) and \(C_c\approx-4.082623466755\).
These decimals are evaluations of the convergent series, not part of the theorem.
The leading constants \(1/(2\pi)\) and \(1/(6\pi^2)\) of \(|\alpha_p|4^{-p}\) and \(\delta_p16^{-p}\) are due to Eckmann, Epstein and Wittwer.
Delbourgo, Hart and Kenny reported the leading ratio \(\delta_p/\alpha_p^2\to2/3\) numerically \cite{DHK}.

\begin{proof}
\emph{Koenigs coordinates.}
The repelling fixed point \(\beta_\varphi\) near \(-1\) and its multiplier \(\omega_\varphi\) are holomorphic in \(\varphi\) near \(\varphi_0\).
Let \(\sigma_\varphi\) be the inverse branch fixing \(\beta_\varphi\), contracting with ratio \(\mathsf r\) on a uniform disk with \(\sup|\omega_\varphi|\mathsf r^2<1\), possible since \(\sigma_{\varphi_0}'(-1)=1/4\).
Then \(\omega_\varphi^j(\sigma_\varphi^{\circ j}(x)-\beta_\varphi)\) converges locally normally, with successive differences at most \(C(\sup|\omega_\varphi|\mathsf r^2)^j|x-\beta_\varphi|^2\).
This defines \(\mathcal K_\varphi\) and its inverse \(\mathcal H_\varphi\), holomorphic in \(\varphi\).
Extend \(\mathcal H_\varphi\) near \([0,W_0]\) by \(\varphi^{\circ N}(\mathcal H_\varphi(u/\omega_\varphi^N))\) for a fixed large \(N\), and \(\mathcal K_\varphi\) near \(0\) by inversion near \(W_0\).

\emph{The branch.}
Treat \(s\) as independent and solve
\begin{equation}\label{eq:chebsys}
 \begin{gathered}
 \mathcal K_\varphi(\varphi(1))=sW,\qquad \mathcal H_\varphi(W)=sA_s,\\
 \varphi(x)=1+\frac{\mathcal H_\varphi\bigl(W+[\mathcal K_\varphi(\varphi^{\circ2}(sA_sx))-\mathcal K_\varphi(\varphi(1))]/s\bigr)-\mathcal H_\varphi(W)}{sA_s} .
 \end{gathered}
\end{equation}
The inner difference is divisible by \(s^2\) by evenness.
Put \(B_\varphi=[x^2]\mathcal K_\varphi(\varphi^{\circ2}(x))\), so \(B_0=8\).
At \(s=0\) the profile equation is \(\varphi(x)=1+\mathcal H_\varphi'(W)B_fA_sx^2\), solved by \(\varphi_0\), \(W_0\) and \(A_0=-\pi/8\).
The derivative in the three unknowns is triangular and invertible.
The nonquadratic part of the profile equation fixes the nonquadratic perturbation.
The first scalar equation fixes the quadratic component, since \(D_\varphi\mathcal K_\varphi(\varphi(1))[k]=\tfrac43k(1)\) at \(\varphi_0\), using \(D_\varphi\beta_\varphi[k]=-k(1)/3\).
The second fixes \(W\), with coefficient \(\mathcal H_0'(W_0)\ne0\), and the quadratic profile equation fixes \(A_s\), with coefficient \(-8\mathcal H_0'(W_0)\).
This gives an analytic branch \(\varphi_s,A(s),W(s)\).
Let \(\ell(s)=\log(\omega_{\varphi_s}/4)\).
In independent variables \((t,z)\) put \(s=t\mathsf U\) with
\begin{equation}\label{eq:Ueq}
 \mathsf U=\exp\bigl(-z\mathsf U\,\ell(t\mathsf U)/(t\mathsf U)\bigr),\qquad \mathsf U(0,0)=1 .
\end{equation}
At \(z=mt\), \(t=4^{-m}\), this gives \(s=\omega_{\varphi_s}^{-m}\).
The Koenigs equation then gives \(\varphi^{\circ p}(ax)=a\varphi(x)\) with \(a=sA(s)\).
The intermediate Koenigs arguments are \(\omega_\varphi^{j-m}(W+O(s))\), \(0\le j\le m\), all in the extension neighborhood.
The critical value is \(1\) and the next \(p-2\) critical images are negative, since \(\mathcal H_0(W_0/4)=-1/\sqrt2\).
Let \(\rho_s>1\) solve \(\varphi_s(\rho_s)=-\rho_s\), which exists since \(\varphi_0'(1)+1=-3\).
Then \(\varphi_s([-\rho_s,\rho_s])\subset[-\rho_s,\rho_s]\), and the return maps the boundary of \(a[-\rho_s,\rho_s]\) to its boundary.
The intermediate images are disjoint, since their Koenigs coordinates are contained in \(\omega_\varphi^j(sW+O(s^2))\) with adjacent centers in ratio \(\omega_\varphi>3\).
This gives a restrictive interval with itinerary \(RL^{p-2}\) and \(a\sim-2\pi4^{-p}\).
The estimates of \cite[Theorem~2.4]{EEW} place their solution in the neighborhood where this branch is unique.

\emph{The eigenvalue.}
At \(\varphi=\varphi_s\) write \(u_x=W+[\mathcal K_\varphi(\varphi^{\circ2}(ax))-\mathcal K_\varphi(\varphi(1))]/s\) and \(v_x=xf_s'(x)-\varphi_s(x)\).
For a tangent \(k\) let \(\mathcal K_x(k)=D_\varphi(\mathcal K_\varphi(\varphi^{\circ2}(ax)))[k]\) at fixed \(a\), \(\Lambda(k)=D_\varphi\omega_\varphi[k]/\omega_\varphi\) and \(\mathcal J(k,u)=D_\varphi\mathcal H_\varphi(u)[k]\).
Differentiating the iterate and the scale gives \(s^2D\mathcal R_p(\varphi_s)=\mathcal T(s,ms)\), with
\begin{equation}\label{eq:chebT}
 \mathcal T(s,y)k(x)=\frac{M_x(k)+v_xM_0(k)}{A(s)},\qquad M_x(k)=s\mathcal J(k,u_x)+\mathcal H_\varphi'(u_x)\bigl(\mathcal K_x(k)+y\Lambda(k)u_x\bigr).
\end{equation}
At \(s=y=0\) the operator is \(k\mapsto\kappa\,k(1)x^2\) with \(\kappa=128/(3\pi^2)\).
Its Riesz projection is analytic, which gives an analytic eigenvalue \(D_e(s,y)\) near \(\kappa\) and \(\delta=s^{-2}D_e(s,ms)\).
For the rest of the spectrum put \(V(x)=v_x+\mathcal H_\varphi'(u_x)/\mathcal H_\varphi'(W)=-2x^2+O(s)\), so \(A\mathcal T=VM_0+E\) with
\[
 E_x(k)=s\Bigl[\mathcal J(k,u_x)-\frac{\mathcal H_\varphi'(u_x)}{\mathcal H_\varphi'(W)}\mathcal J(k,W)\Bigr]+\mathcal H_\varphi'(u_x)\bigl[\mathcal K_x(k)-\mathcal K_0(k)+y\Lambda(k)(u_x-W)\bigr].
\]
Even Taylor expansion gives \(u_x-W=sC_sx^2+O(s^3)\) and \(\mathcal K_x(k)-\mathcal K_0(k)=s^2L_s(k)x^2+O(s^4\|k\|)\).
Hence \(E(k)=x^2C(k)+O((|s|^3+|s|^2|y|)\|k\|)\) with \(\|C\|=O(|s|^2+|sy|)\).
Replacing \(x^2\) by \(V/[x^2]V\) shows that \(\mathcal T/s^2\) is a rank-one operator plus an error of norm \(O(|s|+|y|)\).
The rank-one resolvent and a Neumann series put the spectrum in disks of radius \(O(|s|+|y|)\) about \(0\) and about the large eigenvalue, and the latter projection has rank one.

\emph{Convergence.}
In the variables \((t,z)\) the normalized quantities are analytic near the origin:
\begin{equation}\label{eq:YX}
 Y=\frac{A_0}{\mathsf U\,A(t\mathsf U)},\qquad X=\mathsf U^{-2}\frac{D_e(t\mathsf U,z\mathsf U)}\kappa .
\end{equation}
At \(z=mt\) regrouping by total degree gives polynomials of degree at most \(n\) in \(p\) times \(4^{-np}\).
Absolute convergence in a bidisk gives (2).

\emph{First corrections.}
From \eqref{eq:chebsys}, \(\partial_sf_s|_0=h_1\), the quartic coefficient being \(\mathcal H_0''(W_0)B_0^2A_0^3/2=1/2\), and \(D_\varphi\mathcal K_\varphi(\varphi(1))[h_1]=W_0\).
The multiplier derivative is \(\omega_1=\tfrac43h_1(1)+h_1'(-1)=-1-\pi^2/16\).
The quadratic coefficient equation is \(1=A\mathcal H_\varphi'(W)\mathcal K_\varphi'(\varphi(1))\varphi'(1)\) with \(\mathcal H_\varphi'(W)=1/\mathcal K_\varphi'(sA)\).
The relative derivatives of the three factors are \(W_0/3\), \(-h_1'(1)/4\) and \((P_{h_1}'(0)+A_0)/(\pi/2)\), using \(\mathcal K_0''(-1)=1/3\) and \(\mathcal K_0''(0)=1\).
This gives \(A'(0)/A_0=r_1\).
Write \(D_e(s,y)/\kappa=1+u_1s+b_1y+O((|s|+|y|)^2)\).
Differentiating \eqref{eq:chebT} on \(e_2\) and evaluating at \(1\) gives \(b_1=\Lambda(e_2)W_0/D_\varphi\mathcal K_\varphi(\varphi(1))[e_2]=-\pi^2/64\) and
\begin{equation}\label{eq:u1}
 u_1=-r_1+\frac{h_1(1)}6-\frac{\omega_1}{12}+\frac{\pi^2}{24}-\frac{h_1'(1)-h_1(1)}2+\frac14-\frac{P_{h_1}'(0)+A_0}{\pi/2}-\frac34P_{e_2}(0).
\end{equation}
In detail \(v_1=-3+s(h_1'(1)-h_1(1))+O(s^2)\), the relative derivative of \(\mathcal H_\varphi'(u_1)+v_1\mathcal H_\varphi'(u_0)\) is \(-(h_1'(1)-h_1(1))/2+1/4-(P_{h_1}'(0)+A_0)/(\pi/2)\), the term \(1/4\) coming from \(u_1-u_0=sB_0A_0^2+O(s^2)\).
The relative derivative of \(\mathcal K_0(e_2)\) is \(h_1(1)/6-\omega_1/12+W_0/3\), using \(D_\varphi\beta_\varphi[e_2]=\beta_\varphi^2/(1-\omega_\varphi)\), and \(\mathcal J(e_2,W_0)/\mathcal H_0'(W_0)=-P_{e_2}(0)\).
With \(\ell_1=\omega_1/4\), \eqref{eq:Ueq} gives \(s/t=1-\ell_1mt+O(m^2t^2)\), and \eqref{eq:YX} with \(t=16\varrho\) gives the linear terms in (3).
For the terms \(p^2\varrho^2\) set \(t=0\) in \eqref{eq:YX}.
Then \(\mathsf U=\exp(-\ell_1z\mathsf U)\), and \(D_e(0,y)=\kappa(1+b_1y)\) since \(\mathcal T(0,y)\) has rank one.
The generating functions are \(\mathsf U^{-1}\) and \(\mathsf U^{-2}(1+b_1z\mathsf U)\), with quadratic coefficients \(-\ell_1^2/2\) and \(b_1\ell_1\), which give the stated values.

\emph{The center.}
The map \(y\mapsto y^2+c\) is conjugate by \(y=cx\) to \(\varphi_c(x)=1+cx^2\).
Its period-\(p\) centers solve the scalar equations of \eqref{eq:chebsys} with \(\mathcal H_\varphi(W)=0\).
Write \(\mu=c+2\).
From \(\beta'=-1/3\), \(\beta''=-8/27\) and \(\mathcal K_0''(-1)=1/3\), \(\mathcal K_{\varphi_c}(\varphi_c(1))=\tfrac43\mu+\tfrac49\mu^2+O(\mu^3)\), and \(W(c)=\mathcal K_{\varphi_c}(0)=W_0+\mu P_{e_2}(0)+O(\mu^2)\).
So \(\mu=\mathsf q_1s+\mathsf q_2s^2+\dots\) with \(\mathsf q_1=3\pi^2/32\) and \(\mathsf q_2/\mathsf q_1=\tfrac34P_{e_2}(0)-\mathsf q_1/3\).
Since \(\partial_c\omega|_{-2}=-2/3\), \(\partial_s\log(\omega/4)|_0=-\pi^2/64\), and \eqref{eq:Ueq} gives (4).
The leading term \(c_p+2\sim\tfrac32\pi^2\varrho\) is an instance of the critical-preperiodicity scaling of Eckmann and Epstein \cite{EEmand}, since the critical point of \(y\mapsto y^2-2\) lands on the repelling fixed point \(2\).
The first relative correction and the intercept \(C_c\) are the additions here.
This center is the closest to \(-2\).
Between \(-2\) and it, \(\omega(c)^m\mathcal K_{\varphi_c}(\varphi_c(1))\) has derivative \(\omega(c)^m(4/3+O(m4^{-p}))\), whereas \(\mathcal K_{\varphi_c}(0)\) has bounded derivative, and all intermediate Koenigs arguments stay in the extension neighborhood.
So the two targets meet only once.
For \(c<-2\) the critical orbit escapes.

\emph{The series \eqref{eq:Pk}.}
Differentiate \(\mathcal K_\varphi(x)=\omega_\varphi\mathcal K_\varphi(\sigma_\varphi(x))\) at fixed \(x=-\cos\theta\).
The forcing is \(\dot\omega\theta^2/8-\theta k(-\cos(\theta/2))/\sin\theta\), where \(k(-\cos(\theta/2))/\sin\theta=(H_k/2)\cot(\theta/2)-\mathsf c\sin\theta\) and \(\dot\omega/8+H_k/12+\mathsf c=0\).
The Taylor coefficients of \(P_k(-\cos\theta)\) of orders \(0\) and \(2\) are \(H_k/3\) and \(H_k/18\), by the normalization at \(\beta_\varphi\).
Subtracting them and iterating the recurrence gives \eqref{eq:Pk}, since the residual is \(O(\theta^4)\) and each step halves the angle.

\emph{The relation \eqref{eq:intercept}.}
Put \(\mathsf f(\theta)=1-\theta^2/12-(\theta/2)\cot(\theta/2)\), \(\mathsf g(\theta)=\theta\sin\theta-\theta^2\), \(\mathcal F(\theta)=\sum_j4^j\mathsf f(2^{-j}\theta)\) and \(\mathcal S(\theta)=\sum_j4^j\mathsf g(2^{-j}\theta)\).
With \(H=h_1(1)=3\pi^2/32\) and \(\theta_0=\pi/2\), \eqref{eq:Pk} gives \(P_{e_2}(0)=1/3+\theta_0^2/18+\mathcal F(\theta_0)\) and \(P_{h_1}'(0)=H(\theta_0/9+\mathcal F'(\theta_0))+\mathcal S'(\theta_0)/8\).
Substituting in the formulas for \(C_\alpha\) and \(C_\delta\) gives \(C_\delta-2C_\alpha=4/3+5\pi^2/6-12P_{e_2}(0)\), which is \eqref{eq:intercept}.
\end{proof}

The relation \eqref{eq:intercept} shows that \(\Q(\pi,C_\alpha,C_\delta,C_c)=\Q\bigl(\pi,\mathcal F(\pi/2),H\mathcal F'(\pi/2)+\mathcal S'(\pi/2)/8\bigr)\).
Two dyadic evaluations therefore suffice.

\begin{remark}[Second-order coefficients]\label{re:secondorder}
The coefficients of \(p\varrho^2\) and \(\varrho^2\) also have exact convergent specifications.
Write \(A(s)/A_0=1+r_1s+r_2s^2+\dots\), \(\ell(s)=\ell_1s+\ell_2s^2+\dots\) and \(D_e/\kappa=1+u_1s+b_1y+d_{20}s^2+d_{11}sy+\dots\), the coefficient of \(y^2\) being zero.
Expanding \eqref{eq:Ueq} and \eqref{eq:YX} gives the full coefficients of \(t^2\):
\[
 Y\colon\ r_1^2-r_2+\ell_2m-\tfrac12\ell_1^2m^2,\qquad X\colon\ d_{20}+(d_{11}+u_1\ell_1+2\ell_2)m+b_1\ell_1m^2 .
\]
With \(\mathcal T_{ij}=[s^iy^j]\mathcal T\), the evaluation \(\mathcal E(k)=k(1)\) and \(\mathcal Q=I-e_2\mathcal E\),
\[
 d_{20}=\frac{\mathcal E(\mathcal T_{20}e_2+\mathcal T_{10}\mathcal Q\mathcal T_{10}e_2/\kappa)}\kappa,\qquad
 d_{11}=\frac{\mathcal E(\mathcal T_{11}e_2+(\mathcal T_{10}\mathcal Q\mathcal T_{01}+\mathcal T_{01}\mathcal Q\mathcal T_{10})e_2/\kappa)}\kappa,
\]
by matching \(\mathcal Tk=D_ek\) with the eigenfunction normalized at \(1\).
The coefficients \(r_2,\ell_2\) come from the second-order solution of \eqref{eq:chebsys}, and the Koenigs jets from the normally convergent inverse-iterate series.
In \(\varrho\) the coefficients of \(p\varrho^2\) and \(\varrho^2\) in \(Y\) and \(X\) are
\[
\begin{gathered}
 Y_1=256(\ell_2+2\ell_1^2),\qquad Y_0=256(r_1^2-r_2-2\ell_2-2\ell_1^2),\\
 X_1=256(d_{11}+u_1\ell_1+2\ell_2-4b_1\ell_1),\\
 X_0=256(d_{20}-2(d_{11}+u_1\ell_1+2\ell_2)+4b_1\ell_1),
\end{gathered}
\]
Floating-point evaluation of the Koenigs jets gives
\[
\begin{gathered}
 Y_1\approx114.746086871,\qquad Y_0\approx-166.312048535,\\
 X_1\approx26.280102614,\qquad X_0\approx-103.217437758,
\end{gathered}
\]
These are numerical values, not enclosures, and no proof uses them.
\end{remark}

\subsection{The exact radius on a fixed-period slice}\label{su:radius}

For fixed \(m\) the expansion in \(\varrho\) is the restriction of \eqref{eq:YX} to the line \(z=mt\), \(t=16\varrho\).
These are different one-variable germs for different \(m\), and each has its own radius.

\begin{theorem}\label{th:radius}
For all sufficiently large \(m\), let \(s_m\) be the small positive root of \(1+ms_m\ell'(s_m)=0\).
The Taylor series in \(\varrho\) of \(Y\) and of \(X\) on the slice \(p=m+2\) both have radius
\[
 R_m=\frac{s_m\exp(m\ell(s_m))}{16}\sim\frac{-1}{16\,\eul\,\ell_1m},\qquad \ell_1=-\frac14\Bigl(1+\frac{\pi^2}{16}\Bigr).
\]
Each of the two series has its only singularity on the circle of convergence at the common simple fold \(\varrho=R_m\), and both series converge absolutely on that circle, with coefficients \(O(R_m^{-n}n^{-3/2})\).
\end{theorem}

\begin{proof}
Put \(\eta=1/m\), \(\mathsf q=ms\) and \(z=mt\).
The inverse equation becomes \(z=\Phi_\eta(\mathsf q)=\mathsf q\exp(\ell(\eta\mathsf q)/\eta)\), with \(\Phi_0(\mathsf q)=\mathsf q\eul^{\ell_1\mathsf q}\).
The quotient is analytic at \(\eta=0\) for \(\mathsf q\) bounded.
The inverse \(\mathsf q_0(z)=W(\ell_1z)/\ell_1\), on the principal branch, has a unique nearest branch point \(z_*=-1/(\eul\ell_1)\), from the simple zero of \(\Phi_0'\) at \(\mathsf q_*=-1/\ell_1\) \cite{Corless}.
Its Taylor series has nonnegative coefficients by Lagrange inversion and converges to \(\mathsf q_*\) at \(z_*\), so \(|\mathsf q_0(z)|\le\mathsf q_*\) for \(|z|\le z_*\).
The principal branch is holomorphic through every point of \(|z|=z_*\) other than \(z_*\), and has a square-root chart near \(z_*\).
Fix a small disk \(\Delta\) of radius \(r_\Delta\) about \(z_*\), and take \(\epsilon<r_\Delta\).
Let \(\mathcal C\) be the closed disk \(|z|\le z_*+\epsilon\) with \(\Delta\) removed.
Since \(\epsilon<r_\Delta\), it avoids the cut \([z_*,\infty)\) of the principal branch.
On the compact set \(\mathcal C\) the principal branch is defined and \(\Phi_0'(\mathsf q_0)\) is bounded away from zero, so the implicit function theorem gives a persisting inverse for small \(\eta\).
Near \(z_*\) the simple critical point \(\mathsf q_\eta\) of \(\Phi_\eta\) varies analytically and is real, and \(\Phi_\eta(\mathsf q)-\Phi_\eta(\mathsf q_\eta)=(\mathsf q-\mathsf q_\eta)^2\mathcal G_\eta(\mathsf q)\) with \(\mathcal G_\eta(\mathsf q_\eta)\ne0\).
This gives a square-root inverse on a neighborhood of \(\overline\Delta\) slit along the real ray starting at the perturbed real critical value \(z_\eta=\Phi_\eta(\mathsf q_\eta)\).
Its branch is fixed by the overlap with \(\mathcal C\), and the two inverses glue.
So the inverse is analytic on \(|z|<z_\eta\), it is analytic at every other point of \(|z|=z_\eta\), and it has a square-root singularity at \(z_\eta\).

For \(Y\) the outer function is \(\exp(\ell(\eta\mathsf q)/\eta)A_0/A(\eta\mathsf q)\), whose \(\mathsf q\)-derivative at \(\mathsf q_*\) for \(\eta=0\) is \(\ell_1\eul^{\ell_1\mathsf q_*}\ne0\).
For \(X\) it is \(\exp(2\ell(\eta\mathsf q)/\eta)D_e(\eta\mathsf q,\mathsf q)/\kappa\).
The eigenvalue continues on a neighborhood of \(|\mathsf q|\le\mathsf q_*\) for small \(\eta\), since \(\mathcal T(0,\mathsf q)\) has rank one with eigenvalue \(\kappa(1+b_1\mathsf q)\), bounded away from zero because \(|b_1|\mathsf q_*<1\).
The operator \eqref{eq:chebT} is affine in its second variable, so a locally uniform Riesz projection completes the continuation.
The \(\mathsf q\)-derivative at \(\mathsf q_*\) is \((2\ell_1-b_1)\eul^{2\ell_1\mathsf q_*}\ne0\).
So neither branch cancels the fold.
With \(z=16m\varrho\) and \(\mathsf q_\eta=ms_m\) this gives the radius.
Singularity analysis of a square-root singularity on a slit neighborhood gives the coefficient bound \cite{FO}.
\end{proof}

The argument is asymptotic in \(m\).
At \(m=0,1,2\) the radius is given by Theorem~\ref{th:smallperiods} below.

\subsection{Small periods}\label{su:smallperiods}

For every fixed period there is a lower bound for both radii, on the quadratic slice \(d=2\).
The proof, in Appendix~\ref{ap:small}, writes the return in the inverse root profile, where the period enters only through one scalar factor.
This gives a holomorphic self-map of a fixed ball, uniformly for every fixed \(m\).

Recall \(\varrho=t/16\), and that \(X\) and \(Y\) restricted to the slice are the germs of Section~\ref{su:radius}.

\begin{proposition}\label{pr:smallperiodlower}
For each fixed \(m=p-2\ge0\), put \(\theta_m=\min(1,3/(m+1))\).
The Taylor radii in \(\varrho\) of both marked normalized readouts strictly exceed
\[
 \frac{.0206\,\theta_m}{16}\,\frac{3.65^{m+1}}{4^m} .
\]
For \(p\ge4\) both series converge absolutely at the physical parameter \(\varrho=4^{-p}\), where the marked profile gives the stated real return.
\end{proposition}

Appendix~\ref{ap:small} also gives a shape coordinate in the free spatial scale and a sufficient criterion for the exact radius (Propositions~\ref{pr:freeslice} and~\ref{pr:bentfold}).
At periods three and four this criterion applies, and it gives the exact radii.
At period two the nearest singularities are not real, and a separate argument locates them.
Let \(t_m(u)\) denote the value of \(t=16\varrho\) at the free scale \(u=-a\) on the analytic continuation of the marked shape branch, as in Proposition~\ref{pr:freeslice}.

\begin{theorem}\label{th:smallperiods}
\begin{enumerate}
\item For \(m=1\) and \(m=2\) put \(u(z)=rz/(1+b(1-z))\), with \((r,b)=(.412,.30)\) and \((r,b)=(.340,.35)\), respectively.
The marked shape and its marked eigenvector continue holomorphically along \(u\) to a neighborhood of the closed unit disk in \(z\).
The function \(\Xi_m=t_m\circ u\) has exactly one critical point \(z_m\) in \([.999412211620,.999412211660]\) for \(m=1\), and in \([.999415277185,.999415277225]\) for \(m=2\).
On the slice \(p=m+2\) the Taylor radii in \(\varrho\) of \(X\) and of \(Y\) both equal \(\Xi_m(z_m)/16\), and each of the two readouts has a square-root singularity at \(\varrho=\Xi_m(z_m)/16\).
These radii lie within \(10^{-15}\) of \(.040126487601046\) for \(p=3\) and of \(.026790322326210\) for \(p=4\).
In particular both series converge absolutely at the physical parameter \(\varrho=4^{-3}\) of period three.
\item For \(m=0\) let \(s_f\) be the critical value of Proposition~\ref{pr:localfold} with \(\Im s_f>0\).
On the slice \(p=2\) the Taylor radii in \(\varrho\) of \(X\) and of \(Y\) both equal \(|s_f|/16\), which lies within \(10^{-16}\) of \(.06160144069823652\).
Each of the two readouts has exactly two singularities on its circle of convergence, at \(\varrho=s_f/16\) and \(\varrho=\overline{s_f}/16\), and both are square-root singularities.
Both readouts continue analytically along the real segment from \(\varrho=0\) to the physical parameter \(\varrho=1/16\).
\end{enumerate}
\end{theorem}

The proof is in Appendix~\ref{ap:small}, and it is computer-assisted.
It constructs the shape and the eigenvector on the whole disk in \(z\), with a bound for the inverse of the derivative that holds at every point of the disk, which excludes singularities of the constructed families on that disk.
The fold is then located by Proposition~\ref{pr:bentfold}.
For period two, Appendix~\ref{ap:small} first validates a conjugate pair of folds of a split form of the equations near an explicit complex scale (Proposition~\ref{pr:localfold}).
The proof of part~(2) then continues the marked shape and its marked eigenvector on a disk of a new parameter whose image in the free scale reaches these folds.
It uses one chart on a moving pair of spatial disks, a right inverse of the derivative on the whole parameter disk obtained from boundary estimates alone, and an argument-principle count on the boundary of the parameter disk.
The finite inequalities of this proof are verified by a computer-assisted computation in ball arithmetic (Computer-assisted Proposition~\ref{pr:ptcert}).
Since \(|s_f|/16<1/16\), the physical parameter of period two lies outside the disk of convergence, and the series in \(\varrho\) diverge there.
\section{The Borel plane at large order}\label{se:borel}

This section studies the expansions in \(1/d\) of Section~\ref{se:large} through their Borel transforms.
Theorem~\ref{th:allorders} bounds the coefficients by a factorial, so the Borel transforms converge near the origin.
The question is where they are singular, and whether the series can be summed back to the physical functions.

Section~\ref{su:borel} defines a Borel distribution through the logarithmic domain and records its general properties.
Section~\ref{su:profilesum} shows that the profile series has no ordinary directional Borel sum in any fixed \(C^k\) norm.
Evaluated at a fixed point, a hypothetical sum continues into the complex inner layer, where it grows at points approaching the limiting critical point.
The rest of the section concerns the scalars \(q\), \(q^{-1}\) and \(\delta\).
Theorem~\ref{th:stokes} locates the first singularity of their Borel transforms at \(t_*=\pi^2/(-\log q_\infty)\), shows that it is a simple pole together with a logarithmic branch, and concludes that none of the three series is Borel summable in the positive direction.
Section~\ref{su:cylinder} summarizes the continuation of the transforms up to \(t_*\) by finite Abel cylinders, which is carried out in Appendix~\ref{ap:cylinder}.
Section~\ref{su:lateral} expresses the discontinuity at \(t_*\) by one coefficient of the limiting problem, through a transfer by the first vertical period of the model flow.
Section~\ref{su:residuebounds} lists the bounds that show that this coefficient has nonzero imaginary part.
They come from a computer-assisted construction of the limiting return and two analytic estimates, given in Appendix~\ref{ap:root}.
Section~\ref{su:stokesproof} completes the proof and continues the transforms along both banks of the positive axis.
Section~\ref{su:sheets} determines every singular coefficient on the banks, the singular set of the scales on every sheet, and the singular set of \(\delta\) over all continuations, which is the lattice \(t_*\Z+it_\delta\Z\).
Section~\ref{su:sharp} uses the same coefficient to find the edge of the complex domain of Theorem~\ref{th:logdomain} at large modulus.

Throughout, \(\nu=1/d\) and \(A=2\nu L\) as in Section~\ref{se:large}.
Limits as \(d\to\infty\) carry the subscript \(\infty\): \(q_\infty\), \(\delta_\infty\) and \(L_\infty=-\log q_\infty\).
By Theorem~\ref{th:first}, \(L=L_\infty+L_1\nu+O(\nu^2)\) with \(L_1=-q_1/q_\infty\).

\subsection{The Borel transform of the scalars}\label{su:borel}

We return to the final branch of Section~\ref{se:large}.
The Borel transform of its scalars is defined through the logarithmic domain of Theorem~\ref{th:logdomain}.
Some of its properties use the curve \(\mathcal M\) of Section~\ref{su:fit} to carry information from order one.

For \(\phi=\delta,q,q^{-1}\) let \(\phi_\infty\) be its limit and \(\Phi(d)=\phi(d)-\phi_\infty\), a function of the order.
Write \(\phi=\phi_\infty+\sum_{n\ge1}\phi_n\nu^n\) formally.
By \eqref{eq:factorial} the Borel germ
\[
 \mathsf b_\phi(t)=\sum_{n\ge1}\phi_n\frac{t^{n-1}}{(n-1)!}
\]
converges near \(t=0\).

\begin{theorem}\label{th:borel}
For each \(\phi=\delta,q,q^{-1}\) there is a real distribution \(\mathcal T_\phi\), supported on \([0,\infty)\), of order at most \(C(1+R)\) on \((-1,R)\), defined from the continued function \(\Phi\), with the following properties.
\begin{enumerate}
\item Near \(0\), \(\mathcal T_\phi\) is the zero extension from the right of \(\mathsf b_\phi\).
\item For every smooth compactly supported \(\chi\) equal to one near \([0,r]\), \(r>0\), and every \(0<a<r\),
\(\Phi(x)=\langle\mathcal T_\phi,\chi(t)\eul^{-xt}\rangle+O_{a,\chi}(\eul^{-ax})\) as \(x\to+\infty\).
\item If \(\Phi\) is \(O(\eul^{-ax})\) on the positive axis, then \(\mathcal T_\phi\) vanishes on \((-\infty,a)\).
\item The support of \(\mathcal T_\phi\) is unbounded.
\item The function \(\phi\) is not algebraic over \(\R(d)\) on the final branch.
\item The function \(\phi\) is the Laplace integral of a continuation of \(\mathsf b_\phi\) analytic near \([0,\infty)\) with at most exponential growth if and only if \(\mathcal T_\phi\) is the zero extension of such a density.
\end{enumerate}
\end{theorem}

\begin{proof}
Use the upward contour \(\Gamma\colon z=K_0+D_0\log(2+\sqrt{1+y^2})+iy\), \(y\in\R\), inside the domain of Theorem~\ref{th:logdomain} together with its right side, choosing \(D_0\) and then \(K_0\) large.
Define
\[
 \langle\mathcal T_\phi,\psi\rangle=\frac1{2\pi i}\int_\Gamma\Phi(z)\int_\R\eul^{zt}\psi(t)\,dt\,dz .
\]
For a test function supported below \(R\), integration by parts \(m\) times bounds the inner integral by \(|z|^{-m}\eul^{R\Re z}\|\psi^{(m)}\|_1\), and \(\eul^{R\Re z}\le C|z|^{D_0R}\) on \(\Gamma\).
With \(\Phi=O(1/|z|)\), any \(m>D_0\max(R,0)+2\) suffices, which gives the order bound.
Reflection gives reality.
Shifting the contour to the right by a constant tending to infinity shows that \(\mathcal T_\phi\) vanishes on test functions supported in \((-\infty,0)\).

For (2) put \(J_x(z)=\int\eul^{(z-x)t}\chi(t)\,dt\) and compare with \(1/(x-z)\), whose integral against \(\Phi\) over \(\Gamma\) is \(\Phi(x)\) by closing to the right.
Integration by parts gives \(J_x(z)-1/(x-z)=\bigl(\int\eul^{(z-x)t}\chi'(t)\,dt-1\bigr)/(x-z)\).
The part of \(\chi'\) on the negative axis has integral one, so its contribution is entire in \(z\) and vanishes on closing to the right.
For the positive part integrate by parts further.
On \(\Gamma\), \(|z-x|\gtrsim x+|y|\), and the numerator is at most \(C_m|z-x|^{-m}\eul^{-rx}\eul^{R\Re z}\).

For (3), if \(\Phi=O(\eul^{-ax})\) on the axis, then \(\eul^{az}\Phi(z)/(1+z)^m\) is bounded on \(\Gamma\) and on the axis for \(m>D_0a+2\), hence between them by the Phragm\'en--Lindel\"of principle.
Shifting the contour with this bound shows that \(\mathcal T_\phi\) vanishes below \(a\).

For (1) take a cutoff \(\mathsf h\) of \(\mathsf b_\phi\), equal to it near \(0\), supported in its disk of convergence on the right, and zero on the left.
Its Laplace transform is \(O(1/|z|)\) on the right half-plane, and its distribution by the contour formula is \(\mathsf h\), by deformation to a vertical line and Fourier inversion.
Its Laplace transform has the same factorial expansion as \(\Phi\), since the Taylor remainder of degree \(N-1\) of \(\mathsf h\) is at most \(CA_0^Nt^N\) on the whole ray.
Optimal truncation makes the difference from \(\Phi\) exponentially small, and (3) gives (1).

For (4), if the support were bounded, a cutoff covering it would represent \(\Phi\) up to a flat error by an entire function of \(d\).
Pairings with longer cutoffs are identical, and on the logarithmic contour the pairing is polynomially bounded, using left cutoffs of width \(1/(1+|z|)\).
Dividing by a power of \(1+z\) and applying the following harmonic measure argument identifies \(\phi\) with an entire function of \(d\), contrary to the singularity at order one.
Pull back by \(z=w+D'\log(1+w)+K'\) to the right half-plane and normalize the bound to one.
In the disk \(|w|<2R\) in the right half-plane slit along \([R,3R/2]\), the harmonic measure of the slit at a fixed \(w_0>0\) is at least \(cw_0/R\).
If a bounded function on the logarithmic domain is \(O_a(\eul^{-ax})\) on the positive axis for every \(a\), the two-constants theorem with the bound \(C_a\eul^{-aR}\) on the slit gives \(\log|\cdot|\le-cw_0a\) at \(w_0\) for every \(a\), so the function vanishes.

For (5), an algebraic identity would propagate along the curve \(\mathcal M\) to order one.
There \(\delta-2\sim1/u\) and \(q\sim(d-1)\log(1/(d-1))\), by Theorem~\ref{th:cel} and Section~\ref{su:fit}.
Neither is compatible with a Puiseux expansion in \(d-1\), and \(q^{-1}\) is algebraic exactly when \(q\) is.

For (6), in the forward direction use Fourier inversion on a vertical line right of the growth rate.
In the reverse direction (2) gives a difference flat at all exponential rates and bounded on a far logarithmic domain, which vanishes by the harmonic measure argument.
\end{proof}

A finite Borel radius implies exact Gevrey order one and divergence of the scalar series, by the Cauchy--Hadamard formula.
Theorem~\ref{th:stokes} below shows that the radius is finite for all three scalars.
It cannot be found from the results of Section~\ref{se:large} alone.
Unbounded distributional support does not imply finite radius.
For example \(1/(d+1)\) has density \(\eul^{-t}\), and adding \(\eul^{-ad}/(d+1)\) with \(a>0\) changes no coefficient and preserves the conclusions of Theorems~\ref{th:allorders} and~\ref{th:logdomain} for a scalar, while adding a translated density from \(a\).
Adding \(\eul^{-ad}\) on a narrow logarithmic domain adds a point mass at \(a\).
These examples are not solutions of the doubling equations.
They show that factorial remainders and logarithmic continuation alone cannot identify the sum or the singularities.
The dynamics must supply this information, and the rest of this section, with Appendices~\ref{ap:cylinder} and~\ref{ap:root}, extracts it.

\subsection{The profile series}\label{su:profilesum}

For an integer \(k\ge0\) put \(X_k=C^k([0,1];\C)\).
By Theorem~\ref{th:allorders}, for \(d\) larger than a bound depending on \(k\), the profile \(H_d\) has the expansion \(\sum_jH_j\nu^j\) in \(X_k\) with the remainders \eqref{eq:factorial}.
The coefficients \(H_j\) do not depend on \(k\), since convergence in \(X_k\) implies uniform convergence.
So the Borel germ \(\mathsf B(t)=\sum_{j\ge1}H_jt^{j-1}/(j-1)!\) converges in \(X_k\) near \(t=0\).
An \emph{ordinary directional Borel--Laplace sum} of the series in \(X_k\), in a direction \(|\theta|<\pi/2\), is
\[
 H_0+\int_0^{\eul^{i\theta}\infty}\eul^{-dt}\,\mathsf B(t)\,dt ,
\]
whenever \(\mathsf B\) continues analytically as an \(X_k\)-valued function along the ray \(\eul^{i\theta}[0,\infty)\) with at most exponential growth, for those \(d\) for which the integral converges in norm.
Write \(c_d\) for the zero of \(E_d\) and \(c_\infty\) for its limit, as in Proposition~\ref{pr:limit}.

\begin{theorem}\label{th:profilesum}
Fix \(k\ge0\).
\begin{enumerate}
\item In no direction \(|\theta|<\pi/2\) does the formal profile series \(\sum_jH_j\nu^j\) have an ordinary directional Borel--Laplace sum in \(X_k\).
\item Every coefficient \(H_j\) vanishes at \(c_\infty\).
On the final branch of Remark~\ref{re:final}, \(H_d(c_\infty)>0\) except on a discrete set of orders.
\end{enumerate}
\end{theorem}

Part~(1) contains the statement that no such sum, and no \(X_k\)-valued holomorphic continuation of one, agrees with \(H_d\) on an open interval of orders of the final branch.
Part~(2) gives an elementary second reason for that weaker statement.
Evaluation at \(c_\infty\) is a bounded functional on \(X_k\), and it maps \(\mathsf B\) to the zero germ.
So it would map any sum, and any continuation of one, to zero, by the identity theorem, whereas \(H_d(c_\infty)\ne0\).
The theorem says nothing about the return \(G\), the profile on compact parts of the wings, or the scalars.

The proof of (1) evaluates a hypothetical sum at points \(x>c_\infty\).
For fixed \(x\) the evaluation is a scalar sum built from the clocks of Appendix~\ref{ap:cylinder}.
Along a ray just beyond the imaginary direction it continues into the complex inner layer, where the clock has large negative real part.
At orders of modulus comparable to \((x-c_\infty)^{-2}\) it grows exponentially, against the common norm bound.
A stationary flat profile times a convergent scalar series would have ordinary sums, so the logarithmic time of the unfolded square is essential.

\begin{proof}
\emph{Part (1).}
The inclusion \(X_k\to X_0\) is continuous and commutes with the Laplace integral, so it suffices to take \(k=0\).
Evaluation at \(1\) maps the profile series to that of \(q\), since \(H_d(1)=q\).
An \(X_0\)-valued continuation of \(\mathsf B\) along the positive ray would continue \(\mathsf b_q\) there, contrary to Theorem~\ref{th:stokes} below.
The coefficients \(H_j\) are real, so complex conjugation maps a sum in the direction \(\theta\) to one in the direction \(-\theta\).
It remains to exclude \(0<\theta<\pi/2\).

Suppose that \(S\) is such a sum, with the majorant \(\|\mathsf B(t)\|\le C\eul^{K|t|}\) on the ray.
Fix \(0<\epsilon_1<\min(\theta,1/10)\), put \(\theta_1=\pi/2+\epsilon_1\), and consider the orders \(d=D\eul^{-i\theta_1}\), \(D>0\).
Since \(\cos(\theta_1-\theta)>0\), integration of the majorant gives \(\|S(d)-H_0\|_\infty\le C/(D\cos(\theta_1-\theta)-K)\) for large \(D\).

We use the matched normal form and the model chart of Appendix~\ref{ap:cylinder} on the right arm, with the projected sectorial data of Step~4 of the proof of Proposition~\ref{pr:cylinder} and no spectral equation.
On our ray \(L=L_\infty+O(D^{-1})\), \(A=2L/d\), \(B=b+O(D^{-1})\) and \(c=c_\infty+O(D^{-1})\).
Let \(\mathsf U\) be the clock of the infinite vertical band about \(\Re z=R\), normalized by \(\mathsf U(R)=R\).
By Lemma~\ref{le:cylinder} and Step~4, \(|\mathsf U'-1|<\eta\) on the band \(|\Re z-R|<5\), for any prescribed \(\eta>0\), after taking \(R\) and then \(D\) large.
Extend \(\mathsf U\) along chains of local lifts by the Abel rule, as follows.
Choose a chain of local forward or inverse lifts ending in \(|\Re z-R|<2\).
Its fixed step count defines a holomorphic expression near each parameter value.
Any two admissible landings on the same lifted orbit agree after correcting by their signed step counts, since all the intervening steps stay in the wider band \(|\Re z-R|<5\) by monotone real progress, and the Abel identity applies there.
The empty chain is allowed when the point starts in the band.
For \(x\) on the right arm let \(z=Z_A(u)\), with \(u\) the matched coordinate of \(x\), and put
\[
 P(d,x)=\exp\bigl\{\log q-2L\bigl[\mathsf U(z)-\mathsf U(z_b)+m\bigr]\bigr\},
\]
where \(z_b\) is the model time of \(G^{\circ2m}(1)\) in the entry band.
On the physical real branch the same formula with the physical relative clock \(W\) gives \(H_d(x)\), by \eqref{eq:JW} and \(H\circ G^{\circ2}=q^2H\).

\emph{Identification for fixed \(x\).}
Fix \(x>c_\infty\) close to \(c_\infty\).
At \(A=0\) finitely many inverse steps take its time to within \(2\) of \(R\), since \(\mathsf f(z)=z+1+O(1/z)\) on the positive axis.
These operations are analytic in the data and in \(A\) near the limit.
So \(P(\cdot,x)\) adds one relative clock readout on fixed compacta to the projected equations.
Take slopes on either side of \(h=-\cot\theta\), as in Steps~3 and~4.
The limiting landing and base are real, so they belong to all these bands, and the comparison of Step~3 on common Taylor disks preserves every coefficient.
Hence \(P(\cdot,x)\) is holomorphic, with Gevrey-one asymptotics, on a sector of opening greater than \(\pi\) about \(\arg\nu=\theta\).
For the physical readout, Lemma~\ref{le:physclock} compares the relative values at the landing and base to those of the same finite cylinders with error \(O(\eul^{-\gamma n})\) on the real ray. Transporting the comparison by the finite Abel chain preserves that error. Taking \(n=\lfloor c_1/|A|\rfloor\) for small fixed \(c_1>0\), the finite-cylinder comparison and common Taylor disks of Steps~3 and~4 give the same formal coefficients for the sectorial and physical readouts. Uniqueness of the physical expansion identifies those coefficients as \(H_j(x)\).
The inversion of Step~4 identifies \(P(\cdot,x)\) with the directional Laplace integral of the scalar germ \(\sum_jH_j(x)t^{j-1}/(j-1)!\), which is the evaluation of \(\mathsf B\) at \(x\).
Along \(\arg\nu=\theta_1\) the argument of \((1-ih')A\) lies strictly between \(0\) and \(\pi\) for every slope \(h'\) between \(h\) and \(0\), because \(\epsilon_1<\theta\).
So by Step~4 the vertical band \(h'=0\) gives the same relative clocks there.
Evaluation at \(x\) commutes with the norm-convergent integral, so \(S(d)(x)=P(d,x)\) on the ray for \(D\) larger than a bound depending on \(x\).

\emph{Continuation into the inner layer.}
Put \(\Upsilon(r)=\eul^{-i\theta_1}\log(1+r\eul^{i\theta_1})\) for \(r\ge0\).
Since \(\Upsilon'(r)=1/(1+r\eul^{i\theta_1})\), the imaginary part of \(\Upsilon\) decreases strictly for \(r>0\).
Its real part increases up to \(r=-1/\cos\theta_1\), then decreases to \(-\infty\).
It stays below \(\theta_1+|\cos\theta_1||\log\sin\theta_1|<2\), since \(|1+r\eul^{i\theta_1}|\ge\sin\theta_1\).
Choose \(r_*\) with \(\Re\Upsilon(r_*)=-1\), and \(\eta\) with \(\eta(1+|\Upsilon(r_*)|)<1/8\).

Let \(s=x-c_\infty>0\) be small, and decrease \(D\) from \(\infty\) to \(D_s=2L_\infty/(bs^2r_*)\).
Write \(r=2L_\infty/(Dbs^2)\) and \(\zeta=4L_\infty z/D\).
Then \(D^{-1}=O(s^2)\), \(u=s+O(s^2)\) and \(A/(Bu^2)=r\eul^{i\theta_1}(1+O(s))\), so
\[
 \zeta=\Upsilon(r)+O(sr)
\]
uniformly, the logarithm staying on a compact segment that misses its cut.
The nonzero poles of the model chart lie at \(\zeta=2\pi ijL_\infty\eul^{-i\theta_1}/L\), \(j\ne0\), outside \(|\Re\zeta|\le3\) for large \(D\), since \(2\pi\sin\theta_1>6\).
In the strip cut along the nonpositive real axis we use the square root continued from the right arm.
There \(|\mathsf p_A(z)|^2=O(1/|z|)\) near \(0\) and \(O(D^{-1})\) on bounded scaled sets away from the poles.
On unit neighborhoods in these regions the forward and inverse steps are \(\pm1+O(|\mathsf p_A(z)|^2)\).
Indeed \eqref{eq:matched} bounds the spatial discrepancy by \(C|\mathsf p_A|^2|\mathsf p_A'|\), and \(\mathsf p_A''/\mathsf p_A'=-A-3B\mathsf p_A^2\) keeps \(|\mathsf p_A'|\) comparable on unit disks, so Rouch\'e's theorem about the time-one image gives the forward step and its inversion the inverse step.

For \(0<r\le r_0\), with \(r_0\) small, the starting real part is comparable to \(s^{-2}\).
Step backwards to the band.
While \(\Re z\ge R-3\), each step has error at most \(C/\Re z\), so the real part drops by at least \(1/2\) per step and the total imaginary drift is \(O(1+\log(1/s))\).
After multiplication by \(4L_\infty/D=O(r_0s^2)\) this is small, and the orbit stays in a small scaled disk by a first-exit argument.
For \(r_0\le r\le r_*\) the horizontal segments from \(\Upsilon(r)\) to the imaginary axis form a compact subset of the cut strip strictly below the real axis.
On a fixed thickening of it the error per step is \(O(D^{-1})\).
Move toward the band by forward steps from the left or inverse steps from the right.
At most \(CD\) steps cost \(O(1)\) of unscaled drift, so the orbit stays in the thickening.
Use the same local lift on a small overlap of the two ranges of \(r\).
The local expressions glue along the radial path by the chain rule above.
So \(P(\cdot,x)\) continues analytically along \(D\in[D_s,\infty)\).
This segment lies in the half-plane of \(S\) for small \(s\), so \(S(d)(x)=P(d,x)\) on it by the identity theorem.

\emph{Growth.}
At \(D=D_s\) let \(z'\) be the landing in the band.
The signed step count differs from \(z-z'\) by \(O(1)\), so integrating \(|\mathsf U'-1|<\eta\) gives \(|\mathsf U(z)-z|\le O(1)+\eta|z'-R|\).
Here \(\Re z=(D_s/4L_\infty)(-1+O(s))\) and \(|z'-R|\le(D_s/4L_\infty)(|\Upsilon(r_*)|+O(s))+O(1)\).
The choice of \(\eta\) gives \(\Re\mathsf U(z)\le-D_s/(8L_\infty)\) and \(\mathsf U(z)=O(D_s)\).
The base correction is bounded, and \(L-L_\infty=O(D_s^{-1})\) costs \(O(1)\) in the exponent.
Hence \(\log|S(d)(x)|=\log|P(d,x)|\ge D_s/4-O(1)\), with constants independent of \(s\).
As \(s\downarrow0\) this contradicts the bound \(\|S(d)\|_\infty\le\|H_0\|_\infty+C/(D_s\cos(\theta_1-\theta)-K)\).

\emph{Part (2).}
First, \(H_j(c_\infty)=0\) for every \(j\).
Fix \(j\) and put \(k'=j+1\).
Theorem~\ref{th:allorders} with \(N=1\) gives \(\|H_d\|_{C^{k'}[0,1]}\le C\) and \(|c_d-c_\infty|\le C/d\) for large \(d\).
The signed root \(E_d\) is real analytic near \([0,1]\) and has the single simple zero \(c_d\) there (Section~\ref{su:coords}).
So \(E_d(x)=(x-c_d)e_d(x)\) with \(e_d\) analytic and nonzero on \([0,1]\), and \(H_d=|x-c_d|^d|e_d(x)|^d\).
For \(d>k'\) every derivative of \(H_d\) of order at most \(k'-1\) vanishes at \(c_d\), including for nonintegral \(d\).
Taylor's formula at \(c_d\) gives
\[
 |H_d(c_\infty)|\le\frac{\|H_d^{(k')}\|_\infty}{k'!}|c_\infty-c_d|^{k'}\le Cd^{-k'} .
\]
Evaluation at \(c_\infty\) is continuous on \(C[0,1]\), so \(H_d(c_\infty)=\sum_{i\le j}H_i(c_\infty)\nu^i+O(\nu^{j+1})\).
Comparing the two estimates gives \(H_i(c_\infty)=0\) for \(i\le j\).

For the positivity, the curve \(\mathcal M\) of Section~\ref{su:fit} is a connected real analytic manifold carrying analytic doubling data.
The signed root depends analytically on the manifold coordinate, uniformly on a complex neighborhood of \([0,1]\), and its zero is simple.
By the analytic implicit function theorem the zero \(c\) is a real analytic function on \(\mathcal M\).
Near order one \(\mathcal M\) carries the germ of Theorem~\ref{th:cel}.
There \(E=f\) with \(f\) as in \eqref{eq:celf}, so \(\|E-(1-t)\|_\infty\le\cCEL(1+\|g\|_\infty)\to0\).
Since \(E(c)=0\), \(1-c\le\|E-(1-t)\|_\infty\), and \(c\to1\) at this end of \(\mathcal M\).
At the other end \(c\to c_\infty\), and \(c_\infty<1\) since \(H(c_\infty)=0<q_\infty=H(1)\) at the limit.
So \(c-c_\infty\) is a nonconstant real analytic function on the connected manifold \(\mathcal M\), and its zero set is discrete.
On the final branch the orders with \(c_d=c_\infty\) therefore form a discrete subset of the order interval.
At every other order \(H_d(c_\infty)=|E_d(c_\infty)|^d>0\).
\end{proof}

Even evaluation at a fixed spatial point can fail to be analytic in the order when the critical point passes through it.
If \(d_0\) is not an integer and the derivative of \(c\) in the order is nonzero at \(d_0\), the joint analytic signed root at \(x=c_{d_0}\) factors as \((d-d_0)a(d)\) with \(a(d_0)\ne0\).
Then \(H_d(c_{d_0})=|a(d)|^d\,|d-d_0|^d\), and \(|d-d_0|^d\) vanishes to the nonintegral order \(d_0\) at \(d_0\), since \((d-d_0)\log|d-d_0|\to0\).

\subsection{The first singularity of the scalar transforms}\label{su:stokes}

For \(\phi=q,q^{-1},\delta\) let \(\mathsf b_\phi\) be the Borel germ of Section~\ref{su:borel}.
We say that the series of \(\phi\) is \emph{Borel summable in the positive direction} if \(\mathsf b_\phi\) continues analytically to a neighborhood of \([0,\infty)\) with at most exponential growth there.
Put
\[
 t_*=\frac{\pi^2}{L_\infty},\qquad t_\delta=\frac{\pi\log\delta_\infty}{L_\infty}.
\]

\begin{theorem}\label{th:stokes}
\begin{enumerate}
\item One has \(2.9030240959<t_*<2.9030240961\) and \(t_\delta>t_*\).
\item The germs \(\mathsf b_q\) and \(\mathsf b_{q^{-1}}\) continue holomorphically to \(\C\setminus\bigl((-\infty,-t_*]\cup[t_*,\infty)\bigr)\), and \(\mathsf b_\delta\) continues holomorphically to the part of this set where \(|\Im t|<t_\delta\).
On \((-\infty,t_*)\) the distribution \(\mathcal T_\phi\) of Theorem~\ref{th:borel} is the zero extension from the right of \(\mathsf b_\phi\).
\item For each \(\phi\), on a disk about \(t_*\) slit along \([t_*,\infty)\),
\[
 \mathsf b_\phi(t)=\frac{R_\phi}{t-t_*}+B_\phi(t-t_*)\log(t_*-t)+D_\phi(t-t_*),
\]
with \(B_\phi\) and \(D_\phi\) holomorphic at \(0\), the logarithm real for \(t<t_*\), and \(R_\phi\) real.
The residues satisfy \(R_q<0\), \(R_\delta>0\) and \(R_{q^{-1}}>0\).
Moreover \(B_q(0)<0\), \(B_{q^{-1}}(0)>0\) and \(B_\delta(0)>0\).
\item The radius of convergence of \(\mathsf b_\phi\) is exactly \(t_*\).
None of the three series is Borel summable in the positive direction.
Each has exact Gevrey order one: there is no \(s<1\) with \(|\phi_n|\le CK^n(n!)^s\) for all \(n\).
\end{enumerate}
\end{theorem}

Part~(4) shows in particular that the Borel germs of \(q\) and \(q^{-1}\) have the same radius of convergence.
Part~(3) shows that the first nonzero Taylor coefficient of each \(B_\phi\) is its value at \(0\).
The theorem concerns the three scalars \(q\), \(q^{-1}\) and \(\delta\), and part (2) concerns the principal sheet.
Proposition~\ref{pr:banks} and Theorem~\ref{th:bankcoef} below continue both banks of the positive axis with all their singular coefficients.
Theorem~\ref{th:sheets} gives the singular set of the scales on every sheet, and of \(\delta\) on paths in the strip \(|\Im t|<t_\delta\), and Theorem~\ref{th:lattice} gives the singular set of \(\delta\) over all continuations.

The scale \(|\alpha|=\eul^{\nu L}\), with \(L=-\log q\), is a composite of \(q\), and its Borel transform inherits the first singularity.
As in Section~\ref{su:borel}, its Borel germ \(\mathsf b_{|\alpha|}\) is the shifted transform \(\sum_{n\ge1}a_nt^{n-1}/(n-1)!\) of the formal series \(1+\sum_{n\ge1}a_n\nu^n\) of \(|\alpha|\).

\begin{corollary}\label{co:alphaborel}
The Borel germ \(\mathsf b_{|\alpha|}\) has radius of convergence exactly \(t_*\), and
\[
 \mathsf b_{|\alpha|}(t)=-\frac{R_q}{q_\infty}\log(t_*-t)+O(1)\qquad(t\uparrow t_*).
\]
In particular the series of \(|\alpha|\) is not Borel summable in the positive direction.
\end{corollary}

\begin{proof}
Write \(S=t_*\), \(q_0=q_\infty\) and \(b=\mathsf b_q\).
Multiplication of series without constant term is convolution of their shifted Borel transforms.
The logarithmic series gives
\[
 \mathsf b_L=\sum_{j\ge1}\frac{(-1)^j}{jq_0^j}\,b^{*j}.
\]
This converges normally on compact subsets of \(|t|<S\).
Indeed, on a closed disk inside \(|t|<S\) on which \(|b|\le M\), the \(j\)-fold convolution is at most \(M^j|t|^{j-1}/(j-1)!\), by integration along segments.
To control the singularity, take real \(0<t<S\).
By Theorem~\ref{th:stokes}(3) near \(S\) and compactness away from \(S\), \(|b(s)|\le K/(S-s)\) on \([0,S)\).
Put \(M=\sup_{[0,S/2]}|b|\).
In the convolution simplex \(s_1+\dots+s_j=t\) at most one argument exceeds \(S/2\).
For \(j\ge2\) this gives
\[
 |b^{*j}(t)|\le M^j\frac{S^{j-1}}{(j-1)!}+jM^{j-1}\frac{S^{j-2}}{(j-2)!}\int_{S/2}^t|b(s)|\,ds ,
\]
with the integral read as zero for \(t\le S/2\).
The integral is \(O(1+|\log(S-t)|)\), and the factorials make the sum over \(j\ge2\) of the same order.
The term \(j=1\) is \(-b/q_0\), so Theorem~\ref{th:stokes}(3) gives
\[
 \mathsf b_L(t)=-\frac{R_q}{q_0(t-S)}+O\bigl(1+|\log(S-t)|\bigr).
\]

Multiplication by \(\nu\) integrates the shifted transform and contributes the old constant term \(L_\infty\).
So
\[
 U(t):=\mathsf b_{\nu L}(t)=L_\infty+\int_0^t\mathsf b_L(s)\,ds=-\frac{R_q}{q_0}\log(S-t)+O(1).
\]
Now \(\mathsf b_{|\alpha|}=\sum_{j\ge1}U^{*j}/j!\), again normally convergent on compact subsets of \(|t|<S\).
The same simplex bound applies to \(U\), which is integrable on \([0,S]\), and shows that the terms with \(j\ge2\) have a bounded total contribution on \([0,S)\).
Therefore \(\mathsf b_{|\alpha|}(t)=-(R_q/q_0)\log(S-t)+O(1)\) as \(t\uparrow S\).
Since \(R_q\ne0\), \(\mathsf b_{|\alpha|}\) is unbounded near \(S\).
So its Taylor radius is exactly \(S\), and it has no analytic continuation to a neighborhood of \([0,\infty)\).
\end{proof}

The corollary identifies the leading logarithmic divergence from inside the disk.
Proposition~\ref{pr:banks}(2) below gives the full local germ of \(\mathsf b_{|\alpha|}\) at \(t_*\).

The action \(t_*\) has a simple origin.
By Theorem~\ref{th:inner}, in the variable \(u\) of the centered square the profile is governed at leading order by the time \(\log(1+A/(bu^2))/(2A)\) of the flow \(\dot u=-Au-bu^3\).
Its first vertical period is \(i\pi/A\), and the square root changes arm on the way.
A lower Fourier mode \(\eul^{-2\pi iW}\) of a transition between clocks, translated down by \(i\pi/A\), acquires the factor \(\eul^{-2\pi^2/A}\).
In the order this is \(\eul^{-\pi^2d/L}\), which gives \(t_*\).
That the corresponding coefficient is nonzero is the content of Section~\ref{su:residuebounds} and Appendix~\ref{ap:root}.

\subsection{Finite Abel cylinders}\label{su:cylinder}

The proof of Theorem~\ref{th:allorders} approximates relative time on disks \(|A|<a/n\) of unspecified radius.
Appendix~\ref{ap:cylinder} replaces that radius by the height of a finite Abel cylinder, which reaches \(\pi/|A|\).
After a polynomial change matching the cubic jet and both outer fixed points, the centered square is compared with the time-one map of the flow \(\dot u=-Au-Bu^3\).
On a band of height approaching \(\pi/|A|\) in the time of the model flow, the return becomes a near-translation (Lemma~\ref{le:flight}).
A quasiconformal straightening gives approximate relative clocks on the band whose relative values agree to within \(O(\eul^{-\gamma n})\) for every \(\gamma<2\pi\) (Lemma~\ref{le:cylinder}), and on the positive axis they approximate the physical clock (Lemma~\ref{le:physclock}).
Inserting these clocks in the reconstruction rows and in the induced eigenvalue problem gives approximants in the order whose differences are exponentially small, and Cauchy inversion of the telescoping sum continues the Borel transforms.
The result is Proposition~\ref{pr:cylinder}.
Its part (1) is the truncated Laplace representation
\[
 \phi(x)=\phi_\infty+\int_0^s\eul^{-xt}\mathsf b_\phi(t)\,dt+O_s(\eul^{-sx})\qquad(0<s<t_*,\ x\to+\infty),
\]
and its part (2) gives the continuations of Theorem~\ref{th:stokes}(2).
Parts (3)--(5) give the lateral Borel--Laplace sums on sectors of opening greater than \(\pi\), both in the order and at fixed \(A\).
Part (6) says that the direct contribution of the eigenvalue problem to a jump at the first positive action vanishes.
So a jump of \(\delta\) at \(t_*\) must come through the matched return and scale.

\subsection{The lateral clocks at the first action}\label{su:lateral}

We now compare the lateral sums of Proposition~\ref{pr:cylinder} with the physical functions on the positive axis.
The comparison is made first at fixed real \(A\), where the lateral clocks differ from the straight clocks by Fourier series in \(\Theta_A=\eul^{-2\pi^2/A}\).

\emph{The horn coefficient.}
At \(d=\infty\) let \(W_-\) and \(W_+\) be the attracting times \(-J/(2L_\infty)\) on the left and right arms, normalized by \(W_-(0)=0\) and \(W_+(1)=1/2\).
They continue to the wings by Lemma~\ref{le:wings}, and \(W_+(G(x))=W_-(x)+1/2\) by \(H\circ G=q_\infty H\).
Let \(I=G^{-1}\) be the inverse branch of the limiting return at \(c_\infty\).
By the Epstein property of the limit \cite[\S2.6]{LS}, used in the proof of Theorem~\ref{th:inner}, \(I\) exchanges the half-planes univalently and \(I^{\circ2}\) is a univalent self-map of each half-plane.
Let \(\Psi\) be the repelling time of \(G^{\circ2}\) on each half-plane, that is, the Abel coordinate of \(I^{\circ2}\) normalized by \(\Psi(I^{\circ2}(x))=\Psi(x)-1\).
Near \(c_\infty\) the region \(\Im W_\pm<0\) is the lower half-plane on the left arm and the upper half-plane on the right arm, by \(W_\pm(c_\infty+t)\sim1/(2bt^2)\).
On the right arm, in this lower time overlap, \(\Psi-W_+\) is invariant under \(G^{\circ2}\), so it is a function of \(W_+\) of period one, and it is bounded as \(\Im W_+\to-\infty\).
Write
\begin{equation}\label{eq:horn}
 \Psi-W_+=\varkappa_++\sum_{k\ge1}\mathsf h_k\,\eul^{-2\pi ikW_+},\qquad\mathsf h=\mathsf h_1 .
\end{equation}
We call \(\mathsf h\) the \emph{horn coefficient}.
Lemma~\ref{le:halfstep} below shows that on the left arm the same expansion holds with \(W_-\) and coefficients \((-1)^k\mathsf h_k\).

\begin{lemma}\label{le:halfstep}
The two repelling times satisfy \(\Psi'(G(a))G'(a)=\Psi'(a)\), where the time at \(G(a)\) is the one in the half-plane containing \(G(a)\).
On the left arm, in the lower time overlap, \(\Psi-W_-=\varkappa_-+\sum_{k\ge1}(-1)^k\mathsf h_k\eul^{-2\pi ikW_-}\).
The same half-step relation holds at every small \(A\ge0\) and for nearby complex data: the reversing map sends the absolute clock of one arm to that of the other with time increment exactly \(1/2\).
\end{lemma}

\begin{proof}
The square of \(I\) attracts each half-plane into a vertical petal at \(c_\infty\).
To see this, compare a compact set with an orbit asymptotic to \(c_\infty+i/\sqrt{2bj}\) by the Schwarz--Pick lemma, so that iterates stay at bounded hyperbolic distance from it.
They tend to \(c_\infty\) in a closed angular subinterval of the half-plane.
In the inverse square coordinate \(Y=1/(2bt^2)\) the increments tend uniformly to \(-1\) there, so \(Y_j/j\to-1\), which is entry into the petal.
Taking a common iterate of two points proves injectivity of the continued time.
On the petals, remove the even terms of degrees two and four by a real local change.
The square has the form \(t-bt^3+O(t^5)\) and the reversing germ the form \(-t+a_3t^3+O(t^5)\), and the repelling time has the expansion \(Y+a\log(-Y)+C+o(1)\) with the same \(a\) on both sides.
So composition with the reversing germ changes the time by a quantity with a limit along inverse orbits, which is constant by invariance.
This gives the derivative identity on the petals, and analytic continuation gives it everywhere.
The map \(G\) takes the lower time overlap of the left arm to that of the right arm, with \(W_+(G(a))=W_-(a)+1/2\).
Substituting in \eqref{eq:horn} multiplies the \(k\)-th mode by \(\eul^{-\pi ik}=(-1)^k\).
At \(A\ge0\) the same argument applies to the absolute clocks, normalized by the multiplier: the reversing map has derivative \(-\eul^{-A/2}\) at the center, so it shifts the logarithmic time \(-\log|u|/A\) by \(1/2\) at the attracting end.
\end{proof}

\emph{Straight and lateral clocks.}
Let \(A>0\) be small and real, and let the data be near the limit, possibly complex.
On the half-plane \(\Re z\ge R/3\) of the chart of Lemma~\ref{le:flight}, for the sign \(\sigma\) of the arm, put
\[
 \mathsf B_{\sigma}(z)=\lim_{j\to\infty}\bigl(\mathsf f_{\sigma}^{\circ j}(z)-j\bigr),\qquad\mathsf U_\sigma=\mathsf B_\sigma-\mathsf B_\sigma(R)+R .
\]
The limit exists: \(|\mathsf p_A(z)|^2\le CA/(\eul^{2A\Re z}-1)\), so \(|\mathsf r|\le C/\Re z\), \(|\mathsf r|\le CA\eul^{-2A\Re z}\) for \(A\Re z\ge1\), and \(|\mathsf r'|\le C/(\Re z)^2\).
The product of derivatives along an orbit then differs from one by \(O(1/R)\), so \(|\mathsf B_\sigma'-1|\le C/R\).
By Lemma~\ref{le:physclock} these are the physical clocks up to constants.
Put \(P_A=\pi/A\).
The curve \(\eul^{2Az}-1\) winds once around \(0\) as \(z\) moves up by \(iP_A\) on this half-plane.
So the branch continued vertically satisfies \(\mathsf p_{\sigma}(z+iP_A)=\mathsf p_{-\sigma}(z)\), and
\begin{equation}\label{eq:shift}
 \mathsf U_\sigma(z+iP_A)=\mathsf U_{-\sigma}(z)+iP_A+d_{\sigma,A},\qquad d_{\sigma,A}=\mathsf B_{-\sigma}(R)-\mathsf B_\sigma(R).
\end{equation}
By Lemma~\ref{le:halfstep}, if \(z_G\) is the opposite-chart time of the image under the reversing map of \(\mathsf p_\sigma(R)\), then
\begin{equation}\label{eq:dsigma}
 d_{\sigma,A}=\tfrac12-\bigl(\mathsf U_{-\sigma}(z_G)-\mathsf U_{-\sigma}(R)\bigr),
\end{equation}
a bounded analytic function of the data with a finite limit \(d_{\sigma,0}\) as \(A\to0\).
No absolute logarithmic constant enters.

Let \(\theta>0\) be small, nonresonant for \(\delta\), and let \(h=-\cot\theta\).
The \emph{upper lateral clock} \(\mathsf V_\sigma\) is the clock of the sectorial solution of Proposition~\ref{pr:cylinder}(5) in the direction \(\theta\), evaluated at real \(A\).
Its seam can be deformed, by linear interpolation of real parts at each height and the comparison of Lemma~\ref{le:cylinder}, to the bent seam that runs along \(\Re z=R\) up to height \(P_A-Y\), bends to \(\Re z=-R\) by height \(P_A-Y/2\), and stays there.
Here \(Y\) is a large fixed multiple of \(R\), and \(A\) is so small that \(P_A>4Y\).
Along all intermediate seams the points stay away from \(iP_A\Z\): they pass to the right of \(0\), to the left of the positive lattice points and to the right of the negative ones.
On fixed-width bands about them \(|\mathsf p_A|^2\le C(1/R+A)\), and the estimate of Step~4 of the proof of Proposition~\ref{pr:cylinder} is uniform, because the outer fixed points are matched in \eqref{eq:matched}.

\begin{lemma}\label{le:transfer}
For entry points \(z,z'\) on the arm of sign \(\sigma\),
\begin{equation}\label{eq:transfer}
 \bigl[\mathsf V_\sigma-\mathsf U_\sigma\bigr]_{z'}^{z}
 =\Theta_A\,\mathsf a_{\sigma,A}\eul^{2\pi id_{\sigma,A}}\bigl[\eul^{-2\pi i\mathsf U_\sigma}\bigr]_{z'}^{z}+O(\Theta_A^2),
\end{equation}
where \([g]_{z'}^z=g(z)-g(z')\), and \(\mathsf a_{\sigma,A}\) is the first Fourier coefficient of a translated transition defined below, bounded and analytic in the data.
As \(A\to0\), \(\mathsf a_{\sigma,A}\) tends to the coefficient \(\mathsf a_\sigma\) of \(\eul^{-2\pi iv}\) in the repelling time minus the attracting time of the limiting problem, in the variable \(v=\mathsf U_{-\sigma,0}\) on the lower time overlap.
In the physical normalization of the left arm,
\begin{equation}\label{eq:leftforcing}
 \bigl[\mathsf V_--\mathsf U_-\bigr]_{0}^{x}=\Theta_A\bigl(\mathsf h\,(\eul^{-2\pi iW_-(x)}-1)+o(1)\bigr),
\end{equation}
with the clocks evaluated at the spatial points \(x\) and \(0\) of the left wing.
\end{lemma}

\begin{proof}
On the common right part of the seams below the bend, \(\mathsf V_\sigma-\mathsf U_\sigma\) is a periodic function of \(u=\mathsf U_\sigma\).
Its derivative is bounded at the lower end, so only the modes \(\eul^{-2\pi iku}\), \(k\ge1\), occur besides the constant: integrate the derivative over horizontal periods tending to \(-i\infty\).
Translate the bent seam down by \(iP_A\).
On the common right part \(u-iP_A-d_{\sigma,A}\) becomes \(\mathsf U_{-\sigma}\), by \eqref{eq:shift}.
On the translated seam the step converges on compact sets to the parabolic step of the opposite sign below the origin.
The translated rectifications converge modulo constants to the parabolic rectification of the seam crossing from right to left below zero.
To justify this despite the infinite ends, use on a fixed finite band the construction of Lemma~\ref{le:cylinder} with a cutoff at height \(N\).
For fixed \(N\) it depends continuously on the step, and changing to the infinite rectification changes relative values by \(O(\eul^{-\gamma N})\) uniformly for small \(A\).
Let first \(A\to0\), then \(N\to\infty\).
The translated limiting seam lies on the repelling side above its bend, and its straightening is the repelling clock up to a constant: backward iteration with \(z-a\log(-z)\) and the summable defect give it on the left half-plane, and the seam may be deformed entirely to the left while avoiding \(0\).
Let \(\mathsf a_{\sigma,A}\) be the coefficient of \(\eul^{-2\pi iv}\) in the translated lateral clock minus \(\mathsf U_{-\sigma}\) on the translated overlap, in \(v=\mathsf U_{-\sigma}\).
It tends to \(\mathsf a_\sigma\).
The coefficients of index \(k\) are bounded by \(C\eul^{Ck}\) uniformly in \(A\), by integration over a fixed period below the translated bend.
Substituting \(v=u-iP_A-d_{\sigma,A}\) multiplies the \(k\)-th mode by \(\eul^{-2\pi k P_A}\eul^{2\pi ikd_{\sigma,A}}=\Theta_A^k\eul^{2\pi ikd_{\sigma,A}}\), which gives \eqref{eq:transfer}.

For \eqref{eq:leftforcing} write \(W_\sigma=\mathsf U_{\sigma,0}+K_\sigma\) at the limit.
By Lemma~\ref{le:halfstep} the physical bases, with values \(0\) and \(1/2\), satisfy \(K_{-\sigma}-K_\sigma=d_{\sigma,0}\).
For the left arm the opposite arm is the right one, and \eqref{eq:horn} gives \(\mathsf a_-=\mathsf h\,\eul^{-2\pi iK_+}\).
Hence
\(\mathsf a_-\eul^{2\pi id_{-,0}}\eul^{-2\pi i\mathsf U_-}=\mathsf h\,\eul^{-2\pi i(K_+-K_--d_{-,0})}\eul^{-2\pi iW_-}=\mathsf h\,\eul^{-2\pi iW_-}\).
Taking the base \(z'\) at the point with \(W_-=0\) gives \eqref{eq:leftforcing}.
\end{proof}

The half-step enters twice: in the sign of the left coefficient and in the cancellation of the constants.
Omitting the opposite arm, or the difference of constants in \eqref{eq:shift}, would change \eqref{eq:leftforcing}.

\emph{The full recursion.}
For the second action and for Section~\ref{su:sharp} we need all modes.
Besides the right clocks \(\mathsf U_R=\mathsf U_\sigma\) use the left clocks \(\mathsf U_L\), defined on \(\Re z<-R/3\) by backward iteration.
On the left \(\mathsf p_A(z+iP_A)=\mathsf p_A(z)\), since the exponential circle no longer encloses the origin.
As \(\Re z\to-\infty\) the step tends to translation by \(\beta_*=\log\widetilde F'(u_*)/(2A)\), where \(u_*\) is the corresponding outer fixed point.
The reversing map exchanges the two outer fixed points and commutes with the square, so their multipliers agree.
They are analytic in \(A\) and equal \(1+2A+O(A^2)\), so \(\kappa_*=1/\beta_*=1+O(A)\).
On the left half-plane \(|\mathsf r|\le C/|\Re z|+CA\) and \(|\mathsf r'|\le C/|\Re z|^2\), and the difference of the step from the limiting translation is \(O(A\eul^{2A\Re z})\) for \(A|\Re z|\ge1\).
So the limit of \(\kappa_*\mathsf f^{\circ(-j)}(z)+j\) defines the absolute left clock, its derivative is close to one, and its normalized form satisfies \(\mathsf U_L(z+iP_A)=\mathsf U_L(z)+iP_A\kappa_*\).
For the upper sum, the tilted right clock passes to the right of the lattice points \(jiP_A\) with \(j\le0\) and to the left of those with \(j\ge1\), and the tilted left clock to the right of those with \(j<0\) and to the left of those with \(j\ge0\).
So both are translates of one bent-seam construction, which we denote \(\mathsf V_R\) and \(\mathsf V_L\).
For a transition \(\mathsf V-\mathsf U\) write \([\mathsf V:\mathsf U]_j\) for its Fourier coefficient of \(\eul^{2\pi ij\mathsf U}\), \(j\ne0\), on the indicated overlap.

\begin{lemma}\label{le:recursion}
At fixed small real \(A>0\) and fixed data, modulo constants,
\begin{equation}\label{eq:recursion}
\begin{aligned}
 \mathsf V_R-\mathsf U_R&\equiv\sum_{j\ge1}\Theta_A^j\,\eul^{2\pi ijd_{\sigma,A}}\,[\mathsf V_L:\mathsf U_{R,\mathrm{opp}}]_{-j}\,\eul^{-2\pi ij\mathsf U_R},\\
 \mathsf V_L-\mathsf U_L&\equiv\sum_{j\ge1}\Theta_A^j\,\eul^{-2\pi^2j(\kappa_*-1)/A}\,[\mathsf V_R:\mathsf U_L]_j\,\eul^{2\pi ij\mathsf U_L}.
\end{aligned}
\end{equation}
In the first row the left clock is continued to the common right segment below the bend, with the opposite branch, and in the second the right clock is continued to the common left segment above the bend.
Each coefficient at a fixed index, and each of its fixed derivatives, is a bounded holomorphic operation on the clocks over slightly enlarged fixed compacta, and all coefficients are bounded by \(C\eul^{Cj}\).
The factor \(\eul^{-2\pi^2(\kappa_*-1)/A}\) is a bounded analytic unit.
The lower recursion is obtained by reflection.
\end{lemma}

\begin{proof}
Translate the right seam by \(iP_A\) and compare below the translated bend, and translate the left seam by \(-iP_A\) and compare above its bend.
On the translated right segment \(u=v+iP_A+d_{\sigma,A}\), by \eqref{eq:shift}, and on the translated left segment \(u=v-iP_A\kappa_*\).
Substituting in the negative and positive modes respectively gives the two rows.
The other modes vanish because the derivatives are bounded at the unchanged infinite ends, as in the proof of Lemma~\ref{le:transfer}.
The coefficients are needed only after one fixed bend.
The horizontal transport between \(\pm R\) at the overlap height uses \(O(R)\) steps of \(z+1+\mathsf r(z)\) with \(|\mathsf r|\le C/Y\) and \(|\mathsf r'|\le C/Y^2\), so the displacement error is bounded and inverse germs have a common margin.
These continuations agree with those along the bent seam, by the Abel identity on the overlap and the deformation of Lemma~\ref{le:cylinder}.
A Fourier coefficient is the integral of \((\mathsf V-\mathsf U)\eul^{-2\pi ij\mathsf U}\,d\mathsf U\) between consecutive translates, a bounded operation on the clocks over a fixed compactum, and integrating over a fixed period gives the bound \(C\eul^{Cj}\).
The factor \(\kappa_*-1=O(A)\) makes \(\eul^{-2\pi^2(\kappa_*-1)/A}\) a bounded unit.
\end{proof}

Since every lateral unknown on the right of \eqref{eq:recursion} carries a factor \(\Theta_A\), Taylor substitution expresses the upper and lower lateral clocks through order \(\Theta_A^N\) by the straight clocks, with errors \(O_N(\Theta_A^{N+1})\) on fixed compacta.
The lower rule is the identity modulo \(\Theta_A\), so it can be inverted to the same order, and the upper clocks can be written through the lower lateral clocks alone.

\emph{The first row of the matching problem.}
The responses are computed from the first row of \eqref{eq:system}.

\begin{lemma}\label{le:firstrow}
At \(A=0\), the derivative of the first row of \eqref{eq:system} in the constrained data is a bounded isomorphism onto the functions on \(K\) vanishing at \(0\).
The derivative of the second row in the data vanishes at \(A=0\).
\end{lemma}

\begin{proof}
The image of the first row vanishes at \(0\), because of the base value and \(G(0)=1\).
At \(A=0\) the two relative clocks satisfy the one-step identity near \(0\) for all free data: on the entry sectors the clocks composed with the reversing map differ from the clocks by constants, by the argument of Lemma~\ref{le:halfstep}, and the base points \(0\) and \(G(0)=1\) fix the increment to \(1/2\).
So the second row vanishes identically in the data at \(A=0\), and its derivative is zero.
By the injectivity in the proof of Theorem~\ref{th:allorders} the derivative of the first row alone is injective.
It is the identity minus a compact operator, between spaces of the same index: the two constraints on \(G\) remove two dimensions, \(q\) adds one, and the condition at \(0\) in the target removes one.
So it is a bounded isomorphism.
\end{proof}

\emph{The responses.}
Perturb the left clock of the limiting problem by \(W_-\mapsto W_-+\epsilon(\eul^{-2\pi iW_-}-1)\), in the reconstruction of \(J\) on the left wing used in \eqref{eq:system}, and keep the right clock.
The first row becomes \(G(z)-\exp J(qz)\) with \(J\) replaced by \(J-2L_\infty\epsilon(\eul^{-2\pi iW_-}-1)\).
Solve the perturbed first row by Lemma~\ref{le:firstrow}, discarding the second row, and let \(\rho_q\) and \(\rho_\delta\) be the derivatives at \(\epsilon=0\) of \(q\) and of the marked eigenvalue, the latter by the bordered solve of the proof of Theorem~\ref{th:allorders}.
Put
\[
 \mathsf c_q=\mathsf h\rho_q,\qquad\mathsf c_\delta=\mathsf h\rho_\delta,\qquad\mathsf c_{q^{-1}}=-\mathsf c_q/q_\infty^2,\qquad\mathsf k=\exp\bigl(\pi^2L_1/L_\infty^2\bigr).
\]

\begin{proposition}\label{pr:lateral}
Let \(\phi=q,q^{-1},\delta\), and let \(\phi^+\) and \(\phi^-\) be its sums in small upper and lower directions as in Proposition~\ref{pr:cylinder}(4), continued to large positive \(d\).
\begin{enumerate}
\item For every \(\epsilon>0\),
\(\phi^+(d)-\phi(d)=\eul^{-t_*d}M_\phi(d)+O_\epsilon(\eul^{-(2t_*-\epsilon)d})\), where \(M_\phi\) is a function on the positive axis with \(M_\phi(d)\to\mathsf k\mathsf c_\phi\).
The lower sum satisfies the conjugate relation.
\item For each \(0<s<t_*\),
\(M_\phi(x)=\mathsf k\mathsf c_\phi+\int_0^s\eul^{-xv}m_\phi(v)\,dv+O_s(\eul^{-sx})\), with \(m_\phi\) holomorphic on a neighborhood of \([0,t_*)\).
\item Put \(\mathsf J_\phi=2i\mathsf k\Im\mathsf c_\phi\) and \(\mathsf J(v)=m_\phi(v)-\overline{m_\phi(\bar v)}\).
On a disk about \(t_*\) slit along \([t_*,\infty)\),
\[
 \mathsf b_\phi(t)\equiv\frac1{2\pi i}\Bigl(\frac{\mathsf J_\phi}{t_*-t}-\mathsf J(t-t_*)\log(t_*-t)\Bigr)
\]
modulo a holomorphic germ, with the logarithm real for \(t<t_*\).
The continuations along both banks of \((t_*,2t_*)\) have no further singular point, and their difference, upper minus lower, is \(\mathsf J(t-t_*)\).
\end{enumerate}
\end{proposition}

The proof has three steps.
First, at a fixed multiplier \(A\) we solve the projected equations twice, with the straight clocks and with the upper lateral clocks.
In the first row the leading difference of the residuals is \(\Theta_A\) times the residual generated by the left-arm forcing \eqref{eq:leftforcing}, by Lemma~\ref{le:transfer}.
The right-arm change enters only the second row.
Solving the first row by Lemma~\ref{le:firstrow} and applying the spectral readout gives leading coefficients \(\mathsf h\rho_q\) and \(\mathsf h\rho_\delta\) for the fixed-\(A\) shifts of \(q\) and \(\delta\).
Passing from fixed \(A\) to the physical relation \(A=2\nu L\) turns \(\Theta_A\) into \(\eul^{-t_*d}\) times the unit \(\mathsf k\), which gives (1).
Second, the exponentially accurate approximants of Proposition~\ref{pr:cylinder} give the Laplace representation (2) of the amplitude \(M_\phi\).
Third, the Laplace integral of the lateral difference against \(\eul^{xt}\) reads off the pole and the logarithm at \(t_*\), and a contour deformation through \(0\) identifies them with the singular part of the Borel transform, which gives (3).

\begin{proof}
For (1) impose the projected equations at fixed positive \(A\), once with the straight clocks and actual data, once with the upper lateral clocks and the upper sectorial data.
By Lemma~\ref{le:transfer}, evaluated at the actual data, their residuals differ by \(\Theta_A\) times the residual produced by the clock change \eqref{eq:leftforcing} on the left arm, plus \(o(\Theta_A)\), together with a change on the right arm that enters only the second row.
By Lemma~\ref{le:firstrow} we may solve with the first row alone.
The averaged projected derivative on the segment between the two solutions tends to the isomorphism of Lemma~\ref{le:firstrow}, since both solutions converge and the lateral residual and its data derivatives have the limiting values by Proposition~\ref{pr:cylinder}(5).
So the data differ by \(\Theta_A(\mathsf h\,\dot x+o(1))\), where \(\dot x\) is the response defining \(\rho_q\) and \(\rho_\delta\).
For the eigenvalue the direct lateral error at fixed data is \(O(\Theta_A^{1+\epsilon'})\) by Proposition~\ref{pr:cylinder}(6), and the data derivative of the spectral readout tends to its limit.
This gives the fixed-\(A\) lateral shifts \(\Theta_A(c_\phi(A)+o(1))\) with \(c_\phi(A)\to\mathsf c_\phi\).
Keeping the finite-\(A\) coefficient of Lemma~\ref{le:transfer} instead of its limit makes the error \(O(\Theta_A^2)\) in the clocks, hence in the residuals, and the quadratic part of the data shift is \(O(\Theta_A^2)\) by the uniform second derivatives on the fixed ball.

Now change the variable.
Write \(\widehat\phi(A)\) for the fixed-\(A\) outputs and \(\Theta_Ac_\phi(A)+O(\Theta_A^2)\) for the lateral shifts, likewise for \(L\).
At the physical solution \(A=2\nu\widehat L(A)\) put
\[
 M_\phi(d)=\exp\Bigl[-\pi^2d\Bigl(\frac1{\widehat L(A)}-\frac1{L_\infty}\Bigr)\Bigr]\Bigl(c_\phi(A)+\frac{2\nu\widehat\phi'(A)c_L(A)}{1-2\nu\widehat L'(A)}\Bigr).
\]
The lateral implicit solution moves from the physical \(A\) by \(O(\nu\Theta_A)\), since its equation has derivative \(1+O(\nu)\).
Taylor expansion to second order then gives (1).
The derivative of the fixed-\(A\) difference needed here must be exponentially accurate.
The physical and lateral fixed-\(A\) functions are bounded holomorphic on a common sector about the positive axis, and their difference is \(O(\Theta_A)\) on the ray.
Interpolate that difference at \(A+jh_A\), \(0\le j\le p\), with \(h_A=\exp[-2\pi^2/((p+1)A)]\).
In the first derivative the values cost \(O_p(h_A^{-1}\Theta_A)\) and the remainder \(O_p(A^{-p-1}h_A^p)\), by Cauchy's estimate on a sector disk, so a large fixed \(p\) gives any exponent below \(2\pi^2\).
Second derivatives on the joining segment cost \(O(A^{-2})\), harmless against a quadratic shift.
Since \(2\pi^2/A=t_*d-\pi^2L_1/L_\infty^2+O(1/d)\), \(M_\phi\to\mathsf k\mathsf c_\phi\).
For \(q^{-1}\) the fixed ball keeps \(q\) away from \(0\), and the reciprocal readout has derivative \(-1/q^2\).

For (2) apply Steps 1--2 of the proof of Proposition~\ref{pr:cylinder} to \(M_\phi\).
Use height \(n\) for the clocks and \(m'=\lceil C_*n\rceil\) for the spectral truncation, with \(\lambda C_*>2\pi\).
For the clocks the excluded set in \(d\) is a disk of radius \(an\), since only their Taylor disks enter, and for the spectral part use \eqref{eq:capsule2} at \(m'\).
Each fixed number of derivatives of successive differences costs a polynomial in \(n\), absorbed by a margin in \(\gamma\).
For the quotient by \(\nu\) in the exponent subtract the approximant's own value at \(0\) before dividing.
The real comparison needs only the terminal index \(n=\lfloor\beta_1x\rfloor\), where the physical derivatives are handled by the same interpolation with step \(\eul^{-\gamma n/(p+1)}\).
The contour argument of Step~2 then gives (2), with \(\gamma\) near \(2\pi\), \(a\) near \(2L_\infty/\pi\), small capsule thickness and \(s/\gamma<\beta_1<1/(a+2\varepsilon_0(C_*+1))\).

For (3) fix \(0<s<t_*\) and choose the directions \(\pm\theta\) so small that (1) holds with error \(O(\eul^{-(t_*+s)x})\).
For real \(0<t<t_*\) and large \(D\) put \(I(t)=\int_D^\infty\eul^{xt}(\phi^+(x)-\phi^-(x))\,dx\).
By (1) and (2), \(I\) continues to \(\Re t<t_*+s\) off \([t_*,t_*+s]\), modulo a holomorphic function, as
\[
 \frac{\mathsf J_\phi}{t_*-t}+\int_0^s\frac{\mathsf J(v)}{t_*+v-t}\,dv .
\]
Subtracting \(\mathsf J(t-t_*)\) inside the integral near \(t_*\) produces the logarithm.
For \(\Re t<0\), Fubini identifies \(I\) with the upper minus the lower ray integral of \(\mathsf b_\phi(z)\eul^{-D(z-t)}/(z-t)\).
Continue \(t\) through \(0\) between the rays, deforming the paths around \(0\) to the right of \(t\).
On returning the paths to their positions one gains \(2\pi i\,\mathsf b_\phi(t)\), since the displaced upward path minus the original one encircles \(t\) counterclockwise, while the original ray integrals are holomorphic near the positive axis away from \(0\).
This gives the local form and the continuation along both banks of \((t_*,t_*+s)\) with jump \(\mathsf J(t-t_*)\).
\end{proof}

The residue in Proposition~\ref{pr:lateral}(3) is \(-\mathsf J_\phi/(2\pi i)=-(\mathsf k/\pi)\Im\mathsf c_\phi\).
So the first singular point is a pole exactly when \(\Im\mathsf c_\phi\ne0\).
For the logarithm we need a one-sided form of the first-order comparison.

\begin{lemma}\label{le:onesided}
Let \(\phi=q,q^{-1},\delta,L\).
At fixed small real \(A>0\), choose small nonresonant angles on the two sides, opposite under conjugation, and let \(\widehat\phi_\pm(A)\) be the two lateral fixed-\(A\) outputs.
Then
\begin{equation}\label{eq:onesided}
 \widehat\phi_+(A)-\widehat\phi_-(A)=\Theta_A\,c_\phi^-(A)+O(\Theta_A^2),
\end{equation}
where \(c_\phi^-\) is holomorphic on a sector of opening greater than \(\pi\) about a small lower direction, with a Gevrey-one expansion there, and \(\mathsf kc_\phi^-(A)\to\mathsf J_\phi\) as \(A\downarrow0\).
\end{lemma}

\begin{proof}
On fixed overlap compacta the central straight clocks and the two lateral clocks differ modulo constants by \(O(\Theta_A)\), by the first row of \eqref{eq:recursion}.
For the outer straight clock the same holds by the second row, since \(\eul^{-2\pi^2(\kappa_*-1)/A}\) is a bounded unit and the outer multiplier is the same at the two outer roots.
So in the first-mode formula for the central clock one may replace all central and outer clock inputs by the lower lateral ones, with error \(O(\Theta_A^2)\) in the change.
After this replacement the upper and lower first-mode extractions are two analytic operations on the same lower data, with frequencies of opposite sign and their respective spatial determinations.
Neither involves complex conjugation of the input.
They are integrations over one fixed period on the two overlaps, with local inverse evaluations on larger compacta, and the shift constants are the relative expressions \eqref{eq:dsigma}.
So both make sense on the lower sector of Proposition~\ref{pr:cylinder}(5).
The higher modes cost \(O(\Theta_A^2)\) by the bound \(C\eul^{Cj}\).
The inverse of the lower projected derivative gives the linear output with quadratic error, and the direct spectral difference is \(O(\Theta_A^2)\) by Proposition~\ref{pr:cylinder}(6) with small angles.
The leading constant of upper minus lower is \(c_\phi(0)-\overline{c_\phi(0)}=2i\Im\mathsf c_\phi\), by Proposition~\ref{pr:lateral} and reflection.
For \(q^{-1}\), \(q_+^{-1}-q_-^{-1}=-(q_+-q_-)/(q_+q_-)\), so the lower first coefficient is \(-c_q^-/q_-^2\) with an \(O(\Theta_A^2)\) error and the same sector.
\end{proof}

As a check of the sign conventions, take the free clock problem with \(B=1\) in the model.
The step \(z\mapsto z+1\) has no jump.
For the perturbed step \(z+1+\epsilon A^2/\sinh^2(Az)\), which is analytic in the spatial variable, the derivative in \(\epsilon\) of the difference of the forward clock at \(z=1/4\) and \(z=3/4\) is \(F_{1/4}(A)-F_{3/4}(A)\), with \(F_z(A)=\sum_{l\ge0}A^2/\sinh^2(A(z+l))\).
Euler--Maclaurin and the Fourier series of the Bernoulli polynomials show that its shifted Borel transform in \(A\) is \(-16\pi t/((2\pi^2)^2-t^2)\) modulo a function regular on \(|t|<4\pi^2\), with residue \(8\pi\) at \(2\pi^2\).
The repelling minus attracting clock at \(A=0\) is \(-\pi^2\csc^2(\pi z)\), with first lower Fourier coefficient \(4\pi^2\), and the two evaluations multiply it by \(-2i\).
The formula of Proposition~\ref{pr:lateral}(3), in the variable \(1/A\), predicts the residue \(-\Im(-8\pi^2i)/\pi=8\pi\), in agreement.

\subsection{The bounds that fix the residues}\label{su:residuebounds}

By Proposition~\ref{pr:lateral} the residues are \(-(\mathsf k/\pi)\Im(\mathsf h\rho_\phi)\).
It remains to show that \(\Im(\mathsf h\rho_q)\) and \(\Im(\mathsf h\rho_\delta)\) are nonzero, and to find their signs.
These are statements about the limiting map at \(d=\infty\).
Appendix~\ref{ap:root} constructs that map as the zero \(X_\infty\) of an analytic equation \eqref{eq:rootsys} near an explicit polynomial in a Wiener algebra, identifies it with the limit of Proposition~\ref{pr:limit}, and proves the following bounds.
The finite inequalities in these proofs are exact comparisons of integers, described with their program in the ancillary files, and the analytic truncation and distortion estimates of the appendix transport them to the actual limiting return.

\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{>{\raggedright}p{3.6cm}>{\raggedright}p{6.4cm}l}
quantity & bound & source\tabularnewline
\hline
root & \(\|X_\infty-X_*\|<10^{-43}\), and at \(X_\infty\) one has \(.03338<q<.03339\) and \(.3911<c<.3912\) & Lemma~\ref{le:root}\tabularnewline
inverse & \(\|\mathcal R'(X_\infty)^{-1}\|<12\) & Lemma~\ref{le:root}\tabularnewline
scale response & \(-.087<\Re\rho_q<-.0866\), \(-.0167<\Im\rho_q<-.0163\) & \eqref{eq:rhoq}\tabularnewline
eigenvalue response & \(\Re\rho_\delta>62\), \(|\Im\rho_\delta|<39\) & Lemma~\ref{le:cone}\tabularnewline
horn coefficient & \(\Re a_2>.34\), \(|\Im a_2|<.22\), \(a_2=2\pi i\mathsf h\) & Lemma~\ref{le:horn}\tabularnewline
\end{tabular}
\end{center}

The root bounds and the inverse bound give the identification of \(X_\infty\) with the limiting data (Lemma~\ref{le:identify}) and the decimal bounds for \(t_*\).
The two response bounds and the horn bounds are the inputs of the sign computation in the proof of Theorem~\ref{th:stokes} below.
Remark~\ref{re:stokesnum} records numerical estimates of these quantities, which are not used in any proof.

\subsection{Proof of Theorem~\ref{th:stokes}}\label{su:stokesproof}

\begin{proof}[Proof of Theorem~\ref{th:stokes}]
By Lemma~\ref{le:identify} the estimates of Appendix~\ref{ap:root} concern the limiting data, so \(\rho_q\), \(\rho_\delta\) and \(a_2=2\pi i\mathsf h\) are the quantities of Section~\ref{su:lateral}.

\emph{Part (1).}
The decimal bounds hold for \(t_*=2\pi^2/(-2\log q)\) at the trial point, with slack larger than the root error \(10^{-43}\) of Lemma~\ref{le:root}, and so they hold at the true value.
By Lemma~\ref{le:cone} and Proposition~\ref{pr:cone}, \(\delta_\infty>29>\eul^\pi\), so \(\pi\log\delta_\infty>\pi^2\) and \(t_\delta>t_*\).

\emph{Part (2)} is Proposition~\ref{pr:cylinder}(1)--(2).

\emph{Part (3).}
Proposition~\ref{pr:lateral}(3) gives the local form with
\[
 R_\phi=-\frac{\mathsf J_\phi}{2\pi i}=-\frac{\mathsf k}{\pi}\Im\mathsf c_\phi,\qquad B_\phi(v)=-\frac{\mathsf J(v)}{2\pi i}.
\]
Since \(\mathsf h=a_2/(2\pi i)\), \(\Im\mathsf c_\phi=\Im(a_2\rho_\phi/(2\pi i))=-\Re(a_2\rho_\phi)/(2\pi)\) for \(\phi=q,\delta\).
By Lemma~\ref{le:horn}, \eqref{eq:rhoq} and Lemma~\ref{le:cone},
\[
 \Re(a_2\rho_q)<-.34\cdot.0866+.22\cdot.0167<0,\qquad\Re(a_2\rho_\delta)>.34\cdot62-.22\cdot39>0 .
\]
So \(\Im\mathsf c_q>0\), \(\Im\mathsf c_\delta<0\) and \(\Im\mathsf c_{q^{-1}}=-\Im\mathsf c_q/q_\infty^2<0\).
Since \(\mathsf k>0\), \(R_q<0\), \(R_\delta>0\) and \(R_{q^{-1}}>0\).
These conclusions do not depend on the sign of the small real part of \(\mathsf h\).

The signs of \(B_q(0)\), \(B_{q^{-1}}(0)\) and \(B_\delta(0)\) are Proposition~\ref{pr:firstindex} of Appendix~\ref{ap:root}.
It is proved there from Proposition~\ref{pr:lateral}, with computer-assisted bounds on the order derivatives of the horn coefficient and of the two responses.

\emph{Part (4).}
By part (2) and \(t_\delta>t_*\), each \(\mathsf b_\phi\) is holomorphic on \(|t|<t_*\), and by part (3) it is singular at \(t_*\).
So the radius is \(t_*\), and \(\mathsf b_\phi\) has no analytic continuation to a neighborhood of \([0,\infty)\).
If \(|\phi_n|\le CK^n(n!)^s\) with \(s<1\), the coefficients of \(\mathsf b_\phi\) would be at most \(CnK^n(n!)^{s-1}\), and \(\mathsf b_\phi\) would be entire, a contradiction.
\end{proof}

The leading jump at \(t_*\) is controlled by the first mode of the lateral recursion \eqref{eq:recursion}.
The higher modes, fed back through the order equation, give the singular points on the two banks beyond \(t_*\).
The leading terms there come from the variation of the action alone, and Lagrange inversion computes them.
For \(\phi=q,q^{-1},\delta,L\) put \(\mathsf J_L=-\mathsf J_q/q_\infty\) and
\[
 K_{\phi,n}=\frac{n^{n-1}}{n!}\Bigl(\frac{\pi^2\mathsf J_L}{L_\infty^2}\Bigr)^{n-1}\mathsf J_\phi\qquad(n\ge1),
\]
which is nonzero by Theorem~\ref{th:stokes}.
By the \emph{upper} and \emph{lower bank} we mean the continuations of a Borel germ along paths just above and just below the positive axis.
For the spatial Fatou coordinate of a fixed simple parabolic germ, the relation between lattice singularities and horn invariants is due to Dudko and Sauzin \cite{DudkoSauzinFatou,DudkoSauzinInvariants}, and convolution estimates for resurgent functions to Sauzin \cite{SauzinConvolution} (Section~\ref{su:literature}); here the explicit scalar leading terms and the winding dependence are the contribution.

\begin{proposition}\label{pr:banks}
\begin{enumerate}
\item For \(\phi=q,q^{-1},\delta,L\) the upper bank of \(\mathsf b_\phi\) is holomorphic between consecutive multiples of \(t_*\).
At \(nt_*\) it is
\[
 \frac{(n-1)!\,K_{\phi,n}}{2\pi i\,(nt_*-t)^n}
\]
plus lower powers of \((nt_*-t)^{-1}\), a germ holomorphic at \(nt_*\) times \(\log(nt_*-t)\), and a holomorphic germ.
The lower bank is the reflection of the upper bank.
\item The same holds for \(|\alpha|\), with leading term \((n-2)!\,K_{L,n}/(2\pi i(nt_*-t)^{n-1})\) for \(n\ge2\).
At \(t_*\), on a disk slit along \([t_*,\infty)\), \(\mathsf b_{|\alpha|}(t)=B_{|\alpha|}(t-t_*)\log(t_*-t)+D_{|\alpha|}(t-t_*)\) with \(D_{|\alpha|}\) holomorphic at \(0\).
Here \(B_{|\alpha|}\) is the shifted Borel transform of the formal series \(-\nu(|\alpha|/q)\bigl(R_q+\widetilde B_q\bigr)\), in which \(|\alpha|\) and \(q\) stand for their formal series and \(\widetilde B_q\) is the formal series without constant term whose shifted Borel transform is \(B_q\).
In particular \(B_{|\alpha|}(0)=-R_q/q_\infty\).
\item For \(\phi=q,q^{-1},\delta,|\alpha|\) let \(U\) and \(V\) be the upper and lower banks on \((t_*,2t_*)\).
The continuation that passes above \(t_*\) and then makes \(k\) positive circuits about \(t_*\) is \((1-k)U+kV\), \(k\in\Z\).
Its leading coefficient at \(2t_*\) is \(1-2k\) times that of \(U\), so no such winding removes the singular point \(2t_*\).
The continuation of the logarithmic germ \(B_\phi\) along \((0,t_*)\) has at \(t_*\) a pole of order two for \(\phi=q,q^{-1},\delta\) and of order one for \(|\alpha|\), modulo a logarithmic remainder.
\end{enumerate}
\end{proposition}

For \(n=1\), part~(1) recovers Proposition~\ref{pr:lateral}(3) for \(q,q^{-1},\delta\).
The proposition gives the leading terms on the banks and the windings about \(t_*\).
A leading pole does not determine a Taylor coefficient of the logarithmic germ, since adding a polynomial to a germ changes any finite Taylor jet and preserves its leading pole.
Theorem~\ref{th:bankcoef} below determines all the coefficients, and Theorem~\ref{th:sheets} the other sheets.

\begin{proof}
\emph{The fixed-multiplier expansion.}
Fix a depth \(N\).
Choose opposite small nonresonant angles such that, by Proposition~\ref{pr:cylinder}(6), the direct frozen spectral difference is \(O(\Theta_A^{N+2})\), with finitely many data derivatives.
We show that on the real ray
\begin{equation}\label{eq:fixedAexp}
 \widehat\phi_+(A)=\widehat\phi_-(A)+\sum_{j=1}^N\Theta_A^j\,c_{\phi,j}(A)+O(\Theta_A^{N+1}),
\end{equation}
where the \(c_{\phi,j}\) are holomorphic and bounded on a common sector of opening greater than \(\pi\) about a small lower direction, with Gevrey-one expansions there, and \(c_{\phi,1}=c_\phi^-\) is the coefficient of Lemma~\ref{le:onesided}.
By the paragraph after Lemma~\ref{le:recursion}, Taylor substitution in \eqref{eq:recursion} writes the upper clocks through order \(\Theta_A^N\) by the lower lateral clocks.
First the reflected recursion recovers the straight clocks from the lower clocks degree by degree, and then the upper recursion gives the upper clocks.
Each clock is normalized at its anchor, the constants of the central shifts come from \eqref{eq:dsigma}, and the two overlaps use their own continuations of the input, as in Lemma~\ref{le:onesided}.
A continued value of a lateral clock on the opposite anchor segment is read by finitely many horizontal Abel steps at a fixed large height, as in the proof of Lemma~\ref{le:recursion}.
So each coefficient is a finite composition of analytic operations on the lower clocks over enlarged fixed compacta, chosen backwards from the outputs with a margin at each step.
Truncating a mode sum beyond \(N\) costs \(O(\Theta_A^{N+1})\) by the bounds \(C\eul^{Cj}\).
At each fixed depth and chosen pair of angles use a common strict lower subsector of opening greater than \(\pi\) for the lower clocks and the frozen lower spectral function, and a smaller radius.
All coefficient operations on this sector use the same lower inputs evaluated on the enlarged spatial compacta, including the finitely continued values on the other overlap.
Complex conjugation is used only to write the lower recursion, never as an operation on the lower inputs.
Insert the result into the projected system of Theorem~\ref{th:allorders} and cancel successive coefficients with the inverse of the lower projected derivative, which is uniformly bounded.
Evaluate the spectral output on the resulting data using the frozen lower readout. Proposition~\ref{pr:cylinder}(6), with the angles chosen above, bounds the error from replacing the upper frozen readout by the lower one at the same data by \(O(\Theta_A^{N+2})\).
Finite analytic operations, differentiation on strict subsectors and uniformly bounded inverses preserve Gevrey-one estimates.
This gives \eqref{eq:fixedAexp}.

\emph{The order equation.}
At a large real order \(d\) let \(l=L^-(d)\), so that \(l=\widehat L_-(2\nu l)\), and write \(L^+(d)=l+\nu v\), \(Z=\eul^{-t_*d}\) and \(\xi=dZ\).
The upper root \(A_+=2\nu L^+\) is within \(O(A\Theta_A)\) of the real physical root, since its equation has derivative \(1+O(\nu)\), as in the proof of Proposition~\ref{pr:lateral}.
The remainder in \eqref{eq:fixedAexp} is bounded and holomorphic on a sector about the positive ray.
Interpolate it at \(N+2\) real nodes from the real root with spacing \(A\Theta_A\).
The nodal values are \(O(\Theta_A^{N+1})\), since the exponential ratios are \(1+O(\Theta_A/A)\), the Lagrange weights at \(A_+\) are bounded, and the Cauchy remainder on a circle of radius a fixed multiple of \(A\) is \(O(\Theta_A^{N+2})\).
So \eqref{eq:fixedAexp} holds at \(A_+\) with error \(O(\Theta_A^{N+1})\).
At \(A_+\),
\[
 \Theta_{A_+}=\nu\xi\,\mathsf k_d\exp\Bigl(\frac{\pi^2v}{l(l+\nu v)}\Bigr),\qquad\mathsf k_d=\exp\bigl\{d(t_*-\pi^2/l)\bigr\}\to\mathsf k .
\]
Subtract \(l=\widehat L_-(2\nu l)\) from \(L^+=\widehat L_+(A_+)\) and divide by \(\nu\).
The term of degree zero in \(\xi\) is \((\widehat L_-(2\nu l+2\nu^2v)-l)/\nu=O(\nu v)\), and the term of degree \(j\) carries the factor \(\nu^{j-1}\xi^j\).
After subtracting the limiting constant from \(1/l\) before dividing by \(\nu\), at the cost of one index in the Gevrey remainders, all coefficients are bounded and holomorphic on a common lower sector for small \(v\) and \(\xi\), with Gevrey-one estimates.
The analytic implicit function theorem gives a solution on a fixed disk in \(\xi\), with zero constant term, and the actual \(v\) differs from it by \(O(dZ^{N+1})\).
Treat \((\phi^+-\phi^-)/\nu\) in the same way.
Its Taylor coefficients \(F_{\phi,n}\) in \(\xi\) are lower sectorial Gevrey-one functions of \(d\), and
\[
 \phi^+-\phi^-=\sum_{n=1}^NZ^nd^{n-1}F_{\phi,n}(d)+O(d^NZ^{N+1}).
\]
As \(d\to\infty\), \(\mathsf k_dc_{\phi,1}\to\mathsf J_\phi\) by Lemma~\ref{le:onesided}, and the terms with \(j\ge2\) carry a positive power of \(\nu\).
So the limiting equations are \(v=\xi\mathsf J_L\eul^{\pi^2v/L_\infty^2}\), with output \(\xi\mathsf J_\phi\eul^{\pi^2v/L_\infty^2}=(\mathsf J_\phi/\mathsf J_L)v\).
Lagrange inversion gives \(F_{\phi,n}(\infty)=K_{\phi,n}\).
For \(|\alpha|=\eul^{\nu L}\) divide the difference by \(\nu^2\) instead.
This replaces \(d^{n-1}\) by \(d^{n-2}\), with limiting coefficient \(K_{L,n}\).

\emph{The banks.}
The lateral sums of \(L\) and \(|\alpha|\) are analytic composites of those of \(q\), and by the inversion of Step~4 of the proof of Proposition~\ref{pr:cylinder} they are Laplace integrals of the continued Borel germs along the two rays.
So for all five functions the function \(I(t)\) of the proof of Proposition~\ref{pr:lateral}(3) satisfies: \(I(t)-2\pi i\,\mathsf b_\phi(t)\) continues holomorphically along every path between the two rays, in particular along both banks.
Split \(d^{n-1}F_{\phi,n}\), respectively \(d^{n-2}F_{|\alpha|,n}\), into its polynomial part and a remainder of order \(1/d\).
The remainder is the Laplace integral of an analytic germ \(g\) along a small lower ray, by the inversion of Step~4.
A monomial \(Z^nd^j\) contributes \(j!/(nt_*-t)^{j+1}\) to \(I\), modulo an entire function.
After enlarging \(D\), the remainder contributes
\[
 \int_0^{\eul^{-i\theta'}\infty}\frac{g(v)\,\eul^{-D(nt_*+v-t)}}{nt_*+v-t}\,dv,\qquad0<\theta'<\pi/2,
\]
first for \(\Re t\) very negative, by Fubini.
Its cut runs downward from \(nt_*\), so it continues along the whole upper bank.
Near \(nt_*\), subtracting \(g(t-nt_*)\) on a short initial segment shows that it equals \(-g(t-nt_*)\log(nt_*-t)\) plus a holomorphic germ, and the cuts from the other multiples miss a small disk about \(nt_*\).
The error term integrates to a function holomorphic on \(\Re t<(N+1)t_*\).
Dividing by \(2\pi i\) gives (1) and the first assertion of (2), and reflection gives the lower bank.

At \(n=1\) for \(|\alpha|\) there is no polynomial part, so the singularity at \(t_*\) is logarithmic.
Its germ is \(-g/(2\pi i)\), where \(g\) is the Borel germ of the first coefficient of \(|\alpha|^+-|\alpha|^-\).
To first order \(|\alpha|^+-|\alpha|^-=-\nu(|\alpha|^-/q^-)(q^+-q^-)\).
By the case \(n=1\) for \(q\), the expansion of the first coefficient of \(q^+-q^-\) is \(-2\pi i(R_q+\widetilde B_q)\), since \(R_q=-\mathsf J_q/(2\pi i)\) and \(B_q=-\mathsf J(v)/(2\pi i)\).
This gives the formula for \(B_{|\alpha|}\), and its constant term is \(-R_q|\alpha|_\infty/q_\infty=-R_q/q_\infty\).

For (3), on the incoming disk \(\log(t_*-t)\) acquires the imaginary part \(-\pi\) along the upper path and \(+\pi\) along the lower one, and each positive circuit adds \(2\pi i\).
So the continuation after \(k\) positive circuits is \(U+k(V-U)\) near \(t_*\), and this linear identity continues along \((t_*,2t_*)\).
At \(2t_*\) the leading coefficient \(c\) of \(U\) is \(K_{\phi,2}/(2\pi i)\), or \(K_{L,2}/(2\pi i)\) for \(|\alpha|\).
Since \(\mathsf J_\phi\) and \(\mathsf J_L\) are purely imaginary, \(K_{\phi,2}\) and \(K_{L,2}\) are real, so \(c\) is purely imaginary.
By reflection the leading coefficient of \(V\) is \(\bar c=-c\), and that of \((1-k)U+kV\) is \((1-2k)c\ne0\).
Finally \(B_\phi(t-t_*)=(V-U)/(2\pi i)\) on \((t_*,2t_*)\). Its leading term at \(2t_*\) is \(-2c/[2\pi i(2t_*-t)^p]\), with \(p=2\) for \(q,q^{-1},\delta\) and \(p=1\) for \(|\alpha|\).
\end{proof}

\subsection{All singular coefficients and all sheets}\label{su:sheets}

We now determine every singular coefficient on the two banks, the singular set of the scales on every sheet, and the singular set of \(\delta\) over all continuations.
Three facts drive the argument.
First, the lateral substitution of Lemma~\ref{le:recursion}, applied with the small exponential as an independent variable, yields all bank coefficients by Lagrange inversion of the order equation.
Second, the class of shifted Borel transforms of these coefficients is closed: each new coefficient has the same kind of continuation as the original scalars, on both real rays.
Third, the leading coefficients of iterated jumps are computed exactly, and a permutation identity shows that no integral winding cancels them.
For \(\delta\) a further family of jumps arises from the spectral twist of Step~5 of the proof of Proposition~\ref{pr:cylinder}, at the actions \(t^{\mathrm v}_j=-jt_*+it_\delta\), \(j\in\Z\), and their negatives.

For a formal Laurent series \(F\) in \(\nu\) with finitely many nonpositive powers let \(b_F(t)=\sum_{n\ge1}[\nu^n]F\,t^{n-1}/(n-1)!\) be the shifted Borel transform of its strictly positive part, and put
\begin{equation}\label{eq:singexpr}
 \operatorname{Sing}_a(F)(t)=\sum_{j\ge0}\frac{j!\,[\nu^{-j}]F}{(a-t)^{j+1}}-b_F(t-a)\log(a-t) .
\end{equation}
Modulo germs holomorphic at \(a\), \(\operatorname{Sing}_a(F)\) is zero exactly when \(F=0\).
Write \(S=t_*\) and \(p_*=\pi^2/L_\infty^2\), and let \(\mathsf J_f\) be the first jump of Proposition~\ref{pr:lateral} for \(f=q,q^{-1},\delta\), with \(\mathsf J_L=-\mathsf J_q/q_\infty\).

\emph{The bank coefficients.}
Let \(H_\uparrow(y)\) and \(H_\downarrow(y)\) send a straight clock tuple to its upper and lower lateral tuples at fixed free data and fixed \(A\), by \eqref{eq:recursion} and its reflection with \(\Theta_A\) replaced by an indeterminate \(y\), working modulo constants at the anchors.
Put \(P_+(y)=H_\uparrow(y)\circ H_\downarrow(y)^{-1}\).
To apply it to a tuple \(C\), start the straight tuple at \(C\).
At degree \(j>0\) in \(y\) subtract the reflected mode sum evaluated on the straight coefficients already constructed, and then add the upper mode sum, which uses only upper coefficients of smaller degree.
Each mode is the one-period integral of Lemma~\ref{le:recursion}, and reflection fixes the overlaps and the signs of the frequencies without conjugating the input.
Apply \(P_+(y)\) to the common formal clock tuple, solve the first projected matching row at free multiplier, evaluate the frozen formal spectral readout on the resulting data, and impose \(A=2\nu L\) with \(y\) independent.
This gives formal series in \(\nu\) and \(y\),
\[
 l(\nu,y)=L,\qquad F(\nu,y)=f,\qquad D(\nu,y)=S-\pi^2/l(\nu,y),
\]
for \(f=q,q^{-1},L,\delta,\eul^{\nu L}\), with \(D(0,0)=0\).
Coefficientwise, at each bidegree one substitutes the lower degrees, negates the residual and applies the inverse at degree zero, which is the identity for the multiplier row, Lemma~\ref{le:firstrow} for the matching row and the bordered inverse of Theorem~\ref{th:allorders} for the eigenvalue.
The clock coefficients are actual numbers, for example the Taylor coefficients of the initial finite cylinders plus the sum of those of the successive differences in Proposition~\ref{pr:cylinder}, which converge absolutely by the common Taylor disks.

\begin{theorem}\label{th:bankcoef}
For \(f=q,q^{-1},L,\delta,|\alpha|\), with \(|\alpha|=\eul^{\nu L}\), and \(n\ge1\), put
\begin{equation}\label{eq:bankcoef}
 C_{f,n}(\nu)=\frac1n[y^{n-1}]\,F_y(\nu,y)\exp\bigl(nD(\nu,y)/\nu\bigr).
\end{equation}
This is a Laurent series in \(\nu\) whose most negative power is at least \(1-n\), or \(2-n\) for \(|\alpha|\).
On the upper bank, modulo a germ holomorphic at \(nt_*\),
\[
 \mathsf b_f(t)\equiv\frac1{2\pi i}\,\operatorname{Sing}_{nt_*}(C_{f,n})(t),
\]
and the lower bank is the reflection.
The coefficient of \(\nu^{1-n}\) in \(C_{f,n}\) is \(K_{f,n}\), or \(K_{L,n}\) at \(\nu^{2-n}\) for \(|\alpha|\).
For \(n\ge2\) and \(f\ne|\alpha|\), with \(D_j=[y^j]D\) and \(F_j=[y^j]F\), the next coefficient is
\[
 [\nu^{2-n}]C_{f,n}=[\nu^1]\frac{\eul^{nD_0/\nu}F_1(nD_1)^{n-1}}{n!}+[\nu^0]\eul^{nD_0/\nu}\Bigl(\frac{2F_2(nD_1)^{n-2}}{n(n-2)!}+\frac{F_1D_2(nD_1)^{n-3}}{(n-3)!}\Bigr),
\]
the last term omitted for \(n=2\).
\end{theorem}

The first case \(n=1\) gives \(R_f=-[\nu^0]C_{f,1}/(2\pi i)\) and \(B_f(0)=-[\nu^1]C_{f,1}/(2\pi i)\), and for \(|\alpha|\) it gives the logarithmic germ of Proposition~\ref{pr:banks}(2).
The formula uses only the clocks at zero action, the matching inverse and the frozen spectral solve, so no higher Stokes constant has to be specified separately.

\begin{proof}
In the proof of Proposition~\ref{pr:banks}, the coefficients of \eqref{eq:fixedAexp} are obtained by eliminating the straight tuple through the reflected recursion and building the upper tuple by the upper recursion, to any finite depth and with the frozen spectral readout evaluated at the changed data.
Their formal expansions are therefore those of \(P_+(y)\) at \(y=\Theta_A\), so that, after imposing \(A=2\nu l\), the formal expansion of the upper output in the lateral exponential is \(F(\nu,y)\).
At \(A=2\nu l\) one has \(\Theta_A=\exp(-\pi^2/(\nu l))=Z\exp(D/\nu)\), with \(Z=\eul^{-S/\nu}\).
So the coefficient of \(Z^n\) in \(\phi^+-\phi^-\) is obtained by solving \(y=Z\exp(D(\nu,y)/\nu)\) over the field of Laurent series in \(\nu\), at each positive degree in \(Z\).
The Lagrange--B\"urmann formula gives \([Z^n]F(\nu,y(Z))=C_{f,n}\).
This is the formal expansion of \(d^{n-1}F_{\phi,n}(d)\), respectively \(d^{n-2}F_{|\alpha|,n}(d)\), in the proof of Proposition~\ref{pr:banks}, and the inversion carried out there gives the singular part \(\operatorname{Sing}_{nt_*}(C_{f,n})/(2\pi i)\).
In the expansion
\[
 C_{f,n}=\frac{\eul^{nD_0/\nu}}n\sum_{r=1}^nrF_r\sum_{\substack{m_1,\dots,m_{n-r}\ge0\\ \sum jm_j=n-r}}\prod_{j=1}^{n-r}\frac{(nD_j)^{m_j}}{m_j!\,\nu^{m_j}}
\]
each \(D_j\) with \(j\ge1\) carries at most one factor \(1/\nu\), and \(D_0/\nu\) is regular.
Counting factors gives the bound on the negative powers, and the term \(r=1\), \(m_1=n-1\) at its lowest power gives \(K_{f,n}\).
One power later the contributing terms are the next coefficient of the same term, the term with \(F_2\), and for \(n\ge3\) the term with one \(D_2\).
\end{proof}

\emph{The negative real direction.}
To continue around the negative real axis we need the analogue of Lemma~\ref{le:recursion} at negative real \(A\).
Let \(A=-a<0\) and \(P=\pi/a\).
In the model \(\mathsf p_A^2=A/(B(\eul^{2Az}-1))\) the right end is now outer and the left end central.
On the right use forward iteration and on the left backward iteration.
The straight step converges to the displacement \(1/\kappa_*\) at the outer end and to \(1\) at the central end, by linearization at the corresponding fixed point.
Its error is \(O(a\eul^{-2a|\Re z|})\) for \(a|\Re z|\ge1\), and its derivative is \(O(|\Re z|^{-2})\) there and on the rest of the half-plane, since the discrepancy \eqref{eq:matched} contains the factor vanishing at the root.
The product of derivatives and the subtraction of the limiting displacement construct the straight clocks, with derivative close to one, and the outer clock is normalized by the factor \(\kappa_*\).
At the central end the anchored shift for a vertical translation by \(\pm iP\) is \(\pm iP+d^{\rm arm}\) with a change of spatial sign, where \(d^{\rm arm}\) is the opposite absolute anchor constant minus the current one, given by \eqref{eq:dsigma} at that end.
Indeed the absolute clocks change by \(1/2\) under the reversing step also at a backward central end, by the multiplier \(-\eul^{-A/2}\) and the limit along inverse orbits.
At the outer end the shift is \(\pm iP\kappa_*\), with the same sign.
In coordinates rotated by \(-1\) the tilts change sign, and the comparison of upper and lower lateral clocks reads, modulo anchors,
\begin{equation}\label{eq:negrecursion}
\begin{aligned}
 \mathsf V_R-\mathsf U_R&\equiv\sum_{j\ge1}y^j\eul^{-2\pi^2j(\kappa_*-1)/a}[\mathsf V_L:\mathsf U_R]_{-j}\,\eul^{-2\pi ij\mathsf U_R},\\
 \mathsf V_L-\mathsf U_L&\equiv\sum_{j\ge1}y^j\eul^{-2\pi ijd^{\rm arm}}[\mathsf V_R:\mathsf U_{L,\mathrm{opp}}]_j\,\eul^{2\pi ij\mathsf U_L},
\end{aligned}
\end{equation}
with \(y=\eul^{-2\pi^2/a}\).
The proof is that of Lemma~\ref{le:recursion}, with \(u=v-iP+d^{\rm arm}\) in the second row before substitution.
Let \(P_-(y)\) send the global lower lateral tuple to the global upper one.
In the rotated coordinate it is the inverse of the upper-from-lower substitution \eqref{eq:negrecursion}.

\begin{lemma}\label{le:negray}
\begin{enumerate}
\item For \(A=-a<0\) fix \(s>2\pi^2\).
For a sufficiently small nonresonant direction, the sectorial spectral readout at fixed free data differs from the forward readout on the negative ray by \(O(\eul^{-s/a})\), with any fixed number of derivatives in the data.
\item Let \(J_{\pm,f}\) be the constant term of the first upper-minus-lower coefficient on the positive and the negative real ray, for \(f=q,q^{-1},L,\delta\).
Then \(J_{+,f}=\mathsf J_f\) and
\[
 J_{-,f}=\mathsf n_-\mathsf k^{-2}\mathsf J_f,\qquad\mathsf n_-=\lim_{a\downarrow0}\exp\{-2\pi^2(\kappa_*(-a)-1)/a\}>0 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), the forward iterates after entry lie on the outer-attracting right half of the matched model chart.
There \(|\mathsf p_A|^2\le C/\Re z+Ca\), and the time step has real increment bounded below.
Deepening the fixed entry first and then decreasing \(a\), the tail stays in any prescribed small central disk uniformly on the data ball.
So the word derivative products and their reciprocals are \(O((1+\epsilon)^j)\) for any fixed \(\epsilon>0\), and the telescoping spectral tail of Step~1 of the proof of Proposition~\ref{pr:cylinder} has the same rate on this ray.
Use the same holomorphic finite-word approximants.
Their excluded segment in \(1/A\) is imaginary and symmetric, so in \(-1/A\) the segment and its zero real support are unchanged.
Truncate at the real cutoff of the negative ray using the forward tail just established.
The Borel contour at fixed data in \(-1/A\) can then be moved to any fixed cutoff inside the spectral strip by choosing the angle small, exactly as in Step~6 for the positive ray.

For (2), \(J_{+,f}=\mathsf J_f\) by Proposition~\ref{pr:lateral}.
At the first degree of \eqref{eq:negrecursion} the right row samples the same arm, and on the left spatial arm the harmonic is \(-\mathsf h\) by Lemma~\ref{le:halfstep}.
The anchor phases cancel in the physical bases, now on the same arm.
So in the rotated variable the first response is \(-\mathsf n_-\) times that at positive multiplier, and inverting the rotated substitution changes the sign once more.
By (1) the frozen spectral component is negligible to the needed depth, so it is held fixed.
In the conversion to the order the unit \(\mathsf k\) of Proposition~\ref{pr:lateral} is replaced by \(\mathsf k^{-1}\), since the divided exponent has the opposite sign.
This gives the formula.
\end{proof}

The two response vectors are proportional, with the same ratios \(J_{\pm,f}/J_{\pm,L}\), and all entries are nonzero.

\emph{Iterated coefficients.}
For \(\sigma=\pm1\) and an independent tag \(z\) let \(\mathcal S_\sigma(z)\) act on an expression in the free clock tuple by the substitution
\begin{equation}\label{eq:tagsub}
 C\longmapsto P_\sigma\bigl(z\exp\{\sigma(S/\nu-2\pi^2/A)\}\bigr)C ,
\end{equation}
applied at free \(A\) and free data, followed by the matching and order equations as above, with the frozen spectral functional unchanged at free data.
To perform several substitutions, use a free variable \(y_i\) for each occurrence of \(P_\sigma\), compose all the tuple maps in order at the same free multiplier, solve once, and then solve
\begin{equation}\label{eq:tageq}
 y_i=z_i\exp\{\sigma_i(S-\pi^2/l(\nu,\mathbf y))/\nu\}.
\end{equation}
The exponent at tag degree zero is regular at \(\nu=0\), and each positive tag degree involves finitely many negative powers of \(\nu\).
All exponents in \eqref{eq:tageq} use the final common scale.
For \(j\in\Z\setminus\{0\}\) let
\[
 \mathbf D_jF=[z^{|j|}]\,\mathcal S_{\operatorname{sgn}j}(z)F .
\]
In a word \(\mathbf D_{j_b}\cdots\mathbf D_{j_1}f\) each later substitution acts on the inputs of the earlier maps.
Coefficient extraction in old tags commutes with insertion of a new map, by uniqueness of the formal implicit solve.
For \(f=q,q^{-1},L,|\alpha|\) let \(\Sigma_f=\C\), and let \(\Sigma_\delta\) be the strip \(|\Im t|<t_\delta\).

\begin{lemma}\label{le:closure}
Let \(F\) be \(f\) or a finite linear combination of iterated coefficients \(\mathbf D_{j_b}\cdots\mathbf D_{j_1}f\).
Then \(b_F\) is holomorphic on \(\Sigma_f\setminus((-\infty,-S]\cup[S,\infty))\).
It continues along both banks of every open interval between consecutive points of \(S\Z\setminus\{0\}\), and at \(jS\), \(j\ne0\), on its upper determination,
\begin{equation}\label{eq:closurejump}
 b_F\equiv\frac{\operatorname{sgn}j}{2\pi i}\,\operatorname{Sing}_{jS}(\mathbf D_jF)
\end{equation}
modulo a germ holomorphic at \(jS\).
\end{lemma}

The proof has three parts.
An iterated coefficient is the output of finitely many analytic operations, bounded inversions and Laurent shifts applied to the clock tuple and the frozen spectral functional.
The approximants of Proposition~\ref{pr:cylinder} give a common radial domain for those transforms, and the convolution estimates on compact radial hulls give the same principal continuation for the coefficient.
Next, on a real ray the difference of the upper and lower sums is expanded in powers of \(\eul^{-Sx}\).
The comparison of the lateral clocks inserts the substitution \eqref{eq:tagsub} with \(z=\eul^{-Sx}\), and the implicit equations carry it to the outputs, which gives \eqref{eq:jumpexp} below.
Finally, integration of \eqref{eq:jumpexp} against \(\eul^{xt}\), as in the proof of Proposition~\ref{pr:lateral}(3), turns the term in \(\eul^{-jSx}\) into the singular germ at \(jS\), and a reflection treats the negative ray.

\begin{proof}
\emph{Principal continuation.}
At a fixed finite list of degrees, expand the equations with independent \(\mathbf y\) about the untagged solution.
The ingredients are the clock tuple on fixed compacta at the untagged multiplier \(A(\nu)\), its free-data and spatial derivatives, the frozen spectral functional and its derivatives, and analytic operations including bounded linear inversions.
Multiplier derivatives may be taken after evaluation by the chain rule, since \(A'(0)=2L_\infty\ne0\), and the unit \(\eul^{\pm(S-\pi^2/L)/\nu}\) is formed after removing a zero constant.
For the domains use the approximants of Steps~1--3 of the proof of Proposition~\ref{pr:cylinder}, including the additional clock restrictions as readouts at the same truncation height.
For a left clock replace \(z\) by \(-z\) and invert the step.
The matched-root factor is preserved under inversion, and the change of sign preserves the tilted parallelogram with its ends exchanged.
So the tilted segment \((1-ih)[-an,an]\) and the difference bound \(O(\eul^{-\gamma n})\) apply, for \(\gamma<2\pi\) and \(a>2L_\infty/\pi\).
For a prescribed slope the anchor is first placed farther in its petal and transported back by a fixed number of Abel steps, always subtracting the old anchor, and overlap values are transported at a fixed height as in Lemma~\ref{le:recursion}.
The spectral input uses the separate cutoff \(m\) of Step~1, with differences \(O(\eul^{-\lambda' m})\) for \(\lambda'<2\log\delta_\infty\), and mixed differences \(O(\eul^{-\gamma n-\lambda'm})\) by the mean value formula and the same Cauchy margins.
The contour computation of Step~2 then gives holomorphy on \(|\Re t+h\Im t|<S\), \(|\Im t|<t_\delta\), the second restriction omitted without spectral input.
Taking all \(h\) and gluing at \(0\) gives the stated domain.
Bounded analytic operations preserve this continuation.
On a compact radial hull of length \(R\) on which the shifted transforms are bounded by \(M\), an analytic term of degree \(k\ge1\) in centered inputs has transform bounded by its multilinear norm times \(M^kR^{k-1}/(k-1)!\), by the convolution simplex.
Differentiation of a series in \(\nu\) sends its transform \(b\) to \((tb)''\), and division by \(\nu\) sends it to \(b'\) after the polynomial terms in \(1/\nu\) are removed.
By Steps~4--5 the same procedure gives the expansions on the upper and lower sectors, with Gevrey estimates on strict subsectors of opening greater than \(\pi\).

\emph{The jumps.}
Fix a depth \(N\).
On the ray \(\nu=\sigma/x\), \(x>0\), choose opposite small nonresonant inclinations, the same for \(F\) and all its ingredients.
We claim that
\begin{equation}\label{eq:jumpexp}
 F^{\rm upper}-F^{\rm lower}=\sum_{r=1}^N\eul^{-rSx}\bigl(\mathbf D_{\sigma r}F\bigr)^{\rm lower}+O\bigl(x^{M_N}\eul^{-(N+1)Sx}\bigr),
\end{equation}
where upper and lower refer to the global plane and the right side means evaluation of each coefficient expression on the lower sector.
At real free multiplier apply the triangular comparison of \eqref{eq:recursion} for \(\sigma=1\), or of \eqref{eq:negrecursion} for \(\sigma=-1\).
The Fourier bound gives the remainder on each compactum, uniformly on smaller data balls.
The frozen spectral readouts are compared to a greater depth by Proposition~\ref{pr:cylinder}(6) and Lemma~\ref{le:negray}(1).
For the multiplier derivatives and the displacement to a lateral root use the following estimate.
A bounded sectorial remainder \(O(\eul^{-K/a})\) on the ray has fixed derivatives \(O(\eul^{-K'/a})\) there for any \(K'<K\): interpolate at \(p+1\) real nodes with spacing \(\eul^{-K/((p+1)a)}\) and use a relative Cauchy disk for the remainder, so that the \(b\)-th derivative costs \(O(a^{-p-1}\eul^{-(1-b/(p+1))K/a})\).
The same argument applies at distance \(O(a\eul^{-2\pi^2/a})\), in particular at the lateral roots, by choosing the spacing larger than this displacement.
Taking \(K\) and the depth larger first, and truncating back, costs a polynomial factor.
Insert the resulting substitution into the analytic equations.
Taylor expansion is justified by Cauchy's estimate on relative multiplier disks and by direct differentiation of the exponential on the short joining segment.
With \(z_i=\nu X_i\) in \eqref{eq:tageq} the implicit equations have a fixed small polydisk and identity derivative at zero tags, so the bounded inverse transfers the residual to the root.
The substitution for the untagged free clock is \eqref{eq:tagsub} with \(z=\eul^{-Sx}\), and uniqueness of formal substitution gives \eqref{eq:jumpexp}, also for old coefficients.

\emph{Inversion and signs.}
For \(\sigma=1\) subtract the common Laurent polynomial and integrate \eqref{eq:jumpexp} against \(\eul^{xt}\) for large \(x\), as in the proof of Proposition~\ref{pr:banks}.
The remainder gives a function holomorphic on \(\Re t<(N+1)S\).
Each coefficient gives its poles and a Cauchy integral of its shifted transform on a lower ray starting at \(rS\), whose cut lies below \(rS\).
So on the upper determination the other terms are regular near each action, and subtracting the numerator at \(t-jS\) gives \eqref{eq:closurejump} with the orientation of Proposition~\ref{pr:lateral}.
For \(\sigma=-1\) put \(\tau=-t\) and \(u=-\nu\).
The global upper path is the rotated lower path, and the global upper-minus-lower difference is the negative of the rotated one, whose coefficient integrals have upward cuts in \(\tau\).
In \(b_{F(-u)}(\tau)=-b_F(-\tau)\) the pole monomials and the reflected denominator contribute a combined minus sign, and so does the transform of the regular tail.
Returning to \(t\) gives the factor \(-1/(2\pi i)\) in \eqref{eq:closurejump}.
\end{proof}

\emph{Paths and sheets.}
An incoming determination at a point means a continuation to a deleted neighborhood with a local cut.
Fix a base point just above the real axis, joined to the original germ.
Let a loop of type \((m,k)\), \(m\in\Z\), \(k\in\Z\setminus\{0\}\), go out through the upper half-plane, wind \(k\) times counterclockwise about \(mS\), and return through the upper half-plane.
Every path in \(\Sigma_f\) avoiding \(S\Z\) after departure is homotopic to a sequence of such loops followed by a path through the upper half-plane.
Combine adjacent loops with equal centers and delete zero powers.
Drop an initial loop at \(0\), and, when testing at \(nS\), a final loop at \(n\).
For a target \(nS\) with \(n\ne0\), or for a nonempty reduced sequence, let \(M\) be the total variation of the integer sequence \(0,m_1,\dots,m_b,n\).

\begin{theorem}\label{th:sheets}
Let \(f\) be one of \(q,q^{-1},L,|\alpha|\) on the plane, or \(\delta\) on the strip \(|\Im t|<t_\delta\).
Then \(\mathsf b_f\) continues along every path in \(\Sigma_f\) that avoids \(t_*\Z\) after departure.
Every point of \(t_*\Z\setminus\{0\}\) is singular on every incoming determination, with a pole of order exactly \(M\), or \(M-1\) for \(|\alpha|\), and a nonzero logarithmic term, a pole of order zero meaning a logarithm alone.
At \(0\) the original germ is regular, and a return to \(0\) is singular exactly when the reduced loop sequence is nonempty, in which case it has a nonzero logarithmic term.
In particular, on every sheet the singular set in the open right half of \(\Sigma_f\) is exactly \(t_*\Z_{>0}\).
\end{theorem}

For \(\delta\) the theorem concerns paths inside the strip.
Theorem~\ref{th:lattice} below treats all paths.

\begin{proof}
\emph{Path rule.}
Keep a finitely supported list of Laurent series \(F_i\), \(i\in\Z\), with \(F_0=f\) initially.
The branch in the upper half of \(\Sigma_f\) is \(\sum_ib_{F_i}(t-iS)\).
A loop of type \((m,k)\) changes one entry,
\begin{equation}\label{eq:loopupdate}
 F_m\longleftarrow F_m-k\sum_{i\ne m}\operatorname{sgn}(m-i)\,\mathbf D_{m-i}F_i .
\end{equation}
Indeed a positive circuit adds \(2\pi i\) to the logarithm in \eqref{eq:closurejump}, the new contribution is centered at \(mS\) and regular there, and so the change is linear in \(k\).
At the target put \(A_n=\sum_{i\ne n}\operatorname{sgn}(n-i)\mathbf D_{n-i}F_i\).
The singular expression there is \(\operatorname{Sing}_{nS}(A_n)/(2\pi i)\).
To justify the rule for arbitrary paths, note that the upper and lower halves of \(\Sigma_f\) are simply connected, that each translated principal element is holomorphic on both, and that it crosses any gap between punctures from its upper determination by Lemma~\ref{le:closure}.
Crossing past one puncture at a time, the two results on the lower side differ by the jump there, a sum of translated elements with that puncture as origin, and the initial crossing at the origin of each translate is regular.
This constructs the gluing on both halves without assuming a monodromy theorem.
A compact path has a finite subdivision into half-domain pieces and neighborhoods of gaps, and loops based in the upper half generate the fundamental group.

\emph{The leading coefficient of a word.}
Let \(j_1,\dots,j_a\) be nonzero integers, \(r_i=|j_i|\), \(\sigma_i=\operatorname{sgn}j_i\), \(m=\sum r_i\) and \(n=\sum j_i\).
Put \(b^*_f=J_{+,f}/J_{+,L}\) for \(f\ne|\alpha|\), \(b^*_{|\alpha|}=1\), and \(\epsilon_f=1\) for \(|\alpha|\), \(0\) otherwise.
Then \(\mathbf D_{j_a}\cdots\mathbf D_{j_1}f\) has no power below \(\nu^{1+\epsilon_f-m}\), and
\begin{equation}\label{eq:wordlead}
 [\nu^{1+\epsilon_f-m}]\,\mathbf D_{j_a}\cdots\mathbf D_{j_1}f=b^*_f(p_*n)^{m-1}\prod_{i=1}^a\frac{J_{\sigma_i,L}^{r_i}}{r_i!} .
\end{equation}
To prove this set \(z_i=\nu x_i\) in \eqref{eq:tageq}, subtract the untagged \(L\) and divide by \(\nu\).
In the constant term in \(\nu\), the higher degrees of the fixed-multiplier substitutions carry an extra factor \(\nu\), and the displacement of the untagged multiplier contributes \(O(\nu)\).
So the limiting divided difference \(V\) solves \(V=\sum_iJ_{\sigma_i,L}x_i\eul^{\sigma_ip_*V}\), the limiting output divided by \(\nu^{1+\epsilon_f}\) is \(b^*_fV\) by Lemma~\ref{le:negray}, and the implicit derivative at zero tags is the identity.
Multiply the \(x_i\) by a common variable and apply Lagrange inversion at degree \(m\).
The multinomial coefficient times \([V^{m-1}]\eul^{p_*nV}/m\) gives \eqref{eq:wordlead}.

\emph{No cancellation.}
Expanding \eqref{eq:loopupdate} and \(A_n\), each term chooses a subsequence of the loop centers between \(0\) and \(n\), skips zero increments, and contributes \eqref{eq:wordlead} times \(\operatorname{sgn}(j_a)\prod(-k_i\operatorname{sgn}(j_{\text{into }i}))\) over the chosen intermediate centers \(i\).
The largest possible \(m\) is \(M\), with equality exactly when every strict local extremum of the sequence is kept and the choices on each strictly monotone run are arbitrary.
For \(m=M\) the numbers of positive and negative unit increments are \((M+n)/2\) and \((M-n)/2\), so the jump powers and the factor \((p_*n)^{M-1}\) are fixed, the extrema give fixed nonzero integer factors, and the final sign is fixed.
For a monotone run of length \(d_r\) and sign \(s_r\) put \(a_l=s_rk_i\) at distance \(l\) from its start if a center occurs there, and \(a_l=0\) otherwise.
For \(I\subset\{1,\dots,d_r-1\}\) let \(\mathcal G(I)\) be the multiset of successive differences of the increasing list \(I\cup\{0,d_r\}\).
The remaining run factor times \(d_r!\) is
\begin{equation}\label{eq:runfactor}
 \sum_{I\subset\{1,\dots,d_r-1\}}\frac{d_r!}{\prod_{g\in\mathcal G(I)}g!}\prod_{l\in I}(-a_l)=\sum_{\pi}\prod_{l\in\mathrm{Des}(\pi)}(-a_l)\prod_{l\notin\mathrm{Des}(\pi)}(1-a_l),
\end{equation}
the sum on the right over the permutations \(\pi\) of \(\{1,\dots,d_r\}\), with descent set \(\mathrm{Des}(\pi)\).
Indeed the multinomial counts the permutations increasing within each block, that is, with descent set contained in \(I\), and interchanging the sums gives the identity.
For an integer \(a_l\) the two factors \(-a_l\) and \(1-a_l\) have the same weak sign.
A permutation with descent set exactly \(\{l:a_l\ge1\}\) exists, for example by ranking along a linear extension of the oriented path of these adjacent comparisons, and its summand is nonzero.
So every summand has the same sign, and \eqref{eq:runfactor} never vanishes.
For \(d_r=2\) it is the factor \(1-2k\) of Proposition~\ref{pr:banks}(3).
A half-integral circuit weight could cancel it, so the integrality of the monodromy is used.

For \(n\ne0\), \eqref{eq:wordlead} and \eqref{eq:runfactor} give the exact pole orders.
At a return to \(0\) the factor \(n^{M-1}\) vanishes, and a pole alone would not prove a logarithm.
For any nonempty chain to \(n\) apply \(\mathbf D_r\) to \(A_n\), with \(r\ne0\) and \(n+r\ne0\).
This appends a compulsory last increment, and at the highest total variation \(M+|r|\) the same run factors appear, now with \(n+r\ne0\) in \eqref{eq:wordlead}.
So \(\mathbf D_rA_n\ne0\), and by \eqref{eq:closurejump} \(b_{A_n}\) is singular at \(rS\) on its upper continuation.
Hence \(b_{A_n}\ne0\), and the logarithmic coefficient at \(nS\) is nonzero, also at a return to \(0\) after an excursion.
For an empty reduced sequence and \(n=0\), \(A_0\) is an empty sum and the germ is regular.
\end{proof}

The coefficients on further sheets have a closed form.
In the construction of \eqref{eq:tageq} let \(F(\nu,\mathbf y)\) be the final readout, \(D=S-\pi^2/l(\nu,\mathbf y)\) and \(\vartheta=\sum_i\sigma_iy_i\partial_{y_i}\).
With \(y^{\underline r}=y_1^{r_1}\cdots y_a^{r_a}\) and the notation of \eqref{eq:wordlead},
\begin{equation}\label{eq:wordformula}
 \mathbf D_{j_a}\cdots\mathbf D_{j_1}f=[y^{\underline r}]\,F(\nu,\mathbf y)\exp(nD/\nu)\bigl(1-\vartheta D/\nu\bigr).
\end{equation}
Indeed, take the constant term against \(z_1^{-r_1}\cdots z_a^{-r_a}\).
Then change variables by \(z_i=y_i\exp(-\sigma_iD/\nu)\).
The Jacobian in logarithmic differentials is the identity minus the rank-one matrix \((\sigma_iy_jD_{y_j}/\nu)_{ij}\), whose determinant gives \eqref{eq:wordformula}.
The change of residue is valid over the Laurent field: for a monomial with some nonzero exponent the logarithmic volume form times the monomial is exact, and for the constant monomial the determinant has constant term one.
For \(n\ne0\), moving \(\vartheta\) off the exponential reduces \eqref{eq:wordformula} to
\[
 [y^{\underline r}]\,(\vartheta F)\,\eul^{nD/\nu}/n ,
\]
which is \eqref{eq:bankcoef} for a single positive tag.

\begin{proposition}\label{pr:return}
On a return to \(0\) along a path of Theorem~\ref{th:sheets}, the polar part at \(0\) has order at most two for \(\delta\), at most one for \(q\), \(q^{-1}\) and \(L\), and is absent for \(|\alpha|\).
\end{proposition}

\begin{proof}
For \(n=0\), \eqref{eq:wordformula} lies in \(\nu^{-1}\C[[\nu]]\).
If \(F\) is a function of \(\nu\) and \(l\) alone, as for \(q\), \(q^{-1}\), \(L\) and \(\eul^{\nu l}\), then \(F\vartheta D\) is \(\vartheta\) of a primitive in \(l\) of \(F(\nu,l)\pi^2/l^2\).
Its coefficient of \(y^{\underline r}\) vanishes, since \(\vartheta\) multiplies it by the weight \(\sum\sigma_ir_i=n=0\).
So each such word is regular in \(\nu\), and for \(\eul^{\nu l}\) it is divisible by \(\nu\), since the monomial \(y^{\underline r}\) is not constant.
Summing the words in \(A_0\) and applying \eqref{eq:singexpr} gives the bounds.
\end{proof}

\emph{The vertical actions of the eigenvalue.}
We turn to the jumps of \(\delta\) across the directions excluded in Proposition~\ref{pr:cylinder}(3).
Write \(\ell=2\log\Lambda\), \(\ell_j=\ell+2\pi ij\), \(t^{\mathrm v}_j=-jt_*+it_\delta\) and \(h_j=2\pi j/\ell_\infty\), and fix \(j\).
We work at free \(A\), free constrained data, free \(\Lambda\) and free input of the linear induced operator.
A right or left seam is a seam in model time with positive or negative intercept, each with two spatial determinations.
A right twisted solution is kept as a spatial vector field and written \(\mathsf Y_R\) in right Abel time, so its value in time is the spatial value times the derivative of time, with the forcing of \eqref{eq:twist}.
The free tuple now consists of the right and left anchored clocks and the right twisted solutions on both arms, on fixed compacta.
For directions of the Borel variable near that of \(t^{\mathrm v}_j\) take slopes \(h_-<h_j<h_+\) close to \(h_j\).
The two solutions for these slopes are the clockwise and counterclockwise lateral solutions.
Their clocks agree, since the infinite bands for the intervening slopes are angularly separated from the flight holes, by the comparison of Step~4 of the proof of Proposition~\ref{pr:cylinder}, and on the left by reversing the step as in the proof of Lemma~\ref{le:closure}.
The twisted solutions for each slope use the kernel of Step~5 with the integer fixed by that slope, and on a free ball the strict gap at both slopes persists.

\begin{lemma}\label{le:twoseam}
\begin{enumerate}
\item On either local seam, in its own clock \(u\), the difference of the two twisted solutions is \(b\,\eul^{\ell_ju}\), with amplitudes \(b_R\) and \(b_L\) on the right and the left.
\item Put \(\tau_A=i\pi/A\) and \(Y=\exp(-\ell_j\tau_A)\).
Then \(b_R=YM_jb_L\), where \(M_j\) permutes the arms and multiplies by nonzero units \(\eul^{-\ell_jc_j}\), with \(c_j\) a compact analytic readout of the clocks with a regular Gevrey expansion.
\item Let \(s_-\) and \(s_+\) be initial points of periods on the lower and upper overlaps in left time, and let \(\mathsf C\) be a curve from \(s_-\) to \(s_+\) in the left band, with \(\mathsf C+1\) also in the band.
For the spatial right solutions \(R^\uparrow\) and \(R^\downarrow\) transported over the upper and lower overlaps and written in left time, and the left forcing \(\psi_L\), put
\begin{equation}\label{eq:Ij}
 \mathbf I_j(R)=\int_{s_+}^{s_++1}\eul^{-\ell_ju}R^\uparrow(u)\,du-\int_{s_-}^{s_-+1}\eul^{-\ell_ju}R^\downarrow(u)\,du+\int_{\mathsf C}\eul^{-\ell_ju}\psi_L(u)\,du .
\end{equation}
Then, with \(N_j\) the upper period of the transported right homogeneous modes,
\begin{equation}\label{eq:twoseam}
 b_L=\mathbf I_j(R^-)+N_jb_R,\qquad b_R=Y(I-YM_jN_j)^{-1}M_j\,\mathbf I_j(R^-) .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1) continue each of the two solutions horizontally to the middle seam by the equation.
At height \(y\) this takes at most \(C_j(1+|h_+-h_-||y|)\) steps, since \(\Re z-h_\pm\Im z\) increases by \(1+O_j(\sup|\mathsf r|)\) per step and a slightly wider wedge absorbs the drift.
The estimates of Step~4 hold throughout the wedge, and the clock derivatives on its bands are identified by chaining overlaps, first on bounded heights and then by uniqueness on the infinite strips.
The forcing has polynomial growth times \(\exp(C_j|A||y|)\) there, and iteration costs at most a bounded factor per step.
So both solutions are bounded on the middle seam by a polynomial times \(\exp(C_j(|h_+-h_-|+|A|)|y|)\).
After division by \(\eul^{\ell u}\) their difference is periodic.
Moving a horizontal period of integration to the growing end kills each mode \(k\ne j\), whose gap \(\ell_\infty h-2\pi k\) is at least \(2\pi|k-j|\) in the limit, once the tilt interval and the clock errors are small.

For (2), for each slope the next hole to the right is \(\tau_A\), since \(\Re\tau_A-h_\pm\Im\tau_A\) is positive and of order \(1/|A|\).
Move the intercept from a fixed large \(R_1\) to \(\Re\tau_A-h_\pm\Im\tau_A-R_1\).
Each intervening band stays far from every hole, and the model and \eqref{eq:matched} give \(|\mathsf p_A|^2\le C_j(1/R_1+|A|)\) and \(|\mathsf f(z)-z-1|\le C_j(1/R_1+|A|)\), near a hole by factoring the simple zero of the denominator and elsewhere as in Step~4.
For fixed \(A\) cover the intercept interval by finitely many overlapping collars.
On adjacent collars the clocks agree up to constants by periodicity and the two end bounds, and the twisted solutions agree exactly by the nonzero gap.
This identifies the solution on the far side with the left solution translated by \(\tau_A\), on the continued sign, with no estimate from iterating across the whole cell.
With the corresponding arm identification the clocks satisfy \(u_R=u_L+\tau_A+c_j\).
Write \(c_j=C_R-C_L\), where \(C_R\) and \(C_L\) are the constants of the chosen clocks relative to their model coordinates.
At the end of these bands \(\Re(Az)\to+\infty\), the step error decays exponentially for fixed \(A\), and each clock minus model time has a limit: in the rectification of Lemma~\ref{le:cylinder} the Beltrami coefficient decays there, the far opposite tail of the anchored periodic Cauchy integral is exponentially integrable and the local pole is integrable on a cell.
On the original lower overlap take the constant Fourier coefficient of \(u_R(x)-u_L(x)\) when the arms match.
When \(G\) maps the left spatial determination to the right one, take that coefficient of \(u_R(G(x))-u_L(x)-1/2\) in left time.
The \(1/2\) is the limiting change of model time of \(G\) at the central end, from \(G'(c)=-\eul^{-A/2}\).
This fixes the sign in \(u_R=u_L+\tau_A+c_j\) and in \(\eul^{-\ell_jc_j}\), and the same rule is applied on each transported arm.
It proves the assertion about \(c_j\) without asymptotic expansions of the separate end constants.

For (3), a left particular solution \(\mathsf Y_L\) satisfies, for \(q_j(u)=\eul^{-\ell_ju}\mathsf Y_L(u)\), \(q_j(u+1)-q_j(u)=-\eul^{-\ell_ju}\psi_L(u)\), by \eqref{eq:twist}.
Integrating around the period parallelogram, the top period minus the bottom one equals \(-\int_{\mathsf C}\eul^{-\ell_ju}\psi_L\,du\).
So \eqref{eq:Ij} is the difference of the two homogeneous left coefficients, with no left particular input.
At the upper end the \(j\)-th mode of the left solution minus \(R^{+\uparrow}\) vanishes by the growth gap for \(h_+\), and at the lower end that of the left solution minus \(R^{-\downarrow}\) vanishes by the gap for \(h_-\), in left time, by moving the period to the indicated end.
This gives the first identity, and (2) gives the second.
\end{proof}

All inputs of \eqref{eq:twoseam} belong to the free tuple.
As \(A\to0\) in this sector the left inputs on the two tilts tend to the corresponding parabolic particular solutions, by compact convergence of the clocks and dominated convergence in the kernel integral.
So \(b_L\) is bounded, \(b_R\to0\), and \(\mathbf I_0\) at the limiting marked input is the left difference of Appendix~\ref{ap:root}.

\begin{proposition}\label{pr:vertical}
Let \(\mathsf J_{\mathrm v}\) be the first constant of the counterclockwise minus clockwise difference of \(\delta\) across the direction of \(it_\delta\), converted to the order.
Then \(\mathsf J_{\mathrm v}\ne0\), and the first constant across the conjugate direction is nonzero as well.
The scales have no jump in these directions.
\end{proposition}

\begin{proof}
The change in the induced operator is obtained from \(b_R\) by restoring the right homogeneous solution, dividing by the time derivative and pulling back through the entry steps.
The input section \(qx\) uses one arm.
At \(j=0\) the first term in \(Y\) applied to the marked input is a nonzero constant times the function \(\mathsf P\) of Lemma~\ref{le:projection} in Appendix~\ref{ap:root}, by Lemma~\ref{le:repelling} there.
The eigenvalue column of the bordered solve of Theorem~\ref{th:allorders} is transverse, and Lemma~\ref{le:projection} shows that the left eigenfunctional does not annihilate \(\mathsf P\).
So the scalar variation is nonzero.
The substitution \(A=2\nu L\) multiplies this amplitude by \(\exp\{(it_\delta-i\pi\log\Lambda/L)/\nu\}\) at the unperturbed solution, which is regular with nonzero constant term after root substitution.
The matching solve is unaffected by a pure spectral substitution, so the scales do not jump.
The conjugate direction follows because the formal series of \(\delta\) has real coefficients.
\end{proof}

\emph{Principal elements in all directions.}
Let \(\mathcal A\) consist of \(\pm t_*\) and \(\pm t^{\mathrm v}_j\), \(j\in\Z\).
Each ray through a point of \(\mathcal A\) contains exactly one point of \(\mathcal A\), and the rays accumulate only at the real axis, with the points escaping to infinity.
For \(a=t^{\mathrm v}_j\) let the substitution change the right twisted vector by \eqref{eq:twoseam}, restoring \(\eul^{\ell_ju_R}\) and dividing by the time derivative, and leave the clocks unchanged.
On \(-t^{\mathrm v}_j=\overline{t^{\mathrm v}_{-j}}\) use the inverse of the conjugate of the operation for \(t^{\mathrm v}_{-j}\), because reflection exchanges the two lateral sides, and conjugate the analytic formula and its coefficients by reflection of the arguments, so that the operation is holomorphic in its lower-side free inputs.
For \(a=\pm t_*\) use the substitutions \(P_\pm\) of the clocks, keeping the right twisted vector at free data.
Use a separate variable for the small exponential of each substitution.
The actual exponential is \(\exp(-a(L,\Lambda)/\nu)\), with \(a(L,\Lambda)=\pm\pi^2/L\) for \(a=\pm t_*\) and \(a(L,\Lambda)=\pm(-j\pi^2+i\pi\log\Lambda)/L\) for \(a=\pm t^{\mathrm v}_j\).
Compose the substitutions on the same free tuple, solve the matching problem, \(A=2\nu L\) and the normalized bordered spectral problem once at the final tuple, and solve
\begin{equation}\label{eq:vtageq}
 y_i=z_i\exp\bigl((a_i-a_i(L,\Lambda))/\nu\bigr)
\end{equation}
over the Laurent field, with \(a_i\) the limiting actions.
Every exponential uses the final scale and the final eigenvalue, also for older tags.
Let \(\mathbf D_{a,r}F\) be the coefficient of \(z^r\), \(r\ge1\), for the new tag.
On the real rays \(\mathbf D_{\pm t_*,r}=\mathbf D_{\pm r}\).
We use counterclockwise minus clockwise differences throughout.
On the negative real ray this reverses the convention of Lemma~\ref{le:closure}, and the sign in \eqref{eq:closurejump} disappears.

\begin{lemma}\label{le:allrays}
Let \(F\) be \(\delta\), an intermediate readout or a finite linear combination of iterated coefficients \(\mathbf D_{a,r}\).
Then \(b_F\) has a single radial element on the plane cut along the rays \([1,\infty)a\), \(a\in\mathcal A\).
It continues along both banks of each cut through the open intervals between the points \(ra\), \(r\ge1\), and on the counterclockwise bank at \(ra\),
\begin{equation}\label{eq:allraysjump}
 b_F\equiv\frac1{2\pi i}\,\operatorname{Sing}_{ra}(\mathbf D_{a,r}F)
\end{equation}
modulo a germ holomorphic at \(ra\).
The clockwise bank is given by the inverse substitution with the opposite overall sign.
\end{lemma}

The proof follows that of Lemma~\ref{le:closure}, with two changes.
The principal element is built in every direction at once.
Tilted bands give Gevrey-one solutions on sectors about each nonreal direction outside the rays of \(\mathcal A\), and the finite strips of Lemma~\ref{le:closure} treat the exceptional directions.
Across a nonreal ray of \(\mathcal A\), the two-seam identity \eqref{eq:twoseam} takes the place of the clock comparison.
With the tag equations \eqref{eq:vtageq} it expands the lateral difference in powers of \(\eul^{-|a|x}\).
After a rotation of that ray to the positive axis, the Laplace argument of Lemma~\ref{le:closure} gives \eqref{eq:allraysjump}.

\begin{proof}
At fixed degrees the construction uses the tuple on finitely many compacta at the untagged root, analytic composition, bounded inversions and finite Laurent shifts.
The periods in \eqref{eq:Ij} and the transport constants are taken at a fixed large height with a margin, the right overlap germs come from finitely many twisted steps on the right at that height, and the curve \(\mathsf C\) is fixed in the left coordinate on a smaller data ball.
For the right inputs the estimates of Steps~1--3 and~6 of the proof of Proposition~\ref{pr:cylinder} apply as for the induced operator.
On tilted finite bands the twisted comparison of Step~5 is made in a common rectification.
On \(|A|<c_h/n\) the forward sum through \(2n\) steps has a single end discrepancy \(O(n^C\eul^{-\Re\ell\,n})\) on the tilted collars, since the horizontal translates stay in a cut sector with \(|z+k|\gtrsim_h|z|+k\) and the perturbed translates cost \(O_h(1+\log(1+k/|z|))\).
Subtracting the Step~5 kernel solution for this discrepancy identifies all limiting jets of the right inputs with the forward coefficients.
The tilted infinite bands give Gevrey-one solutions on sectors of opening greater than \(\pi\) about each nonreal direction outside the rays of \(\mathcal A\), by two neighboring slopes in the same gap, and the inversion of Step~4 identifies the ray transforms with the common germ.
At the exceptional directions the finite capsule strips of the proof of Lemma~\ref{le:closure} give the continuation up to the first action, and these constructions agree on common radial segments.

Across a nonreal direction of \(\mathcal A\), \eqref{eq:twoseam} is an identity on a small sector at fixed free data.
Taylor expansion, including \eqref{eq:vtageq}, gives on \(\nu=\eul^{i\arg a}/x\), \(x\to+\infty\),
\[
 F^+-F^-=\sum_{r=1}^N\eul^{-r|a|x}(\mathbf D_{a,r}F)^-+O(x^{m_N}\eul^{-(N+1)|a|x}),
\]
with the coefficients evaluated on the clockwise solution.
For a uniform remainder scale \(z_i=\nu X_i\), solve the untagged equations first and divide the variations of \(L\) and \(\Lambda\) by \(\nu\).
On a fixed small polydisk in the \(X_i\) the free operations have bounded derivatives, the untagged inverse is bounded and the divided exponential increments are bounded analytic functions with invertible linear part at zero tags, uniformly as \(\nu\to0\).
Cauchy's estimate for old coefficients and truncation of the new one cost fixed powers of \(x\).
On the real rays this is \eqref{eq:jumpexp}, with the angular choices made afresh at each depth and the spectral comparison of Proposition~\ref{pr:cylinder}(6) and Lemma~\ref{le:negray}(1).
Rotate the direction to the positive real axis, so that the density is \(\eul^{i\arg a}b_F(\eul^{i\arg a}t)\), and argue as in the proof of Lemma~\ref{le:closure}.
A monomial \(\nu^{-k}\) gives the indicated pole, the phase of \(\nu^{-k}\), the rotation of the density and the rotated denominator cancel on returning to \(t\), and the tail gives a Cauchy integral on a clockwise ray translated by \(r|a|\), whose cut misses the other points on the counterclockwise bank.
Subtracting the numerator at the moving pole gives the logarithm in \eqref{eq:allraysjump}, and inverting the substitution gives the other bank.
\end{proof}

\emph{Sheets of the eigenvalue.}
Start with the single pair \((0,\delta)\).
In an open region off the current cuts a finite list of pairs \((p,F)\) represents the element \(\sum b_F(t-p)\), and the center \(p\) has the translated cuts \(p+[1,\infty)a\), \(a\in\mathcal A\).
Entries with equal centers are combined linearly.
When a path crosses a cut at \(p+sa\), \(s>1\) not an integer, from its counterclockwise to its clockwise side, the pair is retained and the pairs \((p+ra,\mathbf D_{a,r}F)\), \(1\le r<s\), are added, each new translated germ taken on its clockwise bank.
For the reverse crossing the coefficients of the inverse substitution are added, with the new translated germs on their counterclockwise banks.
All additions at a simultaneous collinear crossing are computed from the old list, and transverse coincidences are avoided by a small perturbation of the path.
At a target \(\mathsf t\in t_*\Z+it_\delta\Z\) sum, over the pairs with \(\mathsf t-p=ra\), the coefficient \(\mathbf D_{a,r}F\) on the counterclockwise bank, or minus the inverse coefficient on the clockwise bank, and call the result \(H_{\mathsf t}\).

\begin{theorem}\label{th:lattice}
\begin{enumerate}
\item The germ \(\mathsf b_\delta\) continues along every path in \(\C\) that avoids \(t_*\Z+it_\delta\Z\) after departure, and the rules above compute the continuation.
At a target \(\mathsf t\) the singular expression is \(\operatorname{Sing}_{\mathsf t}(H_{\mathsf t})/(2\pi i)\), the pole order is \(1+\max\{k\ge0:[\nu^{-k}]H_{\mathsf t}\ne0\}\) when this set is nonempty, and the logarithm is present exactly when the positive part of \(H_{\mathsf t}\) is nonzero.
\item The set of points of \(\C\) that are singular on some determination of \(\mathsf b_\delta\) is exactly
\[
 \frac{\pi^2}{L_\infty}\Z+i\,\frac{\pi\log\delta_\infty}{L_\infty}\Z=t_*\Z+it_\delta\Z .
\]
\item On the radial approach along \(\pm it_\delta[0,1)\), \(\mathsf b_\delta\) has at \(\pm it_\delta\) a simple pole and a nonzero logarithmic term.
At \(it_\delta\) the coefficient of \(1/(it_\delta-t)\) is \(\mathsf J_{\mathrm v}/(2\pi i)\), and the lower point is its reflection.
On each bank of the imaginary rays the point \(\pm rit_\delta\) has a pole of order exactly \(r\) and a nonzero logarithmic term.
\item The point \(t_*+2it_\delta\) is regular on the radial determination and is a pole of order three, with a nonzero logarithmic term, on the determination obtained by one positive circuit about \(t_*\).
\end{enumerate}
\end{theorem}

So the boundary of the strip \(|\Im t|<t_\delta\) can be crossed at every point outside the lattice, on every determination.
Theorem~\ref{th:stokes}(2) gives an initial slit-strip domain for the principal element.
At each boundary point outside the lattice the element admits local continuation across the boundary on every determination.
Lemma~\ref{le:allrays} gives a radial element on the plane with the indicated cuts, including points outside the strip.
The set in (2) is a projection over determinations: different sheets have different singular sets.

\begin{proof}
\emph{Continuation.}
Just past the first point of a cut the counterclockwise boundary value minus the clockwise one is the translated \(b_{F_1}\), with \(F_1=\mathbf D_{a,1}F\), since the two logarithms in \eqref{eq:allraysjump} differ by \(-2\pi i\).
Continuing this identity past each later point on the clockwise side and adding the new jump there proves the crossing rule by induction, the earlier translated terms being taken on the clockwise bank.
The reverse rule follows by composition of series in one tag.
No cut leaves a term at its own origin.
Along a polygonal path of length \(l_0\), a descendant center at the current point \(t\) satisfies \(\sum|ra|+|t-p|\le l_0\) over its ancestral shifts, since at a crossing the new center lies on the segment from the old center to \(t\).
The nonzero shifts have length bounded below and are locally finite, so only finitely many centers and cuts enter.
In a disk missing the lattice every term can be continued along the straight segments of the disk, and each individual principal term has at most one cut through a given point and extends across it by \eqref{eq:allraysjump} on the gap.
Polygonal homotopy by straight interpolation then gives single-valued continuation in the disk, and a compact path avoiding the lattice after departure is covered by finitely many such disks.
At a target all terms other than those with \(\mathsf t-p=ra\) are regular, and \eqref{eq:allraysjump} gives the singular expression.
A positive loop at \(\mathsf t\) adds \((\mathsf t,-H_{\mathsf t})\), and the element extends across \(\mathsf t\) exactly when \(H_{\mathsf t}=0\), since a principal part cannot cancel a nonzero logarithmic coefficient.
This proves (1), and the inclusion of the singular set in the lattice.

\emph{Two generators.}
Let \(a=\sigma t_*\) and \(b'=\tau'it_\delta\) with \(\sigma,\tau'=\pm1\).
Let \(J\) be the first horizontal constant for \(L\) and \(K\) the first vertical constant for the marked eigenvalue, with the chosen orientations, both nonzero by Lemma~\ref{le:negray} and Proposition~\ref{pr:vertical}.
Put \(\gamma=J_{\sigma,\delta}/J_{\sigma,L}\), independent of \(\sigma\) by Lemma~\ref{le:negray}.
We need
\begin{equation}\label{eq:gammaineq}
 \gamma>\delta_\infty\log\delta_\infty/L_\infty .
\end{equation}
Indeed \(\gamma=-q_\infty I_\delta/I_q\) in the notation of Proposition~\ref{pr:firstindex}.
The bounds there give \(-I_\delta>6.82\), \(I_q<.00735\) and \(q_\infty>.03338\), so \(\gamma>30\).
By Lemmas~\ref{le:root} and~\ref{le:projection}, \(L_\infty>3.399\), \(\delta_\infty<29.58\) and \(2\log\delta_\infty<6.774\), so \(\delta_\infty\log\delta_\infty/L_\infty<30\).
Put
\[
 c_1=\tau'i\pi\Bigl(\frac{\log\delta_\infty}{L_\infty^2}-\frac\gamma{\delta_\infty L_\infty}\Bigr),\qquad d_1=-\frac{\tau'i\pi}{\delta_\infty L_\infty},
\]
so that \(p_*\sigma\) is nonzero real and \(c_1\), \(d_1\) are nonzero imaginary.
Use one tag of each kind scaled by \(\nu\), with divided tags \(X\) and \(Y\).
At degree zero in \(\nu\), after dividing the variations by \(\nu\), the variation of \(L\) is \(V\) and the marked variation is \(\gamma V+W\), where
\begin{equation}\label{eq:twotag}
 V=JX\eul^{\sigma p_*V},\qquad W=KY\eul^{c_1V+d_1W} .
\end{equation}
Indeed the free substitutions of degree two and higher cost an extra power of \(\nu\), the vertical one has zero first variation on the matching data, and the two rows are the differentials of the negative moving actions in \eqref{eq:vtageq}.
So a coefficient of total degree \(m+n\) has no power below \(\nu^{1-m-n}\), and for \(m,n\ge1\) its coefficient at that power in the marked output is, by inversion first in \(Y\) and then in \(X\),
\begin{equation}\label{eq:mixedlead}
 \frac{K^n(nd_1)^{n-1}}{n!}\cdot\frac{J^m\,nc_1(nc_1+m\sigma p_*)^{m-1}}{m!}\ne0 ,
\end{equation}
since the real and imaginary parts of \(nc_1+m\sigma p_*\) are separately nonzero.
For a pure vertical coefficient the first factor alone applies, and for successive first coefficients one uses independent tags of each kind and the square-free monomial, which multiplies \eqref{eq:mixedlead} by \(m!n!\) independently of the order.
For the clockwise bank the inverse vertical substitution has first constant \(-K\) and the same moving action, so the same computation applies.

\emph{The vertical banks and the axes.}
By \eqref{eq:allraysjump} and the pure vertical case of \eqref{eq:mixedlead}, the \(r\)-th vertical point has a pole of order exactly \(r\) on both banks.
For a nonzero logarithm append one more vertical first tag, keeping the existing coefficient compulsory.
If the coefficient had no positive part, its Borel transform would vanish and could have no singular term after continuation, contrary to \eqref{eq:allraysjump} for the appended tag.
At \(it_\delta\) on the radial approach the coefficient of \(1/(it_\delta-t)\) is \(\mathsf J_{\mathrm v}/(2\pi i)\) by Proposition~\ref{pr:vertical}, and the conjugate point is symmetric.
This proves (3).
The points of \(t_*\Z\setminus\{0\}\) are singular by Theorem~\ref{th:sheets}, and a singular return to \(0\) occurs inside the strip by the same theorem.

\emph{Mixed points.}
For \(ma+nb'\) with \(m,n\ge1\) take the word with \(m\) horizontal and then \(n\) vertical unit increments.
At each intermediate center take the difference made by a positive loop.
By \eqref{eq:allraysjump} this leaves, up to sign, the shifted transform of the next first coefficient, and the straight segment to the next center contains no other lattice point.
At the last center the singular expression of the iterated difference has nonzero polar coefficient by \eqref{eq:mixedlead}.
Since the difference is a finite integral combination of actual continuations, at least one of them is singular.
This proves (2).

\emph{The order-three lift.}
Approach \(t_*\) from the left, stop at \(t_*-\epsilon\), make one positive circle of radius \(\epsilon\) about \(t_*\), then ascend at real part \(t_*-\epsilon\) and approach \(t_*+2it_\delta\) from the left.
Without the circle this is the radial determination, which is regular at the target, since no ray of \(\mathcal A\) has a cut starting in \(0<\Re t<t_*\), \(\Im t>0\), and the direction of the target is not in \(\mathcal A\).
The circle adds exactly \(-b_{F_1}(t-t_*)\), with \(F_1=\mathbf D_{t_*,1}\delta\), and its continuation on this path lies on the counterclockwise bank of the positive imaginary ray in the translated coordinate, since no cut starts in \(-t_*<\Re(t-t_*)<0\), \(\Im t>0\).
By \eqref{eq:mixedlead} with \((m,n)=(1,2)\) its coefficient of \(\nu^{-2}\), including the sign of the loop, is \(-2K^2d_1Jc_1\ne0\), so the pole has order three.
Another compulsory vertical tag gives a nonzero logarithm, as above.
\end{proof}

\subsection{The edge of the complex domain}\label{su:sharp}

Theorem~\ref{th:logdomain} gives a domain of extension \(\Re d>C\log(2+|d|)\) for all sufficiently large \(C\).
For such a domain the boundary carries no singularity.
If \(C_0\) is admissible and \(C>C_0\), every finite boundary point of \(\{\Re d>C\log(2+|d|)\}\) satisfies \(\Re d=C\log(2+|d|)>C_0\log(2+|d|)\), so it lies in the domain for \(C_0\) and is a regular point.
The right question is therefore the sharp logarithmic slope and offset of the actual edge.
The Stokes coefficients answer it at large modulus.

Use the independent multiplier coordinate \(\varpi=1/A\), so that \(d=2\varpi L\) on the physical branch, and put
\[
 \Theta=\eul^{-2\pi^2\varpi},\qquad\gamma=\frac{L_\infty}{\pi^2},\qquad\mu_1=\frac{L_1}{L_\infty},\qquad\kappa_q=\frac{\mathsf c_q}{q_\infty},\qquad
 \Delta_*=\mu_1+\gamma\Bigl(1+\log\frac{\pi^2|\kappa_q|}{L_\infty^2}\Bigr).
\]
By Theorem~\ref{th:stokes}, \(\kappa_q\ne0\) and \(\mathsf c_\delta\ne0\), since their imaginary parts are nonzero.

\begin{theorem}\label{th:sharpdomain}
Let \(\phi\) denote any of \(q\), \(q^{-1}\), \(L\), \(|\alpha|\), \(\delta\), and \(G\) on a fixed complex neighborhood of \([0,1]\).
\begin{enumerate}
\item For every \(\epsilon>0\) there is \(R_\epsilon\) such that the physical functions of the final branch extend to single-valued holomorphic functions on the component containing the large positive reals of
\[
 \{|d|>R_\epsilon,\ \Re d>\gamma\log|d|+\Delta_*+\epsilon\},
\]
where they equal their limits plus \(O(1/|d|)\).
\item There are conjugate sequences \(d_n\), \(\bar d_n\) of simple square-root branch points of all these functions on this determination, with
\[
 d_n=2L_\infty v_n+\mu_1+\gamma\Bigl(1+\log\frac{2\pi^2\kappa_qv_n}{L_\infty}\Bigr)+O\Bigl(\frac{\log n}n\Bigr),\qquad v_n=-\frac{in}\pi,
\]
for a fixed continuous choice of the logarithm along the negative imaginary axis.
They satisfy \(\Re d_n=\gamma\log|d_n|+\Delta_*+o(1)\).
Each \(d_n\) is reached from the domain of (1) along a horizontal segment from the right, which lies in \(\{\Re d>\gamma\log|d|+\Delta_*-\epsilon\}\) for large \(n\).
In particular \(+\epsilon\) in (1) cannot be replaced by \(-\epsilon\), and the least admissible logarithmic slope at infinity is \(\gamma=(-\log q_\infty)/\pi^2=1/t_*\).
\item For every \(M>0\), the same functions extend to the large-modulus part of \(\{\Re d>\gamma\log|d|+\Delta_*-M\}\) with the leftward horizontal rays from the points \(d_n\) and \(\bar d_n\), endpoints included, removed.
\end{enumerate}
\end{theorem}

No assertion is made about a maximal domain at bounded complex orders.
Near order one, Proposition~\ref{pr:celcont} and Theorem~\ref{th:folds} give continuations with unboundedly many determinations and square-root branch points accumulating at \(d=1\), and Section~\ref{su:complexsheets} describes the sheets of the continuation there.
The slits in (3) are choices of cuts, not natural boundaries.

Two inputs are needed besides Theorem~\ref{th:stokes}: the analytic recovery of the straight clocks from the lateral ones with the exponential as an independent variable, and a version of the eigenvalue readout that is holomorphic on a half-plane in \(\varpi\).

\begin{lemma}\label{le:frozen}
There are \(K_0\) and a small ball of free data such that the induced spectral readout \(\mathsf D(A,x)\) of the proof of Theorem~\ref{th:allorders}, with its infinite forward tail and the return and scale held fixed, is holomorphic and bounded on \(\{\Re(1/A)>K_0\}\times\text{ball}\), together with its derivatives in \(x\) on a smaller ball, and \(\mathsf D(A,x)=\mathsf D(0,x)+O(|A|)\) there.
\end{lemma}

\begin{proof}
Use the variable \(y=u^{-2}/(2\beta\eul^A)\) of Step~1 of the proof of Proposition~\ref{pr:cylinder}.
One order further, \(y_{i+1}=E_A(y_i+1+c_1/y_i+O(|y_i|^{-3/2}))\) with \(E_A=\eul^{2A}\) and \(c_1\) bounded and common to both arms.
Put \(\rho=|A|\), \(a_1=\Re A\), \(K=a_1/\rho^2=\Re(1/A)\), \(p_A=1-E_A^{-1}\), \(b_i=1+p_Ay_i\), \(h_i=y_i/b_i\) and \(v_i=y_i-c_1b_i\log h_i\).
In the affine model \(b_{i+1}=E_Ab_i\) and \(h_{i+1}/h_i=1+1/y_i\).
With \(\varepsilon_i=c_1/y_i+O(|y_i|^{-3/2})\), the multiplier of \(h\) is \((1+(1+\varepsilon_i)/y_i)/(1+p_A\varepsilon_i/b_i)\), and taking the small logarithm gives
\begin{equation}\label{eq:signedcancel}
 E_A^{-1}v_{i+1}-v_i-1=O\bigl(\rho+|y_i|^{-3/2}+\rho|y_i|^{-1}(1+|\log h_i|)\bigr).
\end{equation}
The factor \(b_i\) in \(v_i\) is essential: it removes the logarithmic loss per turn of the absolute estimate in the proof of Theorem~\ref{th:logdomain}.
Let \(Y_i=y_0+(1-E_A^{-i})/p_A\) be the affine comparison.
Take the entry modulus large in a narrow positive sector, then \(K\) large compared with its maximum.
For \(i\le c_0/\rho\), \(|Y_i|\gtrsim|y_0|+i\).
For later \(i\), \(\rho^{-1}\min(a_1i,1)\lesssim|Y_i|\lesssim1/\rho\), from \(|1-E_A^{-i}|\ge1-\eul^{-2a_1i}\).
The points \(p_AY_i\) lie in the disk of radius one about \(1+p_Ay_0\), so \(\arg h_i\) has a single bounded lift, also for the true points under the induction hypothesis \(|E_A^{-i}y_i-Y_i|\le\eta_0|Y_i|\) with \(\eta_0\) small.
So \(|b_i|\asymp\eul^{2a_1i}\), \(|\log h_i|\le C+\log|Y_i|\), and the last term of \eqref{eq:signedcancel} is \(O(\rho)\).
On every block of \(\lceil1/\rho\rceil\) indices the sum of \(|Y_i|^{-3/2}\) is bounded.
Before \(a_1i=1\) with \(|\Im A|\ge\rho/2\) this uses \(|1-E_A^{-i}|\gtrsim a_1i+\operatorname{dist}(i\Im A,\pi\Z)\), which grows linearly away from a bounded number of crossings per block.
If \(|\Im A|<\rho/2\) then \(a_1\asymp\rho\), and after \(a_1i=1\), \(|Y_i|\gtrsim1/\rho\).
So the weighted error up to \(j\) is \(O(1+\min(j\rho,\rho/a_1))\), and undoing the change of variable adds \(O(1+\log|y_0|+\log|Y_j|)\).
Divided by \(|Y_j|\) the total is small after first deepening the entry and then increasing \(K\), which closes the induction.
Consequently all induced words stay in the tube with a common margin for \(\Re(1/A)>K_0\), the reciprocal derivative products are \(O((1+\xi)^j)\), and the induced series converges uniformly.
The bordered solve is uniformly close to its limit by a finite part and a uniform tail.
This gives holomorphy and the bounds.
The \(2m\)-word readouts are holomorphic on \(|A|<c/m\) and their successive differences there are \(O(\eul^{-\lambda m})\) on smaller disks, as in Step~1 of the proof of Proposition~\ref{pr:cylinder}.
On the half-plane, the infinite readout and the \(2m\)-word readout differ by \(O(\eul^{-\lambda m})\) by the uniform orbit and reciprocal-product bounds.
For \(m=\lfloor c/(2|A|)\rfloor\), telescope the finite readout down to a fixed index and apply Cauchy's estimate to each difference on its Taylor disk.
The first and second derivative bounds are summable since \(\sum_jj^2\eul^{-\lambda j}<\infty\).
The terminal tails at \(A\) and at zero, and the tail in the linear Taylor coefficient, are exponentially small.
This gives \(\mathsf D(A,x)=\mathsf D(0,x)+A\mathsf D_1(x)+O(|A|^2)\) uniformly on a smaller free-data ball, and in particular the estimate in the lemma.
The stronger expansion justifies differentiating the frozen term in the subsequent fold calculation on fixed-radius disks in \(\varpi\).
\end{proof}

\begin{lemma}\label{le:recover}
Let \(\theta>0\) be small and nonresonant, and let \(\mathcal S^+\) be a reduced sector of opening greater than \(\pi\) about the direction of the upper sectorial solutions of Proposition~\ref{pr:cylinder}(5).
There are \(r>0\) and functions \(x(A,\mathsf y)\), \(\widehat L(A,\mathsf y)\), holomorphic for small \(A\in\mathcal S^+\) and \(|\mathsf y|<r\), with the following properties.
The data \(x(A,0)\) are the upper sectorial data, and \(x(A,\Theta_A)\) are the physical data for small real \(A>0\).
Moreover \(\partial_{\mathsf y}\widehat L(A,0)=\kappa_q+O(|A|)\), \(\partial_{\mathsf y}\mathsf D(A,x(A,\mathsf y))|_{\mathsf y=0}=-\mathsf c_\delta+O(|A|)\) on the intersection with \(\Re(1/A)>K_0\).
\end{lemma}

\begin{proof}
Fix small real \(A>0\) and the upper clocks \(\mathsf V_R\), \(\mathsf V_L\).
In \eqref{eq:recursion} replace \(\Theta_A\) by an independent variable \(\mathsf y\) and solve for the straight clocks \(\mathsf U_R\), \(\mathsf U_L\).
The Fourier coefficients on the right use the given lateral clocks and the straight clock on its own anchor band, which is needed only on a fixed compact rectangle of width several periods.
For example \([\mathsf V_L:\mathsf U_R]_{-j}\) is extracted on a horizontal unit segment in the variable \(\mathsf U_R\) below the bend, by inverting \(\mathsf U_R\) there and evaluating the given \(\mathsf V_L\).
The differences of constants are read from the anchor values by \eqref{eq:dsigma}.
Use the supremum norm of functions holomorphic on the open anchor rectangles and continuous on their closures.
On a small fixed ball about the limiting clocks, the inverse evaluations on strictly interior compacta are defined by Rouch\'e's theorem on small circles, and their derivatives in the functions are bounded.
The Fourier functionals and the pointwise factors in \eqref{eq:recursion} have norms and first derivatives at most \(C\eul^{Cj}\) on the whole rectangles.
So for \(|\mathsf y|<r\), with \(r\) independent of small \(A\), the right sides define an analytic map \(\mathsf U=\mathsf V+O(\mathsf y)\) with derivative \(O(\mathsf y)\) in \(\mathsf U\), and its unique fixed point is analytic in \(\mathsf y\).
The actual straight clocks solve the equations at \(\mathsf y=\Theta_A\) and lie in the uniqueness ball.
The projected data solve with these clocks has a uniform analytic disk in \(\mathsf y\), by bounded inversion on a smaller ball.

Now replace the given lateral data by their holomorphic extensions to \(\mathcal S^+\).
Only the analytic coefficient operations are extended, and the disk in \(\mathsf y\) is kept.
This defines \(x(A,\mathsf y)\), holomorphic in both variables, with the stated value at \(\mathsf y=0\) and, by uniqueness, at \(\mathsf y=\Theta_A\) on the real ray.
The linear term in \(\mathsf y\) of the right clock is \(-\eul^{2\pi id_{\sigma,A}}[\mathsf V_L:\mathsf U_{R,\mathrm{opp}}]_{-1}\eul^{-2\pi i\mathsf U_R}\) at \(\mathsf y=0\).
By Lemma~\ref{le:transfer} it tends to the negative of the first-mode change \eqref{eq:leftforcing}.
The data derivative in \(\mathsf y\) at \(0\) therefore tends to \(-\mathsf h\dot x\), where \(\dot x\) is the response defining \(\rho_q\) and \(\rho_\delta\).
This gives the derivative of \(q\) as \(-\mathsf c_q\), of \(\widehat L=-\log q\) as \(\mathsf c_q/q_\infty=\kappa_q\), and of the readout as \(-\mathsf c_\delta\), in the limit \(A\to0\).
These coefficients are bounded holomorphic on \(\mathcal S^+\) with Gevrey-one expansions, so the errors are \(O(|A|)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sharpdomain}]
The upper sector \(\mathcal S^+\) of \(A\) corresponds to a neighborhood at infinity of the closed fourth quadrant of \(\varpi\).
For \(\Re\varpi>K\) with \(K\) large, \(|\Theta|<r\), so Lemma~\ref{le:recover} defines the analytic functions \(x(1/\varpi,\Theta)\) there.
They agree with the physical data on the real axis, so they continue the physical germ.
For the eigenvalue compose with the readout of Lemma~\ref{le:frozen}.
With \(\widehat L(A,0)=L_\infty+\mu_1A/2+O(A^2)\), which follows from \(L=L_\infty+L_1\nu+O(\nu^2)\) and \(\nu=A/(2L)\), one obtains
\begin{equation}\label{eq:edgeexp}
\begin{aligned}
 L(\varpi)&=L_\infty+\frac{\mu_1}{2\varpi}+O(\varpi^{-2})+\bigl(\kappa_q+O(\varpi^{-1})\bigr)\Theta+O(\Theta^2),\\
 \delta(\varpi)&=\delta_\infty+O(\varpi^{-1})+\bigl(-\mathsf c_\delta+O(\varpi^{-1})\bigr)\Theta+O(\Theta^2),\\
 G(\varpi)&=G_\infty+O(\varpi^{-1})+O(\Theta),
\end{aligned}
\end{equation}
the last in the analytic norm on a fixed neighborhood of \([0,1]\).
The estimates hold on a neighborhood of the closed fourth quadrant at infinity, also for derivatives on disks of fixed radius further inside, and the first quadrant follows by reflection.
In the strip where \(|\varpi\Theta|\le C\), the order is
\begin{equation}\label{eq:edgeorder}
 d(\varpi)=2\varpi L(\varpi)=2L_\infty\varpi+\mu_1+2\kappa_q\varpi\,\eul^{-2\pi^2\varpi}+O(1/|\varpi|),
\end{equation}
and the error remains of this order under a fixed number of derivatives on smaller disks, by enlarging \(C\).

For (1), let \(d\) lie in the lower half of the domain of (1).
Put \(\zeta=(d-\mu_1)/(2L_\infty)\) and \(\mathsf u=2\pi^2(\varpi-\zeta)\).
For \(|\mathsf u|\le1\), \(|\varpi\Theta|\) is bounded, and \eqref{eq:edgeorder} reduces \(d(\varpi)=d\), after division by \(\gamma=2L_\infty/(2\pi^2)\), to
\[
 \mathsf u+\frac{2\pi^2\kappa_q}{L_\infty}\,\zeta\,\eul^{-2\pi^2\zeta}\,\eul^{-\mathsf u}+O(1/|d|)=0 .
\]
Since \(2\pi^2\Re\zeta>\log|d|+(\Delta_*-\mu_1+\epsilon)/\gamma\) and \(|\zeta|=|d|(1+o(1))/(2L_\infty)\), the coefficient of \(\eul^{-\mathsf u}\) has modulus at most \(\eul^{-1-\epsilon/\gamma}(1+o(1))\).
On \(|\mathsf u|=1\) the last two terms have modulus less than one, so Rouch\'e's theorem gives exactly one simple root in the disk, holomorphic by uniqueness.
At large real \(d\) it is the positive real root, by \eqref{eq:edgeorder}.
Reflection gives the upper half, and the two constructions glue on the real axis.
Composing \eqref{eq:edgeexp} with this root, and using \(|\alpha|=\eul^{1/(2\varpi)}\) and \(|\Theta|=O(1/|\varpi|)\) there, gives the bounds.

For (2), put \(\varpi_n^0=v_n'+(2\pi^2)^{-1}\log(2\pi^2\kappa_qv_n'/L_\infty)\) with \(v_n'=-in/\pi\), the logarithm chosen continuously along the sequence.
Then \(\eul^{-2\pi^2\varpi_n^0}=L_\infty/(2\pi^2\kappa_qv_n')\), and on every fixed disk in \(\mathsf u\),
\[
 \frac{d(\varpi_n^0+\mathsf u/(2\pi^2))-2L_\infty\varpi_n^0-\mu_1}{\gamma}=\mathsf u+\eul^{-\mathsf u}+O\Bigl(\frac{\log n}n\Bigr),
\]
with the same estimate for derivatives by Cauchy's estimate.
The derivative of \(\mathsf u+\eul^{-\mathsf u}\) has a simple zero at \(0\) and no other zero in \(|\mathsf u|<1\).
Rouch\'e's theorem and the linear lower bound for the derivative near \(0\) give a unique simple critical point \(\varpi_n=\varpi_n^0+O(\log n/n)\), and the critical value \(d_n=d(\varpi_n)\) has the stated expansion with \(v_n=v_n'\).
Taking real parts, and using \(|d_n|/(2L_\infty|v_n|)\to1\), gives \(\Re d_n=\gamma\log|d_n|+\Delta_*+o(1)\).
At \(\varpi_n\) the readouts have nonzero derivatives in \(\varpi\).
Indeed \(d'(\varpi_n)=0\) gives \(L'=-L/\varpi_n\ne0\), so \(q'\) and \((q^{-1})'\) are nonzero, and \((\eul^{1/(2\varpi)})'\ne0\).
By \eqref{eq:edgeexp}, \(\delta'(\varpi_n)=2\pi^2\mathsf c_\delta\Theta(\varpi_n)+O(|\varpi_n|^{-2})\), and \(|\Theta(\varpi_n)|\asymp1/|\varpi_n|\), so \(\delta'(\varpi_n)\ne0\) for large \(n\).
If the derivative of \(G\) in \(\varpi\) vanished identically in space, the fixed point \(c\) would have zero velocity, because its multiplier is near \(-1\).
Then the multiplier would have zero velocity, contradicting \(G'(c)=-\eul^{-1/(2\varpi)}\).
A simple critical point of \(d(\varpi)\) with nonzero readout derivative gives a nonzero square-root term in \(d-d_n\).

For the access, put \(\Psi_n(\mathsf u)=(d(\varpi_n+\mathsf u/(2\pi^2))-d_n)/\gamma\).
It converges normally on bounded disks to \(\Psi(\mathsf u)=\mathsf u+\eul^{-\mathsf u}-1\), with \(\Psi_n(0)=\Psi_n'(0)=0\) exactly.
For \(t>0\) the inverse of \(\Psi\) with positive values is \(\mathsf u=1+t+W_0(-\eul^{-1-t})\), with \(W_0\) the principal Lambert function, as direct substitution shows, and \(|\mathsf u-(1+t)|<1\).
At \(d=d_n+\gamma t\) the variable of (1) is \(2\pi^2(\varpi-\zeta)=\mathsf u-1-t+o(1)\).
So at a large fixed \(t\), for which \(d_n+\gamma t\) lies in the domain of (1), the perturbed inverse is the root selected in (1).
On compact positive \(t\)-intervals down to any small \(t>0\) the derivative of \(\Psi\) is nonzero, and the inverse persists by the implicit function theorem.
Near \(0\) write \(\Psi_n(\mathsf u)=\mathsf u^2g_n(\mathsf u)\) with \(g_n(0)\to1/2\), and use the chart \(\mathsf u\sqrt{g_n(\mathsf u)}\) with the determination near the positive one.
This reaches \(d_n\) along the segment \(\{d_n+\gamma t:t>0\}\), which lies in \(\{\Re d>\gamma\log|d|+\Delta_*-\epsilon\}\) for large \(n\).
A holomorphic extension there would compose with \(d(\varpi)\) to a function with zero derivative at \(\varpi_n\), contradicting the nonzero readout derivatives.
Reflection gives the conjugate sequence.

For (3), cover the strip left uncovered by (1) with \(\epsilon=\gamma/2\) by the rectangles \(-M/\gamma-2\le\Re t\le3\), \(|\Im t|\le\pi+1/4\) in \(t=(d-d_n)/\gamma\).
Successive centers are spaced \(2\pi+o(1)\) apart in these units, so adjacent rectangles overlap in a connected horizontal band that meets the domain of (1).
On a rectangle slit along \(t\le0\), the model inverse \(1+t+W_0(-\eul^{-1-t})\) is holomorphic, since the principal Lambert cut has no other preimage in the rectangle: the other horizontal preimages lie at imaginary parts \(2\pi j\), \(j\ne0\).
Away from a small disk about \(0\) it extends separately up to each bank, since the Lambert values stay finite, by the differential equation \(dW/dz=W/(z(1+W))\) on compact segments avoiding \(0\) and \(-1/\eul\), and the only critical preimage of a finite nonzero argument is the tip.
So on the rectangle with the two banks separated and the small disk removed, the inverse is bounded and its implicit derivative is bounded away from zero.
A finite cover by implicit neighborhoods gives a unique nearby inverse of \(\Psi_n\) there for large \(n\).
The square-root charts above fill the slit disk and glue by agreement near positive \(t\).
On the overlaps with each other and with the domain of (1) the inverses agree by the identity theorem, and reflection completes the construction.
\end{proof}

The proof uses three facts of different kinds.
The nonvanishing of \(\kappa_q\) and \(\mathsf c_\delta\) is Theorem~\ref{th:stokes}.
The recovery in Lemma~\ref{le:recover} turns the lateral expansion into an analytic function of an independent exponential.
The eigenvalue is read out after the matching, by Lemma~\ref{le:frozen}, and not by extending tilted sums across the accumulating resonant directions.
\section{Algebraic points on the curve}\label{se:counting}

For a point \(P=(x,y)\) with real algebraic coordinates, let \(H(P)\) be the maximum of the absolute multiplicative Weil heights of \(x\) and \(y\).
For a subset \(X\subset\R^2\) and \(k\ge1\), let \(N_k(X,H)\) be the number of points of \(X\) whose coordinates have degree at most \(k\) and with \(H(P)\le H\).
In every sum \(\sum_PH(P)^{-s}\) over a set \(X\) below, \(P\) runs over the points of \(X\) whose coordinates are real algebraic of individual degree at most \(k\).
The counting theorem of Pila and Wilkie \cite[Theorem~1.8]{PW} and its bounded-degree form due to Pila \cite{Pila09} bound \(N_k\) by \(O(H^\eta)\) on the transcendental part of a set definable in an o-minimal structure.
Jones and Wilkie \cite{JW} give the locally polynomially bounded framework.
Binyamini and Novikov \cite{BN17} and Binyamini, Novikov and Zak \cite{BNZ} obtain polylogarithmic bounds under restricted-elementary and restricted-Pfaffian hypotheses, respectively.
Binyamini, Carmon and Novikov \cite{BCN} give the algebraic-curve covering applied below.

\subsection{Near order one}\label{su:countone}

\begin{theorem}\label{th:countone}
There is \(\varepsilon_0>0\) such that on \(I_0=(1,1+\varepsilon_0]\) the three curves
\[
 X_\delta=\{(d,\delta(d))\},\qquad X_\alpha=\{(d,\alpha(d))\},\qquad X_{\delta,\alpha}=\{(\delta(d),\alpha(d))\}\qquad(d\in I_0)
\]
are definable with real parameters in \(\Ranexp\) and have empty algebraic part.
For each of them, each \(k\ge1\) and each \(\eta>0\), \(N_k(X,H)=O_{X,k,\eta}(H^\eta)\) for \(H\ge2\).
The same bound counts the corresponding orders for \(X_{\delta,\alpha}\).
For fixed \(k\) the points counted by \(N_k(X,H)\) are covered by \((\log H)^{O_{X,k}(1)}\) algebraic curves of degree \(O_{X,k}(\log H)\).
\end{theorem}

\begin{proof}
By Theorem~\ref{th:cel}, \(\delta(d)=\Lambda(c,w)\) and \(\alpha(d)=-1/(c(1-G_0(c,w)))\) with \(G_0=g_{c,w}(1)\), where \(G_0\) and \(\Lambda\) are real holomorphic on a polydisk, \(G_0(0,w)=0\) and \(\Lambda(0,w)=2+w\).
Here \(c=\cCEL\) is the auxiliary parameter of Section~\ref{su:celchart}.
The functions \(u=W(1/(\eul\varepsilon))\), \(w=1/u\) and \(c=\eul^{-1-u}\) are definable in the real exponential field.
On a closed real rectangle in the polydisk, rescaled to \([-1,1]^2\), \(G_0\) and \(\Lambda\) are restricted analytic functions.
Choose \(\varepsilon_0\) so that the curve stays in the rectangle.
This proves definability in \(\Ranexp\), which is o-minimal by van den Dries and Miller \cite{vdDM}.

Put \(\mathsf s=\delta-2\) and \(\mathsf t=1/\alpha\).
In the parameter \(w>0\), \(c=\eul^{-1-1/w}\), \(d-1=cw\), \(\mathsf s=w+O(c)\) and \(\mathsf t=-c(1+O(c))\), with \(c=o(w^N)\) for every \(N\).
No nonzero polynomial vanishes on any of the three curves.
For \((d-1,\mathsf s)\) expand in powers of \(d-1\), take the least power whose coefficient \(P_j(\mathsf s)\) is nonzero, and divide by \((cw)^j\).
The later terms are \(O(cw)\), while \(P_j(\mathsf s(w))\) is asymptotic to a nonzero constant times a power of \(w\).
The pair \((\mathsf s,\mathsf t)\) is treated in the same way, with \(\mathsf t\sim-c\).
For \((d-1,\mathsf t)\) take the homogeneous part \(P_m\) of least degree and divide by \(c^m\).
The result is \(P_m(w,-1)+O(c)\), and \(P_m(w,-1)\) is a nonzero polynomial since the monomials of a binary form give distinct powers of \(w\).
Shifts and reciprocals preserve the existence of a polynomial relation.
A positive-dimensional semialgebraic subset of a curve lies in the zero set of a nonzero polynomial, and its preimage in the parameter interval is infinite and definable, hence contains an interval.
This gives a polynomial identity on an interval, hence on the whole connected branch by analyticity, which is excluded.
So the algebraic parts are empty.

The bounded-degree counting theorem \cite{Pila09} gives the bound \(O(H^\eta)\), using individual degree and Weil height directly.
For orders on \(X_{\delta,\alpha}\), \(\delta\) is strictly increasing on \(I_0\) after shrinking, since \(\Lambda=2+w+cL_1(c,w)\) with \(L_1\) holomorphic and \(dc/dw=c/w^2\), so \(d\Lambda(c(w),w)/dw=1+O(c/w^2)\).
For the cover, apply \cite[Theorem~C]{BCN} after compressing each coordinate by \(x\mapsto(1+x/(1+|x|))/2\).
On each sign interval this is a rational map of degree one with an inverse of the same kind, it changes heights by at most a factor \(4\), and pullback at most doubles degrees.
The joint degree of a point of individual degree \(k\) is at most \(k^2\).
\end{proof}

The cover is an application of the interpolation theorem \cite[Theorem~C]{BCN}.
The other assertions of Theorem~\ref{th:countone} do not depend on it.

The exact model \(G_0=0\), \(\Lambda=2+w\) has the same leading scales and is definable in the real exponential field, so the leading scales alone decide nothing about definability in smaller structures.
The actual curves are not definable in the smaller structures used for polylogarithmic counting.
Let \(\R^{\mathrm{RE}}_{\exp}\) be the expansion of the real exponential field by the restricted elementary functions, as in \cite{BCN}.
A restricted sub-Pfaffian set is the projection of a set defined by polynomial equations and inequalities in the variables and in Pfaffian functions restricted to a bounded box, as in \cite{BNZ}.

\begin{theorem}\label{th:nondef}
After shrinking \(\varepsilon_0\), let \(J\subset I_0\) be a nonempty open interval.
None of the arcs \(\{(d,\delta(d))\}\), \(\{(d,\alpha(d))\}\) and \(\{(\delta(d),\alpha(d))\}\), \(d\in J\), is definable with real parameters in \(\R_{\exp}\) or in \(\R^{\mathrm{RE}}_{\exp}\), and none of them is a restricted sub-Pfaffian set.
\end{theorem}

The proof combines Theorem~\ref{th:diffindep} with Lemma~\ref{le:defDA} of Appendix~\ref{ap:applications}.
That lemma says that a function of one variable that is definable in one of these structures satisfies a nonzero algebraic differential equation over \(\R(x)\) on some open interval.

\begin{proof}
Shrink \(\varepsilon_0\) so that \(I_0\subset(1,1+\varepsilon_1)\), with \(\varepsilon_1\) as in Theorem~\ref{th:diffindep}.
For the first two arcs, Lemma~\ref{le:defDA} would give a nonzero algebraic differential equation for \(\delta\) or for \(\alpha\) over \(\R(d)\) on an open subinterval, which Theorem~\ref{th:diffindep} excludes.
For the third arc, \(\delta'>0\) on \(I_0\) by the proof of Theorem~\ref{th:countone}, so \(\delta\) has a real analytic inverse with derivative \(1/\delta'\), and the arc is the graph of \(f=\alpha\circ\delta^{-1}\) over \(\delta(J)\).
Suppose \(P(x,f,\dots,f^{(n)})=0\) on an open subinterval with \(P\ne0\).
Substitute \(x=\delta(d)\).
Then \(f^{(j)}(\delta(d))\) is obtained by applying \((1/\delta')\,d/dd\) to \(\alpha\) \(j\) times.
In formal jet variables this substitution is triangular in the jets of \(\alpha\), with diagonal coefficients \((\delta')^{-j}\) in the field generated by the jets of \(\delta\), and \(x\mapsto\delta\) embeds the coefficient field.
So the substitution is injective, and after clearing powers of \(\delta'\) it gives a nonzero polynomial relation among the derivatives of \(\delta\) and \(\alpha\) on an open subinterval of \(J\).
This contradicts Theorem~\ref{th:diffindep}.
\end{proof}

The proof uses Lemma~\ref{le:defDA}, differential independence as functions of the order, and, for the third curve, the fact that \(\delta\) is an analytic coordinate.
The same argument applies along the curve \(\mathcal M\).
By Corollary~\ref{co:diffjoin}, on every open interval of orders neither of the two graphs over the order is definable with real parameters in \(\R_{\exp}\) or in \(\R^{\mathrm{RE}}_{\exp}\), or is a restricted sub-Pfaffian set.
The same exclusions hold for \(\{(\delta,\alpha)\}\) on each such interval on which \(\delta\) has no critical point.

Theorem~\ref{th:nondef} concerns the applicability of the counting theorems \cite[Theorem~2]{BN17}, \cite[Theorem~1 and Corollary~1]{BNZ} and \cite[Theorem~B]{BCN}, which give polylogarithmic bounds in the structures above.
The structure of \cite[Theorem~2]{BN17} is the smaller restricted-elementary reduct, without the unrestricted exponential.
These theorems do not apply directly to the curves near order one.
The structural facts used in Lemma~\ref{le:defDA} are due to Jones and Wilkie, to Binyamini, Novikov and Zak, and to Binyamini, Carmon and Novikov.
The input specific to the Feigenbaum curves is Theorem~\ref{th:diffindep}.

We now prove a polylogarithmic bound for these curves directly from the chart of Theorem~\ref{th:cel}.
The cover of Theorem~\ref{th:countone} alone does not give a polylogarithmic point count, which would require a bound on intersections polynomial in the degree.
The remaining steps follow the auxiliary-polynomial scheme of Masser \cite{Masser}, Boxall and Jones \cite{BJ} and Boxall, Jones and Schmidt \cite{BJS}.
The new input is the zero count of the next lemma, obtained by interpolating at the exponential translates in the chart of Theorem~\ref{th:cel}.
It uses the two independent complex inputs \((\cCEL,w)\) of that chart and the periodicity of the exponential, and no counting theorem for a smaller structure.

\begin{lemma}\label{le:zerocount}
Let \(\mathbf F=(F_1,F_2)\) be holomorphic on a bidisk \(\Delta\) about \(0\in\C^2\), with Jacobian determinant not identically zero.
Let \(b>1\) be such that \((\eul^{-1-u},1/u)\) lies in a closed bidisk \(\Delta'\subset\Delta\) for \(\Re u>b\), and put \(\mathbf f(u)=\mathbf F(\eul^{-1-u},1/u)\) there.
Fix \(u_0>b\).
Then for \(D\ge1\), \(T\ge u_0\) and every nonzero complex polynomial \(P\) of total degree at most \(D\), the number of zeros of \(P\circ\mathbf f\) on \([u_0,T]\), counted with multiplicity, is
\[
 O\bigl((D^2+T)\,D\log(2D)\bigr),
\]
with the implied constant depending only on \(\mathbf F\), \(\Delta'\), \(b\) and \(u_0\).
In particular \(P\circ\mathbf f\) does not vanish identically.
\end{lemma}

\begin{proof}
Normalize \(P\) so that its coefficient of largest modulus has modulus one, and put \(g=P\circ\mathbf F\).
Choose a closed bidisk \(\Delta''\subset\Delta\) whose interior contains \(\Delta'\), and let \(r\) be its radius in the second variable.
Since \(P\) has at most \((D+1)^2\) monomials and \(\mathbf F\) is bounded on \(\Delta''\), one has \(|g|\le\eul^{CD}\) on \(\Delta''\).
Here and below \(C,C_1,C_2,\dots\) and \(c_1,c_2\) are positive constants depending only on \(\mathbf F,\Delta',\Delta'',b,u_0\).

Fix a small \(c_*>0\) and a closed disk \(K\) of positive radius about \(c_*\), not containing \(0\) and contained in the interior of the first factor of \(\Delta''\).
Let \(v(c)=-1-\log c\) with the principal logarithm, and choose \(c_*\) and \(K\) so that \(b+1<\Re v(c)<b'\) and \(|\Im v(c)|<2\pi\) on \(K\) for a fixed \(b'\).
We first show
\begin{equation}\label{eq:zclower}
 \max\bigl\{|g(c,w)|:\ c\in K,\ |w|\le r/8\bigr\}\ge\eul^{-C_1D}.
\end{equation}
The Jacobian determinant of \(\mathbf F\) does not vanish identically, so by the identity theorem it is nonzero at some interior point \(p\) of \(K\times\{|w|\le r/8\}\).
By the inverse function theorem the image of this set contains a closed polydisk \(B\) of some radius \(r_1>0\) about \(\mathbf F(p)\), with \(r_1\) independent of \(P\).
By Cauchy's estimate at the center of \(B\), every coefficient of \(P(\mathbf F(p)+y)\) as a polynomial in \(y\) has modulus at most \(\max(1,r_1^{-1})^D\sup_B|P|\).
Expanding back in powers of \(y=z-\mathbf F(p)\) with the binomial formula, every coefficient of \(P\) has modulus at most \(\eul^{C_1D}\sup_B|P|\).
One of them has modulus one, and \(\sup_B|P|\) is at most the left side of \eqref{eq:zclower}.

Choose \((c,w)\) attaining the maximum in \eqref{eq:zclower}, and put \(h(\omega)=g(c,\omega)\), holomorphic on \(|\omega|\le r\) with \(|h|\le\eul^{CD}\).
Interpolate \(h\) at the \(n\) nodes
\[
 \omega_j=\frac1{v(c)+2\pi\mathrm ij},\qquad n<j\le2n .
\]
Since \(j\ge n+1\) and \(|\Im v(c)|<2\pi\), one has \(|v(c)+2\pi\mathrm ij|\ge2\pi j-2\pi\ge2\pi n\), so for \(n\) large the nodes satisfy \(|\omega_j|\le1/(2\pi n)\le r/8\).
Since \(|v(c)+2\pi\mathrm ij|\le C_2n\) and
\[
 |\omega_j-\omega_l|=\frac{2\pi|j-l|}{|v(c)+2\pi\mathrm ij|\,|v(c)+2\pi\mathrm il|},
\]
the nodes are separated by \(|\omega_j-\omega_l|\ge c_1|j-l|/n^2\).
Let \(\mathcal L_n\) be the interpolating polynomial of degree less than \(n\).
By the Hermite formula on the circle \(|\zeta|=r\),
\[
 h(w)-\mathcal L_n(w)=\frac1{2\pi\mathrm i}\oint_{|\zeta|=r}\frac{h(\zeta)}{\zeta-w}\prod_{j}\frac{w-\omega_j}{\zeta-\omega_j}\,d\zeta .
\]
Here \(|w-\omega_j|\le r/4\), \(|\zeta-\omega_j|\ge7r/8\) and \(|\zeta-w|\ge7r/8\), so the remainder has modulus at most \((8/7)\eul^{CD}(2/7)^n\).
Take \(n=\lceil C_3D\rceil\) with \(C_3\) so large that this is at most \(\eul^{-C_1D}/2\).
Then \(|\mathcal L_n(w)|\ge\eul^{-C_1D}/2\).
The Lagrange weights satisfy
\[
 \prod_{l\ne j}\frac{|w-\omega_l|}{|\omega_j-\omega_l|}\le\prod_{l\ne j}\frac{r/4}{c_1|j-l|/n^2}\le(C_4n^2)^{n-1},
\]
so some node satisfies \(|h(\omega_j)|\ge\eul^{-C_1D}/(2n(C_4n^2)^{n-1})\).
Put \(z=v(c)+2\pi\mathrm ij\).
Then \(\eul^{-1-z}=c\) and \(1/z=\omega_j\), so \(h(\omega_j)=P(\mathbf f(z))\), and
\begin{equation}\label{eq:zcpoint}
 |P(\mathbf f(z))|\ge\exp\bigl(-C_5D\log(2D)\bigr),\qquad 1<\Re z-b<b'-b,\qquad |\Im z|\le C_6D .
\end{equation}

Now let \(t_1,\dots,t_N\) be the zeros of \(P\circ\mathbf f\) in \([u_0,T]\), repeated with multiplicity.
The function \(P\circ\mathbf f\) is holomorphic on \(\Re u>b\) and bounded there by \(\eul^{CD}\).
The half-plane Blaschke factor \(\mathcal B_t(u)=(u-t)/(u+t-2b)\) vanishes simply at \(t\) and has modulus one on \(\Re u=b\).
After the Cayley transform of the half-plane onto the disk these are disk Blaschke factors, so dividing \(P\circ\mathbf f\) by \(\prod_i\mathcal B_{t_i}\) gives a holomorphic function with the same bound, by the Schwarz lemma applied at each zero in turn.
At the point \(z\) of \eqref{eq:zcpoint},
\[
 |\mathcal B_t(z)|^2=1-\frac{4(\Re z-b)(t-b)}{|z+t-2b|^2}\le1-\frac{4(t-b)}{(t-b+b'-b)^2+C_6^2D^2}\le1-\frac{c_2}{D^2+T},
\]
since \((t-b+b'-b)^2/(t-b)\le C_7T\) and \(D^2/(t-b)\le D^2/(u_0-b)\) for \(u_0\le t\le T\).
Hence \(|P(\mathbf f(z))|\le\eul^{CD}\exp\bigl(-c_2N/(2(D^2+T))\bigr)\).
Comparing with \eqref{eq:zcpoint} gives \(N\le(2/c_2)(D^2+T)(CD+C_5D\log(2D))\).
\end{proof}

The hypothesis on the Jacobian cannot be dropped.
For \(\mathbf F=(c,c^2)\) the polynomial \(P=Y-X^2\) vanishes identically on \(\mathbf F\).

\begin{theorem}\label{th:polylog}
After shrinking \(\varepsilon_0\), for each of the three curves \(X\) of Theorem~\ref{th:countone} and each \(k\ge1\),
\[
 N_k(X,H)=O_{X,k}\Bigl((1+\log H)^3\bigl(1+\log(1+\log H)\bigr)^2\Bigr)\qquad(H\ge2).
\]
The same bound holds for the number of orders \(d\in I_0\) at which the point \((\delta(d),\alpha(d))\) is counted.
\end{theorem}

\begin{proof}
Let \(u=W(1/(\eul\varepsilon))\) be the Lambert parameter of Theorem~\ref{th:cel}, so that \(\cCEL=\eul^{-1-u}\), \(w=1/u\) and \(\varepsilon=d-1=\cCEL w\).
The order \(d\in I_0\) and the parameter \(u\ge u_0=W(1/(\eul\varepsilon_0))\) determine each other.
By the proof of Theorem~\ref{th:countone}, with \(\mathsf s=\delta-2\) and \(\mathsf t=1/\alpha\),
\[
 \varepsilon=\cCEL w,\qquad \mathsf s=w+\cCEL\,\ell_1(\cCEL,w),\qquad \mathsf t=-\cCEL+\cCEL^2\ell_2(\cCEL,w),
\]
with \(\ell_1,\ell_2\) holomorphic on a bidisk about \(0\).
Indeed \(\Lambda(0,w)=2+w\) and \(G_0(0,w)=0\), so \(\Lambda-2-w\) and \(G_0\) are divisible by \(\cCEL\), and \(\mathsf t=-\cCEL(1-G_0)\).
Consider the three maps \((\varepsilon,\mathsf s)\), \((\varepsilon,\mathsf t)\) and \((\mathsf s,\mathsf t)\) of \((\cCEL,w)\).
Their Jacobian determinants, with columns \(\cCEL,w\), restrict at \(\cCEL=0\) to \(w\), \(0\) and \(1\), and the second one equals \(\cCEL+O(\cCEL^2)\), since \(\partial_w\mathsf t=O(\cCEL^2)\) and \(\partial_{\cCEL}\mathsf t=-1+O(\cCEL)\).
So none vanishes identically, and Lemma~\ref{le:zerocount} applies to each of them, with \(b\) fixed.
Shrinking \(\varepsilon_0\) makes \(u_0>b\).

The maps \(d\mapsto\varepsilon\), \(\delta\mapsto\mathsf s\) and \(\alpha\mapsto\mathsf t\) preserve degrees and change heights by at most a factor \(4\), since \(H(x\pm y)\le2H(x)H(y)\) and \(H(1/x)=H(x)\).
So it suffices to count the parameters \(u\ge u_0\) at which the corresponding pair takes values of degree at most \(k\) and height at most \(4H\).
Each pair contains \(\varepsilon\) or \(\mathsf t\), which is real, nonzero and of modulus at most \(2\eul^{-u}\).
A nonzero algebraic number \(\beta\) of degree at most \(k\) satisfies \(|\beta|\ge H(\beta)^{-k}\), by the same inequality for \(1/\beta\).
Hence every counted parameter satisfies \(u\le T=C_k(1+\log H)\).

Put \(D=\lceil1+\log H\rceil\), \(\mathcal S=(D+1)(D+2)/2\) and \(l=\lfloor\mathcal S/(2k^2)\rfloor\).
We may assume \(H\) is sufficiently large in terms of \(k\), by Northcott's theorem and the finiteness of the number of preimages of any fixed pair on the compact parameter interval for bounded height.
The latter finiteness follows from Lemma~\ref{le:zerocount} applied to \(P(X,Y)=X-a\).
Fix \(\rho\in(0,1-b/u_0)\).
For \(V\ge u_0\) the two coordinates are holomorphic and bounded by a constant independent of \(V\) on the disks of radius \(\rho V\) about the points of \([V,2V]\), since these disks lie in \(\Re u>b\).
Cover \([u_0,T]\) by the \(O(1+\log(1+\log H))\) blocks \([V,2V]\), \(V=2^iu_0\), and divide each block into \(\lceil1/h\rceil\) intervals of length at most \(hV\), with \(h\) fixed below.

On one such interval \(I\) choose \(l\) distinct counted parameters, or all of them if there are fewer.
As in the proof of Lemma~\ref{le:aux} below (Section~\ref{su:aux}), whose argument does not use Theorem~\ref{th:polylog}, there is a nonzero integer polynomial \(\mathcal Q\) of degree at most \(D\) vanishing at the values of the pair at these parameters, with coefficients of logarithmic size \(O_k(D\log(2H)+\log\mathcal S)\).
That argument treats each point separately, so the points may generate different number fields.
Here \(\mathbf f\) is the map of the pair in question.
If \(I\) contains fewer than \(l\) counted parameters, they were all chosen, and each is a zero of \(\mathcal Q\circ\mathbf f\).
Otherwise let \(u\in I\) be a further counted parameter.
The function \(\mathcal Q\circ\mathbf f\) is real on \(I\) and has the \(l\) chosen zeros there.
The real interpolation remainder and Cauchy's estimate on the disk of radius \(\rho V\) give
\[
 |\mathcal Q(\mathbf f(u))|\le\exp\bigl(C_k(D\log(2H)+\log\mathcal S)\bigr)(h/\rho)^l .
\]
If \(\mathcal Q(\mathbf f(u))\ne0\), it is an algebraic number of degree at most \(k^2\) whose height is at most \(\mathcal S\) times the largest coefficient of \(\mathcal Q\) times \((4H)^{2D}\).
So its modulus is at least \(\exp(-C_k'(D\log(2H)+\log\mathcal S))\).
Since \(D\log(2H)+\log\mathcal S\le C D^2\) and \(l\ge D^2/(4k^2)\) for \(H\) large, a fixed small \(h\), depending on \(k\), forces \(\mathcal Q(\mathbf f(u))=0\).
Thus on each interval all counted parameters are zeros of one nonzero polynomial of degree at most \(D\) composed with \(\mathbf f\).

By Lemma~\ref{le:zerocount} with \(T\le C_kD\), each such composition has \(O_k(D^3\log(2D))\) zeros in \([u_0,T]\).
There are \(O_k(1+\log(1+\log H))\) intervals, which gives the bound for the counted parameters.
Every counted point and every counted order comes from at least one counted parameter.
\end{proof}

\subsection{Auxiliary polynomials on the final tail}\label{su:aux}

On the final branch use the coordinate \(x=1/d\), which preserves heights and degrees, and write \(\phi(x)\) for one of the ordinates \(\delta,q,q^{-1},|\alpha|\) as a function of \(x\).
By Theorem~\ref{th:allorders} and Cauchy's estimate in the sector, \(|\phi^{(l)}|\le CD^l(l!)^2\) on \([0,x_0]\).
The count on the tail rests on the transcendence of the formal series of \(\phi\) at \(d=\infty\).
This is a consequence of the Borel singularity of Theorem~\ref{th:stokes}.

\begin{corollary}\label{co:formaltrans}
For each \(\phi=\delta,q,q^{-1},|\alpha|\) the formal series of \(\phi\) at \(d=\infty\) diverges and is transcendental over \(\R(1/d)\).
\end{corollary}

\begin{proof}
For \(\phi=q,q^{-1},\delta\), Theorem~\ref{th:stokes} shows that the Borel germ \(\mathsf b_\phi\) has the finite radius \(t_*\).
The Borel transform of a convergent series is entire, so these three series diverge.
Write \(\nu=1/d\) and \(a(\nu)\) for the formal series of \(|\alpha|\).
Since \(|\alpha|=q^{-1/d}=\exp(-\nu\log q)\) and the expansions of Theorem~\ref{th:allorders} are asymptotic, the formal series satisfy \(a(\nu)=\exp(-\nu\log\hat q(\nu))\), where \(\hat q\) is the formal series of \(q\), with constant term \(q_\infty>0\).
If \(a\) converged, then \(-\log a(\nu)/\nu\) would converge, after removing the zero of \(\log a\) at \(\nu=0\), and \(\hat q=\exp(-\log a(\nu)/\nu)\) would converge.
This is excluded, so \(a\) diverges.
A formal power series in one variable that is algebraic over \(\R(\nu)\) converges, by the Newton--Puiseux theorem.
So none of the four series is algebraic.
\end{proof}

In particular no nonzero real polynomial \(\mathcal F\) satisfies \(\mathcal F(x,\sum_j\phi_jx^j)=0\) formally for any of the four ordinates.

\begin{lemma}\label{le:aux}
Fix \(k\).
For \(N\) large and \(H\ge2\), every subinterval of \([0,x_0]\) of length \(c_kN^{-2}H^{-C_k/N}\) has the property that all graph points over it with degree at most \(k\) and height at most \(H\) lie on one algebraic curve of total degree at most \(N\).
Consequently the points of \(N_k\) on the graph over \([0,x_0]\) are covered by \(O_k((1+\log H)^2)\) curves of degree \(O_k(1+\log H)\), and, for each \(\eta>0\), by \(O_{k,\eta}(H^{\eta})\) curves of a fixed degree \(N(k,\eta)\).
\end{lemma}

\begin{proof}
Let \(\mathcal S=(N+1)(N+2)/2\) be the number of monomials of total degree at most \(N\), and put \(l=\lfloor\mathcal S/(2k^2)\rfloor\).
If a short interval carries fewer than \(l\) graph points of degree at most \(k\) and height at most \(H\), the integer linear equations below, written for these points only, have a nonzero solution, and that polynomial gives the curve directly.
Otherwise take \(l\) distinct such points.
There is a nonzero integer polynomial \(\mathcal Q\) of degree at most \(N\) vanishing at all \(l\) points, with logarithmic coefficient size \(O_k(N\log H+\log\mathcal S)\).
Indeed, at each point the monomial values lie in a field of degree at most \(k^2\).
Writing them in a basis chosen among the same monomials gives at most \(k^2\) rational linear conditions per point.
By Cramer's rule on a nonsingular minor of the embedding matrix, and clearing denominators with the \(N\)-th power of the leading coefficients of the minimal polynomials, these conditions have integer coefficients of logarithmic size \(O_k(N\log H+1)\).
So there are at most \(\mathcal S/2\) integer conditions, and Siegel's pigeonhole argument in the box \([0,B]^{\mathcal S}\) gives \(\mathcal Q\).
For \(g(x)=\mathcal Q(x,\phi(x))\) the product rule gives \(\|g^{(l)}\|/l!\le\exp(O_k(N\log H+N+l))\,l!\).
At another point of an interval of length \(h\), interpolation at the \(l\) zeros bounds \(|g|\) by this quantity times \(h^l\).
A nonzero value \(g(x)\) at a further point of degree at most \(k\) and height at most \(H\) has modulus at least \(\exp(-O_k(N\log H+\log\mathcal S))\), by the same denominator and conjugate bounds.
So \(h=c_kl^{-1}H^{-C_k/N}\) forces \(g(x)=0\).
Taking \(N\asymp\log H\) gives the first cover, and a fixed large \(N\) gives the second.
\end{proof}

\begin{lemma}\label{le:intersect}
For each \(r\ge1\) there is \(C_r\) such that every nonzero real polynomial \(\mathcal F\) of degree at most \(r\) has at most \(C_r\) zeros \(x\in(0,x_0]\) of \(\mathcal F(x,\phi(x))\).
\end{lemma}

\begin{proof}
Let \(\mathcal S=(r+1)(r+2)/2\) be the number of monomials of degree at most \(r\).
By Corollary~\ref{co:formaltrans} the formal jets of these monomials in \(x\) and \(\phi\) at \(x=0\) are linearly independent.
Row reduction gives a basis with strictly increasing orders.
Differentiating the Gevrey asymptotics a fixed number of times, by Cauchy's estimate on disks of radius proportional to \(x\), shows that the initial Wronskians of this basis are asymptotic to their leading jet determinants.
These are nonzero by the Vandermonde determinant of the orders.
So all initial Wronskians are nonzero on a common final interval \((0,x_1]\), and successive division and Rolle's theorem bound the zeros of any nonzero combination there by \(\mathcal S-1\).
On the compact segment \([x_1,x_0]\) the restrictions of the monomials are linearly independent analytic functions on a neighborhood, since a linear relation there would continue to \((0,x_1]\).
So a nonzero combination has a number of zeros on \([x_1,x_0]\) bounded uniformly in its coefficients, by compactness of the unit sphere of coefficient vectors.
\end{proof}

\begin{theorem}\label{th:summable}
Let \(\phi\) be one of the ordinates \(\delta,q,q^{-1},|\alpha|\) on the final branch, and let \(X_\phi\) be its graph over \([d_1,\infty)\).
Then \(N_k(X_\phi,H)=O_{k,\eta}(H^\eta)\) for every \(k\ge1\) and every \(\eta>0\).
\end{theorem}

\begin{proof}
By Lemma~\ref{le:aux} with the fixed degree \(N(k,\eta)\), the counted points are covered by \(O_{k,\eta}(H^\eta)\) algebraic curves of degree \(N(k,\eta)\).
By Lemma~\ref{le:intersect} with \(r=N(k,\eta)\), each of these curves meets the graph in at most \(C_r\) points.
\end{proof}

A bound \(O(H^\eta)\) with \(\eta<k\) has a convergent dyadic sum \(\sum_m2^{-km}N_k(X_\phi,2^m)\).
So Theorem~\ref{th:summable} gives \(\sum_{P\in X_\phi}H(P)^{-k}<\infty\) and \(N_k(X_\phi,H)=o(H^k)\), and it contains the bound \(O_{k,M,\eta}(H^\eta)\) for the points with \(d\le(1+\log H)^M\).

\subsection{Counting on the whole curve}\label{su:countjoin}

\begin{theorem}\label{th:countjoin}
Let \(\phi\) be one of \(\delta,q,q^{-1},|\alpha|\), and let \(X\) be the image of \(x\in\mathcal M\) under \(x\mapsto(d(x),\phi(x))\), counting distinct image points.
Then \(N_k(X,H)=O_{k,\eta}(H^\eta)\) for every \(k\ge1\) and every \(\eta>0\).
\end{theorem}

As after Theorem~\ref{th:summable}, this gives \(\sum_{P\in X}H(P)^{-k}<\infty\), \(\sum_{j\ge1}2^{-kj}N_k(X,2^j)<\infty\) and \(N_k(X,H)=o(H^k)\).
It contains the same bound on every bounded order truncation of \(X\), including the initial end, and up to \(d\le(1+\log H)^M\) for each fixed \(M\).
Since \(\mathcal M\) is a graph over the order \cite[Theorem~A]{Curve}, \(X\) is the graph of \(\phi\) over \((1,\infty)\), and it carries every doubling Epstein solution.

\begin{proof}
We first treat the initial end, with \(\varepsilon_0\), \(I_0\) and the notation \(c=\cCEL\), \(w\), \(G_0\) of the proof of Theorem~\ref{th:countone}.
For \(\phi=\delta\) the initial-end bound is Theorem~\ref{th:countone} on \(X_\delta\).
For \(\phi=|\alpha|\) the part of \(X\) over \(I_0\) is the image of \(X_\alpha\) under \((x,y)\mapsto(x,-y)\), since \(\alpha<0\).
This map preserves degrees and heights, so Theorem~\ref{th:countone} gives the bound.
For \(\phi=q\) we use \(\alpha=-1/(c(1-G_0))\), \(d=1+cw\) and \(\log c=-1-1/w\), so that \(c^{cw}=\eul^{-c(1+w)}\) and
\[
\begin{gathered}
 q=|\alpha|^{-d}=\bigl(c(1-G_0)\bigr)^{1+cw}=c\,(1-G_0)\,\eul^{-c(1+w)}\,(1-G_0)^{cw},\\
 (1-G_0)^{cw}=\exp\bigl(cw\log(1-G_0)\bigr).
\end{gathered}
\]
By Theorem~\ref{th:cel}, \(\log(1-G_0)=-\sum_{n\ge1}c^nA_n(w)\) is holomorphic on the polydisk, so on the rectangle of the proof of Theorem~\ref{th:countone} it is a restricted analytic function, as are \(G_0\) and \(c(1+w)\).
Composing with the functions \(u=W(1/(\eul\varepsilon))\), \(w=1/u\) and \(c=\eul^{-1-u}\) and with \(\exp\), the curves \(\{(d,q(d))\}\) and \(\{(d,q(d)^{-1})\}\) over \(I_0\) are definable with real parameters in \(\Ranexp\).
Since \(G_0(0,w)=0\) and \(w\) stays bounded on \(I_0\), each factor after \(c\) is \(1+O(c)\), so \(q=c(1+O(c))\).
Suppose a nonzero polynomial vanishes on an infinite subset of \(\{(d-1,q)\}\) over \(I_0\).
As in the proof of Theorem~\ref{th:countone}, it then vanishes on an interval and so on the whole branch, and we may take it to be \(P(d-1,q)\).
Let \(P_m\) be the homogeneous part of \(P\) of least degree.
Then \(P(cw,q)=c^m\bigl(P_m(w,1)+O(c)\bigr)\), and \(P_m(w,1)\) is a nonzero polynomial in \(w\), since the monomials of a binary form give distinct powers of \(w\).
As \(d\to1\) we have \(w\to0^+\), \(P_m(w,1)\) is asymptotic to a nonzero constant times a power of \(w\), and \(c=o(w^N)\) for every \(N\).
So \(P(cw,q)\neq0\) for \(d\) near \(1\), a contradiction.
Shifts and reciprocals preserve the existence of a polynomial relation, so the same holds for \(q^{-1}\).
Hence the curves for \(q\) and \(q^{-1}\) over \(I_0\) have empty algebraic part, and \cite{Pila09} gives \(N_k=O_{k,\eta}(H^\eta)\) on them.

A polynomial relation on an open arc of \(\mathcal M\) propagates along the connected manifold to the initial end, where it is excluded by Theorem~\ref{th:countone} for \(\delta\) and \(|\alpha|\) and by the preceding paragraph for \(q\) and \(q^{-1}\).
So no open arc of \(X\) is semialgebraic.
The final tail is covered by Theorem~\ref{th:summable}.
The compact intervening portion is covered by finitely many closed order intervals on which the data are restricted analytic.
A semialgebraic subarc would force a polynomial relation on one of them, so the bounded-degree theorem \cite{Pila09} applies there.
The initial end is covered by the four bounds proved at the start of this proof.
Adding the finitely many counts gives the bound.
\end{proof}
\section{Open problems}\label{se:open}

We state the questions that the results above leave open, with the evidence for the first.

\begin{enumerate}
\item\label{op:access} \emph{Access to a nonzero sheet near order one.}
Does the physical continuation \(\mathcal S\) contain, over \(0<|d-1|<1\), an element of a sheet \(\{E_j(\ell)\}\) of Proposition~\ref{pr:sheets} with \(j\ne0\), or more generally an element of \(U\) with \(\nu\ne0\)?
On this disk the order does not meet \((-\infty,0]\), so by Corollary~\ref{co:access} a necessary condition is that along some path in \(\mathcal S\) over \(0<|d-1|<1\) a solution of \(f(t)=f(1)\) enters \([0,1)\) or the scale \(\lambda\) reaches \((-\infty,-1]\).
This condition is not sufficient, since a double solution, or two solutions that enter and leave together, force no change of \(\nu\).
A sufficient condition is an element of \(\mathcal S\) at which the hypotheses of Proposition~\ref{pr:parity} hold, for example one at which \(f(t)=f(1)\) has an odd number of solutions in \((0,1)\), counted with multiplicity, while \(\lambda\notin(-\infty,-1]\).
We expect the answer to be negative, that is, \(\nu=0\) on all of \(\mathcal S\cap U\) over \(0<|d-1|<1\).
By Proposition~\ref{pr:hull}, a change of \(\nu\) cannot be enclosed in a compact part of \(\mathcal S\), and by Theorem~\ref{th:separation} it cannot be reached by following the explicit family \eqref{eq:powerfamily}, which carries every integer.
\item \emph{The domain at bounded complex orders.}
Theorems~\ref{th:sharpdomain} and~\ref{th:folds} describe the complex domain at large modulus and the branch points accumulating at \(d=1\).
What is the maximal domain of the physical branch at bounded complex orders?
In particular, are the branch points of Theorem~\ref{th:folds} the only singularities of \(\lambda\) and \(\delta\) over \(0<|d-1|<1\) on the determinations they lie on?
\item \emph{Exact radii at intermediate periods.}
On the quadratic slice the Taylor radius in \(\varrho\) is known exactly at periods two, three and four (Theorem~\ref{th:smallperiods}) and for all large periods (Theorem~\ref{th:radius}).
At the remaining periods only the lower bound of Proposition~\ref{pr:smallperiodlower} is proved.
Is the radius at every period given by a fold of the parameter map, as at the periods where it is known?
\end{enumerate}

\emph{Numerical evidence for the first question.}
A numerical continuation of the signed root in the complex order, without error bounds, has followed \(\mathcal S\) along circles \(|d-1|=r\) with \(0.02\le r\le0.3\), starting from the real branch, for up to three turns.
On every element reached the sheet integer is \(0\), and neither a solution of \(f(t)=f(1)\) near \([0,1]\) nor a value of \(\lambda\) near \((-\infty,-1]\) was found.
These computations do not reach the region where \(|\lambda|\) approaches \(1\).
There the singularity \(a/q\) of the signed root, which equals \(1/\lambda\) at \(d=1\), approaches the endpoint \(t=1\), as in Corollary~\ref{co:escape}, and the fixed point of \(G\) has multiplier of modulus \(|\lambda|\) close to \(1\).
So any representation of \(f\) on a fixed neighborhood of \([0,1]\), and in particular a polynomial on \([0,1]\) of moderate degree, is unreliable there, and computations of that kind carry no weight for or against access.

Nothing in this paper bears on the arithmetic nature of \(\delta\) or \(\alpha\) at any fixed critical order or period.
The coefficient fields and denominators that appear above concern expansions in the order or the period, and no statement about an individual value follows from them.

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5 and Claude Fable 5.2
from Anthropic in Claude Code. It also used GPT-6.3 Astra from OpenAI in Codex.

\appendix
\section{The rows at resonances of large degree}\label{ap:rows}

This appendix proves Proposition~\ref{pr:rows} for \(m\ge256\).
The idea is to expand the kernel polynomial \(P\) in a basis built from \(\cos(uz)/\cos z\) and \(\sin((1-u)z)/\cos z\), in which the kernel equation becomes a triangular system with nonnegative coefficients.
The weights of the expansion then have explicit size, and the three rows can be estimated from them.
The scale row and the marked row follow from positivity alone.
The quadratic row needs a comparison of the even and odd parts of \(\mathsf F\) and \(\mathsf D\) with explicit trigonometric functions, because the product \(\mathsf F\mathsf D\) is differentiated \(m\) times.

Throughout, \(m\ge256\) is even, \(l=l_m\), \(b=1+l\), \(x=l/b\), \(y=-l\), \(\tau=2^{-m}\) and \(p=x^m\).
Since \(x<1/2\), one has \(p<\tau\), and \(1-l^m=p\) gives \(1-l\le1.001\,\tau/m\).
All three rows are homogeneous of degree one in \(P\), so we may normalize \(P\) by a positive factor.

\begin{proposition}\label{pr:rowslarge}
For every even \(m\ge256\), \(I>0\), \(M<0\) and \(Q>0\).
\end{proposition}

\emph{The coefficients of \(\sec+\tan\).}
Put \(\omega=\pi/2\), \(z=\omega s\), and let \(\gamma_j\) be the coefficient of \(s^j\) in \(\sec z+\tan z\).
Partial fractions give \(\gamma_0=1\) and, for \(j\ge1\),
\[
 \gamma_j=\frac4\pi\sum_{a\ge0}\frac{(-1)^a}{(2a+1)^{j+1}}\quad(j\text{ even}),\qquad \gamma_j=\frac4\pi\sum_{a\ge0}\frac1{(2a+1)^{j+1}}\quad(j\text{ odd}).
\]
So \(\gamma_1=\pi/2\), \(\gamma_2=\pi^2/8\), \(1\le\gamma_j\le1.58\) for all \(j\), \(\gamma_j\ge1.2\) for \(j\ge1\), and \(|\gamma_n-4/\pi|\le2\cdot3^{-n}\) for \(n\ge0\).

\emph{A positive expansion of the kernel.}
For \(j\ge0\) let \(U_j(u)\) be the coefficient of \(s^j\) in \(\cos(uz)/\cos z\) if \(j\) is even, and in \(\sin((1-u)z)/\cos z\) if \(j\) is odd.
It is a polynomial of degree \(j\) in \(u\).
Differentiating the generating functions at \(u=0\) and \(u=1\) shows that for weights \(w_i\) and \(P=\sum_iw_iU_i\),
\[
\begin{gathered}
 P^{(j)}(0)=(-1)^{j/2}\omega^jS_j,\qquad P^{(j)}(1)=(-1)^{j/2}\omega^jw_j\qquad(j\text{ even}),\\
 P^{(j)}(0)=(-1)^{(j+1)/2}\omega^jw_j,\qquad P^{(j)}(1)=(-1)^{(j+1)/2}\omega^jS_j\qquad(j\text{ odd}),
\end{gathered}
\]
where \(S_j=\sum_{i\ge j}\gamma_{i-j}w_i\).
Indeed at \(u=0\) the derivatives of \(\cos(uz)/\cos z\) are \(\pm z^j\sec z\) or \(0\), and those of \(\sin((1-u)z)/\cos z\) are \(\pm z^j\tan z\) or \(\pm z^j\), and at \(u=1\) the roles are exchanged.
Taylor expansion at \(u=0\) shows that \(P=P\circ\mathsf C+P\circ\mathsf B\) holds if and only if \((1-y^j)P^{(j)}(0)=x^jP^{(j)}(1)\) for every \(j\).
By the formulas above this is \(w_j=a_jS_j\) for every \(j\), with
\[
 a_j=\frac{1-l^j}{x^j}\quad(j\text{ even}),\qquad a_j=\frac{x^j}{1+l^j}\quad(j\text{ odd}).
\]
Here \(a_0=0\), \(a_m=1\), and \(a_j<1\) for \(j<m\), because \(x^j+l^j\) decreases strictly in \(j\) and equals \(1\) at \(j=m\).
So choose \(w_m>0\), solve \(w_j(1-a_j)=a_j\sum_{i>j}\gamma_{i-j}w_i\) downward, and normalize \(\sum_iw_i=1\).
All weights are nonnegative, \(w_0=0\), and \(P^{(m)}=(-1)^{m/2}\omega^mw_m\), so \(P\) is a positive multiple of the kernel polynomial of Section~\ref{su:celcont}.

\emph{Size of the weights.}
For even \(j<m\) the mean value theorem gives \(1-l^j=1-(1-p)^{j/m}\le(j/m)p/(1-p)\), so \(a_j\le2^{j-m}\).
For odd \(j\), \(l^j\ge1-p\) gives \(a_j\le.501\cdot2^{-j}\).
Hence \(\sum_{j<m}a_j<1/3+.501\cdot2/3<.668\) and \(\max_ja_j<.251\).
Let \(t_j=\sum_{i\ge j}w_i\), so \(t_0=1\).
From \(S_j\le w_j+1.58\,t_{j+1}\) one gets \(w_j\le1.58a_jt_{j+1}/(1-a_j)\), so \(t_j/t_{j+1}\le\exp(1.58a_j/.749)\), and
\[
 w_m=t_m\ge\exp(-1.58\cdot.668/.749)>.24 .
\]
Since \(S_i\le1.58\), the even weights satisfy \(w_i\le1.58\cdot2^{i-m}\) and the odd weights \(w_i\le.80\cdot2^{-i}\).
Put \(A_0=(4/\pi)\sum_{i\text{ even}}w_i\), so \(.30<A_0<1.28\), and \(b_j=2^{-j}+2^{j-m}\).
Writing \(S_j-A_0=\sum_{i\ge j}(\gamma_{i-j}-4/\pi)w_i+(4/\pi)\bigl(\sum_{i\ge j,\,i\text{ odd}}w_i-\sum_{i<j,\,i\text{ even}}w_i\bigr)\) and using the bounds above gives \(|S_j-A_0|\le10.9\cdot2^{j-m}+3.3\cdot2^{-j}\le20b_j\).
For odd \(j\le m\) one has \(|2^ja_j-1/2|\le3\tau\), so
\begin{equation}\label{eq:rowsweights}
 |S_j-A_0|\le20b_j,\qquad |w_j-2^{-j-1}A_0|\le30\cdot2^{-j}b_j\quad(j\text{ odd}).
\end{equation}

\emph{The scale row.}
Integration of the generating functions over \([0,1]\) gives \(\tan z/z\) and \((\sec z-1)/z\), so \(\int_0^1U_i=\gamma_{i+1}/\omega\) for both parities.
Hence \(I=\sum_iw_i\gamma_{i+1}/\omega\ge1.2/\omega>.75\).

\emph{The marked row.}
For \(0\le v\le1\) let \(c_j(v)\) and \(d_j(v)\) be the coefficients of \(s^j\) in \(\cos(vz)/\cos z\) and \(\sin(vz)/\cos z\).
Then \(c_0=1\), \(c_j''=-\omega^2c_{j-2}\), \(c_j'(0)=0\) and \(c_j(1)=0\) for \(j\ge1\), so by induction \(c_j\) is nonnegative and nonincreasing on \([0,1]\).
Also \(d_j'=\omega c_{j-1}\) and \(d_j(0)=0\), so \(d_j\ge0\).
For odd \(i\), \(U_i'(u)=-\omega c_{i-1}(|1-u|)\le0\) on \([0,2]\), and \(U_1'=-\omega\).
For even \(i\), \(U_i'=-\omega d_{i-1}\le0\) on \([0,1]\).
On \([1,2]\), differentiating \(U_i(u)+U_i(2-u)=2[s^i]\cos((u-1)z)\) shows that the positive part of \(U_i'\) is at most \(2\omega^i/(i-1)!\).
Now \(w_1=a_1S_1\ge a_1=l/b^2>.24\), since \(S_1\ge\sum_{i\ge1}w_i=1\).
So on \([0,2]\),
\[
 P'\le-.24\,\omega+\sum_{i\ge2\text{ even}}1.58\cdot2^{i-m}\frac{2\omega^i}{(i-1)!}\le-.377+3.16\cdot2^{-m}\pi\eul^{\pi}<0 .
\]
Since \(\mathsf C([-bl,b])=[1-l^2,b]\subset[0,2]\) and \(1/l-xu\ge1/l-l>0\) on \([-bl,b]\), which carries \(\rho\), we get \(M<0\).

\emph{The quadratic row.}
The first term of \(Q\) is \(m(x^{m-1}+bl^{m-1})I/b\ge ml^mI>190\), since \(m-1\) is odd.
It remains to bound the second term \(b\int(\mathsf F\mathsf D)^{(m)}d\mu/P^{(m)}\), and since \(|P^{(m)}|=\omega^mw_m>.24\,\omega^m\) it suffices to prove
\begin{equation}\label{eq:rowsint}
 \Bigl|\int(\mathsf F\mathsf D)^{(m)}\,d\mu\Bigr|\le.42\,\omega^m .
\end{equation}
Then the second term has modulus at most \(2\cdot.42/.24<4\), and \(Q>0\).

Write \(\phi_e\) and \(\phi_o\) for the even and odd parts of a function \(\phi\) of \(u\).
From \(\mathsf F'(u)=-xP(\mathsf C(u))=-x(P(u)-P(-lu))\) and \(\mathsf D(u)=P'(-lu)\),
\[
 \mathsf F^{(j)}(0)=-x\bigl(1-(-l)^{j-1}\bigr)P^{(j-1)}(0)\quad(j\ge1),\qquad \mathsf D^{(j)}(0)=(-l)^jP^{(j+1)}(0).
\]
Compare with the functions
\[
 f_e=-\frac{A_0}\omega\cos\frac{\omega u}2,\quad d_e=-\frac{A_0\omega}4\cos\frac{\omega u}2,\quad f_o=\frac{A_0\tau}{2m}\Bigl(\frac{\sin\omega u}\omega-u\cos\omega u\Bigr),\quad d_o=A_0\omega\sin\omega u .
\]
Measure the \(j\)th derivative at \(0\) in units of \(\omega^{j-1}\) for \(\mathsf F,f_e,f_o\) and of \(\omega^{j+1}\) for \(\mathsf D,d_e,d_o\).
By the formulas for \(P^{(j)}(0)\), the expansion \eqref{eq:rowsweights}, \(1-l^j\le j(1-l)\) and \(|1-l^j-j(1-l)|\le j^2(1-l)^2/2\), the derivatives of each pair have the same signs, and in these units
\[
 \begin{array}{c|c|c}
 \text{pair}&\text{each member at most}&\text{difference at most}\\\hline
 \mathsf F_e,f_e & 50\cdot2^{-j} & 500\cdot2^{-j}b_j\\
 \mathsf D_e,d_e & 2\cdot2^{-j} & 500\cdot2^{-j}b_j\\
 \mathsf F_o,f_o & 3\tau(1+j/m) & 500\,\tau(1+j/m)\,b_j\\
 \mathsf D_o,d_o & 2 & 500\,b_j
 \end{array}
\]
For example, for even \(j\ge2\) the signed magnitudes in the first row are \(x(1+l^{j-1})w_{j-1}\) and \(A_02^{-j}\), and for odd \(j\) in the last row they are \(l^jS_{j+1}\) and \(A_0\).
At \(j=0\) in the first row, \(|\mathsf F(0)|\omega\le\omega\sup_{[1,b]}|P|\le(1.58\cosh\pi+.80\sinh(\pi/2))\omega<32\), from the Taylor series of \(P\) at \(0\).
Above the degrees of \(\mathsf F\) and \(\mathsf D\) the differences are the members of the model functions, and \(b_j\ge1\) there.

For \(G=\mathsf F\mathsf D\) one has \(G_e=\mathsf F_e\mathsf D_e+\mathsf F_o\mathsf D_o\) and \(G_o=\mathsf F_e\mathsf D_o+\mathsf F_o\mathsf D_e\).
By Leibniz's rule, \(|ab-a'b'|\le|a-a'||b|+|a'||b-b'|\) and \(\sum_j\binom Njb_j=(3/2)^N+\tau3^N\),
\[
\begin{gathered}
 \frac{|(G_e-f_ed_e-f_od_o)^{(N)}(0)|}{\omega^N}\le28500\Bigl(1+\frac Nm\Bigr)(2^{-N}+\tau)\bigl((3/2)^N+\tau3^N\bigr),\\
 \frac{|G_o^{(N)}(0)|}{\omega^N}\le106\Bigl(1+\frac Nm\Bigr)(3/2)^N .
\end{gathered}
\]
The measure \(\mu\) is carried by \([-bl,b]\subset[-2,2]\).
Taylor summation at \(N=m+r\) on \(|u|\le2\), with \(\sum_{r\ge0}(2+r/m)(3\pi)^r/r!\le(2+3\pi/m)\eul^{3\pi}\), bounds the \(m\)th derivative of \(G_e-f_ed_e-f_od_o\) there by \(3\cdot10^9(3/4)^m\omega^m\).
For the odd part, the invariance of \(\mu\) under the pair \((\mathsf C,\mathsf B)\) with weights \((p,l^m)\) gives, for every odd function \(J\),
\[
 2\int J\,d\mu=p\int J(\mathsf C(u))\,d\mu+\int\bigl(J(u)-l^mJ(lu)\bigr)\,d\mu .
\]
Apply it to \(J=G_o^{(m)}\).
Since \(p\le\tau\), \(1-l^m=p\) and \(1-l\le1.001\tau/m\), and \(J\) and \(J'\) are bounded on \([-2,2]\) by Taylor summation with the bound for \(G_o\), this gives \(|\int G_o^{(m)}d\mu|\le10^8(3/4)^m\omega^m\).
Finally \(f_ed_e=A_0^2(1+\cos\omega u)/8\) and \(f_od_o=A_0^2\tau(1-\cos2\omega u-\omega u\sin2\omega u)/(4m)\).
Differentiating \(m\) times, with \(\tau2^m=1\) and \(|u|\le2\),
\[
 \bigl|(f_ed_e)^{(m)}\bigr|\le\frac{A_0^2\omega^m}8,\qquad \bigl|(f_od_o)^{(m)}\bigr|\le\frac{A_0^2\omega^m}{4m}\Bigl(1+2\omega+\frac m2\Bigr)\le.13\,A_0^2\omega^m .
\]
So \(|\int(f_ed_e+f_od_o)^{(m)}d\mu|\le.255\,A_0^2\omega^m<.418\,\omega^m\), and with the two exponentially small errors this proves \eqref{eq:rowsint}.
This completes the proof of Proposition~\ref{pr:rowslarge}.
\section{The proof of Proposition~\ref{pr:UF}}\label{ap:modes}

This appendix proves Proposition~\ref{pr:UF}, and with it Theorem~\ref{th:diffindep}.
The notation is that of Section~\ref{se:diffindep}.
The structure of the argument is described at the end of that section.

\subsection{The limiting resonance profile}\label{su:limres}

As \(a\to1\) the two maps become \(t\mapsto1-t\) and \(t\mapsto t/2\).
In the coordinate \(y=1-2t\) they are \(y\mapsto-y\) and \(y\mapsto(1+y)/2\).
This subsection studies the limiting linear problem.
Its solutions are explicit, and they determine the constants that appear in the scaling limits below.

Let \(Y\) be a random variable on \([-1,1]\) whose law satisfies
\begin{equation}\label{eq:statY}
 2\,\mathbb Ef(Y)=\mathbb Ef(-Y)+\mathbb Ef\bigl(\tfrac{1+Y}2\bigr)
\end{equation}
for every continuous \(f\).
Such a law exists as a weak limit of the images of \(\mu_a\) under \(t\mapsto1-(1+a)t\) as \(a\to1\), by compactness, since the maps converge uniformly.
It is unique, because \eqref{eq:statY} with \(f(y)=y^j\) determines the moments \(\mathsf m_j=\mathbb EY^j\) by \(\mathsf m_0=1\) and
\begin{equation}\label{eq:momY}
 \mathsf m_j=\frac{\sum_{i<j}\binom ji\mathsf m_i}{2^j(2-(-1)^j)-1}\qquad(j\ge1),
\end{equation}
and a law on \([-1,1]\) is determined by its moments.
In particular the images of \(\mu_a\) converge to the law of \(Y\).

For a function \(q\) of \(y\) put
\[
 \mathcal I_1(q)=\frac12\int_{-1}^1q(y)\,dy,\qquad
 \mathcal J_1(q)=\mathbb E\Bigl[(1-Y)\Bigl(\tfrac32q'(-Y)-\tfrac12q'\bigl(\tfrac{1+Y}2\bigr)\Bigr)\Bigr].
\]
These are the limits of \(\int_0^1q\,dt\) and of \(\mathcal J_a\) in \eqref{eq:UF} when \(q\) is written in the coordinate \(y\), since \(d/dt=-2\,d/dy\), \(1+b\to\frac32\) and \(1/(1+a)\to\frac12\).
For an odd integer \(k\) put \(T=k\pi\), \(t_j=T/2^j\) and
\begin{equation}\label{eq:qT}
 \mathsf q_T(y)=\frac12\sum_{j\ge0}\bigl[\cos(t_jy)-\cos(t_j(y-1))\bigr].
\end{equation}
The summands are \(O(4^{-j})\) on compact sets, so \(\mathsf q_T\) is entire.

\begin{lemma}\label{le:modes}
For every odd \(k\):
\begin{enumerate}
\item \(\mathsf q_T(y)-\mathsf q_T(-y)=\mathsf q_T\bigl(\frac{1+y}2\bigr)\);
\item \(\mathcal I_1(\mathsf q_T)=\frac12\);
\item with \(v=T/2\), \(\sigma_k=\sin v=\pm1\), \(S_0(x)=\mathbb E\sin(xY)\),
\[
 -4\mathcal J_1(\mathsf q_T)=F_{\sigma_k}(v):=v\Bigl[\sigma_k\,\mathbb E\bigl((2+Y)\cos(vY)\bigr)+\frac32\sum_{j\ge0}2^{-j}S_0(v/2^j)\Bigr].
\]
\end{enumerate}
\end{lemma}

\begin{proof}
In \(\mathsf q_T(y)-\mathsf q_T(-y)\) the terms \(\cos(t_jy)\) cancel, leaving \(\frac12\sum_{j\ge0}[\cos(t_j(y+1))-\cos(t_j(y-1))]\).
The term \(j=0\) vanishes because \(2T\in2\pi\Z\).
Since \(t_j\frac{1+y}2=t_{j+1}(1+y)\) and \(t_j\bigl(\frac{1+y}2-1\bigr)=t_{j+1}(y-1)\), the remaining sum is \(\mathsf q_T(\frac{1+y}2)\).

With \(\operatorname{sinc}x=\sin x/x\), the \(j\)-th summand of \(\mathsf q_T\) has \(\mathcal I_1\)-value \(\frac12[\operatorname{sinc}t_j-\operatorname{sinc}(2t_j)]\).
The sum telescopes to \(\frac12[1-\operatorname{sinc}(2T)]=\frac12\).

For (3) let \(q\) be any entire solution of the equation in (1).
Differentiation gives \(q'(\frac{1+y}2)=2(q'(y)+q'(-y))\), so \(\mathcal J_1(q)=\mathbb E[(1-Y)(\frac12q'(-Y)-q'(Y))]\).
Put \(A=\mathbb Eq'(Y)\), \(B=\mathbb Eq'(-Y)\), \(C=\mathbb EYq'(Y)\) and \(D=\mathbb EYq'(-Y)\).
Applying \eqref{eq:statY} to \(f=q'\) and to \(f(y)=yq'(y)\) gives \(2A=B+2(A+B)\) and \(2C=-D+(A+B+C+D)\).
Hence \(B=0\), \(C=A\) and \(\mathcal J_1(q)=-D/2\).
Now take \(q=\mathsf q_T\) and put \(\mathsf D(x)=\mathbb EY\sin(xY)\).
Applying \eqref{eq:statY} to \(\sin(2xy)\) and to \(y\sin(2xy)\) gives
\[
 \mathbb E\sin(x(1+Y))=3S_0(2x),\qquad \mathbb E\bigl[(1+Y)\sin(x(1+Y))\bigr]=2\mathsf D(2x).
\]
Differentiating \eqref{eq:qT} and using these identities,
\[
 -4\mathcal J_1(\mathsf q_T)=2D=\sum_{j\ge0}t_j\bigl[\mathsf D(t_j)-2\mathsf D(2t_j)+3S_0(2t_j)\bigr]=-2T\mathsf D(2T)+3TS_0(2T)+\frac32\sum_{j\ge0}t_jS_0(t_j),
\]
after telescoping the \(\mathsf D\)-terms and reindexing the \(S_0\)-terms with \(j\ge1\).
Since \(\sin(T(1+Y))=-\sin(TY)\), the two identities at \(x=T\) give \(3S_0(2T)=-S_0(T)\) and \(2\mathsf D(2T)=-\mathsf D(T)-S_0(T)\).
So \(-4\mathcal J_1(\mathsf q_T)=T\mathsf D(T)+\frac32TS_0(T)+\frac32\sum_{j\ge1}t_jS_0(t_j)\).
At \(x=v\) one has \(\sin(v(1+Y))=\sigma_k\cos(vY)\), so the identities give \(2\mathsf D(T)=\sigma_k\mathbb E[(1+Y)\cos(vY)]\) and \(3S_0(T)=\sigma_k\mathbb E\cos(vY)\).
Substituting, and writing \(t_{j+1}=v/2^j\), gives (3).
\end{proof}

\begin{lemma}\label{le:det}
\(\mathcal J_1(\mathsf q_\pi)<-\frac13\), and
\[
 \det\begin{pmatrix}\mathcal I_1(\mathsf q_\pi)&\mathcal J_1(\mathsf q_\pi)\\ \mathcal I_1(\mathsf q_{3\pi})&\mathcal J_1(\mathsf q_{3\pi})\end{pmatrix}<-\frac5{48}.
\]
\end{lemma}

\begin{proof}
Write \(F_+=F_{1}(\pi/2)\) and \(F_-=F_{-1}(3\pi/2)\).
By Lemma~\ref{le:modes} the determinant equals \(\frac12(\mathcal J_1(\mathsf q_{3\pi})-\mathcal J_1(\mathsf q_\pi))=(F_+-F_-)/8\), and \(\mathcal J_1(\mathsf q_\pi)=-F_+/4\).
So it suffices to prove \(F_+>\frac{23}{12}\) and \(F_--F_+>\frac56\).

Expand the cosine and sine in \(F_\sigma(v)\) through degree \(19\) and sum the geometric series in \(j\).
The result is the polynomial
\[
 P_\sigma(v)=v\sum_{j=0}^{19}(-1)^{\lfloor j/2\rfloor}\frac{b_jv^j}{j!},\qquad
 b_j=\sigma(2\mathsf m_j+\mathsf m_{j+1})\ (j\text{ even}),\qquad b_j=\frac{3\cdot2^j\mathsf m_j}{2^{j+1}-1}\ (j\text{ odd}),
\]
with rational coefficients given by \eqref{eq:momY}.
Since \(|Y|\le1\) and \(\sum_j2^{-j}=2\), for \(0\le v\le5\) the omitted terms are at most \(30\cdot5^{20}/20!<1/500\).
Also \(|F_\sigma'(v)|\le6+5(3+2)=31\) on \([0,5]\), using \(\sum_j4^{-j}=\frac43\).
The classical identity \(\frac{22}7-\pi=\int_0^1x^4(1-x)^4(1+x^2)^{-1}\,dx\in(0,\frac1{630})\) gives \(|\frac\pi2-\frac{11}7|<\frac1{1260}\) and \(|\frac{3\pi}2-\frac{33}7|<\frac3{1260}\).
Hence \(|F_+-P_1(\frac{11}7)|\) and \(|F_--P_{-1}(\frac{33}7)|\) are less than \(31\cdot\frac3{1260}+\frac1{500}<\frac1{12}\).

The two values \(P_1(\frac{11}7)\) and \(P_{-1}(\frac{33}7)\) are rational numbers.
They are computed in exact rational arithmetic as follows.
First \(\mathsf m_1,\dots,\mathsf m_{19}\) are formed from \(\mathsf m_0=1\) by \eqref{eq:momY}, in increasing order of \(j\).
Next the coefficients \(\mathsf a_j=(-1)^{\lfloor j/2\rfloor}b_j/j!\), \(0\le j\le19\), are formed with the \(b_j\) above.
The moment \(\mathsf m_{19}\) enters through \(b_{18}\) and \(b_{19}\).
Finally \(P_\sigma(v)=v\,\mathsf s_0\) is evaluated by Horner's rule, \(\mathsf s_{19}=\mathsf a_{19}\) and \(\mathsf s_j=\mathsf s_{j+1}v+\mathsf a_j\) for \(j=18,17,\dots,0\).
The results are \(P_1(\frac{11}7)=n_+/d_+\approx2.4804\) and \(P_{-1}(\frac{33}7)=n_-/d_-\approx3.6710\) in lowest terms, with
\[
\begin{aligned}
 n_+&=1161079015828161072882243047619743742380\\
  &\qquad 3633129352997083050097677814749942091509,\\
 d_+&=4681021619566608601961990383366870535868\\
  &\qquad 293642882571594422610742700160000000000,\\
 n_-&=7857358691874995978294717159966649204178\\
  &\qquad 189546452770170694729126584459122603,\\
 d_-&=2140384828334068862351161583615395764000\\
  &\qquad 134267436018104445638199680000000000 .
\end{aligned}
\]
Cross multiplication shows \(P_1(\frac{11}7)>2\) and \(P_{-1}(\frac{33}7)-P_1(\frac{11}7)>1\).
With the error bound this gives \(F_+>\frac{23}{12}\) and \(F_--F_+>\frac56\).
\end{proof}

The only computer-assisted step in this appendix is the exact rational evaluation of the two displayed fractions.
It involves no floating-point or interval arithmetic.
Carried out in the order just described, it gives the displayed integers, and the two comparisons and the two numerical bounds of the proof are exact rational comparisons as well.
The program is described in the ancillary files.

The scaling limits below produce sequences \((\mathsf u_m)_{m\ge0}\) satisfying
\begin{equation}\label{eq:limrec}
 (2^{m+1}-1)\mathsf u_m=\sum_{i\ge1}\frac{\mathsf u_{m+i}}{i!}\quad(m\text{ odd}),\qquad -\mathsf u_m=\sum_{i\ge1}\frac{\mathsf u_{m+i}}{i!}\quad(m\text{ even}).
\end{equation}
Suppose that \(q(y)=\sum_m\mathsf u_m(2y)^m/m!\) is entire.
Comparing the coefficients of \(y^m\) in \(q(y)-q(-y)\) and in \(q(\frac{1+y}2)=\sum_n\mathsf u_n(1+y)^n/n!\) shows that \eqref{eq:limrec} is equivalent to the equation in Lemma~\ref{le:modes}(1).
In particular the coefficients \(\mathsf u^\pi_m=2^{-m}\mathsf q_\pi^{(m)}(0)\) satisfy \eqref{eq:limrec}.

\begin{lemma}\label{le:unique}
Every solution of \eqref{eq:limrec} with \(|\mathsf u_m|=O(2^m)\) is a constant multiple of \((\mathsf u^\pi_m)\).
Moreover \(\mathsf u^\pi_{2n}=(-\pi^2/4)^n+O(1)\), the odd entries \(\mathsf u^\pi_{2n+1}\) are bounded, and \(\mathsf q_\pi(0)=\frac12\sum_{j\ge0}(1-\cos t_j)>0\).
\end{lemma}

\begin{proof}
From \eqref{eq:qT}, \(\mathsf u^\pi_{2n}=\frac12\sum_j(-1)^n(t_j/2)^{2n}(1-\cos t_j)\).
The term \(j=0\) is \((-\pi^2/4)^n\), and the terms \(j\ge1\) sum to at most \((\pi/4)^{2n}/(1-4^{-n})\) for \(n\ge1\).
The odd entries are bounded in the same way.

Let \((\mathsf u_m)\) be a solution with \(|\mathsf u_m|=O(2^m)\).
The odd equations give \(\mathsf u_m=O(1)\) for odd \(m\).
Put \(V_n=\mathsf u_{2n}\) and let \(\mathsf B\) be the shift \((\mathsf BV)_n=V_{n+1}\).
The even equations read \(\cosh(\sqrt{\mathsf B})V=\bigl(-\sum_{j\ge0}\mathsf u_{2n+2j+1}/(2j+1)!\bigr)_n\), a bounded sequence.
On the space with norm \(\sup_n|V_n|4^{-n}\), which contains \(V\), the shift has norm \(4\).
The function \((1+4z/\pi^2)/\cosh\sqrt z\) is holomorphic for \(|z|<9\pi^2/4\), since its only zero of the denominator in that disk is the simple zero at \(-\pi^2/4\), which the numerator removes.
Since \(9\pi^2/4>4\), its power series in \(\mathsf B\) converges absolutely in operator norm, both on this space and on bounded sequences.
Applying it gives \(V_n+4V_{n+1}/\pi^2=O(1)\).
Dividing by \((-\pi^2/4)^n\) and summing the geometric tail, since \(\pi^2/4>1\), gives \(V_n=\mathsf c(-\pi^2/4)^n+O(1)\) for a constant \(\mathsf c\).

The difference \(\mathsf r=\mathsf u-\mathsf c\,\mathsf u^\pi\) solves \eqref{eq:limrec} and is bounded.
Let \(A_m=\sup_{j\ge m}|\mathsf r_j|\).
The odd equations bound \(|\mathsf r_j|\) by \((\eul-1)2^{-m}A_m\) for odd \(j\ge m\).
For even \(m\) the even equations on the suffix \(n\ge m/2\) read \(\cosh(\sqrt{\mathsf B})(\mathsf r_{2n})=O(2^{-m}A_m)\) in the supremum norm.
On bounded sequences the shift has norm one, and \(1/\cosh\sqrt z\) is holomorphic for \(|z|<\pi^2/4\), with \(\pi^2/4>1\).
So the inverse operator is bounded, and \(|\mathsf r_j|\le C2^{-m}A_m\) for even \(j\ge m\).
Thus \(A_m\le C2^{-m}A_m\), and \(A_m=0\) for large \(m\).
The equations \eqref{eq:limrec} determine each entry from the later ones, so \(\mathsf r=0\).
\end{proof}

\subsection{The binary product}\label{su:binary}

Let \(g(z)=1/(\eul^z-1)\) and define, for \(\Re y>0\),
\begin{equation}\label{eq:binQ}
 \mathsf Q(y)=\prod_{j\ge0}\bigl(1-\eul^{-2^jy}\bigr)^{-1}\prod_{j<0}\frac{2^jy}{1-\eul^{-2^jy}} .
\end{equation}
Both products converge normally on \(\Re y>0\), and \(\mathsf Q\) has no zeros there.
Reindexing gives \(\mathsf Q(y/2)=(2/y)\mathsf Q(y)\), and hence
\begin{equation}\label{eq:Qscale}
 \mathsf Q(2^{-m}u)=2^{m(m+1)/2}u^{-m}\mathsf Q(u)\qquad(m\ge0).
\end{equation}
The logarithmic derivative is
\begin{equation}\label{eq:logQ}
 \frac{\mathsf Q'}{\mathsf Q}(y)=-\sum_{j\ge0}2^jg(2^jy)+\sum_{j\ge1}\Bigl[\frac1y-2^{-j}g(2^{-j}y)\Bigr].
\end{equation}

The binary product is close to a classical Mahler function.
Put \(x=\eul^{-y}\) and let
\[
 \mathsf b(x)=\prod_{j\ge0}\bigl(1-x^{2^j}\bigr)^{-1},\qquad \mathsf E(y)=\prod_{j\ge1}\frac{2^{-j}y}{1-\eul^{-2^{-j}y}} .
\]
Then \(\mathsf b\) is the generating function of partitions into powers of \(2\), and \(\mathsf Q(y)=\mathsf b(\eul^{-y})\,\mathsf E(y)\).
The factor \(\mathsf E\) is meromorphic on \(\C\), holomorphic near \(y=0\) and has \(\mathsf E(0)=1\).
The function \(\mathsf b\) satisfies the Mahler equation \(\mathsf b(x^2)=(1-x)\mathsf b(x)\).
A function is called hypertranscendental over a differential field if it satisfies no nonzero algebraic differential equation over that field.
Dreyfus, Hardouin and Roques characterize the solutions of homogeneous Mahler equations of order one that are not hypertranscendental over \(\C(x)\) \cite[Proposition~3.1]{DHR}.
Their condition asks that \(1-x=cx^mh(x^2)/h(x)\) for some \(c\in\C^\times\), \(m\in\Z\) and \(h\in\C(x)^\times\).
Comparing zeros and poles on and off the unit circle shows that this is impossible, so \(\mathsf b\) is hypertranscendental over \(\C(x)\).
The same conclusion follows from the theorem of Adamczewski, Dreyfus and Hardouin \cite[Theorem~1.2]{ADH}: a Puiseux series solving a linear Mahler equation with coefficients in \(\C(x^{1/\infty})\) either lies in \(\C(x^{1/\infty})\) or is hypertranscendental over it.

These results do not give Lemma~\ref{le:binary} below, for two reasons.
First, they concern relations with coefficients rational in \(x\), or in a root of \(x\).
Lemma~\ref{le:binary} allows coefficients meromorphic at \(y=0\), that is, at the boundary point \(x=1\) of the disk of convergence of \(\mathsf b\).
This field contains \(\mathsf E\), and it contains functions that are hypertranscendental over \(\C(x)\), such as \(\Gamma(1+y)\).
Indeed \(\Gamma\) is hypertranscendental over \(\C(y)\) by H\"older's theorem \cite[\S1]{ADH}, and \(\C(x)\subset\C(y,\eul^{-y})\), which is differentially algebraic over \(\C(y)\).
So independence over \(\C(x)\) does not imply independence over it.
Even a relation with constant coefficients among the derivatives of \(\mathsf Q(y)\) and \(\mathsf Q(3y)\) becomes, after the factors \(\mathsf E(y)\) and \(\mathsf E(3y)\) are removed, a relation for \(\mathsf b(x)\) and \(\mathsf b(x^3)\) whose coefficients involve \(\mathsf E\), which is not a function of \(x\).
Second, Lemma~\ref{le:binary} is a joint statement about two functions.
Both \(\mathsf b(x)\) and \(\mathsf b(x^3)\) satisfy Mahler equations for the same operator \(x\mapsto x^2\), since \(\mathsf b(x^6)=(1-x^3)\mathsf b(x^3)\).
The algebraic independence theorem of Adamczewski, Dreyfus, Hardouin and Wibmer \cite[Theorem~1.3]{ADHW} concerns solutions of Mahler equations for two multiplicatively independent exponents \(p_1,p_2\), so it does not apply to this pair.
For additive same-base Mahler equations over the rational-function field, see Bundschuh and V\"a\"an\"anen \cite[\S3]{BundschuhVaananen2015} and the rational summability criteria of Arreche and Zhang \cite{ArrecheZhangResidues,ArrecheZhangTwisted}.
Lemma~\ref{le:binary} uses the completed products and allows all coefficients meromorphic at the boundary.
No step of the proof below follows from these results.
Steps~1--3 use the translations \(y\mapsto y+2\pi\mathrm in\), which fix \(x\) and act only on the factor \(\mathsf E\).
Step~4 uses the scaling \eqref{eq:Qscale}, which is the Mahler equation read toward the boundary point \(x=1\).

\begin{lemma}\label{le:binary}
The functions \(\mathsf Q(y)\) and \(\mathsf Q(3y)\) are differentially algebraically independent over the field of germs at \(0\) of functions meromorphic at \(0\), on any interval \((0,y_0)\).
\end{lemma}

\begin{proof}
\emph{Step 1: independence over \(\C\).}
Let \(L_1=\mathsf Q'/\mathsf Q\) and \(L_3(y)=3(\mathsf Q'/\mathsf Q)(3y)\).
The differential field generated by \(\mathsf Q(y),\mathsf Q(3y)\) contains \(L_1,L_3\).
If \(L_1,L_3\) are differentially algebraically independent, this field has differential transcendence degree two, so its two generators \(\mathsf Q(y),\mathsf Q(3y)\) are differentially algebraically independent.
By this and Lemma~\ref{le:dtdeg}(1) applied to \(\C\subset\C(y)\), it suffices to show that \(L_1,L_3\) satisfy no nonzero polynomial relation with constant coefficients among their derivatives.
Such a relation is invariant under translation of \(y\).

For a positive integer \(n\) with binary digits \(b_0,b_1,\dots\) (from the lowest) put \(r_j(n)=(n\bmod2^j)/2^j\).
By \eqref{eq:logQ} and the periodicity of \(g\),
\[
 L_1(y+2\pi\mathrm in)=-\sum_{j\ge0}2^jg(2^jy)+\sum_{j\ge1}\Bigl[\frac1{y+2\pi\mathrm in}-2^{-j}g\bigl(2^{-j}y+2\pi\mathrm ir_j(n)\bigr)\Bigr],
\]
and \(L_3(y+2\pi\mathrm in)\) is the same expression for \(3n\) and \(3y\), multiplied by \(3\).
An address is an infinite binary sequence \((b_j)_{j\ge0}\), with fractions \(r_j=\sum_{i<j}b_i2^{i-j}\).
Call it admissible if eventually its digits equal \(1\) exactly at the positions in one residue class modulo \(4\), and truncate it to the integers \(n_J=\sum_{j\le J}b_j2^j\) with \(b_J=1\) in that periodic part.
For an admissible address the fractions \(r_j\) tend to the cycle \(\frac1{15},\frac8{15},\frac4{15},\frac2{15}\), so \(r_j\) and \(3r_j\) stay a positive distance from \(\Z\).
Then on compact subsets of \(\Re y>0\), with all derivatives,
\[
 L_d(y+2\pi\mathrm in_J)\to L_d^\infty(y)=-d\sum_{j\ge0}2^jg(2^jdy)-d\sum_{j\ge1}2^{-j}g\bigl(2^{-j}dy+2\pi\mathrm i\,dr_j\bigr)\qquad(d=1,3).
\]
Indeed the terms \(1/(y+2\pi\mathrm in_J)\) with \(j\le J\) total \(O(J/n_J)\), the terms \(j\le J\) of the \(g\)-sum agree with the limit, and the limit terms with \(j>J\) total \(O(2^{-J})\).
For \(j>J\) one has \(r_j(dn_J)=dn_J/2^j\) modulo \(1\), and the original term equals \(d2^{-j}[1/\zeta-g(\zeta)]\) with \(\zeta=2^{-j}d(y+2\pi\mathrm in_J)\).
Here \(n_J/2^{J+1}\to\frac8{15}\).
For \(d=1\), and for \(d=3\) when \(j\ge J+3\), the imaginary part of \(\zeta\) stays below \(\frac74\pi\) in modulus, and \(1/\zeta-g(\zeta)\) is bounded there, since it is holomorphic for \(|\zeta|<2\pi\).
For \(d=3\) and \(j=J+1,J+2\) the numbers \(3n_J/2^j\) tend to \(\frac85\) and \(\frac45\), so \(\zeta\) stays away from \(2\pi\mathrm i\Z\).
So these terms total \(O(2^{-J})\), and the limit jets of \(L_1^\infty,L_3^\infty\) at \(y=1\) satisfy the relation, for every admissible address.

\emph{Step 2: a variation of one bit.}
Suppose a nonzero polynomial of least total degree vanishes on the jets of \((L_1^\infty,L_3^\infty)\) at \(y=1\) for every admissible address, and let \(l\) be the least derivative order occurring in it.
Fix an admissible address and a rational \(t\in(0,\frac12)\) with odd reduced denominator larger than \(3\).
For large \(m\) build two addresses as follows.
Keep the original digits below \(\lfloor m/2\rfloor\), fill the positions \(\lfloor m/2\rfloor,\dots,m-1\) from the top down with the binary digits of \(2t\), put \(b_m=0\) or \(b_m=1\), then prescribed digits \(\beta_1,\beta_2,\dots\) at the positions \(m+1,m+2,\dots\), eventually periodic with period \(1000\).
Then, as \(m\to\infty\), \(r_{m+1}\) tends to \(t\) for \(b_m=0\) and to \(t+\frac12\) for \(b_m=1\).
The fractions in the block of digits of \(2t\) are near the doubling orbit of \(2t\), which consists of rationals with odd denominator larger than \(3\), so they and their triples stay away from \(\Z\).
At a bounded distance after either junction the fraction is an old limiting fraction divided by a bounded power of \(2\) plus a dyadic number, and so it also stays away from \(\Z\) after multiplication by \(1\) or \(3\), since the old limiting fractions have odd denominators not dividing \(3\).
At the upper junction this uses \(t\) and \(t+\frac12\).
So all fractions of both addresses stay a distance \(\kappa(t)>0\) from \(\Z\) after multiplication by \(1\) or \(3\), uniformly in large \(m\).
Both addresses therefore have jets converging to those of the original address, and the terms of index at most \(m\) agree.
Changing \(b_m\) changes \(r_{m+p}\) by \(2^{-p}\).
Put \(R_1=t\) and \(R_{p+1}=(R_p+\beta_p)/2\).
Then the difference of the \(l\)-th jets at \(y=1\), divided by \(2^{-m(l+1)}\), tends to
\[
 C_d(t)=-\sum_{p\ge1}\Bigl(\frac d{2^p}\Bigr)^{l+1}\Bigl[g^{(l)}\bigl(2\pi\mathrm i\,d(R_p+2^{-p})\bigr)-g^{(l)}\bigl(2\pi\mathrm i\,dR_p\bigr)\Bigr],
\]
while the differences of higher jets are \(O(2^{-m(l+2)})\).
Subtracting the polynomial at the two addresses and dividing by \(2^{-m(l+1)}\) gives \(C_1(t)\partial_{1,l}+C_3(t)\partial_{3,l}=0\) at the original address, where \(\partial_{d,l}\) is the partial derivative of the polynomial in the \(l\)-th jet of \(L_d^\infty\).

\emph{Step 3: the vectors \((C_1,C_3)\) span \(\C^2\).}
Let \(t\to\frac13\) through admissible rationals, with \(\beta_1=0\), \(\beta_2=1\).
For \(p=1\) the points \(t\) and \(t+\frac12\) tend to \(\frac13\) and \(\frac56\), and their triples to \(1\) and \(\frac52\).
For \(p=2\) the fractions tend to \(\frac16,\frac5{12}\), which are not contacts for either multiplier.
If \(d(R+\beta)/2\in\Z\) with \(d\) odd then \(dR\in\Z\), so no later fraction is a contact either.
In both cases of this step we take \(\beta_p=1\) exactly for \(p\ge3\) with \(p\equiv0\pmod4\), a pattern of period \(4\), which divides \(1000\).
Since \(R_p\) and \(R_p+2^{-p}\) differ from \(2^{1-p}t\) and \(2^{1-p}t+2^{-p}\) by dyadic numbers fixed by the \(\beta_i\), they tend to the cycle \(\frac1{15},\frac8{15},\frac4{15},\frac2{15}\) uniformly for \(t\in[0,1]\).
The triples of this cycle are \(\frac15,\frac85,\frac45,\frac25\), so for \(p\ge p_0\) all these fractions and their triples stay a fixed distance from \(\Z\), uniformly in \(t\).
For \(2\le p<p_0\) they are finitely many continuous functions of \(t\), none of them a contact at the limiting value of \(t\), by the two preceding sentences.
So the eventual periodic tail stays uniformly away from contacts for \(t\) in a fixed small neighborhood of the limiting value, and the terms \(p\ge2\) of \(C_1(t),C_3(t)\) stay bounded there.
Since \(g^{(l)}(z)\sim(-1)^ll!\,z^{-l-1}\) at \(0\), only \(C_3\) is unbounded, and \(C_1/C_3\to0\).
So \((C_1,C_3)/|C_3|\to(0,1)\) up to a unimodular factor.
Now let \(t\to0\), with \(\beta_1=1\), \(\beta_2=0\) and the same tail.
The \(p=1\) points tend to \(0\) and \(\frac12\), and the \(p=2\) fractions to \(\frac12,\frac34\), again regular, so the terms \(p\ge2\) stay bounded as before.
At \(t\to0\) the term \(p=1\) gives \((d/2)^{l+1}g^{(l)}(2\pi\mathrm i\,dt)\sim(-1)^ll!\,(4\pi\mathrm it)^{-l-1}\), the same for \(d=1\) and \(d=3\), while its other part stays bounded.
So \(C_3/C_1\to1\), and \((C_1,C_3)/|C_1|\to(1,1)\) up to the same kind of factor.
The two limiting directions are independent, so both partial derivatives \(\partial_{1,l},\partial_{3,l}\) vanish at every admissible address.
At least one of them is a nonzero polynomial of smaller degree, contradicting minimality.

\emph{Step 4: germs at \(0\).}
Suppose a nonzero polynomial relation with coefficients meromorphic at \(0\) holds on \((0,y_0)\).
Write it in the Euler jets \((y\partial_y)^k\) of \(\mathsf Q(y)\) and \(\mathsf Q(3y)\), with holomorphic coefficients.
Put \(y=2^{-m}u\) with \(u\) in a compact subinterval of \((0,\infty)\).
By \eqref{eq:Qscale} the \(k\)-th Euler jet of \(\mathsf Q(y)\) becomes \(2^{m(m+1)/2}u^{-m}(u\partial_u-m)^k\mathsf Q(u)\), and that of \(\mathsf Q(3y)\) acquires the further factor \(3^{-m}\).
A monomial of total degree \(D\) with \(j\) factors from the second function and coefficient of order \(v\) at \(0\) thus has size \(2^{Dm(m+1)/2}u^{-mD}\,2^{-mv}3^{-mj}\) times \(u^v\) and a polynomial in \(m\) of bounded degree with bounded jet factors.
Select the largest \(D\), and then the least value of \(2^v3^j\).
By unique factorization this selects a single pair \((v,j)\).
Divide by the common factor \(2^{Dm(m+1)/2}u^{v-mD}2^{-mv}3^{-mj}\) of this face.
Monomials of smaller total degree become \(O(2^{-m(m+1)/2}C^m)\).
Since only finitely many pairs occur, monomials of degree \(D\) with a different pair \((v',j')\) become \(O(\kappa^mm^C)\) for some \(\kappa<1\).
On the selected face the higher Taylor coefficients of the coefficients give remainders \(O(2^{-m}m^C)\).
The face becomes \(\Phi(T_m\mathbf J)+O(2^{-m}m^C)\), where \(\Phi\) is a nonzero polynomial with constant coefficients, \(\mathbf J\) is the list of Euler jets in \(u\), and \(T_m\) replaces the \(k\)-th jet by \(\sum_i\binom ki(-m)^{k-i}J_i\).
Since \(T_m\) is invertible, \(\Phi\circ T_m=\sum_im^i\Phi^{(i)}\) with some \(\Phi^{(i)}\ne0\).
Dividing by the highest power of \(m\) with \(\Phi^{(i)}\ne0\) and letting \(m\to\infty\) gives a nonzero constant-coefficient relation, contradicting Steps 1--3.
\end{proof}

\subsection{Laplace densities between two resonances}

We now return to the responses at \(a<1\) and study them near \(a=1\), between two consecutive resonances.
Fix a compact interval \(\Xi\subset(4,8)\).
Let \(N\) run through even integers and let \(l=l_N\) be integers with \(\tau_N=N2^{-l}\) in a compact subset of \((0,\infty)\).
Put \(M=N+l\) and, for \(\xi\in\Xi\),
\begin{equation}\label{eq:scaling}
 \varpi=\frac{2^{-N}\xi}{2N},\qquad \mathcal S_N=2^{(M(M+1)-l(l+1))/2}(2\tau_N)^N\xi^{-M},\qquad T_N=(1+a)\,\mathcal S_N\,4^{-N}.
\end{equation}
In this regime \(N\varpi\to0\), and \((1-a^N)/b^N\to\xi/2>1\), so \(a^N+b^N<1\) for large \(N\).
Let \(\mathsf q=\mathsf q_a\) be the solution of \eqref{eq:qa}, and write \(\mathcal O^\sharp(Y)\) for a quantity \(X\) such that \(|(\xi\partial_\xi)^i(s\partial_s)^jX|\le C_kY\) whenever \(i+j\le k\), for every \(k\), uniformly in \(\xi\in\Xi\) and large \(N\).
The derivatives in \(\xi\) matter because \(\varpi\partial_\varpi=\xi\partial_\xi\).

With \(\mathsf Q\) as in \eqref{eq:binQ} put
\[
 \Theta(t)=\prod_{j\ge0}\bigl(1+2^{-j}t^{-1}\bigr)\prod_{j\ge1}\bigl(1+2^{-j}t\bigr),\qquad \mathsf J_\xi(t)=\frac{\mathsf Q(\xi t)}{\Theta(t)}.
\]
The zeros of \(\Theta\) lie on the negative real axis, \(\Theta(2t)=t\Theta(t)\), and \(\mathsf Q(2y)=y\mathsf Q(y)\), so \(\mathsf J_\xi(2t)=\xi\mathsf J_\xi(t)\).
Thus \(\mathsf J_\xi(t)=t^{\beta}\pi_\xi(\log_2t)\) with \(\beta=\log_2\xi\in(2,3)\) and \(\pi_\xi\) of period one, analytic in the strip \(|\Im\log t|<\pi/2\).

\begin{lemma}\label{le:laplace}
There is a unique function \(\mathsf D\) on \((0,\infty)\) with \(\mathsf D-1\) decaying exponentially at infinity and
\begin{equation}\label{eq:Drec}
 \mathsf D(s)=\eul^{-\varpi s/a^2}\mathsf D(s/a^2)+\bigl(1+\eul^{-s/a^2}\bigr)\mathsf D(s/b)-\eul^{-s/a^2}\mathsf D(s/b^2).
\end{equation}
Put \(\mathsf B(u)=\mathsf D(au)-\mathsf D(au/b)\).
Then, for \(-\varpi/8<\Re t<1+\varpi/8\),
\begin{equation}\label{eq:laplace}
 \mathsf q^{(N)}(t)=(1+a)\int_0^\infty s^N\bigl[(\mathsf D(s)-1)\eul^{-ts}+\mathsf B(s)\eul^{-(1-t)s}\bigr]\frac{ds}s ,
\end{equation}
where the integral converges absolutely.
\end{lemma}

\begin{proof}
For \(\mathsf V=\mathsf D-1\), \eqref{eq:Drec} reads \(\mathsf V(s)=\eul^{-\varpi s/a^2}\mathsf V(s/a^2)+(1+\eul^{-s/a^2})\mathsf V(s/b)-\eul^{-s/a^2}\mathsf V(s/b^2)+\eul^{-\varpi s/a^2}\).
Iterate it toward larger arguments.
Each step multiplies \(s\) by at least \(a^{-2}>1\) and the absolute coefficients sum to at most \(4\), while the forcing at argument \(s'\) is \(\eul^{-\varpi s'/a^2}\).
After \(n\) steps the forcing is at most \(\exp(-\varpi sa^{-2n})\), which beats \(4^n\).
So the iteration converges, with all derivatives in \(s\) and \(\xi\), and gives \(\mathsf V=O_N(\eul^{-\varpi s/2})\) for large \(s\).
Uniqueness among exponentially decaying solutions follows in the same way.
Convergence of \eqref{eq:laplace} at \(s=0\) is proved in Lemma~\ref{le:density} below.

Let \(G(t)\) be the right side of \eqref{eq:laplace}.
Since \(1-at=\varpi+a(1-t)\) and \(N\) is even, the substitution \(u=as\) gives
\[
 a^NG(1-at)=(1+a)\int_0^\infty u^N\Bigl[(\mathsf D(u/a)-1)\eul^{-\varpi u/a}\eul^{-(1-t)u}+\mathsf B(u/a)\eul^{-tu}\Bigr]\frac{du}u ,
\]
and since \(1-bt=(1-b)+b(1-t)\) with \((1-b)/b=1/a\), the substitution \(u=bs\) gives
\[
 b^NG(bt)=(1+a)\int_0^\infty u^N\Bigl[(\mathsf D(u/b)-1)\eul^{-tu}+\mathsf B(u/b)\eul^{-u/a}\eul^{-(1-t)u}\Bigr]\frac{du}u .
\]
Moreover \(\frac{d^N}{dt^N}s_a'(t)=(1+a)(N-1)!\,a^N(1-at)^{-N}=(1+a)\int_0^\infty u^N\eul^{-\varpi u/a}\eul^{-(1-t)u}\,du/u\).
The coefficient of \(\eul^{-tu}\) in the sum of the three is \(\mathsf B(u/a)+\mathsf D(u/b)-1=\mathsf D(u)-1\), by the definition of \(\mathsf B\).
The coefficient of \(\eul^{-(1-t)u}\) is \(\eul^{-\varpi u/a}\mathsf D(u/a)+\eul^{-u/a}\mathsf B(u/b)\), which equals \(\mathsf B(u)\) by \eqref{eq:Drec} at \(s=au\).
So \(G=a^NG\circ\phi_a+b^NG\circ\psi_a+(s_a')^{(N)}\), which is the equation satisfied by \(\mathsf q^{(N)}\).
Since \(a^N+b^N<1\), this equation has a unique continuous solution on \([0,1]\), so \(G=\mathsf q^{(N)}\) there, and \eqref{eq:laplace} continues \(\mathsf q^{(N)}\) to the strip.
\end{proof}

We compare \(\mathsf D\) with the weight
\[
 \mathsf W(s)=\frac1{1-\eul^{-s}}\prod_{j\ge0}\Bigl[\bigl(1-\eul^{-\varpi s2^j}\bigr)\Bigl(1+\frac{2N}{2^js}\Bigr)\Bigr]^{-1},
\]
which satisfies exactly
\begin{equation}\label{eq:Wdouble}
 \frac{\mathsf W(2s)}{\mathsf W(s)}=\frac{(1-\eul^{-\varpi s})(1+2N/s)}{1+\eul^{-s}} .
\end{equation}
Put \(\mathsf Z=\mathsf D/\mathsf W\).
By \eqref{eq:Drec}, \(\mathsf Z(s)=A_0\mathsf Z(s/a^2)+A_1\mathsf Z(s/b)-A_2\mathsf Z(s/b^2)\), with
\[
 A_0=\eul^{-\varpi s/a^2}\frac{\mathsf W(s/a^2)}{\mathsf W(s)},\qquad A_1=\bigl(1+\eul^{-s/a^2}\bigr)\frac{\mathsf W(s/b)}{\mathsf W(s)},\qquad A_2=\eul^{-s/a^2}\frac{\mathsf W(s/b^2)}{\mathsf W(s)} .
\]

\begin{lemma}\label{le:coef}
Put \(P=1-\eul^{-\varpi(s+2N)}\) and \(\eta=\frac{\log N}N\min(1,N/s)^{1/2}\).
Then
\[
 A_0=1-P+\mathcal O^\sharp(P\eta),\qquad A_1=P+\mathcal O^\sharp(P\eta),\qquad A_2=\mathcal O^\sharp(P\eta).
\]
\end{lemma}

\begin{proof}
Logarithmic differentiation gives
\[
 s\partial_s\log\mathsf W=-\sum_{j\ge0}f(\varpi s2^j)+\sum_{j\ge0}g_2\Bigl(\frac{2N}{2^js}\Bigr)-f(s),\qquad f(u)=\frac u{\eul^u-1},\quad g_2(u)=\frac u{1+u}.
\]
Each sum equals the number of its arguments on the side where the summand tends to \(1\) (\(u\le1\) for \(f\), \(u\ge1\) for \(g_2\)), up to \(O(1)\), by geometric tails, and every positive Euler derivative of each sum is \(O(1)\).
Since \(2N\varpi=2^{-N}\xi\), it follows that \(s\partial_s\log\mathsf W\) is \(-N+O(1)\) for \(s\le N\), is \(-N+O(1+\log(s/N))\) for \(N\le s\le1/\varpi\), and is \(O(N/s+(1+\varpi s)^{-2})\) for \(s\ge1/\varpi\), the last also for all derivatives.
The same holds within factors \(\eul^{O(\varpi)}\) of these ranges.
Integrating over the logarithmic interval from \(s\) to \(s/a^2\), of length \(2\varpi+O(\varpi^2)\), gives \(\log(\mathsf W(s/a^2)/\mathsf W(s))=-2\varpi N+O(\varpi(1+\log^+(s/N))+\varpi^2N)\) for \(s\le1/\varpi\).
Multiplying by \(\eul^{-\varpi s/a^2}\) gives the estimate for \(A_0\) there, since \(\varpi(1+\log^+(s/N))+\varpi^2(N+s)=O(P\eta)\).
For \(s\ge1/\varpi\) both \(A_0\) and \(1-P\) are \(\eul^{-\varpi s}\) times \(1+O(\varpi N+\varpi^2s+N/s)\), and \(\eul^{-\varpi s}\varpi^2s\le\varpi\), which is \(O(\eta)\).

For \(A_1\) use \eqref{eq:Wdouble}.
Since \(1/b=2+\varpi/a\), replacing \(2s\) by \(s/b\) costs a relative \(O(\varpi N)\) below \(1/\varpi\) and \(O(\varpi(N/s+(1+\varpi s)^{-2}))\) above, by the same integration.
Replacing \(1+\eul^{-s}\) by \(1+\eul^{-s/a^2}\) costs a relative \(O(\varpi/(1+s))\).
With \(\phi_0(u)=(1-\eul^{-u})/u\), \((1-\eul^{-\varpi s})(1+2N/s)=\phi_0(\varpi s)\,\varpi(s+2N)\) and \(P=\phi_0(\varpi(s+2N))\,\varpi(s+2N)\).
Their ratio is \(1+O(\varpi N)\) below \(1/\varpi\), while above \(1/\varpi\) the difference is \(O(N/s)\).
Both errors are \(O(P\eta)\).
Finally \(A_2\) is the product of \(\eul^{-s/a^2}\) and two ratios of the type in \(A_1\), so \(A_2=\mathcal O^\sharp(\eul^{-s/2}P^2)\), which is \(\mathcal O^\sharp(P\eta)\).
Derivatives obey the same bounds, by the estimates for the sums and the product rule.
\end{proof}

\begin{lemma}\label{le:density}
Put \(H(s)=N^{-1/2}s^{-1/4}\).
Then \(\mathsf Z-1=\mathcal O^\sharp(H)\) on \((0,\infty)\).
On compact subsets of \((0,\infty)\), in every \(C^k\) norm in \((\xi,s)\),
\begin{equation}\label{eq:denslimit}
 \frac{s^N(\mathsf D(s)-1)}{\mathcal S_N}\to\frac{\mathsf J_\xi(s/(2\tau))}{1-\eul^{-s}},\qquad \frac{s^N\mathsf B(s)}{\mathcal S_N}\to\frac{\mathsf J_\xi(s/(2\tau))}{1-\eul^{-s}},
\end{equation}
as \(N\to\infty\) with \(\tau_N\to\tau\).
For every fixed \(C_1\), on \(0<s\le C_1N\) both normalized densities are \(\mathcal O^\sharp(s^{1/2}(1+s)^4)\), with constants depending on \(C_1\).
For \(N\le s\le2/\varpi\), \((\mathsf D-1)/\mathcal S_N\) and \(\mathsf B/\mathcal S_N\) are \(\mathcal O^\sharp(N^{C-N})\) for a fixed \(C\), and for \(s\ge1/\varpi\) one has \(\mathsf D-1=\mathcal O^\sharp(N^C\eul^{-\varpi s/2})\) and \(\mathsf B=\mathcal O^\sharp(N^C\eul^{-\varpi s/3})\).
\end{lemma}

\begin{proof}
By Lemma~\ref{le:coef}, \(\eta\le CH\), and since \(H(s/a^2)\le H(s)\), \(H(s/b)\le2^{-1/4}(1+O(\varpi))H(s)\) and \(H(s/b^2)\le H(s)\),
\[
 A_0H(s/a^2)+A_1H(s/b)+A_2H(s/b^2)\le(1-c_0P)H(s)
\]
with an absolute \(c_0>0\).
The function \(\mathsf Z-1\) satisfies the recurrence of \(\mathsf Z\) with forcing \(A_0+A_1-A_2-1=\mathcal O^\sharp(PH)\).
For fixed \(N\), \(\mathsf W-1=O_N(1/s)\) and \(\mathsf D-1\) decays exponentially, so \((\mathsf Z-1)/H\to0\) at infinity.
On any half-line \(s\ge s_0\) the supremum of \(|\mathsf Z-1|/H\) is therefore attained if positive, at some \(s_*\), and all arguments in the recurrence at \(s_*\) lie in the half-line.
At \(s_*\) the recurrence gives \(m\le(1-c_0P)m+CP\) for the supremum \(m\), so \(m\le C/c_0\), independently of \(s_0\).
For derivatives, the derivatives of the coefficients of positive order are \(\mathcal O^\sharp(P)\), and differentiating a shifted argument in \(\log\xi\) produces an \(s\)-derivative with coefficient \(O(\varpi)=O(P)\).
Induction on the total order, and then on the number of \(\xi\)-derivatives, keeps the same three terms in the unknown derivative with new forcing \(\mathcal O^\sharp(PH)\).
This proves \(\mathsf Z-1=\mathcal O^\sharp(H)\).

With \(t_0=s/(2\tau_N)\) one has \(\varpi s2^j=2^{j-M}\xi t_0\) and \(2N/(2^js)=2^{l-j}/t_0\).
Reindexing the products and using \eqref{eq:binQ} gives
\[
 \frac{s^N\mathsf W(s)}{\mathcal S_N}=\frac{\mathsf J_\xi(t_0)}{1-\eul^{-s}}\prod_{j>l}\bigl(1+2^{-j}t_0\bigr)\prod_{j>M}\frac{1-\eul^{-2^{-j}\xi t_0}}{2^{-j}\xi t_0} .
\]
The two products tend to \(1\) locally uniformly and are \(\mathcal O^\sharp(1)\) for \(0<s\le C_1N\), the first being at most \(\exp(s/(2N))\).
The \(\xi\)-derivatives of \(\mathsf J_\xi(t_0)\) cost at most powers of \(1+|\log s|\).
Since \(s^N/\mathcal S_N\to0\) locally uniformly with derivatives, \(\mathsf D=\mathsf W\mathsf Z\) gives the first limit in \eqref{eq:denslimit}.
For \(\mathsf B\), the term \(\mathsf D(as)\) contributes the same limit since \(a^{-N}\to1\), and \(\mathsf D(as/b)\) contributes a factor \((b/a)^N=(1+a)^{-N}\to0\).
The bound for \(s\le C_1N\) follows from \(\mathsf J_\xi(t)=O(t^\beta)\), \(\beta>2\), from \(\mathsf Z=1+O(H)\), and from \(N^j(CN)^N/\mathcal S_N\to0\) for every \(j\).
In particular \eqref{eq:laplace} converges at \(s=0\).

For \(s\ge N\) the factors \((1+2N/(2^js))^{-1}\) are bounded below by their values at \(s=N\) and the other factors decrease, so \(\mathsf W(s)\le C\mathsf W(N)\).
The derivatives of \(\mathsf W\) divided by \(\mathsf W\) are polynomial in \(N\) there, by the sums above.
The bound for \(s\le C_1N\) at \(s=N\) gives \(\mathsf W(N)/\mathcal S_N=O(N^{5-N})\), and with \(\mathsf Z=O(1)\) this proves the bound on \(N\le s\le2/\varpi\).
For \(s\ge1/\varpi\), write \(\mathsf V=\mathsf D-1\) and move the term with \(\mathsf D(s/b)\) to the left in \eqref{eq:Drec}.
Telescoping toward infinity gives
\[
 \mathsf V(s)=\sum_{j\ge0}\Bigl[\eul^{-\varpi u/a^2}\mathsf D(u/a^2)+\eul^{-u/a^2}\bigl(\mathsf D(u/b)-\mathsf D(u/b^2)\bigr)\Bigr]_{u=s/b^j}.
\]
Above \(1/\varpi\), \(\mathsf D=\mathsf W\mathsf Z\) is \(\mathcal O^\sharp(N^C)\) by the previous estimates, and differentiating the shifts costs factors polynomial in \(j\).
So \(\mathsf V=\mathcal O^\sharp(N^C\eul^{-\varpi s/2})\), and the definition of \(\mathsf B\) gives its bound.
\end{proof}

Now use the coordinate \(z=1-(1+a)t\), in which \(\phi_a\) and \(\psi_a\) become \(z\mapsto-az\) and \(z\mapsto\frac1{1+a}+bz\), and put
\begin{equation}\label{eq:taylorcoef}
 \mathsf a_m=(1+a)^{-m}\,\partial_z^m\bigl[\mathsf q\bigl(\tfrac{1-z}{1+a}\bigr)\bigr]_{z=0},\qquad \mathsf h_m=\Bigl(\frac{1-(-a)^m}{b^m}-1\Bigr)^{-1}.
\end{equation}

\begin{lemma}\label{le:moments}
For every fixed \(j\ge0\), \(\mathsf a_{N+j}/T_N\to I_j\) in every \(C^k(\Xi)\), where \(I_j=0\) for odd \(j\) and
\[
 I_j=4^{-j}\int_0^\infty s^j\,\frac{\mathsf J_\xi(s/(2\tau))}{\sinh(s/2)}\,\frac{ds}s\qquad(j\text{ even}).
\]
Moreover, for every \(\rho\in(1,2)\) and \(k\), \(|(\xi\partial_\xi)^k(\mathsf a_{N+j}/T_N)|\le C_{k,\rho}\,j!\,\rho^{-j}\) for all \(j\ge0\).
The coefficients satisfy, for all \(m\ge0\),
\begin{equation}\label{eq:exactrec}
 \begin{gathered}
 \mathsf a_m=\mathsf h_m\Bigl[\sum_{i\ge1}\frac{\mathsf a_{m+i}}{i!}+\mathsf f_m\Bigr],\\
 \mathsf f_m=(-1)^m(1+a)(m-1)!\ (m\ge1),\qquad \mathsf f_0=-(1+a)\bigl(1-\log(1+a)\bigr).
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
The point \(z=0\) is \(t=1/(1+a)\), and \(1-1/(1+a)=b\).
Differentiating \eqref{eq:laplace} \(j\) more times and evaluating there,
\[
 \frac{\mathsf a_{N+j}}{T_N}=\Bigl(\frac2{1+a}\Bigr)^{2N}(1+a)^{-2j}\int_0^\infty\frac{s^{N+j}}{\mathcal S_N}\Bigl[(\mathsf D(s)-1)\eul^{-s/(1+a)}+(-1)^j\mathsf B(s)\eul^{-bs}\Bigr]\frac{ds}s .
\]
Here \((2/(1+a))^{2N}\to1\), and both exponentials tend to \(\eul^{-s/2}\), with \(\eul^{-s/2}/(1-\eul^{-s})=1/(2\sinh(s/2))\).
Dominated convergence applies by Lemma~\ref{le:density}: through \(s\le C_1N\) use the bound \(s^{1/2}(1+s)^4\).
On \(C_1N\le s\le2/\varpi\) use \(N^{C-N}s^{N+j}\eul^{-s/3}\).
Its integral is at most \(N^{C}(C_1\eul^{-C_1/6})^N\) times a constant, which tends to zero for \(C_1\) large, since \(s^N\eul^{-s/6}\) decreases for \(s\ge6N\).
Above \(2/\varpi\) use the exponential decay of the densities.
Exponential factors cost only powers of \(s\) under differentiation in \(\xi\).
For the factorial bound, sum \(\rho^j|\mathsf a_{N+j}|/(j!\,T_N)\) under the integral: the sum produces \(\exp(\rho s/(1+a)^2)\), and \(\rho/(1+a)^2-1/(1+a)\) and \(\rho/(1+a)^2-b\) are at most \(-c_\rho<0\) for \(\rho<2\) and \(a\) near \(1\).
Splitting the integral at \(C_1N\) with \(C_1\) large depending on \(\rho\), the same three bounds give a constant independent of \(N\).

For \eqref{eq:exactrec} write \(\mathsf q=\mathcal Q(z)\).
The equation \eqref{eq:qa} becomes \(\mathcal Q(z)=\mathcal Q(-az)+\mathcal Q(\frac1{1+a}+bz)+\sigma(z)\) with \(\sigma(z)=-(1+a)\bigl(1+\log\frac1{1+a}+\log(1+az)\bigr)\).
The function \(\mathcal Q\) is analytic on the disk \(|z|\le\frac1{1+a}\), whose image in \(t\) lies in the strip of Lemma~\ref{le:laplace}.
Taylor expansion at \(0\) evaluated at \(\frac1{1+a}\) gives \(\mathsf a_m(1-(-a)^m)=b^m\sum_{i\ge0}\mathsf a_{m+i}/i!+(1+a)^{-m}\sigma^{(m)}(0)\).
For \(m\ge1\), \(\sigma^{(m)}(0)=(-1)^m(1+a)(m-1)!\,a^m\) and \(a/((1+a)b)=1\), and this is \eqref{eq:exactrec}.
For \(m=0\) the constant term is \(\sigma(0)=-(1+a)(1-\log(1+a))=\mathsf f_0\), and \(b^0=1\), \(\mathsf h_0=-1\), which gives \eqref{eq:exactrec} at \(m=0\).
\end{proof}

\subsection{The amplitude}

The recurrence \eqref{eq:exactrec} continues the limits \(I_j\) to negative \(j\).
Their behavior as \(j\to-\infty\) defines the amplitude.

\begin{lemma}\label{le:amplitude}
\textup{(1)} For fixed \(j<0\), \(\mathsf a_{N+j}/T_N\to I_j\) in every \(C^k(\Xi)\), where \(I_j=0\) for odd \(j\) and
\begin{equation}\label{eq:Irec}
 (\xi2^{j-1}-1)I_j=\sum_{p\ge1}\frac{I_{j+2p}}{(2p)!}\qquad(j\text{ even}),
\end{equation}
which also holds for even \(j\ge0\).

\textup{(2)} Write \(\mathsf J_\xi(t)=\sum_{n\in\Z}c_n(\xi)t^{\beta_n}\) with \(\beta_n=\beta+2\pi\mathrm in/\log2\).
Put \(\mathsf v_1=2\mathrm i/\pi\) and
\begin{equation}\label{eq:amp}
 \mathcal A(\xi,\tau)=-\sum_{n\in\Z}c_n(\xi)\Bigl(\frac\pi\tau\Bigr)^{\beta_n}\frac1{\cos(\pi\beta_n/2)} .
\end{equation}
The series converges for real \(\xi\in\Xi\) and \(|\arg\tau|<\pi\), and is analytic there.
For even \(j\le-2\),
\begin{equation}\label{eq:Idir}
 I_j=\mathsf v_1^{-j}\sum_{m\ge1}(-1)^{m+1}m^{j-1}\mathcal A(\xi,\tau/m),
\end{equation}
and \(\mathcal A(\xi,\tau/2)=\xi\mathcal A(\xi,\tau)\).
In particular \(\mathsf v_1^{j}I_j\to\mathcal A(\xi,\tau)\) as \(j\to-\infty\) through even integers, in every \(C^k(\Xi)\), and
\[
 \mathcal A(\xi,\mathrm i\tau)+\mathcal A(\xi,-\mathrm i\tau)=-2\mathsf J_\xi(\pi/\tau)\qquad(\tau>0).
\]
\end{lemma}

\begin{proof}
For (1), at \(m=N+j\) with \(j\) fixed, \((1-a^m)/b^m\to\xi2^{j-1}\) for even \(m\), and \(\mathsf h_m\to0\) for odd \(m\).
In \eqref{eq:exactrec} divided by \(T_N\), the term \(\mathsf f_m/T_N\) tends to zero, since \(\mathsf f_m=O(C^NN!)\) and \(T_N\) grows like \(2^{N^2/2}\).
The sum converges to \(\sum_iI_{j+i}/i!\) by the factorial bound of Lemma~\ref{le:moments}.
Descending induction on \(j\) gives (1).

For (2), the Fourier coefficients \(c_n\) decay exponentially in \(|n|\), with all \(\xi\)-derivatives, since \(t^{-\beta}\mathsf J_\xi(t)\) is periodic in \(\log_2t\) and analytic in a strip \(|\Im\log t|<\pi/2-\delta\).
On \(\Re z>1\) put \(\mathsf K(z)=\int_0^\infty s^{z-1}\,ds/\sinh(s/2)=2\Gamma(z)(2^z-1)\zeta(z)\).
By Riemann's functional equation \(\mathsf K(z)=(2^z-1)(2\pi)^z\zeta(1-z)/\cos(\pi z/2)\), which continues \(\mathsf K\) meromorphically.
For even \(j\ge0\), termwise integration gives \(I_j=4^{-j}\sum_nc_n(2\tau)^{-\beta_n}\mathsf K(j+\beta_n)\).
Integrating \(s^{z-1}\cosh(s/4)/\sinh(s/2)=s^{z-1}/(2\sinh(s/4))\) gives \(\sum_{p\ge0}4^{-2p}\mathsf K(z+2p)/(2p)!=2^{z-1}\mathsf K(z)\) for \(\Re z>1\).
This continues to all \(z\), since the tail of the sum converges normally.
As \(2^{\beta_n}=\xi\), the same Fourier expression satisfies \eqref{eq:Irec} for every even \(j\).
It has no poles at even \(j\) because \(\beta\notin\Z\), and the continued terms grow at most polynomially in \(|\Im\beta_n|\), by Stirling's formula and the polynomial growth of \(\zeta\) in vertical strips.
Since \eqref{eq:Irec} determines \(I_j\) from the later values, the Fourier expression equals \(I_j\) for every even \(j\).

For even \(j\le-2\), \(\Re(1-(j+\beta_n))>0\), and the alternating Dirichlet identity \((1-2^z)\zeta(1-z)=\sum_{m\ge1}(-1)^{m+1}m^{z-1}\) holds at \(z=j+\beta_n\).
For \(j\le-4\) one has \(\Re(1-z)=1-j-\beta>2\), and the series converges absolutely.
For \(j=-2\) we use it with the terms \(m=2k-1\) and \(m=2k\) paired.
Each pair is \(O\bigl((1+|\Im z|)\,k^{\Re z-2}\bigr)\), and \(\Re z-2=\beta-4<-1\).
So on compact real strips with \(\Re(1-z)>0\) the paired series converges absolutely, with a bound polynomial in \(\Im z\).
Since \(c_n\) and \(1/\cos(\pi\beta_n/2)\) decay exponentially in \(|n|\), this permits the interchange of the Fourier sum over \(n\) with the sum over \(m\).
Also \(\cos(\pi(j+\beta_n)/2)=(-1)^{j/2}\cos(\pi\beta_n/2)\) and \(4^{-j}(2\pi)^j(-1)^{j/2}=\mathsf v_1^{-j}\).
Substituting gives \eqref{eq:Idir}, where \((2\pi m/(2\tau))^{\beta_n}=(\pi/(\tau/m))^{\beta_n}\), and for \(j=-2\) the series in \eqref{eq:Idir} is summed with the same pairing.
The identity \(\mathcal A(\xi,\tau/2)=\xi\mathcal A(\xi,\tau)\) is \(2^{\beta_n}=\xi\).
The scaled tail \(\mathsf v_1^jI_j-\mathcal A(\xi,\tau)\) from \(m\ge2\) is \(O(2^j)\) as \(j\to-\infty\) through even integers, in each fixed \(C^k(\Xi)\) norm.
Indeed \(\beta=\log_2\xi\), so \(k\) derivatives in \(\xi\) of \(\mathcal A(\xi,\tau/m)\) are bounded by \(C_km^\beta(1+\log m)^k\).
For \(j\le-6\) this gives the bound \(\sum_{m\ge2}m^{j-1+\beta}(1+\log m)^k\le C_k2^j\), since \((m/2)^j\le(m/2)^{-6}\) for \(m\ge2\).

For convergence of \eqref{eq:amp} write \(\tau=|\tau|\eul^{\mathrm i\theta}\).
Then \(|(\pi/\tau)^{\beta_n}|\) grows at most like \(\eul^{|\theta||\Im\beta_n|}\), while \(1/\cos(\pi\beta_n/2)\) decays like \(2\eul^{-\pi|\Im\beta_n|/2}\) and \(c_n\) like \(\eul^{-(\pi/2-\delta)|\Im\beta_n|}\).
So the series converges for \(|\theta|<\pi\).
Finally \((\pi/(\pm\mathrm i\tau))^{\beta_n}=(\pi/\tau)^{\beta_n}\eul^{\mp\mathrm i\pi\beta_n/2}\), and the sum of the two exponentials is \(2\cos(\pi\beta_n/2)\), which gives the last identity.
\end{proof}

\begin{lemma}\label{le:ampindep}
There is no nonzero polynomial \(\Phi\), with coefficients in \(\C(\xi)\), such that \(\Phi\) vanishes on the \(\xi\)-derivatives of \(\mathcal A(\xi,\tau)\) and \(\mathcal A(\xi,\tau/3)\) for every real \(\tau>0\).
\end{lemma}

\begin{proof}
The Fourier coefficients \(c_n(\xi)\) can be computed on any ray \(\arg t=\theta\) with \(|\theta|<\pi\) and \(|\theta+\arg\xi|<\pi/2\), by Cauchy's theorem, since \(t^{-\beta}\mathsf J_\xi(t)\) is periodic along each ray.
This continues \(c_n\) analytically to complex \(\xi\) with \(|\arg\xi|<3\pi/4\), and gives \(|c_n|\le C\eul^{\theta\Im\beta_n}\) for each admissible \(\theta\).
At \(\tau=\mathrm i\tau_0\), \(\tau_0>0\), the factor \((\pi/\tau)^{\beta_n}/\cos(\pi\beta_n/2)\) is bounded for \(n>0\) and decays like \(\eul^{-\pi|\Im\beta_n|}\) for \(n<0\).
Taking \(\theta=-\pi/4\), the series \eqref{eq:amp} for \(\mathcal A(\xi,\mathrm i\tau_0)\) converges for \(\xi\) near the imaginary axis with \(-\pi/4<\arg\xi<3\pi/4\).
So \(\mathcal A(\xi,\mathrm i\tau_0)\) is analytic in \(\xi\) near \(\xi=2\mathrm i\tau_0\).
At \(\tau=-\mathrm i\tau_0\) the roles of the signs of \(n\) are exchanged.
For \(0\le\arg\xi<\pi/2\) a small \(\theta>0\) with \(\theta+\arg\xi<\pi/2\) is admissible, so \(\mathcal A(\xi,-\mathrm i\tau_0)\) is analytic on that sector.
On \(|\arg\xi|<\pi/2\) all three series in the last identity of Lemma~\ref{le:amplitude} converge, and the identity holds there.
The terms of these series are meromorphic in \(\xi\), with possible poles only where a cosine denominator vanishes.
For the branch of \(\log\xi\) with \(|\arg\xi|<3\pi/4\), \(\cos(\pi\beta_n/2)=0\) forces \(\beta_n\) to be an odd integer, which happens only for \(n=0\) and \(\xi=2^{2k+1}\).
So the continued series are meromorphic in the indicated \(\xi\)-sectors, with possible cosine-denominator poles only at these points of the positive real axis.

Suppose \(\Phi\) exists.
For real \(\xi\in\Xi\) the identity continues analytically in \(\tau\) to \(\tau=-\mathrm i\tau_0\).
It then continues in \(\xi\) from \(\Xi\) along paths through the first quadrant, avoiding the possible cosine-denominator poles and the finitely many poles of the coefficients of \(\Phi\).
Choose \(\tau_0\) so that \(\xi=2\mathrm i\tau_0\) is a regular point of the coefficients of \(\Phi\).
For the chosen branch of \(\log\xi\) the cosine denominators are nonzero at this nonreal point, so it is also a regular point of the series for \(\mathcal A(\xi,\mathrm i\tau_0)\) and \(\mathcal A(\xi,\mathrm i\tau_0/3)\).
Put \(y=\xi\pi/\tau_0-2\pi\mathrm i\), so that \(\Re y>0\) on the sector \(0\le\arg\xi<\pi/2\).
By the identity,
\[
 \mathcal A(\xi,-\mathrm i\tau_0)=-2\,\frac{\mathsf Q(y+2\pi\mathrm i)}{\Theta(\pi/\tau_0)}-\mathcal A(\xi,\mathrm i\tau_0),\qquad
 \mathcal A(\xi,-\mathrm i\tau_0/3)=-2\,\frac{\mathsf Q(3y+6\pi\mathrm i)}{\Theta(3\pi/\tau_0)}-\mathcal A(\xi,\mathrm i\tau_0/3).
\]
The factors of \(\mathsf Q(y+2\pi\mathrm i)\) with \(j\ge0\) equal those of \(\mathsf Q(y)\).
The ratio of the factors with \(j<0\) is analytic and nonvanishing near \(y=0\), because \(2^j\notin\Z\) for \(j\le-1\).
The same holds for \(\mathsf Q(3y+6\pi\mathrm i)\) and \(\mathsf Q(3y)\), since \(3\) is odd.
So near \(y=0\), on the right half-disk, the two continued amplitudes are \(\mathsf Q(y)\) and \(\mathsf Q(3y)\) times invertible analytic germs, plus analytic germs.
Substituting into \(\Phi\) is an invertible affine transformation of the jets over the field of meromorphic germs at \(y=0\), and it gives a nonzero relation for \(\mathsf Q(y)\) and \(\mathsf Q(3y)\) over that field.
This contradicts Lemma~\ref{le:binary}.
\end{proof}

\subsection{The long recurrence and the first mode}

Put \(\mathsf w_m=\mathsf a_m/(T_N\mathsf v_1^{N-m})\) for \(m\ge0\), and \(\mathsf e_m=\mathsf v_1^m\mathsf u^\pi_m\) with \(\mathsf u^\pi\) as in Lemma~\ref{le:unique}.

\begin{lemma}\label{le:long}
For every fixed \(m\), \(\mathsf w_m\to\mathcal A(\xi,\tau)\,\mathsf e_m\) in every \(C^k(\Xi)\).
The \(\mathsf w_m\), \(0\le m<N\), are bounded in every \(C^k(\Xi)\) uniformly in \(m\) and \(N\).
Consequently, in every \(C^k\) norm in \((\xi,t)\) on \(\Xi\times[0,1]\),
\[
 \frac{\mathsf q(t)}{T_N\mathsf v_1^N}\to\mathcal A(\xi,\tau)\,\mathsf q_\pi(1-2t),\qquad \frac{-U(a)}{T_N\mathsf v_1^N}\to\frac12\mathcal A(\xi,\tau),\qquad \frac{\mathcal J_a(\mathsf q)}{T_N\mathsf v_1^N}\to\mathcal A(\xi,\tau)\,\mathcal J_1(\mathsf q_\pi).
\]
\end{lemma}

\begin{proof}
By \eqref{eq:exactrec},
\begin{equation}\label{eq:wrec}
 \mathsf w_m=\mathsf h_m\Bigl[\sum_{i\ge1}K_i\mathsf w_{m+i}+\frac{\mathsf f_m}{T_N\mathsf v_1^{N-m}}\Bigr],\qquad K_i=\frac{\mathsf v_1^{-i}}{i!}.
\end{equation}
For \(m<N\), with all \(\xi\)-derivatives, \(\mathsf h_m=-1+O(2^{m-N})\) for even \(m\) and \(\mathsf h_m=O(2^{-m})\) for odd \(m\).
Indeed for even \(m\le N-2\), \((1-a^m)/b^m\le(1+o(1))\xi/8<1\) uniformly, and \(1-a^m=\varpi\sum_{p<m}a^p\), while for odd \(m\), \(a^m\to1\).
The forcing terms total \(o(1)\), since \(N\cdot C^NN!/(T_N|\mathsf v_1|^N)\to0\).
The terms with \(m+i\ge N\) are boundary terms.
By the factorial bound of Lemma~\ref{le:moments} their contribution at index \(m\) is at most \(C\sum_{j\ge0}|\mathsf v_1|^{m-N}j!\rho^{-j}/(N-m+j)!\le C'|\mathsf v_1|^{m-N}/(N-m)!\), so they have bounded total \(\ell^1\) norm.

Consider the unperturbed system on \(0\le m<N\), with \(\mathsf h_m\) replaced by \(-1\) at even and by \(0\) at odd \(m\), and with the boundary terms moved to the right side.
Its inverse maps \(\ell^1\) to \(\ell^\infty\) with a bound independent of \(N\) and of truncation to any final segment.
Indeed the odd entries copy the right side, their effect on the even equations costs at most \(\sum_i|K_i|\) in \(\ell^1\), and the even equations read \(\cos(\frac\pi2\sqrt{\mathsf B_2})w=\text{right side}\), with \(\mathsf B_2\) the shift by two.
The coefficients of \(1/\cos(\frac\pi2\sqrt z)\) are bounded, since its only singularity in \(|z|<9\) is a simple pole at \(z=1\).
Treating \(\mathsf h_m-\mathsf h^0_m\) as a perturbation, on each final segment the maximum of \(|\mathsf w_m|\) is at most \(C+C\sum_{m}(2^{m-N}+2^{-m})\max_{j>m}|\mathsf w_j|\), with the sum over the segment.
Backward induction bounds it by \(C\prod_m(1+C(2^{m-N}+2^{-m}))\), which is uniformly finite.
The same holds in each \(C^k(\Xi)\), by the product rule.

For the matching, put \(\mathsf w^*_m=\mathsf v_1^{m-N}I_{m-N}\) for all \(m\ge0\).
By \eqref{eq:Irec} it satisfies \eqref{eq:wrec} without forcing, with \(\mathsf h_m\) replaced by \(\mathsf h^*_m=(\xi2^{m-N-1}-1)^{-1}\) at even \(m<N\) and \(0\) at odd \(m\), and with the boundary values \(\mathsf v_1^jI_j\), \(j\ge0\).
It obeys the same bounds, by Lemma~\ref{le:amplitude}.
For \(B_0\le m<N\) the sum of \(\|\mathsf h_m-\mathsf h^*_m\|_{C^k}\) is \(O(2^{-B_0})+o(1)\), and the boundary contributions differ by \(o(1)\) in \(\ell^1\), by Lemma~\ref{le:moments}.
Applying the bounded inversion to the difference gives \(\sup_{B_0\le m<N}\|\mathsf w_m-\mathsf w^*_m\|_{C^k}\le C_k2^{-B_0}+o(1)\).

Take a subsequence along which every \(\mathsf w_m\) converges in \(C^k(\Xi)\), possible by the bounds one derivative higher, and call the limit \(\mathsf w^\infty_m\).
At fixed \(m\), \(\mathsf h_m\to-1\) for even \(m\) and \(\mathsf h_m\to(2^{m+1}-1)^{-1}\) for odd \(m\).
So \(\mathsf u_m=\mathsf v_1^{-m}\mathsf w^\infty_m\) solves \eqref{eq:limrec}, and \(|\mathsf u_m|\le C(\pi/2)^m\).
By the matching estimate and Lemma~\ref{le:amplitude}, \(\mathsf w^\infty_m\) tends to \(\mathcal A(\xi,\tau)\) through even \(m\) and to \(0\) through odd \(m\).
By Lemma~\ref{le:unique}, \(\mathsf u=\mathsf c\,\mathsf u^\pi\), and \(\mathsf v_1^{2n}\mathsf u^\pi_{2n}\to1\) gives \(\mathsf c=\mathcal A(\xi,\tau)\).
The limit does not depend on the subsequence, which proves the first assertion.

For the profile, the Taylor polynomial of degree \(N-1\) of \(\mathsf q\) at \(z=0\) equals \(\sum_{m<N}\mathsf a_m((1+a)z)^m/m!\).
Divided by \(T_N\mathsf v_1^N\) it becomes
\[
 \sum_{m<N}\mathsf w_m\mathsf v_1^{-m}\frac{((1+a)z)^m}{m!}\longrightarrow\mathcal A\sum_m\mathsf u^\pi_m\frac{(2z)^m}{m!}=\mathcal A\,\mathsf q_\pi(z),
\]
by dominated convergence, with \(z=1-2t\) in the limit.
The remainder is \((1+a)\int_0^\infty[(\mathsf D-1)E_1+\mathsf BE_2]\,ds/s\), where \(E_1,E_2\) are the Taylor remainders of order \(N\) at \(t=1/(1+a)\) of \(\eul^{-ts}\) and \(\eul^{-(1-t)s}\), up to sign.
For \(s\le C_1N\), Taylor's formula bounds them on \([0,1]\) by \((s/(1+a))^N/N!\), since \(|t-1/(1+a)|\le1/(1+a)\) there, and Lemma~\ref{le:density} bounds this part of the normalized remainder by \(\pi^N\eul^{O(N)}/N!\).
For \(s\ge C_1N\) the waves are at most \(1\) on \([0,1]\), and their Taylor polynomials are at most \(N\eul^{-s/3}(s/(1+a))^N/N!\), which is at most \(1\) for \(C_1\) large.
Lemma~\ref{le:density} then bounds this part by \(N^{C-N}\eul^{O(N)}+N^C\eul^{O(N)}/\mathcal S_N\).
Fixed numbers of derivatives in \(t\) and \(\xi\) cost fixed powers of \(N\), \(s\) and \(1/\varpi\), which are absorbed in the same way.
So the normalized remainder tends to zero faster than every exponential in \(N\).

The limit of \(-U=\int_0^1\mathsf q\,dt\) follows with Lemma~\ref{le:modes}(2).
For \(\mathcal J_a\), write \(\mu_a(f)=\mathbb Ef(X_a)\), where \(X_a=\sum_{k\ge1}\gamma_k\prod_{i<k}\lambda_i\) for independent equiprobable choices of \((\gamma,\lambda)\in\{(1,-a),(0,b)\}\).
A product of length \(j\) and its \(a\)-derivatives of order \(k\) are bounded by \(C_k(1+j)^k2^{-\#}\), where \(\#\) is the number of choices of the second kind among the first \(j\).
So \(X_a\) and its \(a\)-derivatives converge in every \(L^p\), uniformly for \(a\) near \(1\) including \(a=1\), and \(X_1\) has the law of \((1-Y)/2\).
The integrand of \(\mathcal J_a(\mathsf q)\), divided by \(T_N\mathsf v_1^N\), converges with derivatives by the profile limit, and the \(\xi\)-derivatives of \(\mu_a\) are \(\varpi\) times bounded quantities.
This gives the last limit.
\end{proof}

\subsection{The second adjoint mode}

The first mode is seen by every functional with nonzero value on \(\mathsf q_\pi\).
To see the amplitude at \(\tau/3\) we cancel it with an adjoint recurrence.
For a continuous linear functional \(\Phi\) on \(C^1[0,1]\) put \(l_m=\Phi\bigl(((1+a)z)^m/m!\bigr)\), with \(z=1-(1+a)t\), so that \(\Phi\) of the Taylor polynomial of degree \(N-1\) of \(\mathsf q\) at \(z=0\) is \(\sum_{m<N}l_m\mathsf a_m\).
We use \(\Phi_1(q)=\int_0^1q\,dt\) and \(\Phi_2=\mathcal J_a\).
For both, \(l_m\) and all its derivatives in \(\varpi\) are bounded by \(C^{m+1}/m!\), uniformly for \(a\) near \(1\), by the representation of \(\mu_a\) in the proof of Lemma~\ref{le:long}.
At \(\varpi=0\) the generating function \(l(z)=\sum_ml_m(0)z^m\) is \(\Phi^{(1)}(\eul^{2zy})\), where \(\Phi^{(1)}\) is \(\mathcal I_1\) or \(\mathcal J_1\), acting in the variable \(y\).

Let \(\mathsf h^0_m\) be \(-1\) for even \(m\) and \((2^{m+1}-1)^{-1}\) for odd \(m\), the values of \(\mathsf h_m\) at \(\varpi=0\).
For a sequence \((\lambda_m)\) with \(|\lambda_m|\le CR^{-m}\), the adjoint sequence \(\mathsf g_m=\lambda_m+\sum_{j<m}\mathsf h^0_j\mathsf g_j/(m-j)!\) has a generating function \(\mathsf g(z)\) analytic near \(0\), by comparison with \(\Lambda_+(z)/(2-\eul^z)\) for a majorant \(\Lambda_+\) of the input.
Write subscripts \(e,o\) for even and odd parts, and put \(O(z)=\sum_{j\text{ odd}}\mathsf g_jz^j/(2^{j+1}-1)\) and \(\Psi=\sinh\cdot O\).
Then \(\mathsf g=\Lambda+(\eul^z-1)(-\mathsf g_e+O)\), with \(\Lambda=\sum\lambda_mz^m\), and since \(2O(2z)-O(z)=\mathsf g_o(z)\), the even and odd parts give
\begin{equation}\label{eq:adjgen}
 \cosh(z)\,\mathsf g_e=\Lambda_e+\Psi,\qquad \mathsf g_o=\Lambda_o+(\cosh z-1)O-\sinh(z)\,\mathsf g_e,\qquad \Psi(2z)-\Psi(z)=\varrho(z),
\end{equation}
where \(\varrho(z)=\frac12\sinh(z)\bigl[\eul^{-z}\Lambda(z)-\eul^z\Lambda(-z)\bigr]\).

\begin{lemma}\label{le:adjoint}
If \(\Lambda\) is entire, then \(\Psi=\sum_{j\ge1}\varrho(z2^{-j})\) is entire, \(\mathsf g_e=N_\Lambda/\cosh\) with the entire numerator \(N_\Lambda=\Lambda_e+\Psi\), and \(O=\Psi/\sinh\).
If \(\Lambda(z)=\Phi^{(1)}(\eul^{2zy})\) for a continuous linear functional \(\Phi^{(1)}\) on \(C^1[-1,1]\), then \(N_\Lambda(\mathrm iT/2)=\Phi^{(1)}(\mathsf q_T)\) for \(T=k\pi\), \(k\) odd.
\end{lemma}

\begin{proof}
Since \(\Psi(0)=0\), the last identity in \eqref{eq:adjgen} gives the series for \(\Psi\) near \(0\), and it extends \(\Psi\) to an entire function.
For the exponential test \(\Lambda(z)=\eul^{2zy}\), \(\varrho(w)=\sinh(w)\sinh((2y-1)w)=\frac12[\cosh(2wy)-\cosh(2w(y-1))]\).
At \(z=\mathrm iT/2\), \(2z2^{-j}=\mathrm it_j\), so \(\varrho(z2^{-j})=\frac12[\cos(t_jy)-\cos(t_j(y-1))]\) for \(j\ge1\).
Also \(\Lambda_e(z)=\cos(Ty)\), which is the summand \(j=0\) of \eqref{eq:qT}, because \(\cos(T(y-1))=-\cos(Ty)\) for odd \(k\).
So \(N_\Lambda(\mathrm iT/2)=\mathsf q_T(y)\) for the exponential test.
The series converge in \(C^1[-1,1]\), which gives the general case by linearity and continuity.
\end{proof}

Put \(\mathsf v_3=\mathsf v_1/3=2\mathrm i/(3\pi)\), \(z_1=\mathrm i\pi/2\), \(z_3=3\mathrm i\pi/2\), and \(c_0=\mathcal J_1(\mathsf q_\pi)/\mathcal I_1(\mathsf q_\pi)\).
For a constant \(c_1\) consider \(\Phi=\Phi_2-(c_0+\varpi c_1)\Phi_1\), with coefficients \(l_m(\varpi)\).
Let \(\mathsf g^0\) be the adjoint sequence with input \(l_m(0)\), and \(\mathsf g^1\) the one with input \(l'_m(0)+\sum_{j<m}\mathsf h^1_j\mathsf g^0_j/(m-j)!\), where primes and \(\mathsf h^1_j\) denote \(\partial_\varpi\) at \(\varpi=0\).
From \eqref{eq:taylorcoef}, \(\mathsf h^1_m=-m2^m\) for even \(m\) and \(\mathsf h^1_m=O((1+m)2^{-m})\) for odd \(m\).

\begin{lemma}\label{le:firstorder}
There is \(c_1\) such that the following holds.
\(|\mathsf g^0_m|\le C|\mathsf v_3|^m\), and \(\mathsf g^0_m/\mathsf v_3^m\) tends to \(G_e\ne0\) through even \(m\) and to a limit \(G_o\) through odd \(m\).
\(|\mathsf g^1_m|\le C(m+1)(2|\mathsf v_3|)^m\), and \(\mathsf g^1_m/((m+1)(2\mathsf v_3)^m)\) tends to limits \(G^1_e,G^1_o\) through each parity.
\end{lemma}

\begin{proof}
By Lemma~\ref{le:adjoint} the numerator of \(\mathsf g^0_e\) at \(\pm z_k\) is \(\mathcal J_1(\mathsf q_{k\pi})-c_0\mathcal I_1(\mathsf q_{k\pi})\).
It vanishes at \(k=1\) by the choice of \(c_0\), and at \(k=3\) it equals \(\det/\mathcal I_1(\mathsf q_\pi)=2\det\ne0\), with the determinant of Lemma~\ref{le:det}.
By \eqref{eq:adjgen} the pole of \(\mathsf g^0_o\) at \(z_1\) and the possible pole of \(O\) at \(2z_1\) are also proportional to the numerator at \(z_1\), since \(2O(2w)=\Lambda_o(w)+(O(w)-\sinh(w)\Lambda_e(w))/\cosh(w)\) and \(O-\sinh\Lambda_e=N_\Lambda/\sinh\) at \(\cosh=0\).
Doubling this relation shows that \(O\) is analytic on \(|z|<3\pi\).
Hence \(\mathsf g^0_e\) and \(\mathsf g^0_o=2O(2z)-O(z)\) are analytic on \(|z|<3\pi/2\), with simple poles at \(\pm z_3\) whose residues are nonzero multiples of \(2\det\), and no other singularity on \(|z|=3\pi/2\).
Since \(\mathsf v_3=-1/z_3\), the assertions on \(\mathsf g^0\) follow by subtracting the polar parts.

The input of \(\mathsf g^1\) has generating function \(\Lambda^1=l'+(\eul^z-1)H_1\), with \(H_1=\sum_j\mathsf h^1_j\mathsf g^0_jz^j\).
The even part of \(H_1\) is \(-z\frac d{dz}[\mathsf g^0_e(2z)]\), with double poles at \(\pm z_3/2\), and its odd part is analytic on \(|z|<3\pi\), since \(\mathsf h^1_j=O((1+j)2^{-j})\) for odd \(j\).
So \(\Lambda^1\) is analytic inside the disk \(|z|<3\pi/4=1/(2|\mathsf v_3|)\), and its only singularities on the boundary circle are double poles at \(\pm z_3/2\).
The constant \(c_1\) enters \(\Lambda^1\) through \(-c_1\sum_ml^{(1)}_m(0)z^m\), with \(l^{(1)}\) the coefficients of \(\Phi_1\), and by Lemma~\ref{le:adjoint} this changes the numerator of \(\mathsf g^1_e\) at \(z_1\) by \(-c_1\mathcal I_1(\mathsf q_\pi)=-c_1/2\).
Choose \(c_1\) so that this numerator vanishes.
The doubling relation for \(O\), now with \(\Lambda^1\) in place of \(\Lambda\), shows that \(O\) is analytic on \(|z|<3\pi/2\).
The term \(O\), which by the doubling relation sees \(\Lambda^1\) only at half the argument, is therefore regular on a neighborhood of the closed disk \(|z|\le3\pi/4\), and so is \(\Psi=\sinh\cdot O\).
By \eqref{eq:adjgen}, \(\mathsf g^1_e=(\Lambda^1_e+\Psi)/\cosh\) and \(\mathsf g^1_o=\Lambda^1_o+(\cosh z-1)O-\sinh(z)\,\mathsf g^1_e\).
Inside the disk the only zeros of \(\cosh\) are \(\pm z_1\), where the numerator vanishes by the choice of \(c_1\) and by parity.
So \(\mathsf g^1_e\) and \(\mathsf g^1_o\) are analytic on \(|z|<3\pi/4\).
Their only possible singularities on the boundary circle are at \(\pm z_3/2\), where they come from the double poles of \(\Lambda^1\) through \eqref{eq:adjgen}, since \(\cosh(\pm z_3/2)=\cos(3\pi/4)\ne0\).
These are at most double poles, and the leading coefficient of a parity component may vanish, in which case the corresponding limit below is zero.
This gives the bound and the limits for \(\mathsf g^1\).
\end{proof}

\begin{lemma}\label{le:secondmode}
With \(c_1\) as in Lemma~\ref{le:firstorder}, in every \(C^k(\Xi)\),
\[
 \frac{\Phi(\mathsf q)}{T_N\mathsf v_3^N}\to\kappa_2\,\mathcal A(\xi,\tau/3),\qquad \kappa_2=-\frac{G_e}{6\mathsf v_3}\sinh\Bigl(\frac1{\mathsf v_3}\Bigr)\ne0 .
\]
\end{lemma}

\begin{proof}
Put \(\mathsf g=\mathsf g^0+\varpi\mathsf g^1\) and \(\mathsf p_m=\mathsf h^0_m\mathsf g^0_m+\varpi(\mathsf h^0_m\mathsf g^1_m+\mathsf h^1_m\mathsf g^0_m)\).
By construction \(l_m(\varpi)=\mathsf g_m-\sum_{i<m}\mathsf p_i/(m-i)!+O(\varpi^2C^{m+1}/m!)\).
By Lemma~\ref{le:long}, \(|\mathsf a_m|\le CT_N|\mathsf v_1|^{N-m}\) for \(m<N\), so the error term contributes \(O(\varpi^23^N)\) after division by \(T_N\mathsf v_3^N\), which tends to zero.
The Taylor remainder of \(\mathsf q\) contributes zero in the limit, since by the proof of Lemma~\ref{le:long} it is smaller than every exponential in \(N\) times \(T_N\mathsf v_1^N\), also after one derivative in \(t\).
Inserting \eqref{eq:exactrec} and rearranging gives
\begin{equation}\label{eq:fluxsum}
 \sum_{m<N}l_m\mathsf a_m=\sum_{m<N}(\mathsf h_m\mathsf g_m-\mathsf p_m)\sum_{i\ge1}\frac{\mathsf a_{m+i}}{i!}+\sum_{m<N}\mathsf p_m\sum_{i\ge N-m}\frac{\mathsf a_{m+i}}{i!}+\sum_{m<N}\mathsf h_m\mathsf g_m\mathsf f_m+E,
\end{equation}
with \(E\) the error above.
The term with \(\mathsf f_m\) is negligible, by its factorial bound.
For \(m<N\) the derivatives of \(\mathsf h_m\) of order \(j\) in \(\varpi'\in[0,\varpi]\) are \(O(((m+1)2^m)^j)\), since the denominators stay away from zero as in the proof of Lemma~\ref{le:long}.
With Lemma~\ref{le:firstorder} this gives \(|\mathsf h_m\mathsf g_m-\mathsf p_m|\le C|\mathsf v_3|^m\varpi^2(m+1)^24^m\) and \(|\mathsf p_m|\le C|\mathsf v_3|^m\), also with \(\xi\)-derivatives.
After division by \(T_N\mathsf v_3^N\) the first sum in \eqref{eq:fluxsum} has the majorant \(C(3/4)^{N-m}\) and the second the majorant \(C|\mathsf v_3|^{m-N}/(N-m)!\), by Lemma~\ref{le:moments} and Lemma~\ref{le:long}.

So we may pass to the limit at fixed offsets \(j=m-N<0\).
By Lemma~\ref{le:firstorder} and \(\varpi(m+1)2^m\mathsf v_3^m/\mathsf v_3^N\to\frac\xi22^j\mathsf v_3^j\), the limits \(\mathsf g[j]=\lim\mathsf g_m/\mathsf v_3^N\) and \(\mathsf p[j]=\lim\mathsf p_m/\mathsf v_3^N\) exist.
For even \(j\), \(\mathsf p[j]=-G_e\mathsf v_3^j+\gamma(\xi)(2\mathsf v_3)^j\) for a polynomial \(\gamma\), while \(\mathsf p[j]=0\) for odd \(j\).
Moreover \(\mathsf g[j]=\sum_{i\ge1}\mathsf p[j-i]/i!\), by the adjoint identity and dominated convergence.
With \(\mathsf h^*_j=\lim\mathsf h_{N+j}\), equal to \((\xi2^{j-1}-1)^{-1}\) for even \(j\) and \(0\) for odd \(j\), the normalized sum tends to
\[
 \sum_{j<0}\bigl(\mathsf h^*_j\mathsf g[j]-\mathsf p[j]\bigr)\sum_{i\ge1}\frac{I_{j+i}}{i!}+\sum_{j<0}\mathsf p[j]\sum_{i\ge-j}\frac{I_{j+i}}{i!} .
\]
Fix an even \(K\) and truncate the first sum to \(-K\le j<0\), at a cost \(O((3/4)^K)\).
By \eqref{eq:Irec}, \(\mathsf h^*_j\sum_{i\ge1}I_{j+i}/i!=I_j\).
Substituting \(\mathsf g[j]=\sum_i\mathsf p[j-i]/i!\) and cancelling the pairs counted twice, the result is the flux
\begin{equation}\label{eq:flux}
 \sum_{r\ge1,\ t\ge0}\frac{\mathsf p[-K-r]\,I_{-K+t}}{(r+t)!}+O((3/4)^K).
\end{equation}
Insert \eqref{eq:Idir} in the form \(I_j=\mathsf v_1^{-j}[(1-2^{j-1}\xi)\mathcal A(\xi,\tau)+3^{j-1}\mathcal A(\xi,\tau/3)+O(4^j)]\) for even \(j\le-6\).
The terms with \(t>K-6\) total \(o(1)\) as \(K\to\infty\), by the factorial bound of Lemma~\ref{le:moments} and \(|\mathsf p[j]|\le C|\mathsf v_3|^j\).
Since \(\mathsf v_1=3\mathsf v_3\), the flux becomes \(\alpha_13^K+\alpha_2(3/2)^K+\alpha_3+o(1)\) with coefficients independent of \(K\), and
\[
 \alpha_3=-\frac{G_e}3\,\mathcal A(\xi,\tau/3)\sum_{\substack{r\ge2,\ t\ge0\\ r,t\text{ even}}}\frac{\mathsf v_3^{-r-t}}{(r+t)!}=-\frac{G_e}{6\mathsf v_3}\sinh\Bigl(\frac1{\mathsf v_3}\Bigr)\mathcal A(\xi,\tau/3),
\]
grouping by \(n=r+t\), which has \(n/2\) such pairs.
It comes only from the product of \(-G_e\mathsf v_3^{-K-r}\) and \(\mathsf v_1^{K-t}3^{-K+t-1}\mathcal A(\xi,\tau/3)\).
The left side of \eqref{eq:flux} does not depend on \(K\), so \(\alpha_1=\alpha_2=0\) and the limit is \(\alpha_3\).
Finally \(\sinh(1/\mathsf v_3)=\sinh(-3\pi\mathrm i/2)=\mathrm i\ne0\).
The same majorants give convergence in every \(C^k(\Xi)\).
\end{proof}

\subsection{Proof of Proposition~\ref{pr:UF}}

Put \(Y_1=-U\) and \(Y_2=-F-(c_0+\varpi c_1)(-U)\), so that \(Y_2=\Phi(\mathsf q)-F^{\mathrm e}\) by \eqref{eq:UF}.
Put \(\sigma_1=2\mathcal S_N4^{-N}\mathsf v_1^N\) and \(\sigma_2=2\mathcal S_N4^{-N}\mathsf v_3^N\), whose only dependence on \(\xi\) is the factor \(\xi^{-M}\).
The explicit term \(F^{\mathrm e}\) and its \(\xi\)-derivatives are \(O(\varpi^{-C})\), since on \([0,1]\) one has \(|\log(1-at)|\le\log(1/\varpi)\) and \(t/(1-at)\le1/\varpi\), and \(\mu_a\) is differentiated through the representation in the proof of Lemma~\ref{le:long}.
As \(\sigma_2\) grows like \(2^{N^2/2}\), Lemmas~\ref{le:long} and~\ref{le:secondmode} give, in every \(C^k(\Xi)\),
\begin{equation}\label{eq:twoamps}
 Y_1/\sigma_1\to\tfrac12\mathcal A(\xi,\tau),\qquad Y_2/\sigma_2\to\kappa_2\mathcal A(\xi,\tau/3).
\end{equation}

Suppose \(U\) and \(F\) satisfy a nonzero polynomial relation over \(\C(a)\).
Then so do \(Y_1,Y_2\), since the change of unknowns is linear and invertible over \(\C(a)\).
Write the relation in the variable \(\varpi\) and the Euler derivative \(\varpi\partial_\varpi\), with coefficients in \(\C[\varpi]\).
It holds on \((0,1)\) away from finitely many poles of its coefficients and from the points \(a_k\), so it holds in the regime \eqref{eq:scaling} for large \(N\).
Substitute \(\varpi=2^{-N}\xi/(2N)\) and \(Y_i=\sigma_iZ_i\).
Then \(\varpi\partial_\varpi=\xi\partial_\xi\), and the \(k\)-th Euler jet of \(Y_i\) is \(\sigma_i(\xi\partial_\xi-M)^kZ_i\).
A monomial of total jet degree \(D\), with \(j\) factors from \(Y_2\) and coefficient of order \(v\) in \(\varpi\), has size \(\sigma_1^D3^{-Nj}(2^{-N}\xi/(2N))^v\) times a polynomial in \(M\) and the jets of \(Z_i\).
Select the largest \(D\), and then the least value of \(2^v3^j\), which determines \((v,j)\) uniquely.
Divide by \(\sigma_1^D3^{-Nj}(2^{-N}/(2N))^v\xi^v\).
The other monomials then tend to zero, since \(\sigma_1\) grows faster than every exponential in \(N\) and distinct values of \(2^v3^j\) differ by a fixed factor.
The selected face becomes \(\Phi_0(T_M\mathbf J)\), where \(\Phi_0\) is a nonzero polynomial with constant coefficients, \(\mathbf J\) is the list of \(\xi\)-Euler jets of \(Z_1,Z_2\), and \(T_M\) replaces the \(k\)-th jet by \(\sum_i\binom ki(-M)^{k-i}J_i\).
As in Step~4 of the proof of Lemma~\ref{le:binary}, \(\Phi_0\circ T_M=\sum_iM^i\Phi^{(i)}\) with some \(\Phi^{(i)}\ne0\).
Divide by the largest such power of \(M\) and let \(N\to\infty\) with \(\tau_N\to\tau\).
By \eqref{eq:twoamps} the nonzero polynomial \(\Phi^{(i)}\), which depends only on the original relation, vanishes on the jets of \(\frac12\mathcal A(\xi,\tau)\) and \(\kappa_2\mathcal A(\xi,\tau/3)\).
Every \(\tau>0\) is a limit of \(\tau_N=N2^{-l}\) with \(N\) even, \(N,l\to\infty\).
This contradicts Lemma~\ref{le:ampindep}, and proves Proposition~\ref{pr:UF}, and with it Theorem~\ref{th:diffindep}.
\qed
\section{Small periods}\label{ap:small}

This appendix treats the slices \(p=m+2\) with \(m\) small, on the quadratic slice \(d=2\).
It proves Proposition~\ref{pr:smallperiodlower}.
It then gives a shape coordinate in the free spatial scale and a sufficient criterion for the exact radius, and proves part~(1) of Theorem~\ref{th:smallperiods} with it.
For period two it gives a conjugate pair of local folds of a split form of the equations, and then proves part~(2) of Theorem~\ref{th:smallperiods} by continuing the marked germs to these folds.

\emph{Inverse coordinates.}
Let \(\varphi\) be even, near \(\varphi_0\) on a stadium about \([-1,1]\), with \(\varphi(x)=f(x^2)\).
Let \(U=f^{-1}\) be the inverse root profile near \([\beta,1]\), so \(U(\varphi(x))=x^2\), \(U(1)=0\) and \(U\) decreases.
The inverse branch of \(\varphi\) fixing \(\beta\) is \(\sigma=-\sqrt U\), and \(U(\beta)=\beta^2\).
Let \(\mathcal K\) be the Koenigs coordinate at \(\beta\), so \(\mathcal K\circ\sigma=\mathcal K/\omega\), \(\mathcal K(\beta)=0\) and \(\mathcal K'(\beta)=1\).
At a fixed point of \eqref{eq:chebsys} with scale \(a=sA_s\), define \(\mathsf P\) near \(1\) by \(\mathsf P(y)=\varphi(ax)\) for \(y=\varphi(x)\).
Then
\begin{equation}\label{eq:invchart}
 U(\mathsf P(y))=a^2U(y),\qquad \mathsf P(1)=1,\qquad \mathcal K(-\mathsf P(y))=\tau\,\mathcal K(ay),\qquad \tau=\frac s\omega=\frac{4^m\,t}{\omega^{m+1}} ,
\end{equation}
the last value at \(t=s(\omega/4)^m\), the fixed-slice parameter of Section~\ref{su:radius}.
Indeed the profile equation in \eqref{eq:chebsys} with \(\mathcal H_\varphi(W)=a\) reads \(a\varphi(x)=\mathcal H_\varphi(\mathcal K_\varphi(\varphi^{\circ2}(ax))/s)\).
Since \(\varphi\) is even and \(-\varphi(ax)\) is near \(\beta\), \(\mathcal K(\varphi^{\circ2}(ax))=\omega\mathcal K(-\mathsf P(y))\).
Conversely these steps reverse near the germ.
Evaluating \eqref{eq:invchart} at \(y=1\) and differentiating there, with \(\mathsf P'(1)=a^2\), gives the two scalar rows
\begin{equation}\label{eq:invrows}
 \mathcal K(-1)=\tau\,\mathcal K(a),\qquad a=-\tau\,\frac{\mathcal K'(a)}{\mathcal K'(-1)} .
\end{equation}
The second row is regular at \(a=t=0\).
Write \(N=U''/U'\) and \(\mathcal L=\mathcal K''/\mathcal K'\).
Logarithmic differentiation of \(\mathcal K\circ\sigma=\mathcal K/\omega\), with \(\sigma''/\sigma'=N-U'/(2U)\), and of the two identities in \eqref{eq:invchart} gives
\begin{equation}\label{eq:Lrec}
 \mathcal L(y)=N(y)-\frac{U'(y)}{2U(y)}+\sigma'(y)\mathcal L(\sigma(y)),\qquad
 N(y)=a\mathcal L(ay)+\mathsf P'(y)\bigl(N(\mathsf P(y))+\mathcal L(-\mathsf P(y))\bigr).
\end{equation}

\emph{The fixed-slice derivative in these coordinates.}
Hold \(t\) fixed.
For an input profile set \(s=t(4/\omega)^m\), choose \(a\) by the first row of \eqref{eq:invrows}, and put \(\widetilde{\mathsf P}(y)=-\mathcal K^{-1}(\tau\mathcal K(ay))\).
The interpolated return of \eqref{eq:chebT} is \(x\mapsto a^{-1}\mathcal H_\varphi(\mathcal K(-\varphi(ax))/\tau)\), and its inverse root profile is
\begin{equation}\label{eq:Uout}
 U_{\rm out}(y)=a^{-2}\,U(\widetilde{\mathsf P}(y)) .
\end{equation}
The first row of \eqref{eq:invrows} gives \(\widetilde{\mathsf P}(1)=1\), so \(U_{\rm out}(1)=0\).
A profile with \(U(1)=0\) is determined by \(N\) and \(\chi=\log(-U'(1))\).
By \eqref{eq:Uout}, \(N_{\rm out}=a\mathcal L(a\,\cdot\,)+\widetilde{\mathsf P}'(N(\widetilde{\mathsf P})+\mathcal L(-\widetilde{\mathsf P}))\).
Since \(\widetilde{\mathsf P}'(1)=a\,a^\sharp\) with \(a^\sharp=-\tau\mathcal K'(a)/\mathcal K'(-1)\), also \(\chi_{\rm out}=\chi+\log(a^\sharp/a)\).
At a fixed point the derivative of \((\chi,N)\mapsto(\chi_{\rm out},N_{\rm out})\) is conjugate, by the change of coordinates \(\varphi\mapsto U\), to the fixed-slice derivative \(s^{-2}\mathcal T(s,ms)\) of \eqref{eq:chebT}.
Indeed the derivative of \(s=t(4/\omega)^m\) is \(-m\dot\omega/\omega\), which is the term \(y\Lambda\) of \eqref{eq:chebT}.

\emph{The lower bound.}
We now prove Proposition~\ref{pr:smallperiodlower}.
All constants are exact rationals.
The finitely many comparisons between them are checked in exact rational arithmetic, using positive rational upper bounds for exponentials.
Fix \(m\) and put \(r_m=.0206\,\theta_m3.65^{m+1}/(16\cdot4^m)\).
Consider the inputs \((\beta,a,N)\) in the product ball
\begin{equation}\label{eq:pball}
 |\beta+1|<.05\,\theta_m,\qquad |a|<.055,\qquad \|N\|<.06,
\end{equation}
where \(\|\cdot\|\) is the supremum on \(|y|\le1.5\) in the disk algebra, and \(|t|\le16r_m\).
From these data put \(\psi(y)=\exp\int_0^yN\), \(Z(y)=\int_0^1\psi(y+v(1-y))\,dv\), and
\[
 U(y)=\beta^2\frac{(1-y)Z(y)}{(1-\beta)Z(\beta)},\qquad \sigma(y)=\beta\sqrt{\frac{1-y}{1-\beta}\,\frac{Z(y)}{Z(\beta)}} .
\]
Then \(U''/U'=N\), \(U(1)=0\), \(U(\beta)=\beta^2\) and \(\sigma(\beta)=\beta\).
Put \(\omega=1/\sigma'(\beta)=2(1-\beta)Z(\beta)/(-\beta\psi(\beta))\) and \(\tau=4^mt/\omega^{m+1}\).
Define the update
\begin{equation}\label{eq:pupdate}
\begin{gathered}
 \beta^\sharp=-1-\frac{\tau\,\mathcal K(a)}{\int_0^1\mathcal K'(\beta+v(-1-\beta))\,dv},\qquad a^\sharp=-\tau\frac{\mathcal K'(a)}{\mathcal K'(-1)},\\
 N^\sharp=a\mathcal L(ay)+\mathsf P'(y)\bigl(N(\mathsf P(y))+\mathcal L(-\mathsf P(y))\bigr),
\end{gathered}
\end{equation}
where \(\mathsf P\) solves \(U(\mathsf P)=a^2U\) near \(1\), and \(\mathcal K\) and \(\mathcal L\) are constructed in the next lemma.
The fixed points of this update are the solutions of \eqref{eq:invrows} and the second identity of \eqref{eq:Lrec}.

Let \(\Omega_1=\{|y+1|\le.5\}\), let \(\Omega_2\) be the closed \(.06\)-neighborhood of \([-1,0]\), and let \(\Omega_2^+\) be its closed \(.083\)-neighborhood.

\begin{lemma}\label{le:pdisk}
On the ball \eqref{eq:pball}, for \(|t|\le16r_m\):
\begin{enumerate}
\item \(|Z/\psi-1|<.080\) and \(|Z'/Z|<.038\) for \(|y|\le1.5\) (so \(|1-y|\le2.5\)), and \(|Z(\beta)/\psi(\beta)-1|<.065\).
Moreover \(|\omega|>3.65\) and \(|\tau|<.0206\,\theta_m\).
\item \(|\sigma'|<.336\) on \(\Omega_1\), \(|\sigma'|<.42\) on \(\Omega_2\) and \(|\sigma'|<.426\) on \(\Omega_2^+\).
The images \(\sigma(\Omega_1)\), \(\sigma(\Omega_2)\) and \(\sigma(\Omega_2^+)\) lie in the interior of \(\Omega_1\).
\item The first identity of \eqref{eq:Lrec} has a unique holomorphic solution \(\mathcal L\) on \(\Omega_1\cup\Omega_2^+\), with \(\|\mathcal L\|_{\Omega_1}<.622\), \(\|\mathcal L\|_{\Omega_2}<.873\) and \(\|\mathcal L\|_{\Omega_2^+}<.90\).
The function \(\mathcal K\) with \(\mathcal K(\beta)=0\), \(\mathcal K'(\beta)=1\) and \(\mathcal K''/\mathcal K'=\mathcal L\) is the Koenigs coordinate of \(\sigma\).
\item The update \eqref{eq:pupdate} is defined, holomorphic in the inputs and in \(t\), and satisfies \(|\beta^\sharp+1|<.040\,\theta_m\), \(|a^\sharp|<.052\,\theta_m\) and \(\|N^\sharp\|<.053\).
The branch \(\mathsf P\) is the unique root with \(|\mathsf P-1|<.01\).
On \(|y|\le1.5\), \(|\mathsf P'|<.0036\) throughout the input ball, and \(|\mathsf P'|<.0036\,\theta_m\) at a fixed point.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The segment from \(y\) to \(1\) lies in the disk \(|y|\le1.5\).
With \(\mathsf h=.06|1-y|\le.15\), \(|\psi(y+v(1-y))/\psi(y)-1|\le\eul^{v\mathsf h}-1\), and averaging gives \(|Z/\psi-1|\le(\eul^{\mathsf h}-1-\mathsf h)/\mathsf h<.080\).
Since \(Z'(y)=\int_0^1(1-v)N\psi(y+v(1-y))\,dv\), \(|Z'/Z|\le.03\,\eul^{.15}/.92<.038\).
At \(\beta\) one has \(|1-\beta|\le2.05\), so \(\mathsf h\le.123\) and the deviation is below \(.065\).
The image of the disk \(|\beta+1|<.05\) under inversion has \(\Re(1/\beta)\le-1/1.05\), so \(|1/\beta-1|\ge1+1/1.05\).
Hence \(|\omega|\ge2(1+1/1.05)(.935)>3.65\), and \(|\tau|\le16r_m4^m/3.65^{m+1}=.0206\,\theta_m\).

(2) Since \((\log U)'=-1/(1-y)+Z'/Z\) and \(\sigma'=\sigma(\log U)'/2\),
\[
 |\sigma'(y)|\le\frac{|\beta|}{2\sqrt{|1-\beta|}}\Bigl|\frac{Z(y)}{Z(\beta)}\Bigr|^{1/2}\Bigl(|1-y|^{-1/2}+.038|1-y|^{1/2}\Bigr),
\]
and \(|Z(y)/Z(\beta)|\le\eul^{.038|y-\beta|}\) by integration from \(\beta\).
On \(\Omega_1\) use \(1.5\le|1-y|\le2.5\) and \(|y-\beta|\le.55\).
On \(\Omega_2\) use \(.94\le|1-y|\le2.06\) and \(|y-\beta|\le1.11\), and on \(\Omega_2^+\) the values \(.917\), \(2.083\) and \(1.133\).
With \(|\beta|\le1.05\) and \(|1-\beta|\ge1.95\) this gives the three bounds.
Integration from \(\beta\) gives \(|\sigma(y)+1|\le.05+.336\cdot.55<.5\) on \(\Omega_1\).
On \(\Omega_2\), \(|\arg(1-y)|\le\arcsin(.06)\) and \(|\arg(1-\beta)|\le\arcsin(.025)\), so the argument of \((1-y)/(1-\beta)\) is below \(.1\).
Hence \(\Re\sqrt{(1-y)/(1-\beta)}\ge\sqrt{.94/2.05}\,(1-.05^2/2)>.67\), and
\[
 \Bigl|\frac{\sigma(y)}\beta-1\Bigr|\le\frac{1.11}{1.95\cdot1.67}+\sqrt{\frac{2.06}{1.95}}\bigl(\eul^{.019\cdot1.11}-1\bigr) .
\]
Multiplying by \(1.05\) and adding \(.05\) gives \(|\sigma(y)+1|<.5\).
On \(\Omega_2^+\) the angle bound is \(\arcsin(.083)+\arcsin(.025)<.110\), the real part is above \(.66\), and the same computation with \(.917\), \(2.083\), \(1.133\) applies.
Each arcsine comparison follows from \(\sin x\ge x-x^3/6\).

(3) On \(\Omega_1\) the first identity of \eqref{eq:Lrec} is a fixed-point equation \(\mathcal L=N-U'/(2U)+\sigma'\mathcal L\circ\sigma\) with contraction factor \(.336\), since \(\sigma(\Omega_1)\subset\Omega_1\).
There \(|U'/(2U)|\le1/(2|1-y|)+.019\le1/3+.019\), so the geometric series gives \(\|\mathcal L\|_{\Omega_1}\le(.06+1/3+.019)/(1-.336)<.622\).
One more step extends \(\mathcal L\) to \(\Omega_2\) and \(\Omega_2^+\), with bounds \(.06+1/1.88+.019+.42\cdot.622<.873\) and \(.06+1/1.834+.019+.426\cdot.622<.90\).
The union \(\Omega_1\cup\Omega_2^+\) is star-shaped about \(\beta\), so \(\mathcal K\) is defined.
The functions \(\mathcal K\circ\sigma\) and \(\mathcal K/\omega\) have the same value \(0\) and derivative \(1/\omega\) at \(\beta\), and the same nonlinearity by \eqref{eq:Lrec}.
So they agree, and \(\mathcal K\) is the normalized linearizing coordinate.
All operations depend holomorphically on the inputs, by the uniform margins and geometric series.

(4) The segment from \(-1\) to \(a\) lies in \(\Omega_2\), so \(|a^\sharp|\le|\tau|\eul^{.873\cdot1.055}<.052\,\theta_m\).
In \(\beta^\sharp\) the denominator differs from \(1\) by at most \(\eul^{.622\cdot.05}-1<.032\).
Integrating \(\mathcal K'\) from \(\beta\) to \(a\) inside \(\Omega_2\) gives \(|\mathcal K(a)|\le(\eul^{.873\cdot1.105}-1)/.873<1.87\).
So \(|\beta^\sharp+1|<.0206\cdot1.87\,\theta_m/.968<.040\,\theta_m\).
For \(\mathsf P\) solve \((1-\mathsf P)Z(\mathsf P)=a^2(1-y)Z(y)\).
On \(|\mathsf P-1|=.01\) the right side is smaller than the left by the factor \(.055^2\cdot2.5\,\eul^{.038\cdot2.51}/.01<1\), so Rouch\'e's theorem gives exactly one simple root in the disk.
From \(U'(\mathsf P)\mathsf P'=a^2U'\), \(\mathsf P'=a^2\psi(y)/\psi(\mathsf P)\), and \(|\mathsf P'|\le|a|\cdot.055\,\eul^{.06\cdot2.51}\).
With \(|a|<.055\) this is below \(.0036\), and at a fixed point \(|a|<.052\,\theta_m\) gives the factor \(\theta_m\).
In \(N^\sharp\) the argument \(ay\) has modulus at most \(.0825\), inside \(\Omega_2^+\), and \(-\mathsf P\) lies in \(\Omega_1\).
So \(\|N^\sharp\|\le.055\cdot.90+.0036(.06+.622)<.053\).
\end{proof}

\begin{lemma}\label{le:pfix}
For each \(|t|\le16r_m\) the update \eqref{eq:pupdate} has a unique fixed point in the ball \eqref{eq:pball}, depending holomorphically on \(t\).
For small \(t\) it is the germ of Theorem~\ref{th:quad} on the slice, written in inverse coordinates.
\end{lemma}

\begin{proof}
Rescale the three coordinates so that the ball \eqref{eq:pball} becomes the unit ball \(\mathbb B\) of a Banach space with the maximum norm.
By Lemma~\ref{le:pdisk}(4) the update \(F\) maps \(\mathbb B\) holomorphically into \(\vartheta\mathbb B\) for some \(\vartheta<1\).
For \(z\in\mathbb B\) and a vector \(w\) let \(\mathsf c(z,w)\) be the supremum of \(|D\ell(z)w|\) over holomorphic \(\ell:\mathbb B\to\mathbb D\) with \(\ell(z)=0\).
Holomorphic self-maps of \(\mathbb B\) do not increase \(\mathsf c\).
A norming functional followed by a disk automorphism shows \(\mathsf c(z,w)\ge\|w\|\), and the Schwarz lemma on the disk \(\zeta\mapsto z+\zeta(1-\|z\|)w/\|w\|\) shows \(\mathsf c(z,w)\le\|w\|/(1-\|z\|)\).
Fix \(z\) and \(\epsilon>0\) with \((1+2\epsilon)\vartheta<1\).
The map \(G(\xi)=F(\xi)+\epsilon(F(\xi)-F(z))\) sends \(\mathbb B\) into \(\mathbb B\), and \(DG(z)=(1+\epsilon)DF(z)\).
So \(\mathsf c(F(z),DF(z)w)\le\mathsf c(z,w)/(1+\epsilon)\).
Hence \(F\) contracts the length distance defined by \(\mathsf c\) by the factor \(1/(1+\epsilon)\).
On \(\vartheta\mathbb B\) this distance is bounded below by the norm and above by the norm divided by \(1-\vartheta\).
So the iterates of \(F\) converge in norm to a unique fixed point, locally uniformly in \(t\), and the fixed point is holomorphic in \(t\).
At \(t=0\) the update is \(\beta^\sharp=-1\), \(a^\sharp=0\) and \(N^\sharp=0\), with fixed point \(\varphi_0\), \(U=(1-y)/2\).
For small \(t\) the germ of Theorem~\ref{th:quad} lies in the ball and satisfies \eqref{eq:invrows} and \eqref{eq:Lrec}, so it is this fixed point.
\end{proof}

At a fixed point with \(t\ne0\) the identity \(\mathcal K(-\mathsf P)=\tau\mathcal K(a\,\cdot\,)\) holds on the common domain.
Indeed both sides have the same nonlinearity by \eqref{eq:Lrec} and \(U(\mathsf P)=a^2U\), and the same value and derivative at \(1\) by \eqref{eq:invrows}.
So the fixed point gives a solution of \eqref{eq:chebsys} with \(s=\tau\omega\).

\emph{The marked eigenvalue.}
In the coordinates \((\chi,N)\) of the fixed-slice derivative, the input scale solves \(\beta=\beta^\sharp(\beta,a,N)\), which is the first row of \eqref{eq:invrows}.
Since \(\partial\chi/\partial\beta=2(1-1/\omega)/\beta\ne0\) on the ball, \((\beta,N)\) are also coordinates.
Write \(B,A,D\) for the three components of the update \eqref{eq:pupdate}, with \(\widetilde{\mathsf P}\) in place of \(\mathsf P\) in \(D\).
At a fixed point and fixed \(t\), a tangent \((\dot\beta,\dot N,\dot a)\) is an eigenvector of the fixed-slice derivative for an eigenvalue \(\zeta\) exactly when
\begin{equation}\label{eq:pspec}
 \dot\beta=\dot B,\qquad \zeta\dot N=\dot D,\qquad \dot a=\dot A-a(\zeta-1)\dot\chi ,
\end{equation}
where the dots on the right are derivatives in the direction \((\dot\beta,\dot N,\dot a)\).
The first equation is the linearized scale constraint, the second is the output nonlinearity, and the third is the output scale \(\chi+\log(a^\sharp/a)\).

\begin{lemma}\label{le:pderiv}
At the fixed point of Lemma~\ref{le:pfix}, for every input direction,
\begin{equation}\label{eq:pderiv}
\begin{gathered}
 |\dot B|\le.18|\dot\beta|+.33\|\dot N\|+.060|\dot a|,\qquad |\dot A|\le.18|\dot\beta|+.40\|\dot N\|+.05|\dot a|,\\
 \|\dot D\|\le.08|\dot\beta|+.23\|\dot N\|+1.10|\dot a|,
\end{gathered}
\end{equation}
and \(|\dot\chi|\le2.69|\dot\beta|+1.30\|\dot N\|\).
\end{lemma}

\begin{proof}
Write \(b_0=|\dot\beta|\), \(n=\|\dot N\|\) and \(u_0=|\dot a|\).
Let \(\dot Z/Z\) denote the variation of \(\log Z\) at fixed argument, and similarly for \(\psi\).
Since \(Z'/Z=(1-\psi/Z)/(1-y)\) and \(|(\log\psi)^{\cdot}(y)-(\log\psi)^{\cdot}(x)|\le n|y-x|\), averaging gives \(|(\dot Z/Z)'|\le\eul^{.15}n/(2\cdot.92^2)<.70n\) and \(|(\log\psi)^{\cdot}(y)-\dot Z/Z(y)|\le\eul^{.15}|1-y|n/(2\cdot.92)\).
Differentiating the formulas for \(\chi\), \(\omega\) and \(\sigma\) then gives
\[
 |\dot\chi|\le2.69b_0+1.30n,\qquad |\dot\tau/\tau|\le(2b_0+4n)/\theta_m,\qquad |(\log\sigma)^{\cdot}(y)|\le.85b_0+.35|y-\beta|n .
\]
For the second bound, the \(\beta\)-coefficient of \(\log\omega\) is at most \(1/(.95\cdot1.95)+.038+.06\), and \(\dot\tau/\tau=-(m+1)\dot\omega/\omega\), with \((m+1)\le3/\theta_m\).
For the third, the rational part of the \(\beta\)-coefficient of \(\log\sigma\) is \((2-\beta)/(2\beta(1-\beta))\), of modulus at most \(3.05/(2\cdot.95\cdot1.95)\), plus \(.019\).
Also \(|\dot\sigma'|\le|\sigma'||(\log\sigma)^{\cdot}|+.35|\sigma|n\).

The images of \(\Omega_1\) and \(\Omega_2^+\) under \(\sigma\) lie in \(\Omega_1\cap\{|y|\le1.25\}\), where \(|\mathcal L'|<.91\).
This follows by differentiating the recursion \eqref{eq:Lrec}: the direct terms cost at most \(.24+1/(2\cdot1.5^2)+.076\) by Cauchy's estimate on the disk of radius \(1.5\), and the composed terms at most \(.336(.06+1/3+.019)\cdot.622+.336^2(.622/.265)\), using \(\sigma''/\sigma'=N-U'/(2U)\).
On \(|y|\le.083\) the same recursion gives \(|\mathcal L'|<1.10\).
Varying the recursion gives \(|\dot{\mathcal L}|\le1.35n+.622|\dot\sigma'|+|\sigma'|(\|\dot{\mathcal L}\|_{\Omega_1}+.91|\dot\sigma|)\).
On \(\Omega_1\) absorb the term \(.336\|\dot{\mathcal L}\|_{\Omega_1}\), which gives \(\|\dot{\mathcal L}\|_{\Omega_1}\le.78b_0+2.66n\).
On \(\Omega_2^+\) this gives the common bound \(\mathsf J=1.10b_0+3.20n\) on both sets.

Write \(\mathsf k=\mathcal K'/\mathcal K'(-1)\).
Then \(|\dot{\mathsf k}(y)|\le|\mathsf k(y)||y+1|\mathsf J\).
On the segment from \(\beta\) to \(a\), \(|\mathsf k|\le2.65\), and its absolute integral is at most \(1.87\,\eul^{.622\cdot.05}<1.94\).
The denominator \(\int_0^1\mathsf k(-1+v(1+\beta))\,dv\) has modulus at least \(.968\), and its variation is at most \(.516(.05\mathsf J+.622b_0)\).
At the fixed point \(|\beta+1|<.040\theta_m\), \(|\tau|<.0206\theta_m\), \(|\widetilde{\mathsf P}'|<.0036\theta_m\) and \(|\dot\tau/\tau|\le(2b_0+4n)/\theta_m\).
In each product of \(\dot\tau/\tau\) with one of the first three quantities the factors \(\theta_m\) cancel, and elsewhere we use \(\theta_m\le1\).
This gives
\[
\begin{aligned}
 |\dot B|&\le.040(2b_0+4n)+\frac{.0206}{.968}\bigl(1.032b_0+2.65u_0+1.94\cdot1.105\mathsf J\bigr)+\frac{.040}{.968}\,.516\bigl(.05\mathsf J+.622b_0\bigr),\\
 |\dot A|&\le.052\bigl(2b_0+4n+1.055\mathsf J+.90u_0\bigr).
\end{aligned}
\]
For \(\widetilde{\mathsf P}\) use \(\int_{-1}^{-\widetilde{\mathsf P}}\mathsf k=\tau\int_a^{ay}\mathsf k\), with \(|\widetilde{\mathsf P}-1|<.01\), \(|1/\mathsf k(-\widetilde{\mathsf P})|<1.01\), and \(|\mathsf k|\le2.65\) between \(a\) and \(ay\).
Differentiation gives
\[
\begin{aligned}
 \|\dot{\widetilde{\mathsf P}}\|&\le1.01\bigl(.00011\mathsf J+.0206\cdot2.65(2.5u_0+.14(2b_0+4n+1.10\mathsf J))\bigr)=:\mathsf p_0,\\
 \|\dot{\widetilde{\mathsf P}}{}'\|&\le.0036\bigl(2b_0+4n+1.10\mathsf J+1.35u_0+.622\mathsf p_0\bigr)+.0206\cdot2.65\cdot1.01\,u_0=:\mathsf p_1 .
\end{aligned}
\]
The second estimate differentiates \(\widetilde{\mathsf P}'=-\tau a\,\mathsf k(ay)/\mathsf k(-\widetilde{\mathsf P})\), keeping \(a\) as a factor.
Finally, with \(\|N'\|\le.06/.49\) on \(|y-1|\le.01\) and \(|\mathcal L'(-\widetilde{\mathsf P})|<.91\),
\[
 \|\dot D\|\le.90u_0+.052(\mathsf J+1.65u_0)+.71\mathsf p_1+.0036(n+\mathsf J+1.2\mathsf p_0) .
\]
Substituting \(\mathsf J\), \(\mathsf p_0\) and \(\mathsf p_1\) and rounding outward gives \eqref{eq:pderiv}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:smallperiodlower}]
Put \(z=1/\zeta\) and consider \(|z|\le1/5\).
First, an eigenvector with \(|\zeta|\ge5\) has \(\dot a\ne0\).
Otherwise the first two equations of \eqref{eq:pspec} read \(\dot\beta=\dot B\), \(\dot N=z\dot D\), a contraction of constant at most \(.51\) by \eqref{eq:pderiv}, so \(\dot\beta=\dot N=0\).
Normalize \(\dot a=1\).
The same two equations then have a unique solution, analytic in \((z,t)\), and the box \(|\dot\beta|\le.18\), \(\|\dot N\|\le.24\) is invariant.
The third equation, multiplied by \(z\), becomes
\[
 z\bigl(1-\dot A\bigr)+a(1-z)\dot\chi=0 .
\]
On \(|z|=1/5\) the terms other than \(z\) have modulus at most \(.2(.18^2+.40\cdot.24+.05)+.052\cdot1.2(2.69\cdot.18+1.30\cdot.24)<.2\).
By Rouch\'e's theorem there is exactly one root \(z(t)\), simple and holomorphic in \(t\).
If \(t\ne0\) then \(z(t)\ne0\): at \(z=0\) one has \(\dot N=0\) and \(\dot\beta=B_a/(1-B_\beta)\), and \(B_a\ne0\) because \(\tau\ne0\).
Then \(\dot\chi=\chi_\beta\dot\beta\ne0\), and the equation would give \(a\dot\chi=0\) with \(a\ne0\).

At \(t=0\) we have \(\chi_\beta=2(1-1/4)/(-1)=-3/2\), and all three updates vanish when \(a=t=0\).
The first two carry the factor \(\tau\), so \(\dot N=O(z)\) and \(\dot\beta=B_a+O(t^2+tz)\).
Since \(B_a=a\,\mathcal K'(-1)/\int_0^1\mathcal K'(\beta+v(-1-\beta))\,dv\) at a fixed point and \(\beta+1=O(t)\), \(B_a=a+O(t^2)\).
The equation gives \(z=O(t^2)\) and then \(z(t)=\tfrac32a^2+O(t^3)\).
Since \(Y\to1\) and \(Y=-\pi t/(8a)\), \(a/t\to-\pi/8\), so
\[
 z(t)=\frac{3\pi^2}{128}t^2+O(t^3) .
\]
Hence \(3\pi^2t^2/(128z(t))\) is holomorphic and equals \(1\) at \(t=0\).

The eigenvector found here is a variation of \(U\) on the disk, through the normalization formula for \(U\).
For small \(t\ne0\), \(U\) is close to \((1-y)/2\) in \(C^1\) on interior compacta.
Its local inverse gives an even analytic profile and a nonzero tangent on a stadium about \([-1,1]\), by the substitution \(x^2=U(y)\).
By the conjugacy described before the proposition this tangent is an eigenvector of \(\mathcal T(s,ms)\) with eigenvalue \(s^2/z(t)\), which tends to \(\kappa=128/(3\pi^2)\).
The rank-one isolation in the proof of Theorem~\ref{th:quad} identifies it with \(D_e(s,ms)\) for small \(t\).
By \eqref{eq:YX}, on the slice \(X=(t/s)^2D_e(s,ms)/\kappa=t^2/(\kappa z(t))=3\pi^2t^2/(128z(t))\).
Also \(t/a=-\omega^{m+1}\mathcal K'(-1)/(4^m\mathcal K'(a))\) by \eqref{eq:invrows}, which is holomorphic and nonzero, so \(Y=-\pi t/(8a)\) is holomorphic.
Both expressions are holomorphic on \(|t|\le16r_m\).
All bounds have strict slack, so they persist on a slightly larger disk.
This proves the bound on the radii, since \(t=16\varrho\).

Dividing \(r_m\) by \(4^{-p}=4^{-m-2}\) gives \(.0206\,\theta_m3.65^{m+1}\).
At \(m=2\) this is \(.0206\cdot3.65^3>1\), and for \(m\ge2\) its ratio from \(m\) to \(m+1\) is \(3.65\,\theta_{m+1}/\theta_m\ge3.65(m+1)/(m+2)>1\).
So the physical parameter lies inside the disk for every \(p\ge4\).

At the physical point \(t=4^{-m}\) the fixed point is real, by conjugation symmetry and uniqueness, and \(\tau=\omega^{-m-1}\), \(s=\omega^{-m}\).
On the real chart \(\mathcal K'>0\) and \(\mathcal K(a)\) has the sign of \(a-\beta\).
So \eqref{eq:invrows} gives \(a<0\) and \(\beta<-1\).
The inverse \(U\) decreases on \([\beta,1]\) with range \([0,\beta^2]\), so the even map is defined on \([\beta,-\beta]\) and maps it into \([\beta,1]\).
Since \(\mathcal K\) is increasing on the real chart, \eqref{eq:invchart} gives \(-\mathsf P(y)=\sigma^{\circ(m+1)}(ay)\).
For \(x\in[\beta,-\beta]\) and \(y=\varphi(x)\) this gives \(\varphi^{\circ(j+1)}(ax)=\sigma^{\circ(m+1-j)}(ay)\) for \(1\le j\le m+1\), so \(\varphi^{\circ p}(ax)=a\varphi(x)\).
The interval \(J=a[\beta,-\beta]\) lies in \([-.055,.055]\), and its first image lies in \([.99,1]\).
The next \(m\) images lie in \(\sigma^{\circ m}(J),\dots,\sigma(J)\), all negative and inside \(\Omega_1\), hence disjoint from \(J\).
Two of them are disjoint because a common point would give, after removing a common iterate of the injective real branch, a point of \(J\cap\sigma^{\circ k}(J)\), \(k\ge1\).
So \(J\) is restrictive with itinerary \(RL^m\).
The input inverse is univalent on its disk, since \(U'\) is a constant multiple of \(\psi\) and \(|\arg\psi|\le.09\), so the inverse tangent gives a forward tangent.
Since \(s=\omega^{-m}\) is preserved under variation at the physical \(t\), the fixed-slice derivative is the derivative of the actual return there.
\end{proof}

\emph{The free spatial scale.}
The next two results describe the slices through the free scale \(u=-a\).
The two scalar rows then separate the shape of the profile from the multiplier power.

\begin{proposition}\label{pr:freeslice}
In the inverse quadratic profile let \(U(\mathsf P)=a^2U\), \(\mathsf P(1)=1\), \(\sigma=-\sqrt U\), and \(\mathcal K\circ\sigma=\omega^{-1}\mathcal K\), with \(\mathcal K\) the normalized local Koenigs coordinate at \(\beta\).
Put \(m=p-2\) and \(u=-a\).
On the local marked shape branch the two scalar rows are equivalent, for \(u\ne0\), to
\[
 \frac{\mathcal K(-1)}{\mathcal K'(-1)}=u\frac{\mathcal K(-u)}{\mathcal K'(-u)},\qquad \frac{t_m(u)}u=\frac{\omega^{m+1}}{4^m}\frac{\mathcal K'(-1)}{\mathcal K'(-u)} .
\]
These quotients have their removable values at the Chebyshev origin.
Matching gives
\[
 \mathsf S\mathcal K=\mathsf SU+\tfrac38(U'/U)^2+\sigma'^2\,\mathsf S\mathcal K(\sigma),\qquad \mathsf SU=a^2\,\mathsf S\mathcal K(a\,\cdot\,)+\mathsf P'^2\bigl(\mathsf SU(\mathsf P)-\mathsf S\mathcal K(-\mathsf P)\bigr).
\]
The first of these identities is used off the zero of \(U\).
Conversely, on the regular local inverse chart let \(\mathcal K\) be the Koenigs coordinate and let \(\mathsf P\) be the specified inverse branch.
For \(a\ne0\) near zero set \(s/\omega=-a\mathcal K'(-1)/\mathcal K'(a)\).
If the first scalar row, the second Schwarzian identity, and the endpoint row
\[
 (1-a^2)\frac{U''(1)}{U'(1)}=a\mathcal L(a)+a^2\mathcal L(-1)
\]
hold, then \(\mathcal K(-\mathsf P)=(s/\omega)\mathcal K(a\,\cdot\,)\) on the connected overlap.
On the analytic shape branch the identity extends to \(a=0\).
The forcing in the second Schwarzian equation begins in degree two in \(a\).
\end{proposition}

Here \(t_m(u)\) denotes the value of \(t=s(\omega/4)^m\) on the shape branch at the scale \(u\).

\begin{proof}
Dividing the two rows of \eqref{eq:invrows} eliminates \(\tau\) and gives the first equation with \(u=-a\).
The second row gives \(s=\omega u\mathcal K'(-1)/\mathcal K'(-u)\), and \(t=s(\omega/4)^m\) gives the second equation.
Conversely the second equation defines \(s\), and then the first gives \(\mathcal K(-1)=\tau\mathcal K(a)\).

For the Schwarzian identities, \(\mathcal K\circ\sigma=\mathcal K/\omega\) gives \(\mathsf S\mathcal K=\mathsf S\mathcal K(\sigma)\sigma'^2+\mathsf S\sigma\).
Since \(\mathsf S\sqrt w=3/(8w^2)\), \(\mathsf S\sigma=\mathsf SU+\tfrac38(U'/U)^2\).
The relation \(U(\mathsf P)=a^2U\) gives \(\mathsf S\mathsf P=\mathsf SU-\mathsf SU(\mathsf P)\mathsf P'^2\), and \(\mathcal K(-\mathsf P)=\tau\mathcal K(a\,\cdot\,)\) gives \(\mathsf S\mathcal K(-\mathsf P)\mathsf P'^2+\mathsf S\mathsf P=a^2\mathsf S\mathcal K(a\,\cdot\,)\).
Eliminating \(\mathsf S\mathsf P\) gives the second identity.

For the converse put \(F_1=\mathcal K(-\mathsf P)\) and \(F_2=(s/\omega)\mathcal K(a\,\cdot\,)\).
The second Schwarzian identity and the relation for \(\mathsf S\mathsf P\) give \(\mathsf SF_1=\mathsf SF_2\).
The first row and the definition of \(s/\omega\) give \(F_1(1)=\mathcal K(-1)=F_2(1)\) and \(F_1'(1)=-a^2\mathcal K'(-1)=F_2'(1)\ne0\).
From \(U(\mathsf P)=a^2U\), \(\mathsf P''(1)/\mathsf P'(1)=(1-a^2)N(1)\), so \(F_1''/F_1'(1)=(1-a^2)N(1)-a^2\mathcal L(-1)\), while \(F_2''/F_2'(1)=a\mathcal L(a)\).
The endpoint row makes these equal.
Two functions with the same Schwarzian differ by a M\"obius map, and a M\"obius map fixing a point with derivative one and second derivative zero there is the identity.
So \(F_1=F_2\) near \(1\), and on the connected overlap by analytic continuation.
At \(a=0\) the identity follows by continuity on the analytic branch.
Finally \(\mathsf P'=a^2U'/U'(\mathsf P)\), so both forcing terms of the second identity are \(O(a^2)\).
\end{proof}

\begin{proposition}\label{pr:bentfold}
Fix a slice \(m\), a scale \(r>0\), and \(b\ge0\).
Let \(u(z)=rz/(1+b(1-z))\).
Suppose that the analytic continuation of the marked shape produces \(\Xi(z)=t_m(u(z))=c_0z\exp(\sum_{j\ge1}l_jz^j)\) on a neighborhood of the closed unit disk, with the series holomorphic there, \(c_0>0\), and all \(l_j\) real.
Assume
\[
 \Xi'(1)=0,\qquad l_1+\sum_{j\ge2}j^2\max(l_j,0)<0 .
\]
Then \(\Xi\) has a simple fold at \(1\), and the inverse at the origin is holomorphic and simple for \(|t|<\Xi(1)\).
The Taylor radius in \(\varrho\) of \(Y=\pi t/(8u)\) is \(\Xi(1)/16\).
If the marked fixed-\(t\) spectral readout is a holomorphic function of \(z\) on a neighborhood of the closed disk and has nonzero derivative at \(1\), the Taylor radius of \(X\) is also \(\Xi(1)/16\).
\end{proposition}

\begin{proof}
For \(b>0\) the denominator has its only zero at \(1+1/b\), outside the closed disk.
For \(b=0\) it is constant.
On the unit circle,
\[
 \log\Bigl|\frac{\Xi(\eul^{\mathrm i\vartheta})}{\Xi(1)}\Bigr|=\sum_jl_j(\cos j\vartheta-1)\ge\Bigl(-l_1-\sum_{j\ge2}j^2\max(l_j,0)\Bigr)(1-\cos\vartheta),
\]
by discarding the nonnegative terms with \(l_j<0\), \(j\ge2\), and using \(1-\cos j\vartheta\le j^2(1-\cos\vartheta)\).
So \(|\Xi|>\Xi(1)>0\) on the circle except at \(z=1\).
For \(|t|<\Xi(1)\), Rouch\'e's theorem shows that \(\Xi-t\) has exactly one zero in the disk, like \(\Xi\).
This gives the simple holomorphic inverse \(z(t)\).
Since \(\Xi'(1)=0\) means \(1+\sum jl_j=0\), one has \(\Xi''(1)/\Xi(1)=\sum j^2l_j\le l_1+\sum_{j\ge2}j^2\max(l_j,0)<0\).
So \(1\) is a simple fold and a local maximum of \(\Xi\) on the real axis.
For real \(t\) just below \(\Xi(1)\) the preimage just below \(1\) lies in the disk, so it is \(z(t)\), and \(z(t)\) has a square-root singularity at \(t=\Xi(1)\).
On the slice \(Y=-\pi t/(8a)=\pi\Xi(z)/(8u(z))\), holomorphic in \(z\) including \(z=0\).
Its derivative at \(z=1\) is \(-\pi\Xi(1)u'(1)/(8u(1)^2)\), nonzero since \(u'(1)=r(1+b)\).
So \(Y\) is holomorphic for \(|t|<\Xi(1)\) and has a square-root singularity at \(\Xi(1)\).
The same argument applies to \(X\) under the stated hypothesis.
The radius in \(\varrho=t/16\) is \(\Xi(1)/16\).
\end{proof}

\emph{Periods three and four.}
We now prove Theorem~\ref{th:smallperiods}.
For \(m=1,2\) we construct the marked shape and its marked eigenvector at fixed \(t\) on the whole disk \(|z|\le1\) of the bent free scale, with error bounds and a bound for the inverse of the derivative that hold at every point of the disk.
Proposition~\ref{pr:bentfold} then gives the radius.
At \(m=0\) the same shape gives the lower bound.
The proof is computer-assisted.
Its inequalities are verified in ball arithmetic on exact rational and dyadic data, by programs described in the ancillary files.
Each inequality is stated where it is used, and the scalar comparisons between the stated bounds are checked as well.
All numerical bounds below are rounded outward from the computed balls.

\emph{A gauge at the repeller.}
Let \(b_{\rm rep}=-\beta\) and \(\rho=1/\omega\), and let \(\mathcal H\) be the inverse of \(\mathcal K\), extended as in the proof of Theorem~\ref{th:quad}.
Put \(\mathsf g(x)=f(b_{\rm rep}^2x)/b_{\rm rep}\) and \(\mathsf H(z)=\mathcal H(b_{\rm rep}z)/b_{\rm rep}\).
Then \(\mathsf g(1)=-1\), \(\mathsf H(0)=-1\), \(\mathsf H'(0)=1\) and \(\omega=-2\mathsf g'(1)\).
With \(q=a^2\), a solution of \eqref{eq:invchart} near the marked germ is the same as a solution of
\begin{equation}\label{eq:gauge}
 \mathsf H(z)=\mathsf g\bigl(\mathsf H(\rho z)^2\bigr),\qquad \mathsf H(v(x))=a\,\mathsf g(x),\qquad \mathsf H(\tau v(x))=-\mathsf g(qx),
\end{equation}
where \(v(x)=b_{\rm rep}^{-1}\mathcal K(ay)\) for \(y=f(b_{\rm rep}^2x)\).
Indeed \(ay=ab_{\rm rep}\,\mathsf g(x)\) and \(\mathsf P(y)=\varphi(ab_{\rm rep}\sqrt x)=b_{\rm rep}\,\mathsf g(qx)\).
So the last identity of \eqref{eq:invchart} is the third equation of \eqref{eq:gauge} after division by \(b_{\rm rep}\), and the first equation is the Koenigs equation.
As in Proposition~\ref{pr:freeslice} we treat \(a\) as a free parameter and \(\tau\) as an unknown.
The shape then does not depend on \(m\), and the slice enters only through \(t=\tau\omega^{m+1}/4^m\).
On the slice the readouts are \(Y=-\pi t/(8a)\) and \(X=3\pi^2t^2\zeta/128\), where \(\zeta\) is the marked eigenvalue of the fixed-slice derivative (proof of Proposition~\ref{pr:smallperiodlower}).

\emph{The fixed-slice derivative in the gauge.}
For an input \(\mathsf g\) and a scale \(a\), let \(v\) solve the third equation of \eqref{eq:gauge}.
The fixed-slice return is \(a^{-1}\mathsf H(v)\), with \(a\) chosen so that its value at \(1\) is \(-1\).
Differentiating in \(a\) and eliminating \(\partial_av\) by the derivatives in \(x\) of the last two equations of \eqref{eq:gauge} shows that a change of \(a\) changes the return by \(\mathcal V\,\dot a/a\), where
\[
 \mathcal V(x)=2x\mathsf g'(x)-\mathsf g(x),\qquad \mathcal V(1)=1-\omega\ne0 .
\]
Hold \(t\) fixed, so that \(\tau=4^mt\rho^{m+1}\).
Let \(k\) be a tangent to \(\mathsf g\) with \(k(1)=0\), let \(\dot{\mathsf H}\) be the induced variation of \(\mathsf H\), and put \(r=\dot\rho/\rho=2\rho k'(1)\) and \(\mathsf y=\tau\dot v\), where \(\dot v\) is the variation of \(v\) at fixed \(a\).
The variation of the return at fixed \(a\) is \(a^{-1}(\dot{\mathsf H}(v)+\mathsf H'(v)\dot v)\), and \(\dot v\) is determined by the variation of the third equation, in which \(\tau\) moves by \((m+1)r\tau\).
This return is conjugate, by the dilation \(b\) of its input and output, to the fixed-slice return of \eqref{eq:chebT}.
So \(k\) is an eigenvector of the fixed-slice derivative with eigenvalue \(\zeta\) exactly when, for some scalar \(\upsilon\),
\begin{equation}\label{eq:gaugespec}
 \tau\bigl(\dot{\mathsf H}(v)+\mathsf H'(v)\,\mathsf y/\tau\bigr)-\hat\zeta k-\upsilon\mathcal V=0,\qquad \dot{\mathsf H}(\tau v)+\mathsf H'(\tau v)\bigl(\mathsf y+(m+1)r\tau v\bigr)+k(qx)=0,
\end{equation}
together with the linearized Koenigs equation for \(\dot{\mathsf H}\), where \(\hat\zeta=a\tau\zeta\).
The scalar \(\upsilon\) is \(-\tau\dot a\), and the condition \(k(1)=0\) on the output fixes it.
We normalize \(k(0)=1\).
On the slice the readouts become
\begin{equation}\label{eq:gaugereadouts}
 Y=-\frac{\pi\hat\tau\omega^{m+1}}{8\cdot4^m},\qquad X=\frac{3\pi^2\hat\tau\omega^{2m+2}}{128\cdot16^m}\,\hat\zeta,\qquad \hat\tau=\frac\tau a .
\end{equation}
The only term of \eqref{eq:gaugespec} that is not linear in the spectral unknowns is \(\hat\zeta k\).

\emph{The centered chart.}
Power series about \(x=0\) do not converge on the images that occur, so we center the spatial variable.
Write \(x=.45+1.1\xi\), \(G(\xi)=\mathsf g(x)\) and \(H(Z)=\mathsf H(.46Z)\).
Put \(v=v_0+a\tilde v\) with \(\tilde v(0)=0\).
Define eight inputs \(u_i\) and four intermediate values \(I_i\) by
\[
 (u_0,u_1,u_2)=\Bigl(\rho Z,\frac{\rho^2v}{.46},\frac{\rho\tau v}{.46}\Bigr),\qquad I_i=H(u_i)\ (i\le2),\qquad I_3=G(u_4),
\]
\[
 u_{i+3}=\frac{I_i^2-.45}{1.1}\ (0\le i\le3),\qquad u_7=\frac{qx-.45}{1.1} .
\]
Then \(\mathsf L_2=G(u_6)\) is \(\mathsf H(v)\) computed through two steps of the Koenigs equation, and \(\mathsf L_1=G(u_5)\) is \(\mathsf H(\tau v)\) computed through one step.
The shape system consists of the rows
\begin{equation}\label{eq:centrows}
 \mathsf L_2-aG,\qquad H-G(u_3),\qquad \mathsf L_1+G(u_7),\qquad G(.5)+1,
\end{equation}
in the unknowns \(G\), the coefficients of order at least two of \(H\), \(v_0\), \(\tilde v\) and \(\hat\tau\).
Here \(H(0)=-1\) and \(H'(0)=.46\) are fixed, \(\omega=-2G'(.5)/1.1\) and \(\rho=1/\omega\).
The second row is kept in the orders at least two in \(Z\).
At a solution its two remaining orders follow from \(G(.5)=-1\) and \(\rho\omega=1\).
The positive degrees in \(\xi\) of the first and third rows are divided by \(-a\) and by \(a^2\), respectively.
These divisions are removable throughout a neighborhood of the data used below, since \(v-v_0\) carries the factor \(a\), \(\tau(v-v_0)\) carries \(a^2\), and so do the nonconstant terms of \(\mathsf g(qx)\).
The spectral system is \eqref{eq:gaugespec} in the same chart, in the unknowns \(k\), the variation \(j\) of \(H\) in the orders at least two, \(\mathsf y\), \(\hat\zeta\) and \(\upsilon\), with the two scalar rows \(k(1)=0\) and \(k(0)=1\).
Its first row is the variation of \(\mathsf L_2\) multiplied by \(\tau\), and its second row the variation of \(\mathsf L_1\) plus \(k(qx)\).
No division by \(a\) or \(\tau\) occurs in it.

\emph{Data and norms.}
The scale is \(a=-u(z)\), with \(u\) as in Theorem~\ref{th:smallperiods}, and for \(m=0\) we use the circle of \(m=1\).
The predictors are polynomials in \(z\).
Their coefficients are decimal strings, read as exact rationals, and are part of the ancillary files.
In order the polynomials are \(40\) coefficients of \(G\), \(30\) free coefficients of \(H\), then \(v_0\) and \(39\) coefficients of \(\tilde v\), then \(\hat\tau\), and then the same blocks for \(k,j,\mathsf y\) followed by \(\hat\zeta\) and \(\upsilon\).
The first \(111\) polynomials agree for \(m=0\) and \(m=1\), so the three slices share one shape.
How the predictors were computed plays no role.
Coefficient sequences in \(\xi\) and \(Z\) carry the sum norm of the Wiener algebra, in which multiplication has norm one.
Tuples carry the sum of the norms of their entries, and operators the maximum column sum.
The following lemma passes from roots of unity to the disk.

\begin{lemma}\label{le:mesh}
Let \(b>1\), let \(f\) be holomorphic on a neighborhood of \(|z|\le b\) with values in a Banach space, and \(\|f\|\le K\) there.
For integers \(0<D<N\) put \(E=K\,b^{-D}/(b-1)\).
Then
\[
 \sup_{|z|\le1}\|f(z)\|\le E+\sec\frac{\pi D}{2N}\Bigl(\max_{z^N=1}\|f(z)\|+E\Bigr) .
\]
If \(f\) is a polynomial of degree at most \(D\), the same holds with \(E=0\).
For any \(f\), linear interpolation between adjacent \(N\)th roots of unity on the unit circle has error at most \(5\sup\|\partial_\theta^2f\|/N^2\).
If the values lie in a Hilbert space, \(\Delta>1\), \(f\) is holomorphic on a neighborhood of \(|z|\le\Delta\) with \(\|f\|\le K\) on \(|z|=\Delta\), and \(p\) is the polynomial of degree less than \(n\) that interpolates \(f\) at the \(n\)th roots of unity, then
\[
 \Bigl(\int_0^{2\pi}\|f-p\|^2\frac{d\theta}{2\pi}\Bigr)^{1/2}\le\frac{2K}{\Delta^n-1},\qquad \sup_{|z|\le1}\|f-p\|\le\frac{2K\Delta^{-n}}{\sqrt{1-\Delta^{-2}}} .
\]
\end{lemma}

In the rest of this appendix the lemma is used with \(b=1.08\) unless another radius is stated.

\begin{proof}
By Cauchy's estimate the Taylor coefficients of \(f\) beyond degree \(D\) contribute at most \(E\) on the unit disk.
So it suffices to treat a polynomial \(f\) of degree at most \(D\), with maximum modulus \(M\) on the unit circle attained at \(\eul^{\mathrm i\theta_0}\).
Choose a norming functional \(\ell\) of norm one with \(\ell(f(\eul^{\mathrm i\theta_0}))=M\).
Then \(T(\theta)=\Re\bigl(\eul^{-\mathrm iD\theta}\ell(f(\eul^{\mathrm i(\theta_0+2\theta)}))\bigr)/M\) is a real trigonometric polynomial of degree at most \(D\), with \(|T|\le1\) and \(T(0)=1\).
We claim \(T(\theta)\ge\cos(D\theta)\) for \(|\theta|\le\pi/D\).
Suppose \(T(\theta_1)<\cos(D\theta_1)\) with \(0<\theta_1<\pi/D\), the negative side being symmetric.
Choose \(\gamma>0\) small, and then \(\epsilon>0\) small, so that \(T(\theta_1)<(1+\epsilon)\cos(D\theta_1+\gamma)\) and \((1+\epsilon)\cos\gamma<1\).
The difference \(T-(1+\epsilon)\cos(D\theta+\gamma)\) has the sign of \((-1)^{k+1}\) at the \(2D\) points \(\theta=(k\pi-\gamma)/D\) of a period, and so changes sign \(2D\) times.
On the interval between \(\theta=-\gamma/D\) and \(\theta=(\pi-\gamma)/D\) it is negative, positive at \(0\), negative at \(\theta_1\), and positive.
This gives two more sign changes, so the nonzero trigonometric polynomial of degree at most \(D\) would have more than \(2D\) zeros in a period.
So the claim holds.
Every point of the unit circle is within angle \(\pi/N\) of an \(N\)th root of unity, which corresponds to \(|\theta|\le\pi/(2N)\).
Hence \(\max_{z^N=1}\|f\|\ge M\cos(\pi D/(2N))\), which is the polynomial case.
For linear interpolation over an arc of length \(2\pi/N\) the error is at most \((2\pi/N)^2/8<5/N^2\) times the bound for the second derivative.
For the last assertion write \(f=\sum_jf_jz^j\).
Parseval on \(|z|=\Delta\) gives \(\sum_j\|f_j\|^2\Delta^{2j}\le K^2\).
The interpolant has coefficients \(p_k=\sum_{l\ge0}f_{k+ln}\) for \(k<n\), by aliasing at the roots of unity.
So \(f-p\) is the tail \(\sum_{j\ge n}f_jz^j\) minus the blocks \(\sum_{k<n}f_{k+ln}z^k\), \(l\ge1\), folded onto the degrees below \(n\).
The tail has norm at most \(K\Delta^{-n}\), and the block of index \(l\) has norm at most \(K\Delta^{-ln}\).
Summing gives at most \(K\Delta^{-n}+K\Delta^{-n}/(1-\Delta^{-n})\le2K/(\Delta^n-1)\).
The supremum of \(f-p\) on the closed disk is at most twice the sum of the omitted coefficient norms, which Cauchy--Schwarz bounds by \(2K(\sum_{j\ge n}\Delta^{-2j})^{1/2}\).
\end{proof}

\emph{Defects.}
The rows are evaluated on truncated spatial series.
Since every outer function is a known polynomial, the retained coefficients are exact.
For the omitted coefficients we use the following rule.
If a series has sum norm at most \(K_\Delta\) on the spatial radius \(\Delta>1\), its coefficients from degree \(n\) on contribute at most \(K_\Delta\Delta^{-n}\) on the unit radius.
The inputs at radius \(\Delta\) are bounded by their finite sums plus their tails estimated at \(\Delta+.07\), by composing polynomials with absolute coefficients.
We use \(\Delta=1.6\) on the unit parameter circle and \(\Delta=1.22\) on the circle \(|z|=1.08\).
With \(1024\) roots of unity and spatial truncation \(128\), ball arithmetic gives at every node, for both predictors, the input norms
\[
 \|u_i\|<(.400,.667,.696,.856,.522,.717,.647,.575)_{i=0,\dots,7},
\]
and the defects \(\|F\|<1.26\cdot10^{-20}\) and \(\|F_\zeta\|<2.84\cdot10^{-10}\) of the shape and spectral systems.
On the circle \(|z|=1.08\), with \(2048\) roots and truncation \(64\), the input norms are below \((.441,.775,.891,.893,.556,.775,.750,.609)\).
To pass to the whole circle \(|z|=1.08\), we propagate bounds for each input and its first two angular derivatives through the compositions, from the absolute coefficient sums with weights \(j^k1.08^j\), \(k\le2\).
After each input the interpolation estimate of Lemma~\ref{le:mesh} sharpens the bound on the input itself.
The resulting suprema are below \((.442,.776,.892,.894,.559,.778,.871,.610)\), all strictly less than one.
The constant coefficient of \(\omega\) dominates its tail there by more than \(1.8\).
On the unit circle the Cauchy bound for the second angular derivative is \(.9(2/.08^2+1/.08)\), and the \(1024\) nodes give the uniform bounds
\begin{equation}\label{eq:unitinputs}
 \|u_i\|<(.402,.669,.697,.858,.524,.719,.649,.577)_{i=0,\dots,7}\qquad(|z|\le1),
\end{equation}
On \(|z|=1.08\) the coefficient sums give \(\|G\|<4.3\), \(\|G'\|<5.6\), \(\|H\|<1.7\), \(\|H'\|<1\), \(\|v\|<4.5\), \(|\tau|<.49\), \(|\rho|<.53\), a spectral tuple of norm below \(20\), and \(.2\le|a|<.46\).
Write \(b_i=2I_iG'(u_{i+3})/1.1\) and \(h_i=H'(u_i)\), and let
\[
 \mathsf m_2=\frac{b_3b_1h_1\rho^2}{.46},\qquad \mathsf m_1=\frac{b_2h_2\rho}{.46}
\]
be the derivatives of \(\mathsf L_2\) and \(\mathsf L_1\) in their scalar arguments \(v\) and \(\tau v\).
Then \(\|b_i\|<44\), \(\|\mathsf m_2\|<1200\) and \(\|\mathsf m_1\|<51\) there, so \(\|F\|<300\).
A unit variation of \(G\) gives \(|\dot\rho/\rho|<1\), since \(\max_jj(.5)^{j-1}=1\).
The lifted argument variations have norm below \(20\) per unit variation, so the variations of the three lifts are below \(21\), \(925\) and \(40701\) before the row scales, which are at most \(25\).
Thus \(10^7\) bounds either derivative in its own unknowns and the spectral defect on \(|z|=1.08\).
Lemma~\ref{le:mesh} with \(D=825\) and \(N=1024\) gives on the closed unit disk
\begin{equation}\label{eq:unitdefects}
 \|F\|<5\cdot10^{-20},\qquad \|F_\zeta\|<10^{-9} .
\end{equation}

\emph{The inverse of the derivative on the disk.}
Let \(D_*\) be either the derivative of the shape system in its unknowns, or the derivative of the spectral system in its own unknowns at frozen shape.
Let \(P_f\) keep the orders below \(48\), \(36\) and \(48\) in the three spatial blocks and all scalars, and let \(Q_f=1-P_f\) and \(D_f=P_fD_*P_f\).
The columns of \(D_*\) are the direct derivatives of the rows.
On the tail only multiplication survives at leading order: a high column of the argument block acts by multiplication with \((-\mathsf m_2,\hat\tau\mathsf m_1)\) in the shape system and with \((\mathsf m_2,\mathsf m_1)\) in the spectral system, since a high shape column moves \(v\) by \(a\) times its input.
Floating-point inverse proposals \(A_i\) at the \(640\)th roots of unity are converted to exact complex dyadics and multiplied by \(D_f\) in ball arithmetic.
No floating-point solver is used as a proof of invertibility.
In the order shape, spectrum, this gives at every node
\[
 \|D_f\|<14,\qquad \|A_i\|<(18.19,11.29),\qquad \|A_iD_f-I\|<10^{-12},\qquad \|Q_fD_*P_f\|<.881
\]
For the last bound the omitted rows through spatial degree \(95\) are summed, and the rest cost at most \(10^8(1.6)^{-96}\) by the tail rule at radius \(1.6\), where all eight inputs are bounded by \(1.12\).
The same nodes give the multiplier bounds
\[
 \|\mathsf m_2\|<1.741,\qquad \|\mathsf m_1-1\|<.305,\qquad \|b_3b_1\|<28.01,\qquad \|b_2\|<6.23,\qquad \|b_3\|<5.07 .
\]
These five are below \(2000\) on \(|z|=1.08\).
Lemma~\ref{le:mesh} with \(D=245\) for them, and with \(D=300\), \(K=10^7\) for the off-diagonal block, gives on the closed unit disk
\begin{equation}\label{eq:unitmult}
 \|\mathsf m_2\|<2.2,\quad \|\mathsf m_1-1\|<.39,\quad \|b_3b_1\|<35,\quad \|b_2\|<8,\quad \|b_3\|<7,\quad \|Q_fD_*P_f\|<1.3 .
\end{equation}

Next we exclude interior singularities of \(D_f\).
Let \(A\) be the discrete Fourier interpolation polynomial of the \(A_i\) in the degrees \(0,\dots,639\), truncated after degree \(155\) for the shape and \(205\) for the spectrum.
An interval discrete Fourier transform bounds the largest column sum of the discarded coefficients by \(2.3\cdot10^{-6}\).
No holomorphic inverse is assumed in this step.
By the polynomial case of Lemma~\ref{le:mesh}, \(A\) has norm below \(20\) and \(13\) on the disk.
Truncate \(D_f\) after degree \(400\) in \(z\).
The remainder is below \(5.34\cdot10^{-6}\) on the unit disk, by the bound \(10^7\) on \(|z|=1.08\).
The product of \(A\) with the truncation is a polynomial of degree at most \(605\).
At the nodes it differs from the identity by less than \(10^{-12}+14(2.3\cdot10^{-6})+20(5.34\cdot10^{-6})\).
The polynomial case of Lemma~\ref{le:mesh} with \(\sec(605\pi/1280)<11.66\), and the omitted product, give \(\|AD_f-I\|<.002\) on the closed disk.
So \(D_f^{-1}\) exists at every point of the disk, with norm below \(21\) for the shape and \(14\) for the spectrum.

On the infinite tail keep only the block multiplications
\[
 M_{\rm s}(k,j,\mathsf y)=(k-\mathsf m_2\mathsf y,\ j,\ \hat\tau\mathsf m_1\mathsf y),\qquad M_{\rm e}(k,j,\mathsf y)=(-\hat\zeta k+\mathsf m_2\mathsf y,\ j,\ \mathsf m_1\mathsf y),
\]
where tail variables are increments.
The scalar margins of the transfer give \(|\hat\tau|>.280\) and \(|\hat\zeta|>.146\) on the disk, by dominance of the constant terms.
So \eqref{eq:unitmult} gives inverse norms below \(19\) and \(27\).
The error made by keeping only this action on tail inputs, including the finite output rows, has norm below \(.00066\).
For a profile monomial of degree \(i\ge48\) one has \(|2\rho k'(1)|<4\cdot10^{-13}\), and by \eqref{eq:unitinputs} the error is at most
\[
 .858^{48}+5(.649^{48}+7\cdot.524^{48})+25(.719^{48}+.577^{48})+10^{-8}<.00066 ,
\]
where \(10^{-8}\) covers the endpoint evaluations and the terms in \(r\).
For a Koenigs monomial of degree at least \(36\) the bound is \(15(.402)^{36}+175(.669)^{36}+200(.697)^{36}<.00066\), using \(\|b_0\|<15\).
The argument block is exact, and the factors \(5\) and \(25\) bound the row scales on the boundary.
The resulting block lower triangular operator has inverse norm at most \(\max(19,(1+19\cdot1.3)21)\) for the shape and \(\max(27,(1+27\cdot1.3)14)\) for the spectrum, both below \(540\).
A Neumann series now gives, for both derivatives at the predictors, uniformly on the closed disk,
\begin{equation}\label{eq:unitinverse}
 \|D_*^{-1}\|<850 .
\end{equation}

\emph{The shape and the eigenvector.}
The coefficient totals of the transfer give on the unit disk
\[
 \|G\|<3.89,\quad\|G'\|<4.86,\quad\|G''\|<3.59,\quad \|H\|<1.599,\quad\|H'\|<.765,\quad\|H''\|<.395,
\]
and \(|\rho|<.459\), \(\|v\|<3.8\), \(|\hat\tau|<.994\), \(|\tau|<.412\).
For shape increments of norm \(l\le10^{-4}\) one has \(|\Delta\rho|\le.4l\), \(|\Delta\omega|\le2l/1.1\), \(\|\Delta v\|\le l\) and \(|\Delta\tau|\le.412l\).
Substituting successively gives, per unit \(l\), the changes \(4\) in \(u_0,u_1,u_2\), \(4.1\) in \(I_0,I_1,I_2\), \(13\) in \(u_3,u_4,u_5\), \(65\) in \(I_3\), \(461\) in \(u_6\) and \(0\) in \(u_7\).
Each difference of compositions costs the norm of the derivative times the change of argument, plus \(l\) for the change of the outer function, and the last square costs \(2(3.9)65/1.1<461\).
So the inputs stay below \(.86\) by \eqref{eq:unitinputs}, the rows are holomorphic on the ball of radius \(10^{-4}\), and \(\|F\|<300\) there.
Take the preconditioned Newton map with the inverse of \eqref{eq:unitinverse} on the ball of radius \(10^{-16}\) about the shape predictor.
Its displacement at the center is at most \(850\cdot5\cdot10^{-20}\), by \eqref{eq:unitdefects}.
On that ball the derivative varies by at most \(4\cdot300\cdot10^{-16}/(10^{-4}-10^{-16})^2\), by Cauchy's estimate on a polydisk in two variables with equal radii.
After multiplication by \(850\) this is below \(.011\).
So the map contracts the ball into itself, and it gives a shape solution holomorphic in \(z\) on the closed disk, within \(10^{-16}\) of the predictor.

The spectral rows contain \(\mathcal V\), and so a spatial derivative of \(\mathsf g\), which is not a bounded operation on the Wiener algebra.
Let \(E_1\) and \(E_2\) be the scaled rows of \eqref{eq:centrows} containing \(\mathsf L_2\) and \(\mathsf L_1\).
Differentiating both unscaled rows in \(x\) and eliminating \(v'\) gives
\begin{equation}\label{eq:gprime}
 \mathsf g'(x)=\frac{\mathsf m_2}{\hat\tau\mathsf m_1}\bigl(E_2'(x)-\mathsf g'(qx)\bigr)+E_1'(x) .
\end{equation}
At the solution the residual derivatives vanish, and \eqref{eq:gprime} expresses \(\mathsf g'\) through \(\mathsf g'(qx)\), whose argument has norm below \(.577\).
At the predictor the two residual derivatives have combined norm at most \(128(1.26\cdot10^{-20}+3\cdot10^{-24})\) on the \(1024\) nodes.
Indeed the retained degrees cost at most a factor \(128\), and on the omitted part \(i\,1.6^{-i}\) decreases from \(i=128\) on.
On \(|z|=1.08\) their sum is below \(10^8\), so Lemma~\ref{le:mesh} with \(D=900\) bounds the combined derivative on the disk by \(10^{-17}\).
For the change from the predictor to the solution, differences of outer functions at arguments of norm at most \(.86\) cost a factor \(\max_ii(.86)^{i-1}<3\).
So \(\Delta h_i\) costs at most \(5\), the first three \(\Delta b_i\) at most \(190\) each and \(\Delta b_3\) at most \(13000\), per unit \(l\).
The first three \(b_i\) have norm below \(15\) and the last below \(36\).
The product rule gives costs below \(80000\) for \(\mathsf m_2\) and \(240\) for \(\mathsf m_1\), and \(\|(\hat\tau\mathsf m_1)^{-1}\|<6\) on both shapes by \eqref{eq:unitmult}.
So \(\Delta(\mathsf m_2/(\hat\tau\mathsf m_1))\) costs below \(510000\), the change of \(\mathsf g'(qx)\) costs at most \(3\), and \eqref{eq:gprime} with \(\|x\|=1.55\) gives \(\|\Delta\mathcal V\|<8\cdot10^{-10}\).

The part of the spectral system that is linear in its unknowns, apart from the term \(\upsilon\mathcal V\), has norm below \(400\) on the shape ball of radius \(10^{-4}\).
Indeed \(\|\mathsf m_2\|<10.2\), \(\|\mathsf m_1\|<1.414\) and \(|r|\le1\) per unit input there, the first row costs less than \(.413(1+36+36\cdot15)+10.2(1+2\cdot.413\cdot3.81)<282\), the second less than \(30\), the Koenigs row less than \(32\), and the two scalar rows at most \(2\).
By Cauchy's estimate this part varies by at most \(4.1\cdot10^{-10}\) between the predictor and the solution.
The spectral predictor has norm below \(8.6\), so by \eqref{eq:unitdefects} the spectral defect at the solution shape is below \(1.2\cdot10^{-8}\).
The derivative at the center varies by less than \(1.3\cdot10^{-9}\), and the only quadratic term is \(\hat\zeta k\).
With the inverse of \eqref{eq:unitinverse}, the Newton map on the ball of radius \(2\cdot10^{-5}\) about the spectral predictor has displacement below \(1.03\cdot10^{-5}\) and Lipschitz constant at most \(850(1.3\cdot10^{-9}+4\cdot10^{-5})<.035\).
So it gives a spectral solution holomorphic in \(z\) on the closed disk.
All estimates are strict, so both solutions extend to a neighborhood of the closed disk.

\emph{Marking.}
At \(z=0\) we have \(a=\tau=0\) and \(\mathsf L_2(v)=0\), and the constant term of the third row gives \(\mathsf g(0)=1\).
The positive degrees of the third row then see only the linear term of \(\mathsf g\) and the argument variation times \(\hat\tau\mathsf m_1=\hat\tau\ne0\), so \(\tilde v\) is linear, and the first row forces \(\mathsf g\) to be affine.
Hence \(\mathsf g=1-2x\), \(\omega=4\), and \(\mathsf H(v)=-\cos\sqrt{2v}\) is the unique normalized Koenigs series.
The validated \(v_0\) lies within \(.001\) of \(\pi^2/8\), so it is that zero of \(\mathsf H\), and the first derivatives give \(\hat\tau=-2/\pi\).
The derivative of the shape system is invertible at \(z=0\) by \eqref{eq:unitinverse}, and the marked shape branch of Proposition~\ref{pr:freeslice} solves the same equations for small \(a\) and tends to these data.
So the validated shape is the marked branch near \(z=0\), by the implicit function theorem, and on the disk it is the continuation of the marked shape along \(u\).
At \(z=0\), before the output projection, the rescaled fixed-slice derivative is the constant function \(A(x)=-(2/\pi)k(0)\), since \(\mathsf H'(v_0)=2/\pi\) and \(\mathsf y=-k(0)\) in the short row.
The endpoint projection subtracts \(\mathcal V A(1)/\mathcal V(1)\), where \(\mathcal V=-1-2x\).
Thus the limiting operator sends \(k\) to \(-4k(0)(1-x)/(3\pi)\), and its simple nonzero eigenvalue is \(-4/(3\pi)\) on \(k=1-x\).
So \(\hat\zeta/(a\tau)\) is the marked eigenvalue near \(z=0\), and \(X\) in \eqref{eq:gaugereadouts} continues the marked spectral readout.
This identification uses the normalization \(k(0)=1\) at \(z=0\), not an ordering of the spectrum elsewhere on the disk.

\emph{The folds.}
Here \(\Xi_m(z)=t=a\hat\tau\omega^{m+1}/4^m\).
Let \(\Xi_{m,0}\) be the same expression at the predictor.
The relative error of \(\Xi_m/z\) on the unit disk is below \(10^{-15}\) in logarithm, since \(\hat\tau\) and \(\omega\) change by at most \(10^{-16}\) and \(2\cdot10^{-16}/1.1\), and are bounded below by \(.280\) and \(2.18\).
The absolute error in \(\Xi_m\) is below \(5\cdot10^{-15}\), by \(|a|\le.412\) (\(.340\) for \(m=2\)), \(|\hat\tau|<.994\) and \(|\omega|<5.82\).
Cauchy's estimate bounds the error in \(\Xi_m'\) on the brackets by \(9\cdot10^{-12}\).
At the bracket endpoints \(\Xi_{m,0}'\) is positive on the left and negative on the right, with modulus above \(3.8\cdot10^{-11}\).
So \(\Xi_m\) has a real critical point in the bracket.
On the bracket \(|\Xi_{m,0}'|<10^{-8}\), so the value of \(\Xi_{m,0}\) at the midpoint, with error \(6\cdot10^{-15}\), encloses the critical value.
Division by \(16\) gives the stated decimals.

Let \(z_m\) be a critical point in the bracket, and put \(z=z_mZ\).
Then \(u(z_mZ)=r'Z/(1+b'(1-Z))\) with \(r'>0\) and \(b'=bz_m/(1+b-bz_m)\ge0\), so \(Z\mapsto\Xi_m(z_mZ)\) has the form of Proposition~\ref{pr:bentfold}, with critical point \(Z=1\).
Its logarithmic coefficients are \(l_jz_m^j\), where \(\sum_{j\ge1}l_jz^j\) is the nonconstant part of \(\log(\Xi_m/z)\), the sum of those of \(\log(-\hat\tau)\), of \((m+1)\log\omega\), and of \(-\log(1+b-bz)\).
At the predictor each relative nonconstant part has norm below \(.7\) on \(|z|=1.08\), so the nonconstant logarithm is bounded by \(10\) there.
The first \(640\) coefficients, computed by logarithmic differentiation, give \(l_1+\sum_{2\le j\le640}j^2\max(l_j,0)<-.0437\) for \(m=1\) and \(<-.2181\) for \(m=2\).
The omitted terms add at most \(10\sum_{j>640}j^2(1.08)^{-j}<2.18\cdot10^{-14}\).
Since \(z_m^j\le z_m\) for \(j\ge1\), the corresponding sum for the coefficients \(l_jz_m^j\) is at most \(z_m\) times the sum for \(l_j\).
The change from the predictor to the solution costs at most \(10^{-15}\sum_{j\ge1}j^2(.99942)^j<.000011\), by Cauchy's estimate on the unit disk.
So the coefficient inequality of Proposition~\ref{pr:bentfold} holds strictly.
In particular every critical point in the bracket is a strict simple maximum of \(\Xi_m\) on the real axis, so there is only one.
Proposition~\ref{pr:bentfold} gives the radius and the square-root singularity for \(Y\).

For \(X\) write \(X=\mathcal A\hat\zeta\) with \(\mathcal A=3\pi^2\hat\tau\omega^{2m+2}/(128\cdot16^m)\), by \eqref{eq:gaugereadouts}.
On each bracket one has \((\mathcal A_0\hat\zeta_0)'<-.66\), \(|\mathcal A_0|<1\), \(|\mathcal A_0'|<4\) and \(|\hat\zeta_0|,|\hat\zeta_0'|<1\) at the predictor.
The shape estimates give \(\|\mathcal A-\mathcal A_0\|<10^{-12}\) on the unit disk, and \(\|\hat\zeta-\hat\zeta_0\|\le2\cdot10^{-5}\).
The derivative errors on the brackets are at most these bounds divided by \(.00058\).
So the derivative of \(X\) on the brackets differs from that of the predictor, near \(-1.1870\) for \(m=1\) and \(-.66841\) for \(m=2\), by less than \(.036\).
The marked eigenvalue therefore does not cancel the fold, and the spectral part of Proposition~\ref{pr:bentfold} gives the radius and the square-root singularity for \(X\).
This uses the motion of the multiplier at fixed \(t\).
The physical parameter of period three is \(4^{-3}=.015625\), inside the disk of convergence.
This proves part~(1) of Theorem~\ref{th:smallperiods}.

\emph{Period two: the real segment.}
For \(m=0\) the shape data and bend are those for \(m=1\).
The spectral defect and the outgoing block satisfy the same bounds, and the spectral tuple has norm below \(7.27\) on the unit circle and \(9.21\) on \(|z|=1.08\).
For the finite spectral inverse, the candidate norms are below \(13.59\) at the nodes and the discarded part of the interpolation is below \(7\cdot10^{-14}\).
Lemma~\ref{le:mesh} gives \(\|A\|<16\).
The same degree-\(605\) product estimate gives \(\|AD_f-I\|<.002\), and hence \(\|D_f^{-1}\|<17\).
The coefficient margin of the spectral predictor excludes zeros of \(\hat\zeta_0\) on the disk.
The boundary estimate \(|\hat\zeta_0|^2>.09718\) and the minimum principle give \(|\hat\zeta_0|>.31\) on the disk at the predictor.
The spectral multiplication inverse therefore has norm below
\[
 \frac{1+2.2/.61}{.31}+\frac1{.61}<17 .
\]
The triangular bound is at most \(17(1+17\cdot1.3)<540\).
The same \(.00066\) tail correction gives the full inverse bound \(850\), so the spectral contraction applies as above.
Now \(\Xi_0=a\hat\tau\omega\), and at the predictor \(\Xi_{0,0}=p_0/q_0\) with polynomials \(p_0\) and \(q_0=1+b-bz\).
The error in \(\Xi_0\) is below \(5\cdot10^{-15}\), as above.
On \([0,.99]\) the numerator of \(\Xi_{0,0}'\) exceeds \(1.07\) at \(200\) interval evaluations, and \(\Xi_{0,0}(.99)>1.014\).
Cauchy's estimate bounds the error in the derivative by \(5\cdot10^{-13}\).
The predictors have real coefficients, so by uniqueness in the balls above the solutions are real on the real axis.
So \(\Xi_0\) is a local coordinate at \(z=0\), its real inverse continues along \([0,1]\) in \(t\), and the readouts continue along the segment \(0\le\varrho\le1/16\).
This proves the last assertion of part~(2) of Theorem~\ref{th:smallperiods}.

\emph{A split form and local folds at period two.}
The disk construction above does not reach the nearest singularities of the readouts at period two, which are not real.
We first locate them for a split form of the equations.
On the slice \(m=0\) one has \(t=s\).
We keep the scale \(a\) free, put \(\rho=1/\omega\), so that \(s=\tau/\rho\) by \eqref{eq:invchart}, and represent the inverse profile on two disks.
Let \(\Omega_+=\{|w-c_+|\le r_+\}\) and \(\Omega_-=\{|y-c_-|\le r_-\}\), with \(c_+=.831-.164\mathrm i\), \(r_+=.491\), \(c_-=-.293-.477\mathrm i\) and \(r_-=1.221\).
On \(\Omega_+\) write \(U=(1-w)/V\) and \(\mathsf P_+(w)=1+(w-1)E(w)\).
On \(\Omega_-\) write \(U=\sigma^2\), with the map \(\mathsf P_-\) and the Koenigs coordinate \(\mathcal K\).
For a function \(F\) put \([F]_c(z)=(F(z)-F(c))/(z-c)\), with its removable value at \(c\).
The split system consists of the five function rows
\begin{equation}\label{eq:splitsys}
\begin{gathered}
 EV-qV(\mathsf P_+),\qquad \mathsf P_-+q\sigma^2V(\mathsf P_-)-1,\qquad -E[\mathcal K]_{-1}(-\mathsf P_+)-a\tau[\mathcal K]_a(aw),\\
 \mathcal K(-\mathsf P_-)-\tau\mathcal K(ay),\qquad \mathcal K(\sigma)-\rho\mathcal K,
\end{gathered}
\end{equation}
the first and third on \(\Omega_+\) and the others on \(\Omega_-\), and the three scalar rows \(\sigma(\beta)=\beta\), \(\mathcal K'(\beta)=1\) and \(\mathcal K(-1)=\tau\mathcal K(a)\).
The unknowns are \(V,E\) on \(\Omega_+\), \(\sigma,\mathsf P_-,\mathcal K\) on \(\Omega_-\), and \(\beta,\tau,\rho\).
The first two rows are obtained from \(U(\mathsf P)=qU\), with \(q=a^2\), in \eqref{eq:invchart}.
On \(\Omega_+\) cancel \(1-w\) and clear \(V(w)V(\mathsf P_+(w))\).
On \(\Omega_-\) clear \(V(\mathsf P_-(y))\) and multiply by \(-1\).
The third row is the identity \(\mathcal K(-\mathsf P_+)=\tau\mathcal K(aw)\) minus its value at \(w=1\), divided by \(w-1\), and the fourth is the same identity on \(\Omega_-\).
The last row is the Koenigs equation, and at a solution \(\sigma(\beta)=\beta\) and \(\rho\ne1\) force \(\mathcal K(\beta)=0\).
At fixed \(s\) put \(u=\dot a/a\) and \(\dot\tau=s\dot\rho\).
The fixed-slice eigenvalue problem differentiates the rows of \eqref{eq:splitsys} and multiplies by \(\zeta\) the two explicit output terms \(E\dot V\) and \(2q\sigma V(\mathsf P_-)\dot\sigma\) of the first two rows.
These are the two inverse forms of the output profile equation \eqref{eq:Uout}, and all other occurrences of the variations are input variations.
We normalize \(u=1\).

\begin{proposition}\label{pr:localfold}
Let \(a_c=.612446284766661-.267121142507579\mathrm i\).
For \(|a-a_c|\le10^{-11}\) the split system \eqref{eq:splitsys} has a solution, holomorphic in \(a\), near the base data described in the proof.
On it \(s=\tau/\rho\) has exactly one critical point with \(|a-a_c|<2\cdot10^{-13}\), and this critical point is simple, with
\[
 \bigl|s-(-.98465605816340665+.04364912511471135\,\mathrm i)\bigr|<10^{-16},
\]
\[
 \bigl||s|/16-.06160144069823652\bigr|<10^{-16} .
\]
The two disk representations glue to a local inverse profile \(U\) on a connected domain, with \(U(1)=0\), \(U'(1)\ne0\), \(U(\beta)=\beta^2\) and \(U'(\beta)=2\beta\rho\ne0\).
The fixed-slice derivative of this local system has an eigenvalue \(\zeta\), holomorphic in \(a\), near \(1.98262345+1.08695025\mathrm i\), and in particular different from \(1\).
The local readouts \(Y=-\pi s/(8a)\) and \(X=3\pi^2s^2\zeta/128\) have nonzero derivatives in \(a\) at the critical point.
So, as functions of \(s\), both have square-root branch points at the critical value.
Complex conjugation gives a second solution with the conjugate critical value.
\end{proposition}

The proposition concerns the split system near \(a_c\).
That this solution is the continuation of the marked germs is proved below, in the proof of part~(2) of Theorem~\ref{th:smallperiods}.
A fold of \(s\) branches a readout only if that readout does not cancel it, as \(s=z^2\) shows: the readout \(z\) branches, while \(z^2\) is entire in \(s\).
This is why each readout is tested separately.

\begin{proof}
The base data and the predictor are decimal strings, read as exact complex rationals, and are part of the ancillary files.
The first gives one point \(\mathcal X_c\) at \(a_c\), and the second a polynomial predictor \(\bar{\mathcal X}(\vartheta)\) of degree seven in \(\vartheta\), where \(a=a_c+10^{-11}\vartheta\).
Each of the five functions has \(680\) Taylor coefficients, in the normalized variables \((w-c_+)/r_+\) and \((y-c_-)/r_-\), in the order \(V,E,\sigma,\mathsf P_-,\mathcal K\), followed by \(\beta,\tau,\rho\).
We use the sum norm on both disks, as before.
The normalized inputs of the functions are
\[
 \Bigl(\frac{\mathsf P_+-c_+}{r_+},\frac{\mathsf P_--c_+}{r_+},\frac{-\mathsf P_+-c_-}{r_-},\frac{-\mathsf P_--c_-}{r_-},\frac{aw-c_-}{r_-},\frac{ay-c_-}{r_-},\frac{\sigma-c_-}{r_-}\Bigr),
\]
and the endpoint arguments \(-1\), \(a\) and \(\beta\) have normalized moduli below \(.699\), \(.762\) and \(.552\) at the base point.
For a normalized input of norm at most one and an endpoint of modulus \(\mu<1\), the divided difference \([F]_c\) costs at most \(\|F\|/(1-\mu)\), by the formula for monomials.
So the third row is holomorphic on the open input disks.

\emph{The inverse at the base point.}
The seven input norms are below \((.904,.854,.862,.777,\allowbreak.903,.884,.898)\), and below one even at the spatial radius \(1.06\).
The only monomial that can be missing in the computed inputs is the last one of \(\mathsf P_+\), and the last coefficient of \(E\) has modulus below \(3\cdot10^{-127}\), so it costs less than \(10^{-108}\) at radius \(1.06\).
At radius \(1.06\) the five functions have norms below \((2.83,.709,1.207,1.048,10.015)\), and at radius one their derivatives have norms below \((1.101,.589,1.613,.662,30.55)\).
On increments \((\dot V,\dot E,\dot\sigma,\dot{\mathsf P}_-,\dot{\mathcal K})\) the multiplication part of the derivative is
\[
 \bigl(E\dot V+\mathcal E\dot E,\ M\dot\sigma+I\dot{\mathsf P}_-,\ L\dot E,\ N\dot{\mathsf P}_-,\ W\dot\sigma-\rho\dot{\mathcal K}\bigr),
\]
with \(\mathcal E=V-qV'(\mathsf P_+)(w-1)\), \(M=2q\sigma V(\mathsf P_-)\), \(I=1+q\sigma^2V'(\mathsf P_-)\), \(L=-\mathcal K'(-\mathsf P_+)\), \(N=-\mathcal K'(-\mathsf P_-)\) and \(W=\mathcal K'(\sigma)\).
At radius one \(\|\mathcal E\|<2.54\), \(\|I\|<1.5\) and \(\|W\|<1.91\), and the reciprocals of \(E,M,L,N\) have norms below \(4.14\), \(2.63\), \(1.68\) and \(1.41\).
For these a truncated reciprocal is multiplied back, with retained defect below \(10^{-26}\).
At radius \(1.06\) the multipliers have norm below \(32\) and the proposed reciprocals below \(5\), so the missing product terms cost at most \(160(1.06)^{-680}\).
Also \(|\rho|>.085\).
By back substitution the multiplication is invertible on any common high tail, with inverse norm below \(1.41(1+2.63\cdot1.5(1+1.91/.085))<135\).
Let \(P_f\) keep the degrees below \(164\) in the five blocks and the three scalars, let \(Q=1-P_f\), and let \(F_{\mathcal X}\) be the derivative in the unknowns.
For the finite section \(D_f\) a dyadic candidate inverse \(A\) of norm below \(417\) gives \(\|AD_f-I\|<3\cdot10^{-13}\) and \(\|QF_{\mathcal X}P_fA\|<3.20\) through spatial degree \(409\), in ball arithmetic.
At radius \(1.06\) every function column of \(F_{\mathcal X}P_f\) has norm below \(100(1.06)^{164}\), since at most two multipliers act on a monomial and the other compositions and divided differences have arguments of norm below one.
So the outgoing degrees from \(410\) on cost at most \(41700(1.06)^{-246}<.026\) after \(A\), and \(\|QF_{\mathcal X}P_fD_f^{-1}\|<3.3\).
Keeping these columns and only the multiplication on the high tail gives an inverse of norm below \(418+135\cdot3.3<864\).
The omitted parts of the high columns have norm below \(10^{-6}\).
For a monomial of degree \(i\ge164\) they are bounded by \(|q|(.904^i+1.092^2\cdot.854^i)\) in the \(V\) block, by \(.552^i\) in the \(\sigma\) block, and in the \(\mathcal K\) block by
\[
\begin{gathered}
 \frac{.672}{r_-}\frac{.862^i}{.862-.699}+\frac{.669\cdot.085}{r_-}\frac{.903^i}{.903-.762}+.777^i+.085\cdot.884^i\\
 +.898^i+\frac{i\,.552^{i-1}}{r_-}+.699^i+.085\cdot.762^i ,
\end{gathered}
\]
all decreasing for \(i\ge164\).
Hence \(\|F_{\mathcal X}^{-1}\|<900\) at the base point.

\emph{The solution and the critical point.}
On the ball of radius \(.03\) about the base data, in the sum norm including \(a\), the seven input norms stay below one and the three endpoint moduli below \(.70\), \(.79\) and \(.58\).
There \(\|F\|<80\), using the function norms \((2.8,.71,1.13,1.04,7.74)\), \(|a|<.70\) and \(|\tau|,|\rho|<.116\).
The eight coefficients of \(\bar{\mathcal X}-\mathcal X_c\) have masses below
\[
 (8\cdot10^{-39},\ 6\cdot10^{-10},\ 1.9\cdot10^{-20},\ 6.7\cdot10^{-31},\ 2\cdot10^{-40},\ 10^{-43},\ 6\cdot10^{-44},\ 1.1\cdot10^{-43}),
\]
so the predictor stays in the ball for \(|\vartheta|\le10^5\).
At the eighth roots of unity the spatial terms of the defect through degree \(1509\) have norm below \(10^{-38}\), and the rest cost at most \(100(1.06)^{-1510}<6.14\cdot10^{-37}\).
The parameter terms from degree eight cost at most \(80\cdot10^{-40}/(1-10^{-5})\), and the truncation of degree seven is bounded on the disk by eight times its maximum on the nodes, by Fourier inversion.
So the defect is below \(6\cdot10^{-36}\) for \(|\vartheta|\le1\).
The Newton map with the base inverse on the ball of radius \(10^{-32}\) about the predictor has displacement below \(5.4\cdot10^{-33}\).
The derivative varies there by at most \(4\cdot80\cdot6.2\cdot10^{-10}/(.03-6.2\cdot10^{-10})^2\) from the base point, by Cauchy's estimate in two variables, so the Lipschitz constant is below \(.20\).
This gives the solution, within \(10^{-32}\) of the predictor.

Let \(\bar s=\bar\tau/\bar\rho\) at the predictor.
On the unit disk in \(\vartheta\), \(|s-\bar s|<3\cdot10^{-31}\).
On \(|\vartheta|=10^5\) the predictor ratio is bounded by \(2\), and its first two nonconstant coefficients have moduli below \(3.7\cdot10^{-24}\) and in \([1.55\cdot10^{-22},1.58\cdot10^{-22}]\).
The terms of \(\bar s'\) coming from degrees \(3\) to \(15\) cost below \(2.4\cdot10^{-32}\) on the unit disk, and the higher ones less than \(10^{-76}\).
On \(|\vartheta|=.02\) the linear term of \(\bar s'\) therefore exceeds the sum of all the other terms and of the correction \(3\cdot10^{-31}/.98\), with slack above \(2.6\cdot10^{-24}\).
By Rouch\'e's theorem \(s'\) has exactly one zero in \(|\vartheta|<.02\), and it is simple.
The same estimates give the stated values from the constant term.
Since \(a,s\ne0\) and \(s'=0\) there, \(\partial_aY=\pi s/(8a^2)\ne0\).

\emph{Gluing.}
At the base point the constant coefficients of \(V\), \(\sigma\) and \(E\) exceed the rest of their norms by more than \(.63\), \(.18\) and \(.044\).
The solution differs from the base data by less than \(6.1\cdot10^{-10}\), so these functions do not vanish, and \(U=(1-w)/V\) on \(\Omega_+\) and \(U=\sigma^2\) on \(\Omega_-\) are defined.
At \(y=.50-.20\mathrm i\) both normalized arguments have modulus below \(.69\).
The base values of \(\mathsf P_+(y)\) and \(\mathsf P_-(y)\) agree within \(10^{-38}\), the normalized argument \((-\mathsf P_-(y)-c_-)/r_-\) has modulus below \(.586\), and the normalized derivative of the base \(\mathcal K\) there has modulus above \(1.02\).
The base \(\mathcal K''\) has norm below \(205\) in normalized coordinates, so on the disk of radius \(.001\) about that argument the derivative of the actual \(\mathcal K\) differs from this base value by less than \(.21\), using \(\max_jj(.59)^{j-1}<2\) for the correction.
So \(\mathcal K\) is injective on that disk.
Both actual normalized arguments lie in it, and \(\mathcal K(-\mathsf P_+)=\tau\mathcal K(ay)=\mathcal K(-\mathsf P_-)\) there, also on a neighborhood of the chosen \(y\).
So \(\mathsf P_+=\mathsf P_-\) near that point, and on the connected overlap \(\Omega_+\cap\Omega_-\) by the identity theorem.
The first two rows give \(U(\mathsf P_\pm)=qU\) on the respective disks, and \(q\ne0\), so the two expressions for \(U\) agree on the overlap.
This is a local inverse profile with \(U(1)=0\), \(U'(1)\ne0\) and \(U(\beta)=\beta^2\).
Since \(\sigma(\beta)=\beta\) and \(\rho\ne1\), \(\mathcal K(\beta)=0\), and then \(\mathcal K'(\beta)=1\) gives \(\sigma'(\beta)=\rho\) and \(U'(\beta)=2\beta\rho\ne0\).
This also fixes the branch of the square root.

The solution is a fixed point of a local inverse return.
Indeed the simple fixed point \(\beta\) of \(\sigma\) determines \(\rho\) and the normalized linearizer.
The strict inclusion of \(\sigma(\Omega_-)\) in a disk about \(\beta\) brings every point into a small Koenigs neighborhood after finitely many iterates, by Schwarz's lemma in a disk chart centered at \(\beta\).
The scalar row \(\mathcal K(-1)=\tau\mathcal K(a)\) determines \(a\) at fixed \(s\), since \(-\tau\mathcal K'(a)\ne0\).
The multipliers \(L,N\) let the third and fourth rows determine \(\mathsf P_\pm\) locally, and the nonvanishing \(E,\sigma\) let the first two rows determine the output profile.
So the fixed-slice derivative of this local return is the linearization described before the proposition.

\emph{The eigenvalue.}
Let \(\mathcal Z=(\dot V,\dot E,\dot\sigma,\dot{\mathsf P}_-,\dot{\mathcal K},\dot\beta,u,\dot\rho,\zeta)\) and
\[
 \mathcal G(\mathcal Z)=\Bigl(DF\,[au,\dot V,\dot E,\dot\sigma,\dot{\mathsf P}_-,\dot{\mathcal K},\dot\beta,s\dot\rho,\dot\rho]+(\zeta-1)\bigl(E\dot V,M\dot\sigma,0,\dots,0\bigr),\ u-1\Bigr),
\]
where \(DF\) includes the derivative in \(a\).
This is the fixed-slice system described before the proposition.
The base data \(\mathcal Z_c\) and the predictor \(\bar{\mathcal Z}\) are exact decimal data of the ancillary files, with \(420\) terms per function and the four scalars last, and the predictor has degree four in \(\vartheta\).
The derivative \(\mathcal G_{\mathcal Z}\) at the base is inverted as \(F_{\mathcal X}\) was, with these changes.
In the multiplication part \(E\) and \(M\) become \(\zeta E\) and \(\zeta M\), and the bound \(135\) persists since \(|\zeta|>2\).
The \(\dot\rho\) column includes \(s\) times the \(\tau\) column, the \(u\) column is \(a\partial_aF\), and the \(\zeta\) column is \((E\dot V,M\dot\sigma,0,\dots,0)\) at \(\mathcal Z_c\).
The candidate has norm below \(377\), the defect is below \(3\cdot10^{-13}\), and the outgoing norm is below \(3.20\) through degree \(429\).
The five spectral functions have norm below \(15\) at radius \(1.06\), and the column bound holds with \(1000\) in place of \(100\), by \(\|\mathcal K'\|<30.55\).
This adds at most \(377000(1.06)^{-266}<.071\), and the same triangular inversion gives \(\|\mathcal G_{\mathcal Z}^{-1}\|<900\).

The five coefficients of \(\bar{\mathcal Z}-\mathcal Z_c\) have masses below \((3\cdot10^{-26},1.24\cdot10^{-9},7.9\cdot10^{-20},6.5\cdot10^{-30},3.3\cdot10^{-34})\).
For \(|\vartheta|\le10^5\) they keep \(\|\mathcal Z\|<16\), the shape stays within \(.01\) of its base data, and \(|s|<1.3\).
For \(|\zeta|\le3\) the part of \(\mathcal G\) linear in the first eight variables has norm below \(5300\), by Cauchy's estimate \(80/.02\) for \(DF\) on the ball of radius \(.03\), the bound \(1.3\) for the direction map and the bound \(4\) for \(E\) and \(M\).
So \(\|\mathcal G\|<10^5\) there.
At the five roots of unity the five shape functions and the five spectral functions each have total norm below \(16\) at radius \(1.06\), with inputs below \(.993\).
Along the direction used in \(DF\), a complex step of modulus at most \(10^{-6}\) changes each input by less than \(.0001\), and the shape defect stays below \(100\) at radius \(1.06\).
So \(\mathcal G\) at the nodes has spatial norm below \(2\cdot10^8\) at radius \(1.06\), and its spatial terms from degree \(1140\) cost below \(2.84\cdot10^{-21}\) at radius one.
For the retained terms we use a forward difference with step \(10^{-29}\) in the direction, with \(s\) fixed, and the computed norms are below \(8\cdot10^{-26}\) at each node.
Since \(1.3\cdot16\cdot.0005<.02\), Cauchy's estimate on the step radius \(.0005\) bounds the error of replacing the difference by the derivative by \(80\cdot10^{-29}/(.0005^2(1-10^{-29}/.0005))<3.3\cdot10^{-21}\).
The parameter terms from degree five cost at most \(10^5\cdot10^{-25}/(1-10^{-5})\), and Fourier inversion on the five nodes gives \(\|\mathcal G(\bar{\mathcal Z})\|<10^{-18}\) for \(|\vartheta|\le1\).
The shape correction of size \(10^{-32}\) raises this to at most \(1.1\cdot10^{-18}\), since the spectral operator varies by at most \(5300\,l/(.01-l)\) for a shape change \(l\).
On the ball of radius \(2\cdot10^{-15}\) about the spectral predictor the derivative differs from that at the base by less than \(5300(6.2\cdot10^{-10})/(.01-6.2\cdot10^{-10})+8(1.3\cdot10^{-9})<.00034\).
So the Newton map with the base inverse has displacement below \(10^{-15}\) and Lipschitz constant below \(.31\) there, which gives a spectral solution holomorphic in \(\vartheta\).

The spectral variations glue across the overlap.
Differentiating \(\mathcal K(-\mathsf P_\pm)=\tau\mathcal K(ay)\) at the comparison point, where \(\mathcal K'\ne0\), shows that the two variations of \(\mathsf P\) agree near it, and then the variations of \(U\) given by the first two rows agree.
Since \(\zeta\ne0\), the input variations agree.
They do not vanish identically.
Otherwise the fixed point, the multiplier and the normalized linearizer would not vary, by local uniqueness, and the row at \(1\) would force \(u=0\), since \(|\mathcal K'(a)|>5.62\) at the base.
This contradicts \(u=1\).
The reciprocal bounds for \(L\) and \(N\) persist under the correction, by the bound on \(\mathcal K''\) and the strict input margins, so these differentiations are legitimate on the disks.

Finally, the coefficient of \(\vartheta\) in \(\bar\zeta\) has modulus above \(5\cdot10^{-11}\).
On \(|\vartheta|\le.02\) the higher terms of \(\bar\zeta'\) cost below \(10^{-19}\), and the correction adds at most \(2\cdot10^{-15}/.98\).
So \(\zeta'\ne0\) at the critical point.
Since \(s'=0\) there, the derivative of \(X=3\pi^2s^2\zeta/128\) is \(3\pi^2s^2\zeta'/128\ne0\).
The eigenvalue lies near \(1.98262345+1.08695025\mathrm i\), separated from \(1\).
Conjugating all data gives a solution of the same equations on the conjugate disks, with the conjugate critical value.
\end{proof}

\emph{Period two: the nearest singularities.}
We now prove the first assertions of part~(2) of Theorem~\ref{th:smallperiods}.
The plan is as follows.
We choose a new parameter \(z\) on a closed disk and a real polynomial \(a=A(z)\) whose image covers the free scales that matter.
On a pair of spatial disks that move with \(z\) we write the split system of Proposition~\ref{pr:localfold} and its spectral system, with every division by \(a\) and by \(w-1\) removed.
A right inverse of the derivative of each system on the whole parameter disk follows from estimates on the boundary circle alone.
The frozen Newton map then gives the marked shape and the marked eigenvector as holomorphic functions on the disk.
At the zero of \(A\) this solution is the marked germ, and at the preimage of \(a_c\) it is the solution of Proposition~\ref{pr:localfold}.
Finally an argument-principle count on one circle of the parameter disk shows that the value \(s=s_f\) is the first obstruction.
The finite inequalities used are collected in Computer-assisted Proposition~\ref{pr:ptcert} at the end of this appendix.

\emph{The chart.}
Let \(z\) range over \(|z|\le1.001\).
Let \(A\), \(\gamma_\pm\), \(\log r_\pm\) be real polynomials in \(z\), and put \(a=A(z)\), \(q=a^2\).
The positive and negative disks are
\[
 \Omega_+(z)=\{w=\gamma_+(z)+r_+(z)\xi:\ |\xi|\le1\},\qquad \Omega_-(z)=\{y=1-(\gamma_-(z)+r_-(z)\xi)^2:\ |\xi|\le1\},
\]
with \(\Re\gamma_->|r_-|\) and the principal square root in the second chart.
We write every function on \(\Omega_\pm\) in the normalized variable \(\xi\), and call \(\xi\) its normalized coordinate.
The unknowns of the shape system are functions \(V,E\) on \(\Omega_+\), functions \(\sigma,B,\mathcal K\) on \(\Omega_-\), and scalars \(\beta,\hat\tau,\rho\).
Put \(\mathsf P_+=1+q(w-1)E\), \(\mathsf P_-=1-qB\) and \(\tau=a\hat\tau\).
The shape system \(F=0\) consists of the five function rows
\begin{equation}\label{eq:ptshape}
\begin{gathered}
 EV-V(\mathsf P_+),\qquad B-\sigma^2V(\mathsf P_-),\qquad E[\mathcal K]_{-1}(-\mathsf P_+)+\hat\tau[\mathcal K]_a(aw),\\
 B[\mathcal K]_{-1}(-\mathsf P_-)-\hat\tau(y-1)[\mathcal K]_a(ay),\qquad \mathcal K(\sigma)-\rho\mathcal K,
\end{gathered}
\end{equation}
the first and third on \(\Omega_+\) and the others on \(\Omega_-\), and the three scalar rows
\[
 \sigma(\beta)-\beta,\qquad \mathcal K'(\beta)-1,\qquad \mathcal K(-1)-a\hat\tau\,\mathcal K(a).
\]
For \(a\ne0\) these are the rows of \eqref{eq:splitsys} divided by \(q\) or \(-q\), with \(E\) there equal to \(qE\) here and \(\mathsf P_-=1-qB\).
Indeed \(\mathcal K(-\mathsf P_-)-\mathcal K(-1)=qB[\mathcal K]_{-1}(-\mathsf P_-)\), and \(\tau\mathcal K(ay)-\tau\mathcal K(a)=q\hat\tau(y-1)[\mathcal K]_a(ay)\), so the fourth row of \eqref{eq:splitsys} minus the last scalar row is \(q\) times the fourth row here.
All removable values are built into \eqref{eq:ptshape}, and the system is holomorphic in \(z\) also at the zeros of \(A\).

For the spectral system we use the tuple \(Z=(v,e,H,b,j;\dot\beta,\dot\rho,\ell)\), where \((v,e,H,b,j)=(\dot V,q\dot E,\dot\sigma,q\dot B,\dot{\mathcal K})\) and \(\ell=q\zeta\).
Variations are taken at fixed \(s\), with the disks held fixed, and normalized by \(q\dot a/a=1\).
In the first four rows we take \(q\) times the differential, with \(q\dot a=a\), \(q\dot q=2q\) and \(q\dot{\hat\tau}=\hat\tau(q\dot\rho/\rho-1)\).
In the two explicit output terms \(Eq\dot V\) and \(-2\sigma V(\mathsf P_-)q\dot\sigma\) of the first two rows we replace \(q\dot V,q\dot\sigma\) by \(\ell v,\ell H\).
The last four rows are differentiated without scaling, with \(\dot\tau=a\hat\tau\dot\rho/\rho\), so that the last scalar row becomes \(j(-1)-a\hat\tau j(a)-a\hat\tau(\dot\rho/\rho)\mathcal K(a)-\hat\tau\mathcal K'(a)\).
We call this system \(G=0\).
It has no pole at \(a=0\).
For \(a\ne0\) it is the fixed-slice eigenvalue problem of Proposition~\ref{pr:localfold}, with the eigenvector rescaled.
The readouts are
\begin{equation}\label{eq:ptreadouts}
 S=\frac{A\hat\tau}\rho,\qquad Y=-\frac{\pi\hat\tau}{8\rho},\qquad X=\frac{3\pi^2}{128}\Bigl(\frac{\hat\tau}\rho\Bigr)^2\ell .
\end{equation}
For \(a\ne0\) one has \(S=\tau/\rho=s\), and \(Y=-\pi s/(8a)\) and \(X=3\pi^2s^2\zeta/128\) are the readouts of Proposition~\ref{pr:localfold}.

\emph{The marking at scale zero.}
Let \(A(z_*)=0\), and suppose that \(F=0\) at \(z_*\), with \(V,E,\sigma,\rho,\mathcal K'\) nonzero where they are evaluated and \(|\rho|<1\).
At \(a=0\) the third row makes \(E\) constant, the first row at \(w=1\) gives \(E=1\), and then \(V\) is constant.
The third row gives \(E=-\hat\tau\mathcal K'(0)/\mathcal K'(-1)\), so \(-\hat\tau\mathcal K'(0)/\mathcal K'(-1)=1\), and the fourth row then gives \(B=1-y\), so \(\sigma\) is a nonzero constant times \(\sqrt{1-y}\) and is injective.
Since \(\mathcal K(-1)=\mathcal K(\beta)=0\), the iterates of \(-1\) under \(\sigma\) are zeros of \(\mathcal K\).
The map \(\sigma\) sends the negative disk strictly inside itself, so by the Schwarz lemma in a disk chart centered at its fixed point these iterates converge to \(\beta\).
Since \(\mathcal K'(\beta)=1\), the zero \(\beta\) is isolated, so \(\sigma^{\circ n}(-1)=\beta\) for large \(n\), and since \(\sigma\) is injective and fixes \(\beta\), this gives \(\beta=-1\).
Thus \(\sigma=-\sqrt{(1-y)/2}\), \(V=2\), \(\rho=1/4\), \(\mathcal K\) is the normalized Koenigs coordinate of the Chebyshev inverse branch, \(\mathcal K'(0)=\pi/2\) and \(\hat\tau=-2/\pi\).
At \(a=0\) the first four spectral rows read \(2e+\ell v=0\), \(b-4\sigma\ell H=0\), \(e+1=0\) and \(b+(1-y)=0\).
The last scalar row gives \(j(-1)=-1\), and the Koenigs row at \(-1\) gives \(H(-1)=3/4\).
Hence \(\ell=2/3\) and \(X=Y=1\) at \(z_*\).

These limiting data are those of the marked germ.
The marked branch of \eqref{eq:chebsys} at \(p=2\) is the unique solution in a ball about the Chebyshev data, by the implicit function theorem (Section~\ref{su:quadslice}).
Suppose the two disks at \(z_*\) cover a neighborhood of \([-1,1]\) in the profile variable, with overlapping real interiors and with \(1\) in the positive disk.
Then for small \(a\) the functions \(U=(1-w)/V\) on \(\Omega_+\) and \(U=\sigma^2\) on \(\Omega_-\) agree on the overlap, because \(\mathcal K(-\mathsf P_+)=\tau\mathcal K(ay)=\mathcal K(-\mathsf P_-)\) there with \(\mathcal K'(-1)\ne0\), and \(U(\mathsf P_\pm)=qU\).
They define one analytic function near \([-1,1]\), close to \(U_0=(1-y)/2\), whose derivative does not vanish.
So \(x^2=U(y)\) has an analytic inverse \(f\) near \([0,1]\), uniformly close to \(1-2x^2\), and \(\varphi(x)=f(x^2)\) solves \eqref{eq:chebsys} at \(s=\tau/\rho\), by \eqref{eq:invchart} and the converse stated after it.
For small \(a\) it lies in the uniqueness ball, so it is the marked branch.
The spectral solution gives, through \eqref{eq:Uout}, a nonzero variation of the profile, which is an eigenvector of the fixed-slice derivative with eigenvalue \(\zeta=\ell/q\).
As \(a\to0\) one has \(q\zeta\to2/3\), so \(s^2\zeta\) tends to the large eigenvalue \(\kappa\) of the rescaled fixed-slice derivative, whose other eigenvalues lie in a disk of radius \(O(|s|)\) about \(0\) (Section~\ref{su:quadslice}).
So this is the marked eigenvalue.
So near \(z_*\) the readouts \eqref{eq:ptreadouts} are the marked readouts \(X\) and \(Y\), composed with \(z\mapsto s=S(z)\).

\emph{Identification at the split solution.}
Let \(z_c\) be a preimage of \(a_c\) under \(A\), and let \((V_l,E_l,\sigma_l,\mathsf P_{-,l},\mathcal K_l;\beta_l,\tau_l,\rho_l)\) be the solution of Proposition~\ref{pr:localfold} at \(a_c\), on its disks \(\Omega_{\pm,l}\).
Suppose \(\Omega_+(z_c)\) lies inside \(\Omega_{+,l}\).
On the positive disk take the restrictions of \(V_l\) and \(E_l/q\).
On the whole negative disk solve the scalar equation \(\mathcal K_l(-p)=\tau_l\mathcal K_l(ay)\) for \(p\) near \(\hat{\mathsf P}_-\), and put
\[
 B_*=\frac{1-p}q,\qquad \sigma_*^2=\frac{B_*}{V_l(p)},\qquad \mathcal K_*=\frac{\mathcal K_l(\sigma_*)}{\rho_l},
\]
near the predicted \(\hat B\), \(\hat\sigma\) and \(\hat{\mathcal K}\).
For a center \(p_0\) and a radius \(b>0\) with the indicated arguments in the local domains, the inequality
\[
 |\mathcal K_l(-p_0)-\tau_l\mathcal K_l(ay)|+\tfrac12b^2\sup|\mathcal K_l''|<b\,|\mathcal K_l'(-p_0)|
\]
gives a unique simple root \(p\) in the disk of radius \(b\) about \(p_0\), holomorphic in \(y\), by Rouch\'e's theorem.
The inequality \(|\sigma_0^2-B_*/V_l(p)|+b_\sigma^2<2|\sigma_0|b_\sigma\) does the same for \(\sigma_*\).
If at one common point of the two negative disks the local \(\mathsf P_{-,l}\) and \(\sigma_l\) lie in these root disks, the new functions agree with the local ones on an open set.
The intersection of the two negative disks is connected: in the square-root coordinate each is the image of a disk under a principal square root, which is convex.
So \(B_*,\sigma_*,\mathcal K_*\) agree with the local functions on the whole intersection.
If moreover the arguments \(-\mathsf P_{+,l}\), \(aw\), \(ay\), \(-1\), \(a\) and \(\beta_l\) lie in that intersection and \(\mathsf P_{+,l}\) maps into the new positive disk, the reconstructed tuple solves the global system \(F=0\) at \(z_c\) exactly.
If its distance from the global solution is less than a uniqueness radius of the global derivative, the two coincide at \(z_c\).
All margins persist near \(z_c\), so the global solution equals the split solution as germs there.
For the eigenvector, extend the normalized eigenvector of Proposition~\ref{pr:localfold}, rescaled to \(q\dot a/a=1\), by the same three eliminations.
This gives an exact solution of the global spectral equations with the local eigenvalue \(\ell_l=q\zeta_l\).
If \(D_g\) is the spectral derivative at the global solution and \(J_0\) is the operator on vector increments formed by the two explicit output terms \(Ev\) and \(-2\sigma V(\mathsf P_-)H\), subtraction gives \((D_g+(\ell_l-\ell_g)J_0)\Delta=0\) for the difference \(\Delta\) of the two normalized eigenvectors.
So \(|\ell_l-\ell_g|\,\|D_g^{-1}J_0\|<1\) forces \(\Delta=0\) and \(\ell_l=\ell_g\).

\emph{The contour.}
The following lemma turns the solution on the parameter disk into the radius statement.

\begin{lemma}\label{le:ptcontour}
Suppose the readouts \eqref{eq:ptreadouts} are holomorphic on a neighborhood of \(|z|\le1.001\), equal to the marked readouts near the simple zero \(z_*\) of \(A\), and equal to the split solution near a point \(z_f\) with \(A(z_f)=a_f\), where \(a_f\) is the critical point of Proposition~\ref{pr:localfold} with \(\Im s_f>0\).
Suppose \(S\) has exactly one zero \(z_*\) in \(|z|\le1.001\), which is simple and satisfies \(|z_*|<|z_f|\), and that on the circle \(|z|=|z_f|\) the function \(|S|^2\) attains its minimum only at \(z_f\) and \(\bar z_f\), with strictly positive second derivative in the angle there.
Then the Taylor radii in \(s\) of \(X\) and \(Y\) equal \(|s_f|\), and each has exactly two singularities on its circle of convergence, at \(s_f\) and \(\overline{s_f}\), both square-root singularities.
\end{lemma}

\begin{proof}
The readouts are real on the real axis, so \(z_f\) and \(\bar z_f\) play symmetric roles.
On \(|z|=|z_f|\) the value \(S\) has modulus at least \(|s_f|\), with equality only at \(z_f,\bar z_f\).
For \(|s|<|s_f|\) the argument principle on this circle counts the preimages of \(s\) inside.
The count equals the number of zeros of \(S\) in \(|z|<|z_f|\), which is one since \(|z_*|<|z_f|\), and the preimage is simple.
So \(s\mapsto z(s)\) is holomorphic on \(|s|<|s_f|\), and \(Y(z(s))\) and \(X(z(s))\) continue the marked germs there.
At every other point of \(|s|=|s_f|\) the same count holds in a neighborhood, so both readouts extend across it.
At \(z_f\) one has \(S'(z_f)=0\), and the angular second derivative of \(|S|^2\) equals \(-2\Re(z_f^2S''(z_f)\overline{s_f})>0\), so \(S''(z_f)\ne0\) and the critical point is simple.
The Laplacian of \(|S|^2\) at \(z_f\) is \(4|S'(z_f)|^2=0\), so the radial second derivative is negative.
Hence the radial segment just inside \(z_f\) maps into the disk \(|s|<|s_f|\), and the inverse \(z(s)\) reaches \(z_f\) along its image.
There \(z(s)\) has a square-root singularity.
By Proposition~\ref{pr:localfold} and the identity theorem near \(z_f\), both readouts have nonzero derivatives in \(z\) at \(z_f\), since \(A'(z_f)\ne0\) and the readouts have nonzero \(a\)-derivatives there.
So neither readout cancels the fold, and each has a square-root singularity at \(s_f\).
\end{proof}

\emph{The linear problem.}
We now reduce both derivatives to one operator of the form identity minus compact on a fixed Hilbert space.
Write \(x=(v,e,H,b,j)\) for the five function increments and \(t\) for the three scalar increments.
Put \((\lambda_0,\nu_0)=(1,1)\) for the shape derivative \(D_XF\), and \((\lambda_0,\nu_0)=(\ell,q)\) for the spectral derivative \(D_ZG\) at frozen shape.
With \(V_\pm=V(\mathsf P_\pm)\), both derivatives have the form \(D(x,t)=(Mx+N(v,j)+D_{\rm col}t,\ Cx+Jt)\), where
\[
 Mx=\begin{pmatrix}
 \lambda_0Ev+(V-q(w-1)V'(\mathsf P_+))e\\
 -2\lambda_0\sigma V_-H+(1+q\sigma^2V'(\mathsf P_-))b\\
 \mathcal K'(-\mathsf P_+)e\\ \mathcal K'(-\mathsf P_-)b\\ \mathcal K'(\sigma)H-\rho j
 \end{pmatrix},
\]
\[
 N(v,j)=\begin{pmatrix}
 -\nu_0v(\mathsf P_+)\\ -\nu_0\sigma^2v(\mathsf P_-)\\
 \nu_0\bigl(E[j]_{-1}(-\mathsf P_+)+\hat\tau[j]_a(aw)\bigr)\\
 \nu_0\bigl(B[j]_{-1}(-\mathsf P_-)-\hat\tau(y-1)[j]_a(ay)\bigr)\\
 j(\sigma)
 \end{pmatrix},
\]
the columns \(D_{\rm col}\) and the block \(J\) come from the three scalar unknowns, and \(Cx=(H(\beta),j'(\beta),j(-1)-a\hat\tau j(a))\).
The multiplication \(M\) is lower triangular after ordering the increments as \(e,b,v,H,j\), with pivots \(\mathcal K'(-\mathsf P_+)\), \(\mathcal K'(-\mathsf P_-)\), \(\lambda_0E\), \(-2\lambda_0\sigma V_-\) and \(-\rho\).
Let \(\mathcal H=H^2_+\oplus H^2_-\oplus\C^3\), where \(H^2_\pm\) is the Hardy space of the unit disk in the normalized coordinate of \(\Omega_\pm\), the first carrying \(v\) and the second \(j\).
Write \(R_2x=(v,j)\), let \(C_H\) be the first scalar row of \(C\), acting on \(H\), and let \(C_K\) be its last two rows, acting on \(j\).
Define
\[
 \mathcal U(\alpha,t)=-M^{-1}(N\alpha+D_{\rm col}t),\qquad T(\alpha,t)=\bigl(R_2\,\mathcal U(\alpha,t),\ -C_H\,\mathcal U(\alpha,t)-C_K\alpha+(I-J)t\bigr).
\]
Then for data \((f,g)\) the equation \(D(x,t)=(f,g)\) is equivalent to
\begin{equation}\label{eq:ptsolve}
 (I-T)y=b_0,\qquad b_0=(R_2M^{-1}f,\ g-C_HM^{-1}f),\qquad x=M^{-1}f+\mathcal Uy,\qquad t=y_{\rm scal},
\end{equation}
by substitution.
If all arguments of the input functions in \(N\) and \(C\) lie strictly inside the unit disks of the normalized coordinates, then \(\mathcal U\) is compact from \(\mathcal H\) into the disk algebras, and \(T\) is compact on \(\mathcal H\).
Indeed evaluation of a unit vector of \(H^2\) at \(|u|<1\) costs at most \((1-|u|^2)^{-1/2}\), and its part of degree at least \(n\) costs at most \(|u|^n(1-|u|^2)^{-1/2}\).
The divided differences are controlled in the same way, through the monomial formula.
All these maps are holomorphic in \(z\) wherever the pivots do not vanish.

For a finite Blaschke product \(B_*(u)=\prod_i(u-b_i)/(1-\bar b_iu)\) the functions
\[
 \psi_i(u)=\frac{\sqrt{1-|b_i|^2}}{1-\bar b_iu}\prod_{j<i}\frac{u-b_j}{1-\bar b_ju}
\]
form an orthonormal basis of \(H^2\ominus B_*H^2\), and every unit vector of \(B_*H^2\) is \(B_*g\) with \(\|g\|_2\le1\).
Its evaluation at \(u\) therefore costs at most \(|B_*(u)|(1-|u|^2)^{-1/2}\), and its derivative at \(u\) costs at most \(|B_*'(u)|(1-|u|^2)^{-1/2}+|B_*(u)|(1+|u|^2)^{1/2}(1-|u|^2)^{-3/2}\).
These bounds come from Cauchy--Schwarz on the power series of \(g\).
We use two such projections in each slot.
Let \(P\) be the orthogonal projection of \(\mathcal H\) onto the span of the three scalar coordinates and of \(H^2\ominus B_PH^2\) in each slot, and let \(P'\le P\) be the same with \(B_{P'}\), where \(B_{P'}\) divides \(B_P\).
The zeros are taken with the multiplicities of Table~\ref{ta:ptzeros}, the same multiplicity at each member of a conjugate pair.
Both multisets are closed under conjugation, so the projections commute with complex conjugation and real coordinates can be used.
The dimensions are \(223\) for \(P\) and \(175\) for \(P'\), including the scalars.

\begin{table}[ht]
\caption{Zeros of the Blaschke products in the normalized coordinates, with multiplicities for \(P\) and for \(P'\)}\label{ta:ptzeros}
\small
\begin{tabular}{llll}
\hline
slot & zero & \(P\) & \(P'\)\\
\hline
\(V\) & \(0\) & 12 & 0\\
 & \(.50\) & 6 & 2\\
 & \(.89\pm.16\mathrm i\) & 14 & 14\\
 & \(.62\pm.43\mathrm i\) & 9 & 9\\
 & \(.34\pm.76\mathrm i\) & 11 & 11\\
 & \(.13\pm.69\mathrm i\) & 7 & 7\\
\(\mathcal K\) & \(0\) & 38 & 6\\
 & \(-.76\) & 12 & 12\\
 & \(-.76\pm.22\mathrm i\) & 11 & 11\\
 & \(.76\) & 14 & 14\\
 & \(.61\pm.42\mathrm i\) & 10 & 10\\
 & \(.12\pm.67\mathrm i\) & 7 & 7\\
\hline
\end{tabular}
\end{table}

The next lemma needs a right inverse only on the range of \(P'\).

\begin{lemma}\label{le:ptinverse}
Let \(T\) be a holomorphic family of compact operators on \(\mathcal H\), defined on a neighborhood of a closed disk, let \(P\) be a finite orthogonal projection with \(Q=I-P\), and let \(P'\le P\) be another.
Let \(\mathcal C:P'\mathcal H\to P\mathcal H\) be holomorphic, and put \(\mathcal E=P'-P(I-T)\mathcal C\) and \(\mathcal O=QT\mathcal C\).
Suppose that on the boundary circle
\[
 \|\mathcal E\|\le e,\qquad \|\mathcal O\|\le o,\qquad \|TQ\|\le k,\qquad \|T(I-P')\|\le k',\qquad \eta=\sqrt{(e+ko)^2+k'^2}<1 .
\]
Then \(I-T\) is invertible at every point of the closed disk, with holomorphic inverse.
If moreover \(\mathcal U\) and \(M\) are as above, the scalar coordinates lie in the range of \(P'\), and on the boundary
\[
\begin{gathered}
 \|M^{-1}\|_\infty\le m,\qquad \|\mathcal UQ\|_{2\to\infty}\le u,\qquad \|\mathcal U(I-P')\|_{2\to\infty}\le v_0,\\
 \max\bigl(\|\mathcal U\mathcal C\|_{2\to\infty},\|\mathcal C_{\rm scal}\|_{2\to\infty}\bigr)\le c_0,
\end{gathered}
\]
with \(m\ge2\), then on the closed disk the inverse of the derivative \(D\) satisfies
\begin{equation}\label{eq:ptDinv}
 \|D^{-1}\|_\infty\le m+\bigl(1+\sqrt3\,m\bigr)\frac{\sqrt{(c_0+uo)^2+v_0^2}}{1-\eta} .
\end{equation}
\end{lemma}

Here \(\|\cdot\|_\infty\) is the maximum of the five uniform norms and the three scalar moduli, \(\|\cdot\|_{2\to\infty}\) is the operator norm from \(\mathcal H\) to this norm, and \(\mathcal C_{\rm scal}\) is the scalar part of \(\mathcal C\).

\begin{proof}
Since \(Q\mathcal C=0\) and \(P\mathcal C=\mathcal C\), one has \((I-T)\mathcal C=P'-\mathcal E-\mathcal O\).
Put \(L=(\mathcal C+\mathcal O)P'+(I-P')\).
Then \((I-T)L=I-W\) with \(W=(\mathcal E+T\mathcal O)P'+T(I-P')\).
Since \(\mathcal O\) takes values in the range of \(Q\), \(\|T\mathcal O\|\le ko\).
The two components \(P'y\) and \((I-P')y\) of an input are orthogonal, so \(\|W\|\le\eta\) by Cauchy--Schwarz.
The four bounds are bounds for holomorphic operator functions, whose norms are subharmonic, so they hold on the closed disk.
Hence \(L(I-W)^{-1}\) is a holomorphic right inverse of \(I-T\).
Since \(I-T\) is Fredholm of index zero, a right inverse is the inverse.
For the second assertion solve \eqref{eq:ptsolve} with \(y=Lp\), \(p=(I-W)^{-1}b_0\), so \(\|p\|\le\|b_0\|/(1-\eta)\).
The pointwise bound gives \(\|M^{-1}f\|_\infty\le m\) for unit data, and \(\|b_0\|\le\sqrt{3m^2+2m+3}\le1+\sqrt3\,m\) since \(m\ge2\).
The scalars lie in the range of \(P'\) and \(\mathcal O\) has no scalar output, so \(t=\mathcal C_{\rm scal}P'p\).
Also \(\mathcal Uy=\mathcal U(\mathcal C+\mathcal O)P'p+\mathcal U(I-P')p\), and \(\mathcal U\mathcal O=(\mathcal UQ)\mathcal O\) has norm at most \(uo\).
Orthogonality of the two components of \(p\) and Cauchy--Schwarz give \eqref{eq:ptDinv}.
\end{proof}

\emph{The nonlinear problem.}
The frozen Newton map, in the form of the Newton--Kantorovich argument, turns the inverse bound into solutions.
Suppose that on the parameter disk the inverse bound \eqref{eq:ptDinv} gives \(\|D^{-1}\|_\infty\le10^{10}\) for both \(D_XF\) and \(D_ZG\) at the predictors, that \(\|F\|<10^{-51}\) and \(\|G\|<10^{-25}\) at the predictors, and that on the shape ball of radius \(10^{-4}\) and the spectral ball of radius one (with \(|\ell|\le3\)) one has \(\|F\|<10^6\) and \(\|G\|<10^{11}\).
Cauchy's estimate in two variables on half radii gives \(\|D^2F\|<2\cdot10^{15}\) on the half shape ball.
On the shape tube of radius \(10^{-40}\) the frozen Newton map has displacement at most \(10^{10}\cdot10^{-51}<10^{-41}\) at the predictor and Lipschitz constant at most \(10^{10}\cdot2\cdot10^{15}\cdot10^{-40}\), so it contracts the tube into itself.
Uniform iteration gives a shape solution holomorphic in \(z\), within \(10^{-40}\) of the predictor.
On a ball of radius \(\varrho\le4\cdot10^{-26}\) about the predictor the Lipschitz constant of the same map is at most \(10^{10}\cdot2\cdot10^{15}\varrho\le.8\), so the shape solution is unique out to distance \(4\cdot10^{-26}\) from the predictor.
This is the radius with which item~(4) of Computer-assisted Proposition~\ref{pr:ptcert} is compared in the identification.
A shape displacement of at most \(10^{-40}\) changes \(G\) and \(D_ZG\) at the spectral predictor by at most \(2\cdot10^{15}\cdot10^{-40}\), by Cauchy's estimate.
The only quadratic spectral term is \(\ell\) times the two explicit output terms, so \(D_ZG\) varies by at most \(120\) times the spectral displacement.
On the spectral tube of radius \(10^{-13}\) the frozen Newton map has displacement at most \(10^{10}(10^{-25}+2\cdot10^{-25})=3\cdot10^{-15}\) and Lipschitz constant below \(.121\).
This gives a spectral solution holomorphic in \(z\), and by the Neumann series the spectral derivative at the solution has inverse at most \(1.2\cdot10^{10}\).
The error in \(S\) is below \(10^{-10}\).

\emph{Finite inequalities.}
All inequalities used above are finite comparisons on explicit data.
They are collected in the following proposition.
Its data are the real polynomials \(A\), \(\gamma_\pm\), \(\log r_\pm\), the real polynomial predictors of the shape and spectral tuples, of degree at most \(6143\) in \(z/1.001\) and at most \(895\) in \(\xi\), and for each of the two derivatives a real matrix \(\mathcal C(z)\) of size \(223\times175\) in the coordinates of \(P\) and \(P'\), polynomial of degree at most \(3071\) in \(z/1.001\).
All these coefficients are exact dyadic rationals.
The split solution of Proposition~\ref{pr:localfold} enters through its own data and error bounds.
We write \(\mathbb T_\rho\) for the torus \(\{|z|=1.001\rho\}\times\{|\xi|=1\}\), and \(\mathbb T'_\Delta\) for \(\{|z|=1.001\}\times\{|\xi|=\Delta\}\).

\begin{cat}\label{pr:ptcert}
The following inequalities hold.
\begin{enumerate}
\item \emph{Envelopes on \(\mathbb T_1\).} \(.37<|a|<1.1\), \(|r_+|>.14\), \(|r_-|>.44\), \(|w|<2.5\), \(|y|<6\), \(\min|w-1|>.025\) on the positive circle, \(.011<|\rho|<1\), \(|\hat\tau|<3\), \(|\ell|<2\), \(\|V\|<8\), \(\|E\|,\|\sigma\|<3\), \(\|B\|<15\), \(\|\mathcal K\|<50\), \(\|Z\|<99\).
All arguments of input functions and all endpoints have normalized moduli at most \(.985\), except \(\mathsf P_+\), which is at most \(.990\), and \(\beta\), which is at most \(.92\).
The radicands of the two coordinate changes have real parts above \(.10\).
\item \emph{Zero-freeness.}
(a) On \(\mathbb T_1\) the functions \(E\), \(V\), \(\sigma\), \(\mathcal K'(-\mathsf P_\pm)\), \(\mathcal K'(-1)\), \(\mathcal K'(a)\), \(\rho\), \(\ell\), \(\hat\tau\), \(r_\pm\) have modulus above \(10^{-6}\).
Their winding numbers in \(z\) at one point of the \(\xi\)-circle and in \(\xi\) at one point of the \(z\)-circle are zero.
The winding number of \(A\) on \(|z|=1.001\) is one, and \(A\) has no zero in \(.999999\le|z|\le1.001\).
(b) On the enlarged tori \(\mathbb T_{1.01}\) and \(\mathbb T'_{1.04}\) the functions \(E\), \(V\), \(\sigma\), the derivatives of \(\mathcal K\) at the images, \(\rho\) and \(\ell\) have positive lower bounds, \(\min|w-1|>0\) on the positive circle, the normalized arguments of the pivots have modulus less than one, and the winding numbers in \(z\) at one point of the \(\xi\)-circle and in \(\xi\) at one point of the \(z\)-circle are zero.
At the zero of \(A\) the two disks cover a neighborhood of \([-1,1]\) in the profile variable, with overlapping real interiors and with \(1\) in the positive disk.
\item \emph{The contour.} The point \(z_0=\eul^{\mathrm i\theta_0}\), \(\theta_0=-.2473282\), on the unit circle satisfies \(|A(z_0)-a_c|<3\cdot10^{-7}\), \(|A'(z_0)|>1.5\) and \(|A''|<40\) on \(|z-z_0|\le10^{-6}\).
The predictor \(\hat S\) of \(S\) satisfies \(\|\hat S\|\le4\).
On \(1-10^{-6}\le|z|\le1+10^{-6}\), \(|\hat S|>.9858\) at angular distance at least \(.01\) from the two design angles \(\pm\arg z_0\), and on the complementary arcs \(\partial_\theta^2|\hat S|^2>5\) and \(|\hat S'|,|\hat S''|<200\).
\item \emph{Matching at \(z_c\).} At a point \(z_c\) with \(|A(z_c)-a_c|<10^{-40}\), the disk inclusions and root comparisons of the identification above hold with \(b=5\cdot10^{-30}\) and \(b_\sigma=8\cdot10^{-27}\), the predictors differ from the split solution by less than \(10^{-26}\) in \(V\), \(E\), \(\beta\), \(\rho\) and \(\hat\tau\), the residual comparisons are below \(10^{-30}\), \(10^{-28}\) and \(10^{-27}\), \(|q\zeta_l-\hat\ell|<10^{-13}\), and the shape second derivative is at most \(1.6\cdot10^{11}\) on a ball of radius \(10^{-3}\).
The errors of Proposition~\ref{pr:localfold} are included.
\item \emph{High inputs.} On \(\mathbb T_1\), for both derivatives, \(\|TQ\|\le1/32\), \(\|\mathcal UQ\|_{2\to\infty}\le10\), \(\|T(I-P')\|\le1/3\), \(\|\mathcal U(I-P')\|_{2\to\infty}\le10^4\) and \(\|M^{-1}\|_\infty\le5000\).
\item \emph{Finite inputs.} At the \(4096\)th roots of unity in \(z/1.001\), for both derivatives, \(\|\mathcal E\|_{\rm HS}\le.0405\), \(\|\mathcal O\|_{\rm HS}\le1.8\) and \(\|\mathcal U\mathcal C\|_{2\to\infty},\|\mathcal C_{\rm scal}\|_{2\to\infty}\le9\cdot10^4\), including the spatial interpolation error of Lemma~\ref{le:mesh} with \(640\) nodes and the row bounds on \(\mathbb T'_{1.04}\).
The bounds of the same four quantities on \(\mathbb T_{1.01}\) give, by Lemma~\ref{le:mesh} with \(b=1.01\), \(D=3456\) and \(N=4096\), the bounds \(\|\mathcal E\|\le.174\), \(\|\mathcal O\|\le7.57\) and \(\|\mathcal U\mathcal C\|_{2\to\infty},\|\mathcal C_{\rm scal}\|_{2\to\infty}\le3.8\cdot10^5\) on the closed disk \(|z|\le1.001\).
For \(\mathcal E\) the transfer error is below \(.001\).
\item \emph{Residuals.} At the points \((1.001\eul^{2\pi\mathrm ik/N},\eul^{2\pi\mathrm il/N'})\) with \((N,N')=(16384,1536)\), \(\|F\|\le2\cdot10^{-53}\), and with \((N,N')=(8192,1024)\), \(\|\rho G\|\le2\cdot10^{-29}\).
The bounds of \(F\) and of \(\rho G\) on \(\mathbb T_{1.01}\) and on \(\mathbb T'_{1.12}\) give, by Lemma~\ref{le:mesh} applied first in \(\xi\) and then in \(z\), with \((D,N)=(15360,16384)\) and \((1500,1536)\) for \(F\) and \((8100,8192)\) and \((1000,1024)\) for \(\rho G\), the bounds \(\|F\|<10^{-51}\) and \(\|\rho G\|<10^{-27}\) on the closed polydisk.
\item \emph{Analyticity.} On the closed polydisks \(\{|z|\le1.001\cdot1.01\}\times\{|\xi|\le1\}\) and \(\{|z|\le1.001\}\times\{|\xi|\le\Delta\}\), \(\Delta=1.04,1.12\), all predictor expressions and basis columns used in (6) and (7) are holomorphic: the factors \(1-\bar b_iu\) do not vanish on the images, the pivots are zero-free by item~(2b) and the two-winding argument below, and the radicands have positive real parts.
On \(\mathbb T_{1.01}\) and \(\mathbb T'_{1.12}\), used in (7), the rows of \(F\) and of \(\rho G\) are written with every division by \(q\), \(a\), \(w-1\) or \(\rho\) removed, so they contain no divisor that can vanish, and only the radicands are tested, by \(\Re>0\) on the torus and the minimum principle for the real part.
\end{enumerate}
\end{cat}

The ball bounds \(\|F\|<10^6\), \(\|G\|<10^{11}\) and the constant \(120\) used in the nonlinear step follow from the envelopes of item~(1) by the product, quotient and composition rules, and the program checks them as well.
On the shape ball of radius \(10^{-4}\) the displaced arguments change by less than \(.0031\) in normalized coordinates, so they stay below \(.994\), and \(|\rho|>.01\).
On the positive circle the third and fourth rows are endpoint differences divided by \(q(w-1)\) and by \(q\), which gives \(\|F\|<10^6\), and the same rules applied to the scaled differential give \(\|G\|<10^{11}\).
For \(\mathcal E\), item~(6) gives \(\|\mathcal E\|\le4.15\cdot.0405+5.15\cdot.001<.174\) on the closed disk, since \(\sec(27\pi/64)<4.15\), and the other three disk bounds are those stated in item~(6).
With item~(5) this gives \(e+ko<.411\) and \(\eta<\sqrt{.411^2+1/9}<.53\) in Lemma~\ref{le:ptinverse}, and \eqref{eq:ptDinv} gives \(\|D^{-1}\|_\infty<5000+8662\cdot381000/.47<10^{10}\).
Item~(7) gives \(\|G\|<10^{-27}/.011<10^{-25}\).
A function holomorphic on the closed bidisk, without zeros on the torus, whose winding number in \(z\) vanishes at one point of the \(\xi\)-circle and whose winding number in \(\xi\) vanishes at one point of the \(z\)-circle, has no zero in the closed bidisk.
Indeed the winding number in \(z\) is constant along the \(\xi\)-circle, so the function has no zero on the product of the closed \(z\)-disk and the \(\xi\)-circle, and then the winding number in \(\xi\) is constant over the closed \(z\)-disk.
With item~(2a) this shows that the pivots and the nonzero factors have no zeros on the closed polydisk over \(\mathbb T_1\), and with item~(2b) the same holds on the enlarged polydisks used in items~(6) to~(8).
The maximum principle carries the strict inclusions of item~(1) from the torus to the polydisk.
So the operator \(T\) is a holomorphic family of compact operators on a neighborhood of the closed parameter disk.

The inequalities are verified in ball arithmetic on the exact dyadic data, by a program described in the ancillary files, which also regenerate the data.
Bounds on tori are obtained on finite covers by closed cells, with a cell enclosure of each composed expression.
Winding numbers are computed from certified polygons of consecutive overlapping cells, in which the change of the function along each cell is smaller than its modulus at the start.
The finite-dimensional inner products with the columns \(\psi_i\) are exact rational-function residues at the zeros \(b_i\).
No floating-point computation is used in a comparison.

\begin{proof}[Proof of part~(2) of Theorem~\ref{th:smallperiods}]
By Computer-assisted Proposition~\ref{pr:ptcert} and the paragraphs before it, the hypotheses of Lemma~\ref{le:ptinverse} hold for both derivatives, with \(\|D^{-1}\|_\infty<10^{10}\) on the closed disk \(|z|\le1.001\).
The nonlinear step gives holomorphic shape and spectral solutions on that disk, with \(S\) within \(10^{-10}\) of \(\hat S\).
By item~(2) the function \(A\) has exactly one zero \(z_*\) in the disk, which is simple, and \(\hat\tau\) and \(\rho\) have no zeros there, so \(S=A\hat\tau/\rho\) has exactly one zero, which is simple.
By the marking at scale zero, the readouts \eqref{eq:ptreadouts} equal the marked readouts near \(z_*\).
By item~(3) and linear dominance, the disk of radius \(10^{-11}\) about \(a_c\) has a simple holomorphic preimage under \(A\) inside \(|z-z_0|<10^{-6}\), so this preimage lies in the annulus \(1-10^{-6}<|z|<1+10^{-6}\) of item~(3).
By item~(4) and the identification above, the solution on the parameter disk equals the split solution of Proposition~\ref{pr:localfold} near the preimage \(z_c\) of \(a_c\), and by the identity theorem on the whole preimage of that disk.
So the preimage \(z_f\) of \(a_f\) satisfies \(S(z_f)=s_f\) and \(S'(z_f)=0\), and \(|z_f|>1-10^{-6}>.999999>|z_*|\), because \(A\) has no zero in \(.999999\le|z|\le1.001\) by item~(2a).
On \(|z|=|z_f|\) the error in \(S\) is below \(10^{-10}\), and Cauchy's estimate on the collar of width \(.000999\) bounds the errors in \(S'\) and \(S''\) by \(10^{-10}/.000999<2\cdot10^{-7}\) and \(2\cdot10^{-10}/.000999^2<3\cdot10^{-4}\).
These change the angular second derivative of \(|S|^2\) by less than \(.01\), against the bound \(5\) of item~(3), and \(|S|\) by less than \(10^{-9}\), against \(.9858\).
So \(|S|^2\) has strictly positive second derivative in the angle on the two arcs near \(\pm\arg z_0\) and exceeds \(.9857^2\) elsewhere.
On the near arcs it therefore has exactly one critical point each in the angle, which are \(z_f\) and \(\bar z_f\), with \(|s_f|<.9857\).
Lemma~\ref{le:ptcontour} now gives the radii and the singularities in \(s\).
On the slice \(p=2\) one has \(s=t=16\varrho\), which gives the statement in \(\varrho\).
The last assertion of part~(2) was proved above.
\end{proof}
\section{Finite Abel cylinders}\label{ap:cylinder}

The proof of Theorem~\ref{th:allorders} approximates relative time on disks \(|A|<a/n\) of unspecified radius.
We now replace that radius by the height of a finite Abel cylinder.
This is what moves the Borel germ up to \(t_*\).

\emph{The matched normal form.}
Let the free constrained data \(x=(G,q)\) of the proof of Theorem~\ref{th:allorders} vary in a small complex ball about the limiting data, with \(A\) an independent small complex parameter.
Remove the terms of degrees two and four of the reversing germ \(G\) at \(c\) by a real polynomial change tangent to the identity, as in the proof of Theorem~\ref{th:logdomain}.
The centered square becomes \(F(u)=\eul^{-A}u-\beta u^3+O(u^5)\), with \(\beta\) close to \(b\) and holomorphic in \((x,A)\).
Define \(B=B(x,A)\) by \(B\eul^{-A}(1-\eul^{-2A})/(2A)=\beta\), with the removable value \(B=\beta\) at \(A=0\).
Then the time-one map \(\mathsf M_A\) of the flow \(\dot u=-Au-Bu^3\) has the same terms of degrees at most three as \(F\).
The fixed points of \(F\) near \(0\) other than \(0\) are \(r_\pm=\pm s+O(s^3)\) with \(s^2=-A/B\), analytic in \(s\) and exchanged by \(s\mapsto-s\).
This follows from the scaling \(u=sv\) and the simple roots \(v=\pm1\) of the scaled equation, which uses the absence of the quartic term.
Let \(\phi(u)=u+a_3u^3+a_4u^4\) be the polynomial with \(\phi(\pm s)=r_\pm\).
Its coefficients are the odd and even parts of \(r_+-s\), divided by \(s^3\) and \(s^4\), so they are bounded and analytic in \((x,A)\).
Put \(\widetilde F=\phi^{-1}\circ F\circ\phi\).
Then
\begin{equation}\label{eq:matched}
 \widetilde F(u)-\mathsf M_A(u)=u^3(A+Bu^2)\,k(u)
\end{equation}
with \(k\) holomorphic and bounded on a fixed disk, uniformly in the data.
Indeed the difference vanishes to order three at \(0\), and the quotient by \(u^3\) vanishes at the common fixed points \(\pm s\), the zeros of \(A+Bu^2\).
The bound on \(k\) follows from the maximum principle on a fixed small circle.
We use this matched form in all that follows.

\emph{The model chart.}
The flow \(\dot u=-Au-Bu^3\) is integrated by \(u^{-2}\).
Put
\[
 \mathsf p_A(z)=\pm\Bigl[\frac{B(\eul^{2Az}-1)}{A}\Bigr]^{-1/2},\qquad
 Z_A(u)=\frac{\log\bigl(1+A/(Bu^2)\bigr)}{2A}.
\]
Then \(\mathsf M_A(\mathsf p_A(z))=\mathsf p_A(z+1)\), and \(Z_A\) inverts \(\mathsf p_A\) near the positive time axis.
At \(A=0\), \(\mathsf p_0(z)=\pm(2Bz)^{-1/2}\).
The two signs correspond to the two real arms at \(c\).
We take them separately and continue each from the positive time axis at \(A=0\).
The construction depends on three fixed margins \(\epsilon>0\), \(M_*\) large and \(\eta>0\) small.
For an integer \(n\) let \(\mathcal A_n\) be the set of complex \(A\) with \(|A|n<\pi-\epsilon\), together with those with \(|A|n<M_*\) and \(\operatorname{dist}(\arg A,\pi\Z)\ge\eta\).
It is star shaped about \(0\).

\begin{lemma}\label{le:flight}
Fix a width \(w_0>0\) and a margin \(C_0\).
There are \(R_0\) and \(C\) such that for \(R\ge R_0\), \(n\ge n_0(R)\), data in the ball and \(A\in\mathcal A_n\), the following holds on the band \(|\Re z-R|\le w_0\), \(|\Im z|\le n+C_0\).
The two branches of \(\mathsf p_A\) are defined, \(|\mathsf p_A(z)|\asymp|z|^{-1/2}\), \(|\mathsf p_A'(z)|\asymp|z|^{-3/2}\) and \(\mathsf p_A''/\mathsf p_A'=O(1/|z|)\).
There is a holomorphic map \(\mathsf f(z)=z+1+\mathsf r(z)\) with \(\widetilde F(\mathsf p_A(z))=\mathsf p_A(\mathsf f(z))\) and \(|\mathsf r(z)|\le C/|z|\).
The same bound holds for any fixed number of derivatives of \(\mathsf r\) on a slightly narrower band.
Everything depends holomorphically on \((x,A)\).
\end{lemma}

\begin{proof}
On the band \(|A\Re z|=O(R/n)\) is small and \(|A\Im z|\le|A|(n+C_0)\).
In the first case of \(\mathcal A_n\), \(|A\Im z|<\pi-\epsilon/2\) for large \(n\), so \(Az\) stays a fixed distance from \(i\pi(\Z\setminus\{0\})\).
In the second case \(A\cdot i\Im z\) has argument at distance at least \(\eta\) from \(\pm\pi/2\), so again \(Az\) avoids \(i\pi(\Z\setminus\{0\})\) by a fixed relative margin.
Write \(\eul^{2Az}-1=2Az\,\mathrm{exprel}(2Az)\) with \(\mathrm{exprel}(w)=(\eul^w-1)/w\).
On these compact scaled sets \(\mathrm{exprel}\) is bounded and bounded below, so \(|\eul^{2Az}-1|\asymp|Az|\) and \(|\eul^{2Az}|\asymp1\).
This gives \(|\mathsf p_A|^2\asymp1/|z|\).
From \(\mathsf p_A'=-\mathsf p_A\,A\eul^{2Az}/(\eul^{2Az}-1)\) we get \(|\mathsf p_A'|\asymp|z|^{-3/2}\), and differentiating once more gives \(\mathsf p_A''/\mathsf p_A'=O(1/|z|)\).
The radial segment from \(0\) to \(A\) stays in \(\mathcal A_n\), and along it \(\eul^{2Az}-1\ne0\) on the band, so each square root continues from \(A=0\).

Since \(|A|\le C/|z|\) on the band, \eqref{eq:matched} gives
\(|\widetilde F(\mathsf p_A(z))-\mathsf p_A(z+1)|\le C|z|^{-5/2}\).
On the disk of radius \(C_2/|z|\) about \(z+1\), \(\mathsf p_A'\) is of size \(|z|^{-3/2}\) and varies by a relative amount \(O(C_2/|z|^2)\).
So \(\mathsf p_A\) is injective there and its image contains the disk of radius \(cC_2|z|^{-5/2}\) about \(\mathsf p_A(z+1)\).
With \(C_2\) large, Rouch\'e's theorem gives a unique solution \(\mathsf f(z)\) of \(\mathsf p_A(\mathsf f(z))=\widetilde F(\mathsf p_A(z))\) in that disk.
It is holomorphic in \(z\) and in the data by the implicit function theorem, and Cauchy's estimate on a narrower band bounds the derivatives of \(\mathsf r\).
\end{proof}

The point of Lemma~\ref{le:flight} is that the height of the band can approach \(\pi/|A|\).
The next lemma straightens \(\mathsf f\) on such a band.

\begin{lemma}\label{le:cylinder}
For every \(\varsigma>0\) there is \(R\) such that, for \(n\) large, there is a function \(\mathsf U_n\), holomorphic on the band \(|\Re z-R|\le w_0/2\), \(|\Im z|\le n-C_1\), and holomorphic in \((x,A)\in\text{ball}\times\mathcal A_n\), with \(|\mathsf U_n'-1|<\varsigma\), \(\mathsf U_n(R)=R\), and \(\mathsf U_n(\mathsf f(z))=\mathsf U_n(z)+1\) whenever both \(z\) and \(\mathsf f(z)\) lie in the band.
Let \(\mathsf U\) and \(\mathsf U^\sharp\) be two such functions for the same \(\mathsf f\), on bands of heights \(n-O(1)\).
For every \(\gamma<2\pi\), if \(\varsigma\) is small enough, the relative values \(\mathsf U(z)-\mathsf U(z')\) and \(\mathsf U^\sharp(z)-\mathsf U^\sharp(z')\) differ by \(O(\eul^{-\gamma n})\) for \(z,z'\) in a fixed compact subset of the band.
\end{lemma}

\begin{proof}
On the fundamental strip \(R\le\Re s\le R+1\) put \(g(s)=s+\chi(\Re s-R)\,\mathsf r(s-1)\), where \(\chi\) is a fixed smooth cutoff, zero near \(0\) and one near \(1\).
Then \(g(s+1)=\mathsf f(g(s))\) in the collars, \(g\) is a \(C^2\)-small perturbation of the identity, and \(g\) is injective.
Its complex dilatation \(\mu=g_{\bar s}/g_s\) vanishes near the two seams.
Multiply \(\mu\) by a smooth cutoff in \(\Im s\), equal to one up to height \(n-C_1+2\) and zero beyond \(n-C_1+3\), and extend it periodically in the real direction.
For a fixed \(0<\alpha<1\) its \(C^\alpha\) norm is \(O(1/R)\).
It depends holomorphically on the data, because \(g_{\bar s}=\tfrac12\chi'(\Re s-R)\mathsf r(s-1)\) involves no conjugation of the data.

On the cylinder \(\C/\Z\) solve \(\bar\partial V=h\) for \(h\) supported in bounded height by
\[
 V(s)=-\int\cot\bigl(\pi(\zeta-s)\bigr)h(\zeta)\,dA(\zeta)
\]
over one period, minus its value at \(R\).
As a kernel in \(s\), \(-\cot(\pi(\zeta-s))\) has principal part \(1/(\pi(s-\zeta))\) at each lattice translate, so \(\bar\partial V=h\).
Let \(\mathcal Sh=\partial V\), a principal value integral.
Its kernel is \(-1/(\pi\zeta^2)\) near \(0\) plus a smooth part, and it decays exponentially away from a fixed horizontal strip, together with its derivatives.
The principal part has zero mean on circles.
Subtracting \(h\) at the evaluation point and integrating \(r^{\alpha-1}\) gives the supremum bound.
For two points at distance \(a<1/16\), the integrals within \(3a\) of either point cost \(O(a^\alpha)\) by the same subtraction, and on the common exterior the kernel difference costs \(Ca\int_{2a}^1r^{\alpha-2}dr=O(a^\alpha)\).
Hence \(\|\mathcal Sh\|_{C^\alpha}\le C_\alpha\|h\|_{C^\alpha}\), independently of the height.

Solve \(h=\mu(1+\mathcal Sh)\) by the geometric series in \(C^\alpha\), which converges for \(R\) large.
Then \(H(s)=s+V(s)\) satisfies \(H(s+1)=H(s)+1\), \(H_{\bar s}=\mu H_s\) and \(\|DH-I\|_\infty=O(1/R)\).
On the image of the strip \(\mathsf U_n=H\circ g^{-1}\) is holomorphic, since \(H\) and \(g\) have the same dilatation.
It is holomorphic in the parameters: \(g\), \(\mu\) and \(h\) are, and differentiating \(H=\mathsf U_n\circ g\) in a conjugate parameter shows that the conjugate derivative of \(\mathsf U_n\) vanishes.
The collars give the Abel identity.
It extends \(\mathsf U_n\) over a fixed number of neighboring strips, by the local inverses of \(\mathsf f\).
These maps differ from integer translations by \(O(1/R)\) in \(C^1\), so the images cover the band with a fixed margin, and \(|\mathsf U_n'-1|<\varsigma\) for \(R\) large.
Normalize by \(\mathsf U_n(R)=R\).

For the comparison work in the variable \(u=\mathsf U(z)\).
The straightened seam \(\mathsf U(R+iy)\) is a graph over the imaginary height with vertical speed \(1+O(\varsigma)\).
Between it and its unit translate, \(\mathsf U^\sharp\circ\mathsf U^{-1}(u)-u\) extends periodically across the seams, by the two Abel identities.
It is holomorphic for \(|\Im u|<(1-C\varsigma)n-C\) and bounded there by \(C(1+n)\).
Moving the integration segment of its \(k\)-th Fourier coefficient to height \(\pm((1-C\varsigma)n-C)\) bounds the coefficient by \(C(1+n)\eul^{-2\pi|k|((1-C\varsigma)n-C)}\) for \(k\ne0\).
The constant mode cancels in relative values.
Translating points through the finitely many adjacent strips gives the claim there as well.
\end{proof}

The next lemma says which clock the cylinders approximate on the positive axis.

\begin{lemma}\label{le:physclock}
Let \(0\le A\) with \(An<\pi-\epsilon\), and let the data lie in the ball, possibly complex.
Transport the relative Abel coordinate of the centered square of Lemma~\ref{le:abel} to the variable \(z\) of Lemma~\ref{le:flight}.
On fixed entry compacta its relative values differ from those of \(\mathsf U_n\) by \(O(\eul^{-\gamma n})\), for every \(\gamma<2\pi\).
On actual solutions this coordinate is \(W\) of \eqref{eq:JW} up to an additive constant.
\end{lemma}

\begin{proof}
Define \(\mathsf f\) on the half-strip \(\Re z>R/3\), \(|\Im z|\le n+C_0\), by the same inversion.
For \(A\Re z\le1\) the scaled estimates of Lemma~\ref{le:flight} still hold, with the lattice avoided because \(|A\Im z|\le\pi-\epsilon/2\).
There
\[
 \mathsf r(z)=\frac az+O\bigl(|z|^{-3/2}+A\bigr),
\]
with \(a\) bounded and holomorphic in the data.
Indeed the discrepancy \eqref{eq:matched} divided by \(\mathsf p_A'(z+1)\) has the form \(a(Az,A)/z\) with a bounded analytic factor, by \(\eul^{2Az}-1=2Az\,\mathrm{exprel}(2Az)\), and replacing \(Az\) by \(0\) in it costs \(O(A)\).
Terms of degree six and higher cost \(O(|z|^{-3/2})\).
For \(A\Re z\ge1\), \(|\mathsf p_A|\asymp\sqrt A\,\eul^{-A\Re z}\) and \(\mathsf r=O(A\eul^{-2A\Re z})\), by the factor \(A+Bu^2\) in \eqref{eq:matched}.
Put \(v(z)=z-a\log[(1-\eul^{-2Az})/(2A)]\), read as \(v=z-a\log z\) at \(A=0\).
Its derivative is \(1-2aA/(\eul^{2Az}-1)\), equal to \(1-a/z+O(A)\) in the first region and \(1+O(A\eul^{-2A\Re z})\) in the second.
So \(\mathsf e=v\circ\mathsf f-v-1\) is \(O(|z|^{-3/2}+A)\) in the first region and \(O(A\eul^{-2A\Re z})\) in the second.
Along an orbit the real part increases by at least \(1/2\) per step.
The imaginary displacement up to \(A\Re z=1\) is \(O(1+\log(1/A))\), less than \(\epsilon/(6A)\), so orbits from the strip \(|A\Im z|\le\pi-\epsilon\) stay in \(|A\Im z|\le\pi-\epsilon/2\), and no exit occurs.
Hence \(\sum_j|\mathsf e(\mathsf f^{\circ j}(z))|\le C\), by the integral test, the at most \(C/A\) steps of the first region and the geometric tail.
So \(\mathsf U=v+\sum_{j\ge0}\mathsf e\circ\mathsf f^{\circ j}\) converges normally, solves \(\mathsf U\circ\mathsf f=\mathsf U+1\), and \(|\mathsf U'-1|=O(1/R)\) on the working band by Cauchy's estimate.
For \(A>0\), along an orbit \(\mathsf U(z)-z\) tends to a constant and \(z=-(\log u)/A+\mathrm{const}+o(1)\) on the corresponding arm, which is the normalization of Lemma~\ref{le:abel}.
By invariance and passage to the limit \(\mathsf U\) is the relative clock of Lemma~\ref{le:abel}, hence \(W\) up to a constant on actual solutions.
At \(A=0\), \(\mathsf U=z-a\log z+O(|z|^{-1/2})\).
The parabolic clock of Lemma~\ref{le:abel} has the expansion \(z+\widetilde a\log z+\mathrm{const}+O(|z|^{-1/2})\), and its Abel identity forces \(\widetilde a=-a\), so the two agree up to a constant.
Now Lemma~\ref{le:cylinder} applies to \(\mathsf U\) and \(\mathsf U_n\).
For the entry compacta take a fixed iterate of the limiting square.
In the coordinate at \(A=0\) its iterates satisfy \(z_j=j+a\log j+O(1)\) uniformly, so the width and entry height can be fixed before \(R\) is chosen large, with \(R=j+a\log j\) at that iterate.
\end{proof}

\emph{Approximants in the order.}
Let \(\mathcal D_n\) denote \(\mathcal A_n\) with slightly reduced margins.
Insert the relative clocks \(\mathsf U_n\), on the two arms, into the two reconstruction rows of \eqref{eq:system}.
This gives residuals \(\mathcal R_n(A,x)\), holomorphic on \(\mathcal D_n\times\)ball.
For the eigenvalue use a separate index \(m\).
Retain the words \(G^{\circ j}Q\), \(0\le j<2m\), in the induced operator of the proof of Theorem~\ref{th:allorders}, with the return and scale as free data and \(A\) independent.
Let \(\mathcal A_m'\) be the set of \(A\) with \(|A|m<\pi-\epsilon\), together with those with \(|A|m<M_*\) and argument at distance at least \(\eta\) from \(\pm\pi/2\).
Put \(\ell_\infty=2\log\delta_\infty\).

\begin{proposition}\label{pr:cylinder}
Let \(\phi=q,q^{-1},\delta\).
\begin{enumerate}
\item For \(0<s<t_*\),
\begin{equation}\label{eq:trunclaplace}
 \phi(x)=\phi_\infty+\int_0^s\eul^{-xt}\mathsf b_\phi(t)\,dt+O_s(\eul^{-sx})\qquad(x\to+\infty),
\end{equation}
where \(\mathsf b_\phi\) is continued along \([0,s]\).
\item The continuations of Theorem~\ref{th:stokes}(2) exist.
\item For each direction \(0<|\theta|<\pi\), the continuations of \(\mathsf b_q\) and \(\mathsf b_{q^{-1}}\) along \(\eul^{i\theta}[0,\infty)\) have at most exponential growth.
The same holds for \(\mathsf b_\delta\) in every direction other than \(0\), \(\pi\) and \(\arg(\pm(-kt_*+it_\delta))\), \(k\in\Z\).
\item In each such direction \(\theta\) the Laplace integral \(\phi^\theta\) of \(\mathsf b_\phi\) is holomorphic in \(d\) on a sector of opening greater than \(\pi\) centered at \(\arg d=-\theta\), and it has the asymptotic expansion \(\sum\phi_n\nu^n\) with Gevrey-one remainders on closed subsectors.
For \(\phi=q,q^{-1}\), \(\phi^\theta\) does not depend on \(\theta\) within each open half-plane.
\item The same holds at fixed \(A\) before the change of parameter.
For data and readouts as functions of \(A\), the sectorial solutions of the projected equations exist on sectors of opening greater than \(\pi\) about small nonreal directions of \(A\), with Gevrey-one asymptotics, and the corresponding Laplace representation holds with \(1/A\) in place of \(d\).
\item Fix \(s>2\pi^2\).
For a sufficiently small nonresonant direction, the sectorial spectral readout at fixed free data differs from the forward readout of the proof of Theorem~\ref{th:allorders} at the same data by \(O(\eul^{-s/A})\) for small \(A>0\), together with any fixed number of derivatives in the data.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1. Implicit approximants.}
On \(\mathcal D_{n+1}\) the residuals \(\mathcal R_n\) and \(\mathcal R_{n+1}\) differ by \(O(\eul^{-\gamma n})\) on a fixed ball, together with their derivatives in the data on a smaller ball, by Lemma~\ref{le:cylinder}.
On the positive real part of the disk the same bound holds against the residual of \eqref{eq:system} on actual data, by Lemma~\ref{le:physclock}.
At \(A=0\) they converge to the residual of the proof of Theorem~\ref{th:allorders}.
On slightly smaller domains the derivatives in \(A\) are uniformly bounded: for the \(j\)-th difference use a Cauchy circle of radius \(\kappa/(j+1)\) and sum \(C(j+1)\eul^{-\gamma j}\).
The domains are star shaped, so the residual differs from its value at \(A=0\) by \(O(|A|+\eul^{-\gamma n})\).
So the fixed left inverse \(\mathcal P\) of the proof of Theorem~\ref{th:allorders} gives a contraction on the whole smaller domain.
Its fixed points \(x_n(A)\) differ successively by \(O(\eul^{-\gamma n})\), also after any bounded analytic readout, and approximate the actual solutions on the positive axis to the same accuracy.
Solve \(A=2\nu L_n(A)\) for \(A\) near \(2L_\infty\nu\) on the disk of radius \(C|\nu|(|\nu|+\eul^{-\gamma n})\), using the derivative bound.
Equivalently, in \(d=1/\nu\) the approximants are holomorphic and bounded, including at infinity, outside
\begin{equation}\label{eq:capsule1}
 [-a n,a n]+\{|d|\le\varepsilon_0 n\},\qquad a>2L_\infty/\pi,\quad\varepsilon_0>0,
\end{equation}
for any such \(a\) and \(\varepsilon_0\), with \(\epsilon,M_*,\eta\) chosen accordingly.

For the eigenvalue, the centered orbits satisfy \(y_{i+1}=\eul^{2A}(y_i+1+O(1/|y_i|))\) in \(y=u^{-2}/(2\beta\eul^A)\).
For \(A\in\mathcal A_m'\) and \(i\le m\), \(|\sum_{l<i}\eul^{-2Al}|\asymp i\), by the same avoidance applied to \(Ai\), so \(|y_i|\gtrsim|y_0|+i\) for entries deep enough.
So the late images stay near the center, the finitely many initial words map a thin tube strictly inside itself, and the reciprocal derivatives of the words are \(O((1+\xi)^j)\) for any fixed \(\xi>0\).
The two added words have operator norm \(O(\eul^{-\lambda m})\) for every \(\lambda<\ell_\infty\), on a small neighborhood of \(\delta_\infty\) in the spectral parameter.
On real \(A\ge0\) the same tail bound holds for the infinite forward tail.
The bordered solve gives readouts \(\mathsf D_m(A,x)\) differing successively by \(O(\eul^{-\lambda m})\), with bounded \(A\)-derivatives on reduced domains.
After inserting \(x_n(A_n(\nu))\), the joint approximants \(\mathsf D_{nm}\) are holomorphic outside the union of \eqref{eq:capsule1} and
\begin{equation}\label{eq:capsule2}
 i[-a m,a m]+\{|d|\le\varepsilon_0m\},
\end{equation}
since \(A_n/(2L_\infty\nu)=1+O(|\nu|+\eul^{-\gamma n})\).
Their mixed differences are \(O(\eul^{-\gamma n-\lambda m})\), by the mean value theorem in the data and the Cauchy bound \(Cm\eul^{-\lambda m}\) in \(A\), with the factor \(m\) absorbed into \(\lambda\).

\emph{Step 2. Cauchy inversion.}
Let \(P_{nm}\) be one piece of the double telescoping sum, including the initial edges, and \(p_{nm}=P_{nm}(\infty)\).
For the scales omit \(m\).
Let \(\Gamma_{nm}\) be the outer boundary of the union of the excluded capsules with slightly increased \(\varepsilon_0\).
Its length is \(O(n+m)\), and on it \(|\Re z|\le an+2\varepsilon_0(n+m)\) and \(|\Im z|\le am+2\varepsilon_0(n+m)\).
The entire function
\[
 \mathsf b_{nm}(t)=\frac1{2\pi i}\int_{\Gamma_{nm}}\eul^{zt}\bigl(P_{nm}(z)-p_{nm}\bigr)\,dz
\]
is the shifted Borel transform of the expansion of \(P_{nm}\) at infinity, and
\[
 |\mathsf b_{nm}(t)|\le C(n+m)\exp\bigl\{-\gamma n-\lambda m+an|\Re t|+am|\Im t|+2\varepsilon_0(n+m)(|\Re t|+|\Im t|)\bigr\}.
\]
With \(\gamma\) and \(\lambda\) near \(2\pi\) and \(\ell_\infty\), \(a\) near \(2L_\infty/\pi\) and \(\varepsilon_0\) small, the sum converges normally on compact subsets of \(|\Re t|<t_*\), \(|\Im t|<t_\delta\).
For the scales the terms in \(m\) are absent, and the sum converges on compact subsets of the strip \(|\Re t|<t_*\).

For (1) fix \(0<s<t_*\), with margins such that \(s<\gamma/a\).
At real \(d=x\to\infty\) telescope up to \(n_x=\lfloor\beta_1x\rfloor\) and \(m_x=\lfloor\beta_2x\rfloor\), with \(s/\gamma<\beta_1<1/a\), \(\beta_2>s/\lambda\), and \(\varepsilon_0\) so small that \(a\beta_1+2\varepsilon_0(\beta_1+\beta_2)<1\).
The terminal approximant differs from the true value by \(O(\eul^{-\gamma n_x}+\eul^{-\lambda m_x})=O(\eul^{-sx})\).
For each retained piece integrate \(\mathsf b_{nm}\) against \(\eul^{-xt}\) over \([0,s]\).
The kernel becomes \((1-\eul^{-(x-z)s})/(x-z)\).
The part with numerator one gives \(P_{nm}(x)-p_{nm}\) by the exterior Cauchy formula, and the rest is \(O(\eul^{-sx})\) after summation, by the strict negative slopes of the exponent and \(|x-z|\gtrsim x\).
The omitted pieces have integrated majorants with exponent \(-\gamma n-\lambda m+t[-x+an+2\varepsilon_0(n+m)]\), maximal at an endpoint of \([0,s]\), and both endpoints give \(O(\eul^{-sx})\).
Since \(\sum p_{nm}=\phi_\infty\), this proves \eqref{eq:trunclaplace}.
Taylor expansion of \eqref{eq:trunclaplace} identifies the coefficients, so the normally convergent sum continues \(\mathsf b_\phi\).
Subtracting the truncated Laplace integral from \(\Phi\) and applying Theorem~\ref{th:borel}(3) to the difference shows that \(\mathcal T_\phi\) is the zero extension of \(\mathsf b_\phi\) on \((-\infty,t_*)\).
The subtracted integral is bounded on the right half-plane and its contour distribution is the truncated density, by Fourier inversion.

\emph{Step 3. Tilted cylinders.}
For a fixed real \(h\) replace the band of Lemma~\ref{le:flight} by the parallelogram \(|\Re z-R-h\Im z|\le w_0\), \(|\Im z|\le n+C_0\), and the cutoff in Lemma~\ref{le:cylinder} by a function of \(\Re s-R-h\Im s\).
The two sides are still unit translates, and all estimates hold with constants depending on \(h\), since \(|z|\asymp_hR+|\Im z|\) there.
The scaled variable becomes \((1-ih)A\), because \((h+i)y=i(1-ih)y\), and the conditions defining \(\mathcal A_n\) are imposed on it.
At \(A=0\) the parabolic clock extends along the tilted band, since \(|\arg z|\le\pi-\kappa_h\) there and the recurrence gives \(z_j=z+j+O_h(1+\log(1+j/|z|))\).
The imaginary component of the straightened seam has derivative \(1+O_h(1/R)\) with respect to \(y\), so every \(\gamma<2\pi\) is still admissible.
The excluded capsule \eqref{eq:capsule1} becomes \((1-ih)[-an,an]+\{|d|\le\varepsilon_0n\}\).
To identify coefficients, compare the tilt \(h\) with \(0\) on a common disk \(|A|<c_h/n\) along a chain of slopes with spacing at most \(1/n\).
Adjacent bands overlap on a whole fundamental strip, and the same \(\mathsf p_A\) and \(\mathsf f\) are used.
So the two approximants differ by an exponentially small amount on that disk, and every fixed Taylor coefficient agrees in the limit.
In Step 2 replace \(an|\Re t|\) by \(an|\Re t+h\Im t|\), the support function of the tilted segment, and keep the spectral segment.
Each resulting region is convex and contains \(0\), so the continuations glue by the identity theorem.
For \(\Im t\ne0\) take \(h=-\Re t/\Im t\).
This gives Theorem~\ref{th:stokes}(2) for the scales, and for \(\delta\) on the part of the plane with \(|\Im t|<t_\delta\).
This proves (2).

\emph{Step 4. Infinite tilted bands.}
Fix a closed sector \(\operatorname{dist}(\arg((1-ih)A),\pi\Z)\ge\eta\).
For \(|A||\Im z|\) bounded the reasoning of Lemma~\ref{le:flight} applies.
Beyond a large fixed scaled height \(|\mathsf p_A|=O(\sqrt{|A|})\), whether \(\mathsf p_A\) tends to \(0\) or to an outer fixed point.
Its derivative \(\mathsf p_A'=-\mathsf p_A(A+B\mathsf p_A^2)\) may be small, but the discrepancy \eqref{eq:matched} carries the same factor, and \(\mathsf p_A''/\mathsf p_A'=-A-3B\mathsf p_A^2\) is small on unit disks.
So local inversion gives \(|\mathsf r(z)|\le C|\mathsf p_A(z)|^2\le C_h(1/R+|A|)\) along the whole infinite band, with no cutoff in height.
Construct the rectifications of Lemma~\ref{le:cylinder} at all integer heights for this fixed \(A\).
Anchored at \(R\), they converge on the entry compacta by the exponential comparison.
The limit is holomorphic on the sector and has the Gevrey-one asymptotics: stop at \(n=\lfloor c/|A|\rfloor\) and use the common Taylor disks and exponential differences of the approximants as in the proof of Theorem~\ref{th:allorders}.
The projected solve and \(A=2\nu L\) give the same for the scalars on strict subsectors.
For two slopes whose intervening slopes all respect the angular separation, the limiting relative clocks agree, by comparison at height \(n\) along a chain of slopes and \(n\to\infty\).
For a nonreal direction \(\theta\) of \(\nu\) choose \(h\) with \(\arg((1-ih)\eul^{i\theta})=\pm\pi/2\).
The two slopes \(h\pm\zeta\) give overlapping sectors whose union contains a sector of opening greater than \(\pi\) centered at \(\theta\), with the same solution on the overlap.

On such a sector the Laplace representation follows by an elementary inversion.
Rotate so that \(\theta=0\), write \(z\) for the reciprocal variable and choose an angle \(\pi/2+\omega\) inside the sector.
Put \(\widehat{\mathsf b}(t)=(2\pi i)^{-1}\int\eul^{zt}(\phi(z)-\phi_\infty)\,dz\) along the lower ray, a circular arc of fixed large radius and the upper ray.
It has exponential growth on \(|\arg t|<\omega\).
To identify it with \(\mathsf b_\phi\) near \(0\), subtract the Taylor polynomial through degree \(N-1\), use an arc of radius \(DN\), and bound the remainder by \(CK^NN!(DN)^{1-N}\eul^{DN|t|}\).
With \(D>2K\) and \(|t|\) small this tends to zero, and the subtracted monomials invert to the shifted Borel monomials.
Integrating back along the central ray gives \(\phi\) by the exterior Cauchy formula.
This proves (3) and (4) for the scales.
For \(q\) the upper sums for different directions in the open upper half-plane agree, since the clocks for intermediate slopes agree, and likewise below.
The construction is at fixed \(A\) before the change of parameter, which gives (5) for the scales.
This periodic comparison of sectorial Fatou coordinates is the mechanism of the summability theory of parabolic unfoldings.
The estimates above include the free data and the matching steps needed here.

\emph{Step 5. The spectral twist.}
For the eigenvalue let \(\mathsf p\) denote the tilted cylinder chart composed with the changes back to the spatial variable, and \(D=G^{\circ2}\), so that \(D(\mathsf p(z))=\mathsf p(\mathsf f(z))\).
Let \(w_*\) be the input of the induced solve on the thin tube, and put
\[
 g_*(x)=\frac{w_*(x)}{q\Lambda}+\frac{w_*(G(x))}{q\Lambda^2G'(x)},\qquad\ell=2\log\Lambda .
\]
The lifted equation becomes \(\mathsf v(x)=g_*(x)+\eul^{-\ell}\mathsf v(D(x))/D'(x)\).
On the working band put \(u=\mathsf U_n(z)\),
\(\mathsf Y(u)=\mathsf U_n'(z)\mathsf v(\mathsf p(z))/\mathsf p'(z)\) and \(\psi(u)=\mathsf U_n'(z)g_*(\mathsf p(z))/\mathsf p'(z)\).
Then
\begin{equation}\label{eq:twist}
 \mathsf Y(u+1)=\eul^{\ell}\bigl(\mathsf Y(u)-\psi(u)\bigr).
\end{equation}
Fix a tilt \(h\) with \(\rho_h=\operatorname{dist}(\ell_\infty h,2\pi\Z)>0\) and choose \(k\) with \(2\pi k<\ell_\infty h<2\pi(k+1)\).
On the upward curve \(C_n\colon s=\mathsf U_n(R+(h+i)y)\), \(|y|\le n-C_3\), put
\[
 \mathsf K(v)=\frac{2\pi i\,\eul^{(\ell+2\pi ik)v}}{1-\eul^{-2\pi iv}},\qquad
 \mathsf Y(u)=\frac1{2\pi i}\int_{C_n}\mathsf K(u-s)\psi(s)\,ds .
\]
The kernel has residue one at \(0\) and multiplier \(\eul^{\ell}\) under translation by one.
By the Plemelj jump of the Cauchy kernel across the upward curve and the residue theorem, \(\mathsf Y\) solves \eqref{eq:twist} across the seams.
With the tilt fixed, \(|\mathsf K(u-s)|\le C\eul^{-\rho'|\Im(u-s)|}\) for every \(\rho'<\rho_h\), when both points are within bounded horizontal distance of the curve, after shrinking \(\varsigma\) and the spectral neighborhood.
For bounded scaled height \(|\psi|\le C(1+|y|)^{3/2}\|w_*\|\), and for unbounded height in an angularly separated sector \(|\psi|\le C(1+|y|)^{3/2}\eul^{C_h|A||y|}\|w_*\|\), from the model.
So \(\mathsf Y\) has the same growth, depends holomorphically on the data, and defines a bounded compact induced operator on the tube after finitely many forward steps.
Two such constructions, written in the first rectifying coordinate, solve \eqref{eq:twist} with the same forcing, so their difference is \(\eul^{\ell u}\) times a periodic function.
Integrating its \(j\)-th mode along a horizontal unit segment at the top if \(\ell_\infty h-2\pi j>0\) and at the bottom otherwise gives differences \(O(\eul^{-\gamma_hn})\) for every \(\gamma_h<\rho_h\).
At \(A=0\) the truncated forward induced sum, corrected by gluing its edge discrepancy through the same integral, agrees with this construction to exponential precision on a small common disk, which identifies the coefficients.
With a common height \(n\) for the clocks and the twist, Steps 1--2 give holomorphy of \(\mathsf b_\delta\) on \(|\Re t+h\Im t|<\pi\operatorname{dist}(\ell_\infty h,2\pi\Z)/(2L_\infty)\).
Choosing \(h=-\Re t/\Im t\), or a nearby nonresonant tilt when this \(h\) equals some \(2\pi k/\ell_\infty\), recovers \(|\Im t|<t_\delta\) away from the real axis and proves (3) for \(\delta\) in the stated directions.
On separated infinite bands the growth version of the integral and the mode comparison give the sectorial solutions, and Step 4 gives (4) and (5) for \(\delta\).

\emph{Step 6. The spectral readout at fixed data.}
With the return and scale held fixed and \(A\) free, Steps 1--2 with only the index \(m\) give a Borel transform in the variable \(A\) on the strip \(|\Im t|<2\pi\log\delta_\infty\), because the segment \eqref{eq:capsule2} in the variable \(1/A\) is \(i[-am,am]\) with \(a>1/\pi\) and has zero real support function.
After fixing \(s\) and the real cutoff, take the capsule thickness small.
This gives the representation \eqref{eq:trunclaplace} in \(1/A\) for every fixed \(s>0\), in operator norm and uniformly on a smaller ball of data.
Now take \(s>2\pi^2\) and a small nonresonant upper direction \(\theta\) with \(s\tan\theta<2\pi\log\delta_\infty\).
The Laplace contour of the sectorial readout through \(s+is\tan\theta\) can be deformed to \([0,s]\) and a vertical segment, inside the strip.
The vertical segment and the remaining ray cost \(O(\eul^{-s/A})\), by the growth bound of Step 5.
This proves (6).
\end{proof}

Part~(6) says that the direct contribution of the eigenvalue problem to a jump at the first positive action vanishes.
A jump of \(\delta\) at \(t_*\) must come through the matched return and scale.
\section{The limiting return and the residue bounds}\label{ap:root}

This appendix proves the bounds listed in Section~\ref{su:residuebounds}.
They concern the limiting map at \(d=\infty\).

\subsection{The limiting return as a constrained root}\label{su:root}

We first construct the limiting map as the zero of an analytic equation near an explicit polynomial, with enough quantitative information for the estimates of Sections~\ref{su:responses} and~\ref{su:horn} of this appendix.
The construction uses no numerical bound on the fixed point taken from the literature.
Its identification with the limit of Proposition~\ref{pr:limit} is proved at the end of the subsection.

\emph{Method.}
The argument is a polynomial defect estimate in one Banach algebra, followed by the area theorem and a cone estimate.
The finite inequalities are exact comparisons of integers, with coefficient truncation and rounding accounted for in the analytic error budgets.
The signs of the two coefficients use these finite data.
The data are polynomial witnesses, a trial center and a trial inverse orbit, with coefficients given as integer numerators over \(2^{384}\), and every inequality stated below is checked on them with integers.
The witnesses come from a floating-point Newton iteration, but only the integer tests on the witnesses themselves are used, so any witnesses passing the same tests would serve.
The witnesses and the program that checks them are described in the ancillary files.
There is no interval arithmetic, no interval Newton step and no assumption on the accuracy of any earlier computation.
Terminating decimals in inequalities below denote rational numbers.

\emph{The equations.}
Let \(\mathcal W\) be the algebra of power series in \(z=x-1/2\) with absolutely summable coefficients on \(|z|\le1\), with norm \(\|\sum a_jz^j\|=\sum|a_j|\), and let \(\mathcal X=\C^2\oplus\mathcal W\) with the sum norm.
For \((q,c,\mathsf s)\in\mathcal X\) put
\[
 G=\exp(2\log q\,\mathsf s),\qquad\widehat G=G-\bigl(G(c)-c\bigr)-\bigl(G'(c)+1\bigr)(x-c),
\]
so that \(\widehat G(c)=c\) and \(\widehat G'(c)=-1\) for all data.
Evaluation of \(\mathsf s\) at a spatial point \(x\) uses \(z=x-1/2\).
Let \(n=256\) and let \(\Pi\) be the inverse of the relative time of \(\widehat G^{\circ2}\) on the left arm based at \(0\), so that \(\Pi(n+j)=\widehat G^{\circ2(n+j)}(0)\).
The equations are
\begin{equation}\label{eq:rootsys}
 \mathcal R(q,c,\mathsf s)=\Bigl(G(c)-c,\ G'(c)+1,\ \frac{\Pi(n+\mathsf s)-\widehat G^{\circ2n}(qx)}{\tau}\Bigr)=0,
\end{equation}
with a fixed positive rational \(\tau\) chosen below.
At a solution \(\widehat G=G\), and \(\mathsf s(x)\) is the relative time from \(0\) to \(qx\), so \(\mathsf s(x)=W(qx)\) and \(G(x)=\exp(-2L\,W(qx))=H(qx)\) with \(L=-\log q\).
The inverse time is used only far inside the attracting petal, which avoids differentiating at the parabolic point.
The normalization \(G(0)=1\) follows from \eqref{eq:rootsys} by local injectivity of \(\Pi\).
Let \(\mathcal R_h\) be \(\mathcal R\) with \(\Pi\) replaced by the Lagrange interpolant through the samples \(\widehat G^{\circ2(n+j)}(0)\), \(|j|\le h=48\).

\emph{Arithmetic.}
Polynomials are lists of integer numerators over \(D_*=2^{384}\).
The operations are addition, convolution, integer division of coefficients, with error below one unit, and deletion above degree \(84\) in products.
For each group of products we bound the sum of the discarded absolute numerators, using the full integer convolution before truncation.
So the error of one product is at most the discarded bound plus \(100/D_*\).
The constants use \(2\log q=4\bigl(\operatorname{atanh}((32q-1)/(32q+1))-5\operatorname{atanh}(1/3)\bigr)\) and Machin's formula, with \(160\) terms of the odd series, whose tails are below \(2(1/3)^{321}\).
Initial exponentials, sines and cosines have arguments of modulus below \(2\) and use \(180\) Taylor terms.
So all scalar constants and initial values have errors below \(10^{-100}\).
For polynomial exponentials we use the following bound.
If \(p\) and \(u\) are in \(\mathcal W\), then
\begin{equation}\label{eq:expdefect}
 \|p-\eul^u\|\le\eul^{\|u-u(0)\|}\bigl(|p(0)-\eul^{u(0)}|+\|p'-u'p\|\bigr).
\end{equation}
Indeed \(p-\eul^u\) solves a linear equation of first order along each radius, with multiplier \(\eul^{u(z)-u(tz)}\), whose norm is at most \(\eul^{\|u-u(0)\|}\) since \(|1-t^j|\le1\), and integration costs at most one in the norm.

\emph{The trial point.}
The trial data \(X_*=(q_*,c_*,\mathsf s_*)\) are the trial center, with \(\mathsf s_*\) a polynomial of degree \(64\).
They satisfy \(\|\mathsf s_*\|<.644\), \(\|\mathsf s_*'\|<.548\) and \(6.799<-2\log q_*<6.800\).
The full differential defects of the polynomial approximations to \(\eul^{2\log q\,\mathsf s}\), \(\eul^{-2\log q\,\mathsf s}\) and the two real components of \(\eul^{-2\pi i\mathsf s}\) are below \(10^{-64}\), \(10^{-55}\) and \(10^{-47}\), so by \eqref{eq:expdefect} their errors are below \(10^{-61}\), \(10^{-52}\) and \(10^{-44}\).
On arguments of norm at most \(.6\) the first two derivatives of such an error cost at most a factor \(20\).
The polynomial \(G_*\) has norms below \(3\), \(6\) and \(20\) through two derivatives, and its scalar constraint defects are below \(10^{-90}\).
Iterate \(\widehat G_*\) from \(qx\) in \(\mathcal W\) for \(512\) steps and from \(0\) as a scalar for \(608\) steps, with arguments \(u_i\) and \(y_i\).
These polynomials satisfy the following bounds.
\begin{center}
\begin{tabular}{ll}
quantity & bound\\
\(\|u_i-1/2\|\) at substitution & \(<.54\)\\
\(\|\widehat G_*'(u_i)\|\) & \(<2.4\)\\
\(\|\widehat G_*'(u_{2i})\|\,\|\widehat G_*'(u_{2i+1})\|\) & \(<.996\)\\
discarded norm in an orbit product & \(<10^{-90}\)
\end{tabular}
\end{center}
The scalar image \(y_{2n}\) lies in \((.3502,.3503)\), the even scalar images for times \(n-h\) through \(n+h\) lie in \((.34,.36)\), and \(\|u_{2n}-y_{2n}\|<.0001\).
With argument norm below \(.55\) the Horner error is below three times the product error.
On a neighborhood of radius \(10^{-5}\) of the trial arguments the derivative norms change by less than \(.0003\), so the derivative product of a pair stays below one.
Hence a local error \(\epsilon\) per step gives an error below \(4000\epsilon\) along either orbit, by grouping pairs, and the same induction compares two arguments through the segment integral of the derivative.
At the trial point \(\epsilon=10^{-59}\) suffices, including the affine correction and the exponential error.
On the complex ball \(\|X-X_*\|<10^{-13}\) the change of \(2\log q\,\mathsf s\) is at most \(50\|X-X_*\|\), since \(|2/q|<61\), the change of \(G\) is at most \(160\|X-X_*\|\), and the change of \(\widehat G\) is at most \(2000\|X-X_*\|\), with derivative change below \(10^{-7}\) on arguments of norm below \(.55\).
The initial motion is at most \(1.5\|X-X_*\|\).
So both orbits stay within \(10^{-6}\) of the trial orbits, and all compositions are holomorphic on the ball.

\emph{The interpolation and the Jacobian.}
Put \(p_j=\widehat G^{\circ2(n+j)}(0)-1/2\) and use the cardinal polynomials
\[
 \mathsf L_0(w)=\prod_{i=1}^{48}\Bigl(1-\frac{w^2}{i^2}\Bigr),\qquad
 \mathsf L_j(w)=\frac{(-1)^{|j|+1}}{j}\,\frac{\binom{96}{48+j}}{\binom{96}{48}}\,w\prod_{0<|i|\le48,\,i\ne j}\Bigl(1-\frac wi\Bigr)\quad(j\ne0),
\]
\(|j|\le48\).
Set \(p=\sum_j\mathsf L_jp_j\) and \(p^{(1)}=\sum_j\mathsf L_j\,\mathsf v_j\), with the nodal derivatives
\[
 \mathsf v_i=\sum_{j\ne i}\frac{(-1)^{i-j}\binom{96}{48+j}}{\binom{96}{48+i}}\,\frac{p_j-p_i}{i-j} .
\]
This is exact differentiation of the interpolant, since the weights are the derivatives of the cardinal polynomials at the nodes, with the diagonal recovered from constants.
Fix \(\tau\) to be the computed \(\mathsf v_0\) at the trial point.
One verifies
\[
\begin{gathered}
 .000077<\tau<.000078,\qquad\sum_j\|\mathsf L_j(\mathsf s_*)\|<5,\qquad|\mathsf v_i|<.01,\\
 \|p^{(1)}-\tau\|<.004\tau,\qquad\|p-(u_{2n}-1/2)\|<10^{-65}.
\end{gathered}
\]
The discarded norm in any product of the cardinal computation is below \(10^{-60}\), and every subproduct propagates perturbations by at most \(\prod_{i=1}^{48}(1+1/i)^2=2401\) since \(\|\mathsf s_*\|<1\).
So each cardinal has error below \(10^{-54}\).
The weight ratios in nodal differentiation cost less than \(2^{96}\), and each scalar node has error below \(10^{-55}\).
So the errors in \(p\) and \(p^{(1)}\) are below \(10^{-50}\) and \(10^{-22}\), and \(\|\mathcal R_h(X_*)\|<10^{-45}\).

Let \(\mathsf M\) be the matrix of the computed columns of \(\mathcal R_h'(X_*)\) through degree \(64\), including both scalar rows and columns, and let \(\mathsf M_\infty\) contain the parts of the same columns in degrees above \(64\).
Matrix norms are maximal absolute column sums.
With \(\mathsf N\) a dyadic approximate inverse fixed in the data, direct integer products give
\begin{equation}\label{eq:jacobian}
 \|\mathsf M\|<100,\qquad\|\mathsf M_\infty\|<.004,\qquad\|\mathsf N\|<10,\qquad\|\mathsf M\mathsf N-I\|<10^{-90}.
\end{equation}
The columns are computed as follows.
Let \(A_i\) be the derivative product from just after step \(i\) to the final image on the orbit of \(qx\), and let \(w_i\) be the sum of the corresponding products on the scalar orbit from just after step \(i\) to each later sample, weighted by its cardinal polynomial.
For a perturbation \(v\) of the uncorrected map put \(V_c(x)=v(x)-v(c)-(x-c)v'(c)\).
The difference row before division by \(\tau\) is
\begin{equation}\label{eq:column}
 p^{(1)}\dot{\mathsf s}+\sum_iw_iV_c(y_i)-\sum_iA_iV_c(u_i)-\bigl(\widehat G^{\circ512}\bigr)'(qx)\,x\,\dot q .
\end{equation}
For a variation of \(c\) replace \(V_c\) by \(2-(x-c)G''(c)\), which is the derivative of the corrected map also off the constraint surface, since the two occurrences of \(G'(c)\) cancel.
Its scalar rows are \(G'(c)-1\) and \(G''(c)\).
For the other columns take \(v=2G\mathsf s/q\) or \(v=2\log q\,G\,z^j\), with scalar rows \(v(c)\) and \(v'(c)\).
Any consecutive derivative product has norm below \(6\) by pairing, so \(\|w_i\|\le31\).
The derivative values at the computed arguments differ from the true ones by less than \(10^{-51}\), and the errors of the reverse recursions are below \(10^{-44}\).
So every computed column, including its high part, has error below \(10^{-15}\) in the full norm.
For \(j>64\) the affine and scalar terms are bounded using \(|c-1/2|<.11\) and \(j(.11)^{j-1}\), and the direct terms by \(21(.55)^j\), so \(\|V_c(u_i)\|,|V_c(y_i)|<30(.55)^j\).
Hence the whole column, except multiplication by \(p^{(1)}/\tau\), has norm below \(10^{-6}\), since \(608\cdot37\cdot30(.55)^{65}/.000077<10^{-6}\).
This is the infinite-dimensional part of the argument: finite inverses alone would not give it.

\emph{The inverse time.}
On the whole ball write \(t=x-c\) and \(\widehat G^{\circ2}(c+t)-c=t-\beta t^3+t^4\mathcal Q(t)\).
One verifies \(1.102<\beta_*<1.103\) and a bound \(.73\) for the part of \(\mathcal Q\) through degree \(36\) at radius \(1/8\).
The composed polynomial above degree \(36\) costs at most \(2\cdot2^{-37}8^4\), and moving the data within the ball costs less than \(.00001\).
So \(|\beta-1.1025|<.002\) and \(\|\mathcal Q\|_{1/8}<.75\), where \(\|\cdot\|_r\) is the weighted norm \(\sum|a_j|r^j\).
On the left arm put \(Y=1/(2\beta t^2)\), \(t=-(2\beta Y)^{-1/2}\).
For \(\Re Y>80\) the square is \(\Phi(Y)=Y+1+\mathsf d(t)\) with \(\mathsf d(0)=0\) and \(\|\mathsf d\|_{1/8}<.125\).
Indeed, with \(u=-\beta t^2+t^3\mathcal Q(t)\) one has \(\|u\|_{1/8}<.019\), the error in \((1+u)^{-2}-1\) after \(-2u\) is at most \(3.2\|u\|^2\), and so the step error is at most \(.75r/1.1+3.2(.019)^2/(2.2r^2)<.125\) with \(r=1/8\).
Since \(|t|/r<.68\) and \(\sup_jj(.68)^{j-1}<1.4\), \(|\Phi'(Y)-1|\le.5|Y|^{-3/2}\), and the real increment exceeds \(.875\).
So the products of derivatives along orbits converge locally normally to a function within \(.16\) of one, since \(\sum_{j\ge0}\frac12(80+.875j)^{-3/2}\le\frac12(80^{-3/2}+2/(.875\sqrt{80}))\).
Its primitive \(\mathcal U\), normalized by \(\mathcal U(Y_n)=n\) at the image \(Y_n\) of \(\widehat G^{\circ2n}(0)\), solves \(\mathcal U\circ\Phi=\mathcal U+1\), is univalent by the segment inequality, and has derivative tending to one.
It is the relative parabolic clock, since the clock of Lemma~\ref{le:abel} has the same limiting derivative and pullback forces equality of derivatives.
One finds \(\Re Y_n>260\), and the whole sample segment lies in \(\Re Y>80\).
For the algebra argument at time \(n\), \(|Y-Y_n|<5\) pointwise.
On the circle \(|Y-Y_n|=140\), \(|\mathcal U(Y)-n|\ge.84\cdot140\).
Consequently \(\Pi(n+w)=c-(2\beta\,\mathcal U^{-1}(n+w))^{-1/2}\) is holomorphic and bounded by one on \(|w|\le100\), also holomorphically in the data.
For \(|w|\le1\) the interpolation remainder is at most
\[
 \frac{100}{99}\cdot\frac1{100}\prod_{j=1}^{48}\frac{1+j^2}{100^2-j^2}<10^{-68},
\]
by Cauchy's formula with the nodal polynomial on \(|v|=100\).
Taylor expansion on the unit circle gives an error below \(3\cdot10^{-68}\) in \(\mathcal W\) at \(\|\mathsf s\|\le.645\), and below \(10^{-67}\) for the derivative in \(w\).
So \(\|\mathcal R-\mathcal R_h\|<10^{-62}\) on the ball, the derivatives differ by less than \(10^{-48}\) at its center, and \(\|\mathcal R\|<10^5\).
All of this uses one attracting chart, with no exponentially small subtraction between sectorial clocks.

\begin{lemma}\label{le:root}
Equation \eqref{eq:rootsys} has a real solution \(X_\infty\) with \(\|X_\infty-X_*\|<10^{-43}\), and \(\|\mathcal R'(X_\infty)^{-1}\|<12\).
On \([0,1]\), with \(\mathsf g=\log G\),
\[
\begin{gathered}
 .03338<q<.03339,\quad .3911<c<.3912,\quad .069<G(1)<.071,\\
 -3.21<\mathsf g'<-2.23,\quad -1.11<\mathsf g''<-.49,\quad|\mathsf g'''|<.51,\quad -2.67<\mathsf g\le0,\quad|G'|<2.31 .
\end{gathered}
\]
In particular \(G\) is strictly decreasing and strictly convex, \(\mathsf SG<0\), \(G(0)=1\), \(G(c)=c\) and \(G'(c)=-1\).
\end{lemma}

\begin{proof}
Let \(\mathsf D_0=\mathsf M\oplus I\) on the first \(67\) coordinates and the Taylor tail.
By \eqref{eq:jacobian}, \(\|\mathsf D_0^{-1}\|<10.01\).
On the head columns the difference from \(\mathcal R'(X_*)\) is at most \(.004\) plus the column and interpolation errors, and on the tail it is controlled by the bound \(10^{-6}\) above.
So \(\|\mathcal R'(X_*)-\mathsf D_0\|<.005\) and \(\|\mathcal R'(X_*)^{-1}\|<11\), since \(10.01\cdot.005<1\).
On the concentric ball of radius \(10^{-13}/2\), Cauchy's estimate in two variables with radii \(10^{-13}/4\) gives \(\|\mathcal R''\|\le2\cdot10^{32}\).
On the ball of radius \(10^{-43}\) the Newton map with the fixed inverse has derivative below \(10^{-8}\) and moves the center by less than \(2\cdot10^{-44}\), using \(\|\mathcal R(X_*)\|<10^{-45}+10^{-62}\).
So it has a unique fixed point, which is real by symmetry, with inverse norm below \(12\).
The bounds follow from the integer tests at \(X_*\), since evaluation through three derivatives on the half disk costs at most \(100\) times the norm.
The lower bound on \(|\mathsf g'|\) uses \(\mathsf g''<0\) and the left endpoint.
Then \(G''=(\mathsf g''+\mathsf g'^2)G>0\) and \(\mathsf SG=\mathsf g'''/\mathsf g'-\tfrac32(\mathsf g''/\mathsf g')^2-\tfrac12\mathsf g'^2<0\).
\end{proof}

At \(X_\infty\) the inverse-time identity gives \(W(qx)=\mathsf s(x)\) and \(W(0)=0\), so the return and the left profile satisfy the scale equation.
The right profile is obtained by one reversing step with time increment \(1/2\).

\begin{lemma}\label{le:identify}
The data \(X_\infty\) are the limiting data \((q_\infty,c_\infty,G)\) of Proposition~\ref{pr:limit}.
\end{lemma}

\begin{proof}
Replace \(1\) by \(\eul^{-A/2}\) in the second constraint and in the affine correction.
For small real \(A\ge0\) take the relative Abel time of the new square, normalized at \(\widehat G^{\circ512}(0)\) to equal \(n\).
On a fixed compact part of the left petal of the inverse disk these times converge holomorphically in the data as \(A\to0\), uniformly on a smaller data ball.
To see this, iterate a fixed further number of times into the sector of Lemma~\ref{le:abel}, simultaneously for the base and the compact, which is possible at \(A=0\) by the translation estimates above and persists by continuity, and apply the summable construction of Lemma~\ref{le:abel}.
So the inverse disk \(|w|\le1\) persists, substitution at \(\|\mathsf s\|<.65\) converges in \(\mathcal W\), and Cauchy's estimate gives convergence of the derivatives.
The invertibility in Lemma~\ref{le:root} and the implicit function theorem then give real solutions for all small \(A>0\).

For such a solution the relative time equals \(-\log E/A\) on the left for the normalized signed Koenigs coordinate \(E\) of \(G\) at \(c\), with \(E(0)=1\).
It exists along \([0,1]\): \(((G^{\circ2})')^{-1/2}\) is strictly convex with minimum one at \(c\) at the limit, and at small \(A>0\) its minimum is \(\eul^{A/2}-O(A^2)>1\), since its derivative at \(c\) is \(O(A)\).
So \((G^{\circ2})'<1\) on \([0,1]\), every real point enters the linearization disk, and \(E\) is decreasing with nonzero derivative.
Then \(E(qx)>0\), \(G(x)=E(qx)^d\) with \(d=2L/A\), \(E(G)=-\eul^{-A/2}E\), \(E(1)=-\lambda\) with \(\lambda=\eul^{-A/2}\) and \(\lambda^d=q\).
The Schwarzian chain rule gives \(\mathsf SE<0\), by summing the negative terms \(\mathsf SG(G^{\circ j})((G^{\circ j})')^2\), the terminal term tending to zero.
The interval \([-1,1]\) maps into itself under \(E(|x|^d)\), its copy \([-\lambda,\lambda]\) maps into \([E(q),1]\), disjoint from it since \(G(1)>q\), and the second image lies in the copy by the signed identity.
With \(U=E^{-1}\) on \([-\lambda,1]\), \(S_0(u)=-\lambda u\) and \(P_0(u)=U(S_0u)^{1/d}\), one has \(P_0(1)=1\), \(P_0'(1)=q<1\), \(P_0(-\lambda)>0\), and a small enlargement gives strict inclusions under \(P_0\) and \(S_0\).
Now \(U=q^{-1}U\circ P_0\) and \(\mathsf SU>0\), which is exactly the input of the lens induction in the proof of the persistence of the Epstein class \cite[Theorem~4.3 and Proposition~4.4]{Curve}.
So these solutions are doubling Epstein fixed points of order \(d=2L/A\).
By Proposition~\ref{pr:limit}, as \(A\to0\) they converge to the limit, and so \(X_\infty\) is the limiting data.
No uniqueness for arbitrary solutions of \eqref{eq:rootsys} is needed.
\end{proof}

\subsection{The two responses}\label{su:responses}

We compute \(\rho_q\) and bound \(\rho_\delta\) at \(X_\infty\).
In the chart \eqref{eq:rootsys} the left clock perturbed at fixed data is \(W+\epsilon(\eta(W)-\eta(0))\) with \(\eta(W)=\eul^{-2\pi iW}\).
Inverting at a prescribed time introduces a minus sign, and moving the term to the other side of \eqref{eq:rootsys} gives
\begin{equation}\label{eq:response}
 \mathcal R'(X_\infty)\dot X=\bigl(0,0,\Pi'(n+\mathsf s)\,\eta_1/\tau\bigr),\qquad\eta_1=\eul^{-2\pi i\mathsf s}-1 .
\end{equation}
On the constrained tangent the affine correction has zero variation.
The two real right sides \(\cos(2\pi\mathsf s)-1\) and \(-\sin(2\pi\mathsf s)\) give the real and imaginary parts of the complex response.

The response of \eqref{eq:response} is the response defining \(\rho_q\) and \(\rho_\delta\).
Indeed the differential of the time row is the differential of \(\mathsf s-W(qx)\) multiplied by \(\Pi'(n+\mathsf s)/\tau\), which is nonzero on the actual orbit.
In the first row of \eqref{eq:system} the corresponding factor is \(2\log q\,G\).
The two maps of tangent variables are inverse to each other by \(\dot G=G(2\log q\,\dot{\mathsf s}+2\mathsf s\dot q/q)\) and \(\dot c=\dot G(c)/2\), with identical constrained tangent coordinates.
Use the inverse of the first row of Lemma~\ref{le:firstrow} on functions vanishing at \(0\), with the second entry discarded.
It is a left inverse of the combined derivative at \(A=0\), and the relative forcing vanishes at the base.
The restriction of the solution of \eqref{eq:response} lies in its domain, so uniqueness identifies the two scalar responses.

The proposed solutions of \eqref{eq:response} are the two vectors obtained by multiplying \(\mathsf N\) by the first \(67\) entries of the right side, using the degree-\(84\) exponential test.
They have norms below \(9\).
Multiplication by \(\mathsf M\) leaves residuals below \(10^{-74}\), multiplication by \(\mathsf M_\infty\) leaves residuals below \(10^{-31}\) against the high part, and the discarded norm per product is below \(10^{-34}\).
By the column estimates the matrix error on either vector is below \(10^{-13}\), and the forcing error is below \(10^{-12}\), by the bound on \(p^{(1)}\), \(\|\eta_1\|<100\) and the interpolation estimate.
On the ball the true forcing has norm below \(10^7\), and its motion to the root is below \(10^{-21}\).
The derivative of \eqref{eq:rootsys} moves by at most \(2\cdot10^{-11}\) between \(X_*\) and \(X_\infty\).
With the inverse bound \(12\), each proposed solution has error below \(10^{-8}\).
This gives
\begin{equation}\label{eq:rhoq}
 -.087<\Re\rho_q<-.0866,\qquad -.0167<\Im\rho_q<-.0163 .
\end{equation}

For the eigenvalue, write for each real response \(\mathsf p=2\log q\,\dot{\mathsf s}+2\mathsf s\dot q/q\), \(\mathsf r_1=\mathsf g'\mathsf p+\mathsf p'\), \(\mathsf u_1=(\mathsf r_1'-\mathsf r_1\mathsf g')\mathsf g'-2\mathsf r_1\mathsf g''\), so that \(\dot G=G\mathsf p\) and, for \(M=1/G'\), \(\dot M'=-\eul^{-\mathsf g}\mathsf u_1/(\mathsf g')^3\).
The norm tests at radius \(1/2\) give \(\|G\mathsf p\|_{1/2}<5.8\), \(|(G\mathsf p)'(0)|<17\), and \(\|\eul^{-\mathsf g}\mathsf u_1\|_{1/2}<1800\) and \(<4300\) for the two real responses, using the degree-\(140\) test for \(\eul^{-\mathsf g}\).
The response error changes \(\mathsf p\) by less than \(10^{-6}\), its first two derivatives by less than \(2\cdot10^{-6}\) and \(10^{-5}\), and the base by less than \(10^{-36}\) through three derivatives.
With \(\|\mathsf g'\|_{1/2}<3.21\), \(\|\mathsf g''\|_{1/2}<1.11\) and \(\|\eul^{-\mathsf g}\|_{1/2}<16\), the error in the last numerator is below \(.1\).
So, on the real interval,
\begin{equation}\label{eq:respbounds}
 |\dot q|<.09,\qquad\|\dot G\|_\infty<6,\qquad|\dot G'(0)|<18,\qquad\|\dot M'\|_\infty<170\text{ and }<400
\end{equation}
for the two real responses respectively.

\begin{lemma}\label{le:cone}
The response of the marked eigenvalue satisfies \(\Re\rho_\delta>62\) and \(|\Im\rho_\delta|<39\).
\end{lemma}

\begin{proof}
Let \(T\) be the operator \eqref{eq:T} at the limit, \(v\) its cone eigenvector with \(v(0)=1\), and \(M=1/G'\).
By Proposition~\ref{pr:cone}, \(0<v\le1\) and \(\delta_\infty\ge1/q+1/G'(0)>29\), by Lemma~\ref{le:root}.
Also \(|M(0)|<.45\), \(\|M'\|_\infty<15\) and \(\|M''\|_\infty<55\).
Indeed \(M'=-\eul^{-\mathsf g}(1+\mathsf g''/\mathsf g'^2)\) with the parenthesis in \((0,1)\) and \(\eul^{-\mathsf g}<\eul^{2.67}<14.5\), and \(M''=\mathsf g'\eul^{-\mathsf g}(1+\mathsf g''/\mathsf g'^2)-\eul^{-\mathsf g}(\mathsf g'''/\mathsf g'^2-2\mathsf g''^2/\mathsf g'^3)\) is bounded by \(14.5(3.21+.51/2.23^2+2\cdot1.11^2/2.23^3)<55\).
Evaluating \(Tv=\delta v\) at \(0\) gives \(\delta=1/q+M(0)v(1)\), and differentiating gives \(\delta v'=v'(qx)+v'(G)+M'v(G)\).
So \(\|v'\|_\infty\le15/27<.56\), and differentiating once more,
\[
 \|v''\|_\infty\le\frac{55+15\cdot2.31\cdot.56}{29-.034-2.31}<3 .
\]
The eigenvector is differentiable in the data as a \(C^1\) function: subtract the eigen-equations at two parameter values, divide by the difference, and note that the quotient vanishes at \(0\), so its sup norm is bounded by that of its derivative.
The derivative equation for the quotient is then inverted by a geometric series of ratio at most \((2+\|M'\|)/\delta<1\), and strong continuity of the series gives the derivative, with the eigenvalue differentiated by the bordered solve.
Let \(D_v=\|\dot v'\|_\infty\) and \(D_\delta=|\dot\delta+\dot q/q^2|\).
Evaluating at \(0\) and differentiating the derivative equation give
\[
 D_\delta\le.45D_v+\frac{18}{(2.23)^2},\qquad
 12D_v\le.56|\dot\delta|+3(.09+6)+15\cdot.56\cdot6+\|\dot M'\|_\infty .
\]
The second inequality keeps the two terms in \(\dot v'\), \(M'\dot v(G)\), the two motions of the arguments of \(v'\), \(M'v'(G)\dot G\), and \(\dot M'v(G)\).
For the two real responses substitute \(|\dot\delta|\le|\dot q|/q^2+.45D_v+18/2.23^2\) in the second inequality, with \(|\dot q|<.087\) and \(|\dot q|<.0167\) respectively, by \eqref{eq:rhoq}.
With \eqref{eq:respbounds} this gives \(D_v<25\) and \(D_v<42\) for the two real responses, and then the first inequality gives \(D_\delta<15\) and \(D_\delta<23\).
For the complex response \(\rho_\delta=\dot\delta\) this gives \(\Re\rho_\delta\ge-\Re\rho_q/q^2-15>.0866/.03339^2-15>62\) and \(|\Im\rho_\delta|\le|\Im\rho_q|/q^2+23<.0167/.03338^2+23<39\).
Only the unperturbed eigenvector uses the cone, and no positivity of a complex perturbation is assumed.
\end{proof}

\subsection{The horn coefficient}\label{su:horn}

The horn coefficient \(\mathsf h\) of \eqref{eq:horn} is the first nonconstant Fourier coefficient of an exponentially ill-conditioned transition.
We extract it at an ordinary point by a coefficient estimate for schlicht functions.

\emph{The disk normalization.}
On the left arm, in the lower time quadrant \(\Re W>0\), \(\Im W<0\), the inverse logarithmic chart of Lemma~\ref{le:wings} gives the point with attracting time \(W\) in the lower spatial half-plane.
Compose it with the repelling time \(\Psi\) there.
The composition \(\mathsf t(W)\) is univalent, as a composition of univalent maps.
The identity \(\mathsf t(W+1)=\mathsf t(W)+1\) extends \(\mathsf t\) to the lower half-plane by translation, and it stays injective, since two points can be translated together into the original quadrant.
On the punctured unit disk put \(\mathsf F_0(\xi)=\exp(-2\pi i\,\mathsf t(W))\) with \(\xi=\exp(-2\pi iW)\).
If two images agree, the values of \(\mathsf t\) differ by an integer, and injectivity after translation gives equal disk arguments.
So \(\mathsf F_0\) is injective on the punctured disk, and its isolated singularity at \(0\) is not essential, by Picard's theorem.
The loop \(W\mapsto W-1\) winds once positively about \(0\) in both the \(\xi\)-plane and the \(\mathsf F_0\)-plane, so \(\mathsf F_0\) has a simple zero at \(0\).
The function \(\mathsf F=\mathsf F_0/\mathsf F_0'(0)\) is schlicht with \(\mathsf F'(0)=1\).
By Lemma~\ref{le:halfstep} the first coefficient of \(\mathsf t-W\) on the left arm is \(-\mathsf h\), so
\[
 \mathsf F(\xi)=\xi+a_2\xi^2+\cdots,\qquad a_2=2\pi i\,\mathsf h .
\]
Also \(\xi\mathsf F'(\xi)/\mathsf F(\xi)=\mathsf t'(W)\).

\begin{lemma}\label{le:area}
Put \(\kappa=\mathsf t'(W)\) at a point with \(\xi=\eul^{-2\pi iW}\) in the unit disk and \(\kappa\ne0\).
Then
\[
 \Bigl|a_2-\frac{\kappa-1}{\kappa\,\xi}\Bigr|\le\Bigl(\sum_{j\ge1}\frac{(1+j/|\kappa|)^2}{j}|\xi|^{2j}\Bigr)^{1/2}.
\]
\end{lemma}

\begin{proof}
Write \(1/\mathsf F(\xi)=1/\xi-a_2+\sum_{j\ge1}b_j\xi^j\).
The map \(1/\mathsf F(1/\zeta)\) is injective on \(|\zeta|>1\) with pole coefficient one at infinity, so the area theorem gives \(\sum j|b_j|^2\le1\).
From \(\kappa=\xi\mathsf F'/\mathsf F\) one gets \(\kappa Q=-\xi Q'\) for \(Q=1/\mathsf F\), that is,
\(\kappa(1/\xi-a_2+\sum b_j\xi^j)=1/\xi-\sum jb_j\xi^j\).
Solving for \(a_2\) and applying the Cauchy--Schwarz inequality with the area theorem gives the bound.
\end{proof}

The quotient \(\kappa\) is computed from the return.
At a spatial point \(x\) of the lower half of the unit disk about \(1/2\) put \(W=\mathsf s(x)\), the time of \(qx\).
The inverse logarithmic identity continues from the real interval, so \(\kappa=q\Psi'(qx)/\mathsf s'(x)\).
The derivative \(\Psi'\) is transported by the identity of Lemma~\ref{le:halfstep}, \(\Psi'(G(a))G'(a)=\Psi'(a)\), along an inverse orbit.

\begin{lemma}\label{le:horn}
The horn coefficient satisfies \(\Re a_2>.34\) and \(|\Im a_2|<.22\), where \(a_2=2\pi i\mathsf h\).
\end{lemma}

\begin{proof}
Use \(x_*=1/2-.99i\) and \(W=\mathsf s(x_*)\).
Along the vertical segment to \(x_*\), \(\Re\mathsf s>0\), since the constant coefficient of \(\mathsf s\) exceeds \(.17\) and the part from degree two on has norm below \(.08\).
The linear coefficient exceeds \(.389\) and the derivative tail has norm below \(.16\), so \(\Im W<0\).

The trial inverse orbit consists of \(203\) complex rationals \(a_j\).
One verifies that \(a_0\) is within \(10^{-89}\) of \(q_*x_*\), that \(.03<(-1)^{j+1}\Im a_j<.78\) and \(|a_j-1/2|<.85\), that \(G_*(a_j)\) is within \(10^{-54}\) of \(a_{j-1}\) for \(j\ge1\), and that \(|G_*'(a_j)|>.0099\).
For the actual map the seed and step errors are below \(10^{-39}\), by Lemma~\ref{le:root}.
The branch is the right one.
On the disk of radius \(.85\) the real part of \(\mathsf s'\) is positive, and along the vertical segment from the real axis to each point \(|\Im\mathsf g|\le6.8\cdot.549\cdot.78<\pi\), so \(G\) exchanges the half-planes.
On the real diameter \(G\) is positive and decreasing with nonzero derivative, so the inverse germ continues there and agrees on the adjacent half-plane with \(I\), and vertical continuation gives the assertion at the test points.

Small defects in this orbit can be used without controlling a long numerical inverse trajectory.
At a point at distance \(y\) from the boundary of its half-plane, a univalent time has the expansion \(\Psi(a+u)-\Psi(a)=\Psi'(a)(u+\sum_{j\ge2}d_ju^j/y^{j-1})\) with \(|d_j|\le j\), by the coefficient theorem for schlicht functions on the inscribed disk.
So at distance below \(10^{-39}\) with \(y>.029\) the relative change of the derivative is below \(10^{-35}\).
Transport the derivative identity directly at the test points, replacing \(G(a_j)\) by \(a_{j-1}\) in the argument of \(\Psi'\), and \(G'(a_j)\) by its polynomial value, at a relative cost below \(10^{-35}\) each, by Cauchy's estimate at radius \(.1\) and the derivative floor.
Hence
\[
 \Psi'(q x_*)=\frac{\Psi'(a_{200})}{\prod_{j=1}^{200}G_*'(a_j)}(1+\vartheta_1),\qquad|\vartheta_1|<10^{-31}.
\]
Put \(t_1=a_{202}-a_{200}\), \(t_2=a_{198}-a_{200}\) and \(y=-\Im a_{200}\).
One verifies \(y>.068\), \(.005y<|t_1|,|t_2|<.006y\) and \(|t_1-t_2|>.01y\).
The two time increments are \(-1\) and \(1\) up to errors below \(10^{-30}|\Psi'(a_{200})|\), by the exact square identity at \(a_{202}\) and \(a_{200}\), with the forward images replaced by their trial values.
The derivative of the quadratic interpolant through the three times with exact unit increments is
\[
 D_*=\frac{t_1^2+t_2^2}{t_1t_2(t_1-t_2)} .
\]
Its two Lagrange weights have moduli at most \(120/y\), linear moment one, quadratic moment zero and cubic moment \(-t_1t_2\).
So the relative error of \(D_*\) as an approximation to \(\Psi'(a_{200})\) is at most \(240\sum_{j\ge3}j(.006)^j+240\cdot10^{-30}/y<.00017\).
Denote by \(\kappa_*\) and \(\xi_*\) the values obtained by substituting \(D_*\), \(\mathsf s_*'\), \(q_*\) and the polynomial exponential.
One verifies
\[
 .092<|\xi_*|<.094,\qquad|\kappa_*-(1.0365-.0374i)|<.0001,\qquad\Bigl|\frac{\kappa_*-1}{\kappa_*\xi_*}-(.542-.013i)\Bigr|<.001 .
\]
Complex Horner evaluation and each complex quotient lose at most two units per operation, the derivative product uses exact Gaussian integer multiplication with one rescaling, its modulus lies between \(1\) and \(10^6\), \(|\mathsf s_*'(x_*)|>.30\) and \(|t_1t_2(t_1-t_2)|>10^{-11}\).
So the rescaling errors are below \(10^{-80}\), and \(|\kappa-\kappa_*|<.0002\), \(|\xi-\xi_*|<10^{-35}\).
In particular \(|\kappa|>1\), the center \((\kappa-1)/(\kappa\xi)\) moves by less than \(.003\), and the right side of Lemma~\ref{le:area} is below \(2|\xi|/(1-|\xi|^2)<.192\), since \((1+j)^2/j\le4j\).
The margins are \(.542-.001-.003-.192=.346\) and \(.013+.001+.003+.192=.209\).
\end{proof}

A transition with nonzero higher modes but zero first mode would violate this lower bound.
The estimate concerns the first index only.

\begin{remark}[Numerical values]\label{re:stokesnum}
Collocation of the limiting problem, with the spatial degree raised from \(29\) to \(34\), gives the following estimates, which are not enclosures and are used in no proof.
In the notation of Proposition~\ref{pr:lateral}, \(\mathsf h\approx-0.000392217-0.084493714\,i\), \(\mathsf c_q\approx-0.001356955+0.007342295\,i\), \(\mathsf c_\delta\approx1.0529468-6.8296431\,i\) and \(\mathsf k\approx1.58996\cdot10^{-6}\).
The residues are then \(R_q\approx-3.716\cdot10^{-9}\) and \(R_\delta\approx3.456\cdot10^{-6}\).
These very small residues explain why the first few dozen coefficients of the series show no clear sign of the singularity.
\end{remark}

\subsection{The values of the logarithmic germs at the first action}\label{su:firstindex}

This subsection proves the signs of \(B_q(0)\), \(B_{q^{-1}}(0)\) and \(B_\delta(0)\) in Theorem~\ref{th:stokes}(3), and the bounds used for \eqref{eq:gammaineq}.
The residues used the limiting responses and the horn coefficient.
The values at \(0\) need one more order in \(\nu\): the multiplier jet through order two, the mixed variation of the matching in the order and the clock forcing, and the order derivatives of the horn coefficient and of the eigenvalue response.
As before, the finite inequalities are exact integer comparisons.
They are checked with the same integer arithmetic on trial jets computed from the trial center, and only the integer tests on the actual witnesses are used.
The program is described in the ancillary files.

\emph{Reduction.}
Fix \(\nu\) and perturb the left clock by \(W_-\mapsto W_-+\epsilon\eta_1(W_-)\), \(\eta_1(W)=\eul^{-2\pi iW}-1\), in the reconstruction of the left wing, as in Section~\ref{su:lateral}, keeping the multiplier constraint at order \(\nu\).
Let \(\rho_\phi(\nu)\) be the formal series in \(\nu\) of the derivatives at \(\epsilon=0\) of the readouts \(\phi=q,\delta\), so that \(\rho_\phi(0)=\rho_\phi\).
Let \(\mathsf h(\nu)\) be the formal series of the coefficient of \(\eul^{-2\pi iW_+}\) in the repelling minus the attracting time on the right arm, computed from the clock jets of Lemma~\ref{le:clockjet} below at the matched data of order \(\nu\), so that \(\mathsf h(0)=\mathsf h\).
A dot denotes the coefficient of \(\nu\) at fixed time.
Write \(L=L_\infty+L_1\nu+L_2\nu^2+O(\nu^3)\) and \(\gamma_2=\pi^2(L_2-L_1^2/L_\infty)/L_\infty^2\).
The first coefficient of \(\phi^+-\phi^-\) in \(Z=\eul^{-t_*d}\) has the formal expansion
\begin{equation}\label{eq:firstcoef}
 E_\phi(\nu)=2i\,\eul^{(t_*-\pi^2/L)/\nu}\,\Im\bigl(\mathsf h(\nu)\rho_\phi(\nu)\bigr),
\end{equation}
with the imaginary part taken coefficientwise on the real formal solution.
Indeed, replacing the action in the perturbation by the action at the unperturbed data costs only the second exponential order.
The half-step of Lemma~\ref{le:halfstep} holds for the straight clocks before expansion, hence coefficientwise, and it fixes the phase as in Lemma~\ref{le:transfer}.
The factor \(q^\nu\) in the multiplier constraint supplies the implicit term \(2\nu\widehat\phi'c_L/(1-2\nu\widehat L')\) of the proof of Proposition~\ref{pr:lateral}, so no derivative of the action is added a second time.
Under \(W\mapsto W+\epsilon\eta_1(W)\) the inverse time at a prescribed value \(s\) is \(s-\epsilon\eta_1(s)\) modulo \(\epsilon^2\), which gives the sign below.
It is the expansion of the upper-minus-lower difference of \(\mathsf kM_\phi\) in the proof of Proposition~\ref{pr:lateral}, so Proposition~\ref{pr:lateral}(3) gives \(R_\phi=-[\nu^0]E_\phi/(2\pi i)\) and \(B_\phi(0)=-[\nu^1]E_\phi/(2\pi i)\).
It is also the coefficient \(C_{\phi,1}\) of Theorem~\ref{th:bankcoef}.
Expanding the exponential to first order, with \(\mathsf k=\exp(\pi^2L_1/L_\infty^2)\),
\begin{equation}\label{eq:IN}
 I_\phi=\Im(\mathsf h\rho_\phi),\quad
 N_\phi=\gamma_2I_\phi+\Im\bigl(\dot{\mathsf h}\rho_\phi+\mathsf h\dot\rho_\phi\bigr),\qquad
 R_\phi=-\frac{\mathsf k}{\pi}I_\phi,\quad B_\phi(0)=-\frac{\mathsf k}{\pi}N_\phi .
\end{equation}
The variation of \(\mathsf h\) is along the unforced solution, since its variation with the forcing enters only at the second exponential order.
The constrained jets are essential.
A free first response \(\rho(\nu)=\rho_0(1-(\gamma_2+\dot{\mathsf h}/\mathsf h)\nu)\) with \(\Im(\mathsf h\rho_0)\ne0\) would give the same nonzero residue and \(N=0\).

\begin{proposition}\label{pr:firstindex}
One has \(15.63644<-L_1<15.63647\), \(70.09<\gamma_2<70.10\),
\[
 |\mathsf h-(-.000392217-.084493714\,i)|<10^{-7},\qquad|\dot{\mathsf h}-(-.029507158-.010676518\,i)|<.0005,
\]
and
\[
 .00734<I_q<.00735,\quad .387<N_q<.390,\quad -7<I_\delta<-6,\quad -164<N_\delta<-158 .
\]
Consequently \(B_q(0)<0\), \(B_{q^{-1}}(0)>0\) and \(B_\delta(0)>0\).
\end{proposition}

The proof occupies the rest of this subsection.
We use the notation of Section~\ref{su:root}.
Let \(g\) be the corrected map \(\widehat G\) with \(1\) in its derivative constraint replaced by \(q^\nu\).
In \(t=x-c\) its square at the unperturbed multiplier has cubic coefficient \(-\beta\), which we keep at its base value.
On the attracting petal use \(Y=1/(2\beta t^2)\) and the square.
On the repelling petal use \(Y=-1/(2\beta t^2)\) and the inverse square, whose increasing coordinate is minus forward time.

\begin{lemma}\label{le:clockjet}
Let the anchor satisfy \(260<\Re Y_a\) and \(|Y_a|<400\), and consider paths in the data and \(\nu\) whose coefficients of degrees one and two have sum norms below \(25\) and \(3000\).
Suppose that the first two path coefficients of the anchor, in the unperturbed time of the moving centered point, are below \(10^{18}\) and \(10^{34}\).
Then the inverse time \(\Pi(n+w)\) has path coefficients of degrees \(0,1,2\) holomorphic on \(|w|\le125\) and bounded there by \(1\), \(10^{24}\) and \(10^{49}\).
The same bounds hold on the repelling petal with time reversed, under the corresponding anchor bounds.
In the repelling application we use only the coefficients of degrees zero and one, so only the first anchor bound is needed there.
For the interpolant on the nodes \(-48,\dots,48\), the error divided by the respective bound is at most \(\frac r{125-r}\prod_{j=1}^{48}\frac{r^2+j^2}{125^2-j^2}\) on \(|w|\le r\), which is below \(3\cdot10^{-80}\) at \(r=1\) and \(6\cdot10^{-75}\) at \(r=5\).
\end{lemma}

\begin{proof}
At the base, on \(\Re Y>80\), the forward step in the chosen orientation is \(Y+1+\mathsf d(Y)\) with \(|\mathsf d|<.125\) and \(|\mathsf d'|\le.52|Y|^{-3/2}\).
For the attracting step this is the estimate of Section~\ref{su:root}.
For the repelling step invert the same expansion on the circle of radius \(.125\) about \(-Y-1\).
The displacement bound of Section~\ref{su:root} is a power-series bound in \(t\), so it applies there, with strict room in \(.75r/1.1+3.2(.019)^2/(2.2r^2)<.125\).
Inversion loses a factor below \(1/(1-.5\cdot80^{-3/2})\), which \(.52\) covers.
So the derivative of the limiting relative time \(\mathcal U\), zero at the anchor, differs from one by less than \(.16\), since \(.52(80^{-3/2}+2/(.875\sqrt{80}))\) bounds the sum of the derivative errors.
In time the distance of the \(j\)-th iterate to the edge is at least \(.84(180+.875j)>146+.70j\), so the inverse is defined on \(|w-j|\le146+.70j\), where \(|Y|\le2(500+j)\).

In the base time the varied step is \(w+1+\varphi_1(w)\omega+\varphi_2(w)\omega^2\) in the path variable \(\omega\), with \(|\varphi_1|\le10^9(500+j)\) and \(|\varphi_2|\le10^{19}(500+j)^2\) on these disks.
Indeed on the path circle of radius \(10^{-7}\) the data move by less than \(2.6\cdot10^{-6}\), and the centered varied square and its local inverse at fixed \(Y\) have values of modulus below \(3|Y|\), by Rouch\'e's theorem on \(|t|\le.076\) with the centered expansion of Section~\ref{su:root}.
Cauchy's estimate bounds the two coefficients in \(Y\) by \(6\cdot10^7(500+j)\) and \(6\cdot10^{14}(500+j)\), and composition with \(\mathcal U\), where \(|\mathcal U'|<1.16\) and \(|\mathcal U''|<2\), gives the bounds.
Write the moving inverse as \(w+V_1(w)\omega+V_2(w)\omega^2\).
With \(\Delta V(w)=V(w+1)-V(w)\),
\[
 \Delta V_1=\varphi_1,\qquad\Delta V_2=\varphi_2+\varphi_1'V_1 .
\]
The required solutions are those of polynomial growth on narrow cones about the positive time ray, which have no periodic summand once the value at \(0\) is fixed.
On the attracting side this follows from the primitive and defect of Lemma~\ref{le:abel}.
In a narrow attracting sector the primitive coefficients through degree two grow polynomially, and on disks of radius \(c_0/(|Y|+m)\) up to step \(m\) a defect of degree \(k\) is \(O((|Y|+m)^{-7+k})\).
This is summable through \(k=2\), and the bound at \(k=3\) on the retained part controls the Taylor remainder of order two.
The real tail beyond \(m\asymp|A|^{-1}\) is \(O(|A|^6)\) on the ray where the center attracts, which identifies the jets of the primitive with those of the cylinders.

For the reversed step put \(\zeta=-z,\ u=iv,\ A'=-A\) in the model chart.
The inverse model in \(v\) is the time-one map with linear term \(-A'v\) and cubic term \(-Bv^3\).
The inverse exact map differs from the inverse model by \(u^3(A+Bu^2)\) times a bounded analytic function.
The inverse maps have the same linear and quadratic jets and fix the same two noncentral roots, so uniform division on a fixed circle gives the factorization.
The finite band comparison therefore applies on the reversed side.
On the ray \(A'<0\) use its normalized outer end and on \(A'>0\) its normalized central end.
At the outer end the matched factor gives \(O(|A'|\eul^{-2|A'||\Re\zeta|})\) for the deviation from the limiting translation and \(O(|\Re\zeta|^{-2})\) for the derivative error.
Multiplying by the inverse limiting displacement normalizes the translation to one.
The normalized clock has derivative \(1+O(1/R+|A'|)\) on the band.
Comparing it with the same finite cylinder via the periodic difference gives an error \(O(\eul^{-\gamma n})\) in relative values at either straight end for \(|A'|n<\pi-\epsilon\).
The Taylor disks about zero give the same coefficient jets on both rays.
No absolute time constant is differentiated.
For the last implication choose \(n=\lfloor c/|A'|\rfloor\) inside a smaller Taylor disk.
The successive differences have Taylor bounds by Cauchy's estimate with radius comparable with \(1/n\) and exponentially decaying numerators, and they sum with all Taylor remainders of fixed order, with a further fixed margin in \(c\).

For the bounds, continue from the narrower cone by the recurrence.
A high derivative tends to zero under large positive translations, by polynomial growth and Cauchy's estimate.
Integrating back, the difference between \(V_1'''\) and \(-\sum_{l\ge0}\varphi_1'''(w+l)\) is a periodic polynomial, hence a constant.
A nonzero constant would give growth \(j^3\) at the integers, while the right side sums to \(O(j^2)\) and integrating the decaying derivative sum costs at most \(O(j^2\log j)\).
So, with Cauchy radii \(.015(500+j+l)\), \(|V_1'''|\le3\cdot10^{15}/(499+j)\) on \(|w-j|\le137+.67j\).
The values at \(0,1,2\) give \(|V_1'(0)|,|V_1''(0)|<10^{15}\), and integration gives \(|V_1|<10^{16}(500+j)^3\), hence \(|\varphi_2+\varphi_1'V_1|<10^{28}(500+j)^3\).
The same argument at order five, with growth \(j^5\) against \(O(j^4\log j)\), gives \(|V_2^{(5)}|<10^{40}/(499+j)\) on \(|w-j|\le128+.64j\).
The values of \(V_2\) at \(0,\dots,4\) are below \(10^{38}\), and interpolation at these nodes with remainder at most \(10^{40}\,129^5/(499\cdot5!)\) gives \(|V_2|<10^{48}\) on \(|w|\le125\).
Composing the spatial inverse, with Cauchy's estimate at margin one for its first and second derivatives, gives the lemma.
The interpolation bound is the nodal Cauchy formula on \(|w|=125\), applied separately to the three degrees.
\end{proof}

\emph{The matching jets.}
Use commuting variables \(u,v\) with \(u^2=v^2=0\), and the three substitutions \(\nu=u+v,\ \epsilon=0\) and \(\nu=u,\ \epsilon=v\) with the real and the imaginary part of \(\eta_1\).
In each, solve
\begin{equation}\label{eq:jetsys}
 G(c)-c=0,\qquad G'(c)+q^\nu=0,\qquad\bigl\{\Pi(n+\mathsf s-\epsilon\eta_1(\mathsf s))-g^{\circ2n}(qx)\bigr\}/\tau=0 .
\end{equation}
The mixed slot \(uv\) of the first substitution is twice the ordinary second coefficient.
This row is equivalent to the first matching row, because the time shift of period one commutes with translation and vanishes at the base.
At degree zero it is \eqref{eq:rootsys}, and at each later degree the same inverse of norm below \(12\) applies.
The trial jets \(X_{0*},X_{u*},X_{v*},X_{uv*}\) have the following coefficients of \(q\) and \(c\).
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lrrrrrr}
 & \(\nu\) & \(\nu^2\) & \(\Re\eta_1\) & \(\Im\eta_1\) & mixed \(\Re\eta_1\) & mixed \(\Im\eta_1\)\\
\hline
\(q\) & \(.52196144\) & \(-1.06009204\) & \(-.08682111\) & \(-.01646285\) & \(1.49942831\) & \(2.31668979\)\\
\(c\) & \(1.15416572\) & \(-4.38120849\) & \(-.85143725\) & \(.58524861\) & \(-.62336897\) & \(.33800930\)
\end{tabular}
\end{center}
The matching uses spatial cutoff \(132\).
It verifies that the computed unscaled defects are below \(10^{-69}\), \(10^{-65}\), \(10^{-40}\) and \(10^{-37}\) in the four slots.
It also verifies the following bounds: the map tails above degree \(110\) are below \(10^{-55}\), the orbit arguments are within \(.54\) of \(1/2\), the first and mixed argument slots are below \(10^4\) and \(10^7\), the derivatives on the orbit are below \(2.4\), and the products of aligned pairs are below \(.996\).
So a local error per step propagates with total factor below \(4000\), by pairing.
The derivative of a composition in the mixed slot is \(f_0'x_{uv}+f_0''x_ux_v+f_u'x_v+f_v'x_u+f_{uv}\), with all terms kept.
The base defect, the exponential defect of Section~\ref{su:root}, the cardinal bound \(5\) and Lemma~\ref{le:clockjet} give a true base defect below \(2\cdot10^{-69}\), and the inverse gives the first bound below.
Next replace only the base by the true one.
Its corrected map changes by at most \(2000\cdot10^{-63}\), so the orbit arguments move by less than \(10^{-56}\).
For the two first slots the additional local error is below \(5\cdot10^{-51}\) per step, by \(|g''|<21\), first argument slots below \(10^4\), first map derivatives below \(1001\), and the second and third differentials \(10^{12}\) and \(10^{18}\) of the corrected map in the free data on a ball of radius \(10^{-5}\), from Cauchy's estimate.
So the first orbit errors are below \(2\cdot10^{-47}\), and the true unscaled row errors are below \(4\cdot10^{-46}\) in the unforced direction and \(2\cdot10^{-40}\) in the forcing direction, where the trigonometric error \(10^{-44}\) is multiplied by the time derivative, of norm below \(.001\).
Finally replace both first slots by the true ones.
The first orbit errors become \(10^{-27}\), the local mixed error per step is below \(10^{-21}\), dominated by \(2\cdot21\cdot10001\cdot10^{-27}\), and the mixed orbit errors are below \(4\cdot10^{-18}\).
In the interpolation row the mixed nodal error costs less than \(3\cdot10^{-17}\), the other slots less than \(10^{-18}\), and the scalar constraints obey the same bound \(10^{-17}\).
The inverse of norm below \(12\), used only at the base, then gives the true jets with
\begin{equation}\label{eq:jeterr}
 \|X_0-X_{0*}\|<10^{-63},\quad\|X_u-X_{u*}\|<10^{-40},\quad\|X_v-X_{v*}\|<10^{-34},\quad\|X_{uv}-X_{uv*}\|<10^{-10} .
\end{equation}

These are the jets of the first-row chart of Lemma~\ref{le:firstrow}.
Restrict both to a common thin neighborhood of the interval.
At the first unmatched degree their difference is a homogeneous solution, whose forcing cancels.
The unknown in the derivative of the reconstruction is evaluated at the points \(G^{\circ j}(qz)\) and at fixed central points, by the Abel orbit sum.
All the maps \(G^{\circ j}Q\) take a slightly enlarged connected working interior of \(K\) into a common compact subset of it, contained in a relatively compact subdomain.
The ratio of the hyperbolic densities of the ambient domain and the subdomain is strictly below one on that compact set, so these maps contract the hyperbolic metric by a uniform factor.
Real orbits remain real, so long compositions enter the thin tube uniformly on compacta.
Pullback extends a thin-tube kernel vector to the whole domain, with the same normally convergent defects and central evaluations.
So it vanishes by Lemma~\ref{le:firstrow}, and the jets agree by induction.
The inverse applies after division by the fixed \(\tau\), in the coordinates of Section~\ref{su:root}.

\emph{The horn coefficient and its order derivative.}
On the left lower-time overlap put \(T(W)=\Psi(X_-(W))\), where \(X_-\) is the inverse attracting time.
By Lemma~\ref{le:halfstep} the left coefficient of \(T-W\) is \(-\mathsf h\), so
\[
 T'(W)=1+2\pi i\,\mathsf h\,\eul^{-2\pi iW}+\cdots,
\]
and the same holds for the varied coefficient.
Indeed the reversing map gives a half step on the attracting side and a constant shift between the repelling coordinates, by commuting with the square at the backward end, where the two outer multipliers coincide.
The constant of the repelling clock drops out of the derivative.
Take the sixteen points \(W_j=n-1/2+j/16-4i\), \(0\le j<16\).
Interpolate the attracting inverse at \(W_j\), with its time derivative and their order variations, and follow \(1248\) inverse steps of the reversing map.
With positions \(x_i\), order variations \(u_i\), time derivatives \(w_i\) and mixed derivatives \(z_i\), put \(a_i=G'(x_i)\) and
\[
 G(x_i)=x_{i-1},\quad u_i=\frac{u_{i-1}-\dot G(x_i)}{a_i},\quad w_i=\frac{w_{i-1}}{a_i},\quad z_i=\frac{z_{i-1}-(\dot G'(x_i)+G''(x_i)u_i)w_i}{a_i}.
\]
At \(J=1152\) interpolate the inverse repelling velocity \(b\) from \(x_{J-2k}\), \(|k|\le48\), by differentiation at zero, and \(\dot b\) with the same weights on \(u_{J-2k}\), which accounts for the motion of the terminal point.
Translation of the repelling coordinate through \(J/2\) full steps gives
\begin{equation}\label{eq:Tprime}
 T'=w_J/b,\qquad\dot T'=(z_J-T'\dot b)/b .
\end{equation}
At the sixteen points and at the control \(n-2.5i\), one has forward defects of the inverse steps below \(10^{-90}\), \(|x_i-1/2|<1/\sqrt2\), \(|x_i-c_*|<.5\), \((-1)^{i+1}\Im x_i>10^{-4}\), \(|a_i|>1/\sqrt{10}\), prefix products of modulus between \(1/\sqrt{1600000}\) and \(2\), and \(|b|>5\cdot10^{-5}\).
At \(J\) the real part relative to the center is below \(.002\) and \(.037<-\Im x_J<.039\), so the repelling anchor satisfies Lemma~\ref{le:clockjet}.
Measure the error at step \(i\) after multiplication by the trial prefix product, so that the homogeneous factor is one.
The initial errors are \(10^{-48},2\cdot10^{-27},10^{-48},10^{-26}\) by Lemma~\ref{le:clockjet}, \eqref{eq:jeterr} and the cardinal bound \(10^6\) on \(|w|\le4.3\).
The true maps differ from the trial ones on the orbit by at most \(10^{-58}\) and \(10^{-35}\) through two spatial derivatives.
The preimages are the actual inverse branch, as in Lemma~\ref{le:horn}.
Summing the four recurrences over \(1248\) steps gives scaled errors below \(3\cdot10^{-45}\), \(3\cdot10^{-27}\), \(10^{-38}\) and \(4\cdot10^{-19}\).
With the nodal derivative weights of absolute sum below \(10\), the errors of \(T'\) and \(\dot T'\) from \eqref{eq:Tprime} are below \(10^{-28}\) and \(3\cdot10^{-14}\).

The limiting \(X_-\) extends to the lower time half-plane as a holomorphic map into the lower spatial half-plane, by translating far to the right and applying a power of \(I^{\circ2}\).
On the line \(\Im W=-2.5\) the left samples and the intermediate half steps satisfy \(|x-c_\infty|<.501\), and the infinite tails stay on their petals by Lemma~\ref{le:clockjet}.
Schwarz--Pick for the inverses and the maximum principle then give \(|x-c_\infty|<.62\) on and below the line.
The first variations continue there: translate to a deep attracting entry and differentiate the finite inverse chain, and go back to a deep repelling entry for the repelling time.
On overlaps the prescriptions agree by the differentiated Abel equations, with one common repelling constant.
Near the lower imaginary end the two sectorial time expansions meet in the sector about \(\arg t=-3\pi/4\), where the primitive and defect construction works on each side because \(|Y\pm j|\gtrsim|Y|+j\).
This identifies the differentiated constructions with the coefficient of Lemma~\ref{le:recursion} and gives polynomial growth as \(\Im W\to-\infty\) on a period.
So \(T'-1\) and \(\dot T'\) have only negative frequencies.
On the disk of radius \(.6\) about \(n-2.5i\), Schwarz--Pick bounds the inverse derivative products by \(2\cdot10^4\).
With the starting variation below \(10^{24}\) and \(|\dot G|<51\), the terminal variation is below \(10^{30}\), and \(|T'|<2\) there by the coefficient bound for schlicht functions.
Differentiating the inverse identity and Cauchy's estimate give \(|\dot T'|<10^{39}\) on the line \(\Im W=-2.5\).
The mean of \((T'-1)\eul^{2\pi iW}/(2\pi i)\) over the sixteen points gives \(\mathsf h\) plus the aliased modes \(1+16l\), \(l\ge1\), and likewise for \(\dot T'\).
Their total is at most \(10^{39}\eul^{5\pi}\eul^{-48\pi}/(2\pi(1-\eul^{-48\pi}))<10^{-19}\).
The error \(3\cdot10^{-14}\) costs at most \(1.4\cdot10^{10}\cdot3\cdot10^{-14}<.00042\) after multiplication by \(\eul^{8\pi}/(2\pi)\).
The Fourier weights, computed with Machin's formula and \(240\) Taylor terms, place the averages within \(2\cdot10^{-9}\) of the centers in Proposition~\ref{pr:firstindex}.
This proves the bounds on \(\mathsf h\) and \(\dot{\mathsf h}\).
As a control, \(2\pi i\mathsf h\) satisfies both inequalities of Lemma~\ref{le:horn}.

\emph{The spectral jet.}
Let \(v(0)=1\), \(\Lambda=\delta\), \(M=1/G'\) and \(Tv=v(qx)/q+Mv(G)\), with \(C^j\) norms on \([0,1]\).
Lift the induced eigenfunction by the series of Theorem~\ref{th:allorders} at the base.
After a fixed entry \(|G'|^{\pm1}\) are close to one, so any fixed number of spatial and parameter derivatives of a word of length \(j\) is \(O((1+\varepsilon)^j)\) for every \(\varepsilon>0\).
So the factor \(\Lambda^{-j}\) permits the formal lift through both variations.
We form, for trial polynomials \(v_*\) of degree \(80\) in each slot and trial scalars \(\Lambda_*\), the whole polynomial
\[
 \mathcal H=G'\{q\Lambda_*v_*-v_*(qx)\}-qv_*(G)
\]
on the dyadic map jets.
For each derivative it writes \(x-1/2=(\mathsf z+\mathsf z^{-1})/4\) and bounds the real norm by the sum of the absolute Laurent coefficients up to input degree \(550\) plus the monomial tail at radius \(1/2\).
This avoids estimating a cancelling polynomial by its monomial norm.
The residuals are below \(10^{-28}\) in \(C^3\) for the base, \(10^{-28}\) in \(C^2\) for both first slots, and \(10^{-29}\) in \(C^1\) for the mixed slot.
The trial scalars, within \(2\cdot10^{-6}\), are
\[
 29.576303,\qquad-470.390745,\qquad80.770604+12.836770\,i,\qquad-3760.880304-2549.992118\,i,
\]
for the base, the order, the forcing and the mixed slot.
By \eqref{eq:jeterr} the uncorrected map slots change by at most \(2\cdot10^{-61},2\cdot10^{-38},2\cdot10^{-32},2\cdot10^{-8}\).
With \(|M|\le7\), \(|M'|\le15\), \(|M''|\le55\) and \(|M'''|<10^4\) at the base, the residual \(R=\Lambda_*v_*-Tv_*=M\mathcal H/q\) of the actual operator satisfies
\[
 \|R_0\|_3<4\cdot10^{-21},\qquad\|R_a\|_2<10^{-16},\qquad\|R_{uv}\|_1<.02,
\]
for \(a=u,v\).
The same product estimate separately gives \(\|R_0\|_1<2\cdot10^{-24}\) and \(\|R_0\|_2<10^{-23}\).
For a normalized difference \(e(0)=0\) with \((\Lambda-T)e+bv_{0*}=F\), evaluation at zero and differentiation give \(|b|\le\|F\|_0+.45\|e'\|\) and \(12\|e'\|\le\|F'\|+1.01|b|\).
They use \((Te)'=e'(qx)+e'(G)+M'e(G)\), \(MG'=1\), \(G(0)=1\) and \(\Lambda>29\).
So \(\max(\|e\|_1,|b|)\le2\|F\|_1\).
Two further differentiations give
\[
 26\|e''\|\le\|F''\|+2.01|b|+91\|e'\|,\qquad
 23\|e'''\|\le\|F'''\|+6.01|b|+11000\|e'\|+110\|e''\|.
\]
For the last inequality use \(0<G''<5\).
The first of these two bounds gives \(\max(\|e\|_2,|b|)\le10\|F\|_2\).
For \(F=-R_0\) the separate residual bounds now give \(\|e_0\|_3,|b_0|<10^{-20}\).
The first-slot forcing \(-R_a-b_0v_{a*}+(T_a-\Lambda_{a*})e_0\) gives errors below \(2\cdot10^{-11}\), since \(T_a\) has norm below \(10^8\) from \(C^{j+1}\) to \(C^j\).
The mixed forcing is
\[
 -R_{uv}-b_0v_{uv*}+(T_{uv}-\Lambda_{uv*})e_0
 +\sum_{(a,b)=(u,v),(v,u)}\bigl((T_a-\Lambda_{a*})e_b-b_av_b\bigr).
\]
Here \(\|T_{uv}\|<10^{13}\) from \(C^3\) to \(C^1\), and with the restored base inequalities \(\|e_0'\|,|b_0|<4\cdot10^{-24}\) and \(\|e_0''\|<10^{-22}\), so the forcing has \(C^1\) norm below \(.03\).
So the mixed eigenvalue error is below \(.06\) in each real computation.
This bounds the actual simple marked eigenvalue, independently of the rest of the spectrum of the collocation matrix.

\emph{Signs.}
Put \(L_1=-q_1/q_\infty\) and \(L_2=-q_2/q_\infty+L_1^2/2\).
Exact rational comparisons combine \eqref{eq:jeterr}, the bounds on \(\mathsf h,\dot{\mathsf h}\) and the spectral errors in exact rational comparisons.
It gives the bounds on \(L_1\), \(\gamma_2\), \(I_\phi\) and \(N_\phi\) in Proposition~\ref{pr:firstindex}.
For the marked response, the same comparison gives \(-6.830<I_\delta<-6.829\), which will be used in \eqref{eq:gammaineq}.
By \eqref{eq:IN}, \(B_q(0)<0\) and \(B_\delta(0)>0\).
For the reciprocal, differentiating \(-q^{-2}\) gives
\[
 B_{q^{-1}}(0)=-q_\infty^{-2}B_q(0)+2q_1q_\infty^{-3}R_q=\frac{\mathsf k}{\pi q_\infty^2}\Bigl(N_q-2\frac{q_1}{q_\infty}I_q\Bigr),
\]
and the parenthesis exceeds \(.15\).
The scale has \(B_{|\alpha|}(0)=-R_q/q_\infty>0\), consistent with the same calculation.
This proves Proposition~\ref{pr:firstindex}.

\subsection{The marked input and the vertical mode}\label{su:vertinput}

This subsection proves the two facts used in Proposition~\ref{pr:vertical}: the left eigenfunctional detects the neutral mode, and the true limiting forcing excites it.
The finite inequalities are exact integer comparisons on dyadic witnesses, a trial eigenvector and two test polynomials, with the trial jets above as base data, and the rational margins of \eqref{eq:gammaineq} and of the moment bound below are exact comparisons as well.
Only the integer tests on the actual witnesses are used, and the program is described in the ancillary files.
Polynomial norms are sums of absolute coefficients on the unit disk of the independent variable unless qualified, with the arithmetic of Section~\ref{su:root}: integer numerators over \(D_*=2^{384}\), full integer convolutions followed by truncation, and one downward rounding per coefficient.
The reference solution is that of Lemmas~\ref{le:root} and~\ref{le:identify}, with the base error \(10^{-63}\) of \eqref{eq:jeterr}.

\emph{The marked input.}
Write \(\Lambda_0=\delta_\infty\), \(\ell_0=2\log\Lambda_0\), and \(w(x)=v(qx)\) with \(w(0)=1\), where \(v\) is the cone eigenvector.
On \(K_1=\{|x-1/2|\le1\}\) put \(x_j=G^{\circ j}(qx)\) and \(p_j=1/(G^{\circ j})'(qx)\).
Then \(w=\mathcal K_{\Lambda_0}w\), with the induced operator \(\mathcal K_\Lambda\) of the proof of Theorem~\ref{th:allorders}, that is, \(q\Lambda\,\mathcal K_\Lambda W=\sum_{j\ge0}\Lambda^{-j}p_jW(x_j)\).

\begin{lemma}\label{le:projection}
Let \(\Lambda_*\) and \(w_*\) be the dyadic number and polynomial of the trial eigenvector.
Then \(|\Lambda_*-\Lambda_0|<3\cdot10^{-29}\) and \(\sup_{K_1}|w-w_*|<2\cdot10^{-30}\).
In particular \(29.5763032000988108519<\delta_\infty<29.576303200098810852\).
Let \(s\) be the time series of Section~\ref{su:root} at \(X_\infty\), so that \(W(qx)=s(x)\), and put \(\mathsf P(x)=q\,\eul^{\ell_0s(x)}/s'(x)\).
Then the left eigenfunctional of Proposition~\ref{pr:cone} does not annihilate \(\mathsf P\).
\end{lemma}

\begin{proof}
The logarithms use the odd series after reduction by \(32\), with ratio at most \(1/9\), so the error through degree \(319\) is below \(10^{-149}\).
A degree-\(110\) polynomial \(g_*\) satisfies \(|g_*(-1/2)-1|+\|g_*'-f_*'g_*\|<2\cdot10^{-78}\) with \(f_*=-2L_*s_*\), in translated coordinates.
By \eqref{eq:expdefect}, with \(\|\eul^{\pm f_*}\|\le\eul^{4.4}\), its distance to the normalized exponential is below \(10^{-70}\), and since \(s(-1/2)=0\) in translated coordinates the base displacement gives \(\|G-g_*\|<10^{-57}\) and derivative error below \(10^{-55}\) on radius \(.55\).
The norms of \(g_*\) through two derivatives are below \(3\), \(6\) and \(21\), and \(|1/G'|<10\) on radius \(.55\), since \(\|s_*\|_{.55}<.42\) and \(2s_*'(0)-\|s_*'\|_{.55}>.30\).

All \(x_j\) have translated modulus below \(.55\) on \(K_1\).
Through \(512\) steps this is the orbit estimate of Section~\ref{su:root}.
Afterwards the even orbit lies in the half-plane \(\Re Y>260\) at entry, which is forward invariant for the square, and the odd images are within \(.07\) of \(c\).
So the words are strictly interior disk maps.
They contract the disk metric uniformly and preserve the real interval, so every sufficiently long composition maps \(K_1\) into the tube of Theorem~\ref{th:allorders}, and substituting the induced equation that many times extends \(w\) to \(K_1\), by normal convergence and \(\Lambda_0>29\).

For the first \(22\) words one has \(\|p_1\|<.50\), \(\|p_2\|<2.2\), \(\|p_j\|<21\) for \(1\le j\le22\), and
\[
 \Bigl\|\sum_{j<22}\Lambda_*^{-j}p_jw_*(x_j)-q\Lambda_*w_*\Bigr\|<10^{-35} .
\]
The orbit computations use degree \(55\), argument norms below \(.539\), inverse norms below \(6\), Horner intermediate norms below \(4\), discarded norms below \(10^{-59}\) per product and reciprocal defects below \(10^{-108}\).
Each Horner error costs at most three product errors, the orbit error is below \(10^{-47}\) by the pair bound of Section~\ref{su:root}, the reciprocal errors are below \(10^{-43}\), and the propagated product errors are at most \(6.1^j\cdot22\cdot22\cdot10^{-43}\) at step \(j\), within the stated margins after the geometric weights.
The polynomial \(w_*\) has norm below \(1.01\), derivative norm below \(.002\) and anchor defect below \(10^{-48}\).
The tail of the series is at most \(1.01\cdot21\cdot29^{-22}/(1-10/29)\).
So the full residual is below \(3\cdot10^{-31}\).

Now use the supremum norm on \(K_1\).
For real \(\Lambda\ge29\) the part of \(q\Lambda\mathcal K_\Lambda\) with \(j>0\) has norm below \(.021\) and \(\Lambda\)-derivative below \(.001\), by the bounds above and the same tail with the factor \(j/\Lambda\).
On functions vanishing at \(0\) the word with \(j=0\) has norm at most \(.07\), by the Schwarz lemma at \(0\), since \(|qx|\le1.5q\) and the disk coordinate is \(qx/(.75+.5qx)\).
Write \(E_w=\|w-w_*\|_\infty\) and \(d_0=|\Lambda_0-\Lambda_*|\).
Subtracting the two equations and evaluating at \(0\) gives
\[
 .96E_w\le.091E_w+.035d_0+3.1\cdot10^{-31},\qquad.03338\,d_0\le.021E_w+.0011d_0+3.1\cdot10^{-31},
\]
using \(q\Lambda_0>1-q\) in the first.
These give the two bounds and, with the slack in \(\Lambda_*\), the enclosure of \(\delta_\infty\).

In attracting time the homogeneous field \(\eul^{\ell_0W}\), pulled back to the induced section, is a nonzero multiple of \(\mathsf P\), since \(W(qx)=s(x)\) and a field in time is divided by the derivative of time in space.
Applying the left eigenfunctional to \((\delta-T)\mathcal U=(I-\mathcal B\mathcal U)/q\) in the proof of Theorem~\ref{th:allorders} shows that its restriction to the input space annihilates the range of \(I-\mathcal K_{\Lambda_0}\), and this restriction is nonzero by density.
Suppose it annihilated \(\mathsf P\).
Then \((\Lambda_0-T)e=\mathsf P\), \(e(0)=0\), has a solution \(e\in C^1\), by Fredholm simplicity, after subtracting a multiple of the eigenvector.
With \(M=1/G'\), \(|M(0)|<.45\) and \(|M'|G\le1\) by Lemma~\ref{le:root}.
Evaluation at \(0\) gives \(\mathsf P(0)\le.45\|e'\|_\infty\).
Differentiating, the two transported derivatives cost \(2\) and the remaining term at most \(1\) in units of \(\|e'\|_\infty\), so \(26\|e'\|_\infty\le\|\mathsf P'\|_\infty\).
But \(s'>0\), \(s''>0\), \(s(1)<2.67/6.799\), \(s'<3.21/6.799\) and \(s''/s'<1.11/2.23\), by Lemma~\ref{le:root}, so \(\mathsf P/\mathsf P(0)<15\) and \(0<\mathsf P'/\mathsf P<3.21\).
Since \(.45\cdot15\cdot3.21<26\), the two inequalities are incompatible.
\end{proof}

\emph{The repelling integral.}
In the remainder of this subsection \(\ell=\ell_0\) and \(\Lambda=\Lambda_0\).
Let \(a_c=G''(c)/4\) and \(\mu_a(u)=u/(1-a_cu)\).
In the coordinate \(x=c+\mu_a(u)\) the reversing map \(\tilde g\) has no quadratic term and its square \(\widetilde D=\tilde g\circ\tilde g\) has no quartic term.
Write \(\widetilde D(u)=u-\beta u^3+\cdots\), \(b=1/(2\beta)\) and \(Z=-b/u^2\), and on the upper repelling petal take \(u=i\sqrt{b/Z}\).
Then \(Z(\widetilde D)=Z-1+\varsigma/Z+O(Z^{-3/2})\), where \(\varsigma=b[u^2]\Delta_Z\) and \(\Delta_Z=Z-Z(\widetilde D)=b((\widetilde D/u)^{-2}-1)/u^2\).
Put
\[
 p_w(u)=\frac{(1-a_cu)^2w(c+\mu_a(u))}{q\Lambda},\qquad f_w(u)=p_w(u)+\frac{p_w(\tilde g(u))}{\Lambda\,\tilde g'(u)} .
\]
The square equation for a vector field in this coordinate has forcing \(f_w\), since the transported unknown is \(v(c+\mu_a(u))/\mu_a'(u)\), and a coboundary is \(V-\Lambda^{-2}V(\widetilde D)/\widetilde D'\).
Let \(Q_0\) and \(V_*\) be the two test polynomials, put
\[
 U_0=-Z-\varsigma\log Z+Q_0(u),\qquad e_1=\Delta_Z-1+2\varsigma\log(\widetilde D/u)+Q_0(\widetilde D)-Q_0 ,
\]
with the logarithm vanishing at \(u=0\), so that \(e_1=U_0(\widetilde D)-U_0-1\), and put \(r_0=.29\), \(R_0=b/r_0^2\), \(\kappa_1=3/2+\varsigma\ell\) and \(X_1=\ell R_0\).

\begin{lemma}\label{le:repelling}
After subtraction of a polynomial coboundary, the forcing \(f_w\) has a residual \(R_f\) vanishing to order \(16\) at \(u=0\), and the integral
\[
 \mathbf I_{\rm rep}=\int_{R_0-i\infty}^{R_0+i\infty}\eul^{-\ell U(Z)}U_Z^2\,\frac{-2Z}u\,R_f(u)\,dZ ,
\]
with \(U\) the normalized repelling clock, is nonzero.
Up to orientation and a nonzero factor it is the difference of the two tilted particular solutions across the tilt zero, after removal of the homogeneous factor, and the integral on the other repelling arm is its conjugate up to orientation and normalization.
\end{lemma}

\begin{proof}
\emph{The clock.}
In the coefficient norm of radius \(.34\) the integer tests give \(\|\Delta_Z-1\|<.09\), \(\|e_1\|<8\cdot10^{-7}\), \(\|Q_0\|<.085\) and \(\|uQ_0'\|<.111\), with the errors described below.
The coefficients of \(e_1\) through degree two vanish identically, by the choice of \(\varsigma\) and the missing quartic term.
For \(\Re Z>4\) the branch \(u=i\sqrt{b/Z}\) stays within \(.34\), and the inverse step is \(Z\mapsto Z+1+\epsilon(Z)\) with \(|\epsilon|<.09\), by Rouch\'e's theorem.
With \(Z_j\) the \(j\)-th inverse iterate, \(U=U_0-\sum_{j\ge1}e_1(u(Z_j))\) is the exact forward Abel coordinate, by shifting the summation index in \(U(\widetilde D)-U\).
The correction has modulus below \(8\cdot10^{-6}\), since \(\sum_{j\ge1}(4/(4+.91j))^{3/2}\le8/.91\), it tends to zero at infinity in the half-plane, and its \(Z\)-derivative on \(\Re Z\ge5.3\) is below \(8\cdot10^{-6}\) by Cauchy's estimate.
So \(U\) is the normalized repelling clock up to a constant, by pulling back the limiting derivative along inverse iterates, and the lower arm is obtained by conjugation.

\emph{The residual.}
In \(z=u/r_0\) let \(\mathsf W\) be a dyadic polynomial of degree \(212\).
It approximates
\[
 \eul^{-\ell Q_0(u)}U_{0,Z}^2\bigl[f_w-V_*+\Lambda^{-2}V_*(\widetilde D)/\widetilde D'\bigr],\qquad U_{0,Z}=-1-\frac{\varsigma+uQ_0'/2}Z .
\]
One verifies \(3.586<\kappa_1<3.587\), \(36.52<X_1<36.53\), and, with \(\mathsf W_{\ge n}\) and \(\mathsf W_{<n}\) the parts of degree at least \(n\) and below \(n\),
\[
\begin{gathered}
 \|\mathsf W\|<1.04\cdot10^{-23},\qquad\|\mathsf W_{\ge110}\|<3.7\cdot10^{-26},\qquad\|\mathsf W_{<80}\|<10^{-67},\\
 (-1)^j\mathsf W_{81+2j}>2\cdot10^{-26}\ (0\le j\le14),\qquad \mathsf W_{81}>9.5\cdot10^{-25} .
\end{gathered}
\]
The residual before multiplication has norm below \(9.6\cdot10^{-24}\) and norm below \(10^{-70}\) through degree \(79\), and the multiplier has norm below \(1.55\).

The errors are controlled as follows.
The two spatial changes are evaluated as \(y=G(c+\mu_a)-c\) and \(\tilde g=y/(1+a_cy)\), then \(\widetilde D=\tilde g\circ\tilde g\), \(\Delta_Z\) by the displayed quotient, and the logarithm by integrating \((\widetilde D/u)'/(\widetilde D/u)\).
The known jets of \(\tilde g\) and \(\widetilde D\) are set exactly, with tested discrepancies below \(10^{-75}\) and \(10^{-85}\).
At radius \(.34\) the norms of \(\mu_a\), \(\tilde g\) and \(\widetilde D\) are below \(.421\), \(.370\) and \(.391\), and at \(.29\) those of \(\tilde g\) and \(\widetilde D\) are below \(.307\) and \(.32\).
Intermediate Horner norms are below \(2\), reciprocals have product defect below \(10^{-108}\), the tail per product is below \(10^{-65}\) in the clock tests and \(10^{-50}\) elsewhere, and \(\eul^{-\ell Q_0}\) has constant term \(1\) and differential defect below \(2\cdot10^{-50}\).
The composition \(\tilde g\circ\tilde g\) needs the outer map beyond radius \(.34\).
After the retained coefficients of each copy of \(\tilde g\) are rescaled to radius \(.40\), the defining identity \((1+a_cy_4)\tilde g_4-y_4=0\) holds there up to a defect, with \(\|y_4\|<1.18\), \(\|\tilde g_4\|<.46\) and defect plus largest tail below \(10^{-70}\).
For the true \(y_4\) the substitution error is below \(10^{-51}\), by \(\|c-1/2+\mu_a\|<.63\) at radius \(.40\) and the bound on \(G-g_*\), and the inverse of \(1+a_cy_4\) has norm below \(3\).
So each outer polynomial has error below \(10^{-49}\) on radius \(.40\), its derivative on \(.37\) has norm below \(200\), and all errors before the final evaluation of \(V_*(\widetilde D)\) on radius \(.29\) are below \(10^{-40}\).
Differentiation of retained polynomials costs at most \(212/.29\), an error \(\epsilon\) in \(\widetilde D/u\) changes the logarithm by at most \(2\epsilon\), since \(\|\widetilde D/u-1\|<.2\), and the derivative cost for \(V_*(\widetilde D)\) is at most \(80\cdot1.42/.34\).
These leave errors below \(10^{-38}\) for \(\widetilde D\), below \(10^{-30}\) for the clock tests and below \(10^{-35}\) for the chart errors in the residual, all for the analytic map and the fixed trial pair.
Finally substitute the true pair.
At the arguments \(c+\mu_a(u)\) and \(c+\mu_a(\tilde g(u))\) the translated norm is below \(.49\), so Lemma~\ref{le:projection} costs at most \(2\cdot10^{-30}/(1-.49)\) per evaluation, and with \((1+.5571\cdot.307)^2<1.38\), \(q\Lambda>.96\) and the inverse bounds the total change of the residual is below \(2\cdot10^{-29}\).
Cancel its first \(16\) coefficients by adding to \(V_*\) a polynomial of degree at most \(15\).
On that space the pullback \(\Lambda^{-2}V(\widetilde D)/\widetilde D'\) has norm at most \(1.33(.32/.29)^{15}/29^2<.008\), so the correction costs at most \(2.1\cdot10^{-29}\).
Denote the resulting residual by \(R_f\).
On the line \(\Re Z=R_0\), with \(z=i\sqrt{R_0/Z}\),
\begin{equation}\label{eq:repres}
 \bigl|\eul^{-\ell(U+Z+\varsigma\log Z)}U_Z^2R_f(u)-\mathsf W_{\ge80}(z)\bigr|<10^{-26}|z|^{16} ,
\end{equation}
since before correcting the clock the error has norm below \(2\cdot10^{-28}\) and order at least \(16\), \(|U_{0,Z}|<1.1\) and \(|\eul^{-\ell Q_0}|<1.8\) on the line, and the clock correction changes the multiplier by less than \(.0002\).

\emph{Identification.}
Take the left seam far into the repelling petal and subtract the particular polynomial vector, which is admissible on either tilt by its polynomial growth.
By uniqueness under the mode gap, the remaining solution on each tilt is the kernel integral of Step~5 of the proof of Proposition~\ref{pr:cylinder} for the corrected forcing, which in time is \(U_uR_f\).
The kernels with indices \(0\) and \(-1\) differ by \(2\pi i\eul^{\ell v}\).
Move both contours to a common vertical seam before subtracting, with the unit strip of evaluation between the seam and its translate, so that no pole crosses.
On the ends the zero mode of each kernel is on its decaying side up to vertical, and the other side has a strict margin \(2\pi\).
On the neutral edge the integrand is \(O(|Z|^{\kappa_1-8})\) and the closing arcs have length \(O(|Z|)\), so they tend to zero.
For \(|\Im Z|\) large and \(\Re Z\ge-\epsilon|\Im Z|\) the first \(2\epsilon|\Im Z|+O(1)\) inverse steps keep \(|Z_j|\ge|\Im Z|/2\) with increments \(1+O(1/|Z_j|)\), after which the half-plane estimates apply, so the common line can be taken in \(Z\).
The Jacobian is \(U_Z\,dZ\), and \(1/u_Z=-2Z/u\).
This proves the identification, and the same contour calculation gives zero for a translated exact coboundary.

\emph{Nonvanishing.}
Divide \(\mathbf I_{\rm rep}\) by the nonzero common factor coming from \(-2Z/u=2iZ^{3/2}/\sqrt b\), \(Z=R_0(1+iy)\), the differential and \(\eul^{X_1}R_0^{\kappa_1}\).
By \eqref{eq:repres} and the tail bound, the resulting integral differs from that of the terms of degrees \(80\) to \(109\) of \(\mathsf W\) by at most
\[
 (10^{-26}+3.7\cdot10^{-26})\int_\R(1+y^2)^{(\kappa_1-8)/2}dy<1.5\cdot10^{-25} .
\]
The monomial of degree \(n\) contributes exactly \(i^n\mathsf W_n\,2\pi\eul^{-X_1}X_1^{s_n-1}/\Gamma(s_n)\), with \(s_n=n/2-\kappa_1\), by Fourier inversion of the gamma density.
In the imaginary part the fifteen odd terms have the same sign.
For \(n=81\), \(36.913<s_{81}<36.914\), and Stirling's upper bound with the factor \(\exp(1/(12s))\), together with \(\log(X_1/s)\ge1-s/X_1\), shows that the positive weight exceeds \(.35\).
Since \(.35\cdot9.5\cdot10^{-25}>1.5\cdot10^{-25}\), \(\mathbf I_{\rm rep}\ne0\), whatever the even components.
\end{proof}

The exact coboundary is the control here: an analytic coboundary has zero transfer even at a resonant tilt, so the change of tilt alone does not produce a jump.
\section{Definable functions and two examples}\label{ap:applications}

This appendix contains two complements to Section~\ref{se:counting}.
The first is Lemma~\ref{le:defDA}, used in the proof of Theorem~\ref{th:nondef}.
The second shows, by examples of scalar functions, that the bound of Theorem~\ref{th:countjoin} cannot be obtained from regularity at the ends alone.

\subsection{Algebraic differential equations for definable functions}\label{su:nondef}

The structures \(\R^{\mathrm{RE}}_{\exp}\) and the restricted sub-Pfaffian sets are those of Section~\ref{su:countone}.

\begin{lemma}\label{le:defDA}
Let \(J\) be an open interval and \(f:J\to\R\).
Suppose that \(f\) is definable with real parameters in \(\R_{\exp}\) or in \(\R^{\mathrm{RE}}_{\exp}\), or that its graph is restricted sub-Pfaffian.
Then there are an open interval \(J'\subset J\) and a nonzero polynomial \(P\) with real coefficients such that \(P(x,f,f',\dots,f^{(n)})=0\) on \(J'\).
\end{lemma}

\begin{proof}
\emph{The real exponential field.}
The real exponential field is locally polynomially bounded in the sense of Jones and Wilkie \cite[\S3 and Example~1]{JW}.
Name the parameters.
Their definable closure is countable, so \(J\) contains a point \(x_0\) outside it.
By \cite[Theorem~4.1 and Corollary~4.2]{JW} there are \(m\ge1\), polynomials \(Q_1,\dots,Q_m\) with real coefficients and real analytic functions \(y_1=f,y_2,\dots,y_m\) on an interval \(J'\ni x_0\) such that
\[
 Q_i\bigl(x,y(x),\eul^x,\eul^{y_1(x)},\dots,\eul^{y_m(x)}\bigr)=0\qquad(1\le i\le m),
\]
and the Jacobian matrix in \(y\) of the left sides, computed with \(\partial\eul^{y_j}/\partial y_j=\eul^{y_j}\), is invertible on \(J'\).
Let \(K\) be the field generated over \(\R(x)\) by the germs \(y_j\), \(\eul^x\) and \(\eul^{y_j}\) at \(x_0\).
Differentiating the equations and inverting the Jacobian expresses each \(y_j'\) as an element of \(K\).
Then \((\eul^{y_j})'=\eul^{y_j}y_j'\) and \((\eul^x)'=\eul^x\) lie in \(K\), so \(K\) is closed under differentiation.
Its transcendence degree over \(\R(x)\) is at most \(2m+1\), so \(f,f',\dots,f^{(2m+1)}\in K\) are algebraically dependent over \(\R(x)\).
Clearing denominators gives \(P\).

\emph{Restricted sub-Pfaffian graphs.}
The proof of \cite[Theorem~3]{BNZ} lifts a full-dimensional piece of such a graph to a smooth semi-Pfaffian set with an invertible Jacobian in the lifted variables.
So there are an open interval \(J'\subset J\), a Pfaffian chain \(g_1,\dots,g_r\) on a bounded open box \(B_0\subset\R^{1+m}\), polynomials \(F_1,\dots,F_m\) and a real analytic map \(y:J'\to\R^m\) with \(y_1=f\), \((x,y(x))\in B_0\), \(F_i(x,y,g(x,y))=0\), and invertible Jacobian in \(y\) of \(F(x,y,g(x,y))\) along the curve.
Let \(K\) be generated over \(\R(x)\) by the \(y_j\) and the values \(g_k(x,y(x))\).
The chain equations make the first partial derivatives of the \(g_k\) polynomials in the variables and the chain values.
Solving \(F_x+F_yy'=0\) puts each \(y_j'\) in \(K\), and then the chain rule puts the derivatives of the chain values in \(K\).
As before \(K\) has finite transcendence degree over \(\R(x)\) and gives \(P\).

\emph{The structure \(\R^{\mathrm{RE}}_{\exp}\).}
This case uses \cite{BCN}.
By \cite[Definition~2.20 and Theorem~2.21]{BCN} the class of projections of quantifier-free definable sets in this language is closed under complements.
It is closed under projections, finite intersections and finite unions, so the graph of \(f\) is the projection of a set defined by polynomial equations and inequalities in the variables, unrestricted exponentials and restricted sines.
For each positive integer \(N_0\), intersect that set with the box \([-N_0,N_0]^r\) in all coordinates before projecting.
The exponential on a bounded box is a restricted Pfaffian function.
On \([0,1]\) the sine is one too: with \(\tau=\tan(x/2)\) and \(q=1/(1+\tau^2)\) one has \(\tau'=(1+\tau^2)/2\), \(q'=-\tau(1+\tau^2)q^2\) and \(\sin x=2\tau q\).
Splitting at the endpoints of the restriction, each truncated projection is therefore a restricted sub-Pfaffian subset of the graph of \(f\).
Their domains are definable in the o-minimal structure \(\Ranexp\) \cite{vdDM}, and their union over \(N_0\) is \(J\).
So some domain contains an open interval, and the previous case applies there.
\end{proof}

\subsection{What regularity alone cannot give}\label{su:transfer}

The proof of Theorem~\ref{th:countjoin} uses, at the infinite end, the transcendence of the formal series given by Corollary~\ref{co:formaltrans}, and hence the Borel singularity of Theorem~\ref{th:stokes}.
The next two results show that the remaining information cannot replace it.
A function with the same kind of regularity at both ends, but with a constant formal series at infinity, can carry \(\gg H\) rational points, and need not even have a convergent sum \(\sum_PH(P)^{-k+\eta}\).
They are statements about scalar functions with prescribed regularity.
They are not solutions of the doubling equations.

\begin{proposition}\label{pr:counter}
There is a real analytic function \(\mathcal D_0\) on \((1,\infty)\) with the following properties.
Near order one it has the form \(\mathcal D_0=30+\mathcal M_0(z)[\tilde\Lambda-30]\), \(z=d-1\), where \(\tilde\Lambda\) is the eigenvalue germ \(\Lambda\) of Theorem~\ref{th:cel} evaluated at analytic deformations of \((c,w)\).
Its coefficients agree with those of \(\delta\) through \(c^{m-1}\) for a prescribed \(m\ge2\), lie in \(\Q(w)\), and have the same pole orders at \(w=-1,-2\) and the same degree growth at \(w=\infty\) as those of \(\delta\).
It is definable in \(\Ranexp\) near order one with empty algebraic part, differentially transcendental, has Gevrey-one expansion \(30\) at infinity with bounded holomorphic extension to a sufficiently narrow sector about the positive real \(d\)-axis at infinity, and \(\mathcal D_0(n)=30\) for every integer \(n\ge2\).
In particular its graph has \(\gg H\) rational points of height at most \(H\).
\end{proposition}

\begin{proof}
Fix \(m\ge2\), put \(z=cw\), and choose a large positive integer \(K_1\).
Define
\[
 \mathcal D_0(d)=30+\mathcal M_0(z)\Bigl[\Lambda\Bigl(\frac c{1+K_1c^m},\frac w{1+K_1z^m}\Bigr)-30\Bigr],\qquad
 \mathcal M_0(z)=\eul^{-10z}\frac{\sin(\pi z)}{\pi z}\,\mathcal B\Bigl(\frac z{1+z}\Bigr),
\]
with \(\mathcal B\) entire and \(\mathcal B(0)=1\).
Both inputs stay in a fixed small polydisk of convergence for \(K_1\) large.
The first is at most \(\max_{x>0}x/(1+K_1x^m)=O(K_1^{-1/m})\).
For the second, \(w\to0\) as \(z\downarrow0\), and \(\sup_{z\ge z_0}w/z<\infty\) for any fixed \(z_0>0\), while \(z/(1+K_1z^m)=O(K_1^{-1/m})\).
At infinity the inputs are analytic in \(1/d\) by the Lambert germ at zero.
Choose the coefficients of \(\mathcal B\) successively so that the Taylor coefficients \(M_n\) of \(\mathcal M_0\) are rational, vanish for \(1\le n<m\), and for \(n\ge m\) satisfy \(|[x^n]\mathcal B|<1/n!\).
This is possible since each new coefficient of \(\mathcal B\) enters \(M_n\) with factor one.
Then \(\mathcal D_0\) agrees with \(\Lambda\) through \(c^{m-1}\) and has rational coefficients in \(w\).
At \(-1\) and \(-2\), an earlier row costs at most one pole order per \(m\) lost orders, so the top poles are unchanged.
At infinity in \(w\) the degree at order \(n\) is at most \(n+1\), and exactly that after excluding the single value of \(M_n\) that would cancel the coefficient of \(w^{n+1}\).
On a sector \(|\arg z|\le\theta\) one has \(|\sin(\pi z)|\le\eul^{\pi|\Im z|}\).
Choose \(\theta\) so small that \(10\Re z-\pi|\Im z|\ge \kappa_\theta|z|\) there, with \(\kappa_\theta=10\cos\theta-\pi\sin\theta>0\).
The factor \(\mathcal B(z/(1+z))\) and the bracket are bounded on this sector at infinity.
So \(\mathcal D_0-30=O(\eul^{-\kappa_\theta|z|})\) there, which gives the bounded extension and the zero Gevrey-one expansion of \(\mathcal D_0-30\).
At every integer \(d\ge2\) the factor \(\sin(\pi z)\) vanishes.
Near order one the function is restricted analytic in the two inputs composed with the Lambert substitution, and the leading term \(2+w\) excludes an algebraic arc as in Theorem~\ref{th:countone}.

For differential transcendence enumerate the nonzero differential polynomials over \(\Q[z]\) by encoding length.
Evaluate them on \(\mathcal D_0\), differentiating by \(\partial_z=\frac1{w(1+w)}\partial_c+\frac w{c(1+w)}\partial_w\).
Every Laurent coefficient in \(c\) of such an evaluation depends on finitely many \(M_n\), so a fixed coefficient is determined by a sufficiently long finite prefix of the rational choices.
For each differential polynomial in turn, extend the choices made so far by a finite word that makes one Laurent coefficient of its evaluation nonzero.
Such a word exists.
Otherwise that coefficient would vanish for every allowed rational tail.
The allowed tails are Zariski dense among all polynomial tails, by successive interpolation in one variable at a time, so the coefficient would vanish for every polynomial tail.
Consecutive powers have a nonzero Wronskian, so polynomial tails prescribe arbitrary finite jets of \(\mathcal M_0\) at a point \(z>0\).
The analytic factor multiplying the variable series is nonzero near \(z=0\).
Hence the differential polynomial would vanish on every such jet, and so it would vanish identically, which is excluded.
An identity along the physical germ forces formal vanishing.
Indeed, by Cauchy's estimate on smaller polydisks the later \(c\)-orders of the evaluation are bounded, also after differentiation, and along \(c=\eul^{-1-1/w}\) they are exponentially dominated by the first nonzero rational Laurent coefficient evaluated at \(w>0\).
A relation with complex coefficients gives a rational one by linear algebra on the rational Laurent data.
\end{proof}

The sector in Proposition~\ref{pr:counter} cannot be replaced by the logarithmic domain of Theorem~\ref{th:logdomain}.
A bounded holomorphic function on that domain which is not constant equal to \(30\) cannot take the value \(30\) at every integer.
To see this compose with \(d=w+D_1\log(1+w)+D_2\) on the right half-plane, with \(D_1\) larger than the domain constant and then \(D_2\) large.
This map is increasing on the positive ray and asymptotic to \(w\).
Under \(w\mapsto(w-1)/(w+1)\), the Blaschke condition for a bounded nonzero function shows that the large real points where the function equals \(30\) have a convergent sum of reciprocals.
The reciprocals of the integers have a divergent sum.
The next proposition keeps the logarithmic domain and uses a sparse set of orders.

\begin{proposition}\label{pr:sharp}
Fix \(k\ge1\) and increasing even integers \(m_n\ge4\) with \(\sum1/m_n<\infty\).
There is a function with the near-one germ properties and the constant formal expansion of Proposition~\ref{pr:counter}, bounded and holomorphic on the domain of Theorem~\ref{th:logdomain} after enlarging its constant, taking the value \(30\) at orders \(d_n\) of degree \(k\) with \(H(d_n)^k=d_n\).
Here \(d_n=m_n\) for \(k=1\), and \(m_n<d_n<m_n+1\) for \(k>1\).
With \(m_n\asymp n\log^2(n+2)\) its graph has \(\gg H^k/\log^2H\) points of degree \(k\) and height at most \(H\), and \(\sum_PH(P)^{-k+\eta}=\infty\) for every \(\eta>0\).
\end{proposition}

So, without the transcendence of the formal series, this regularity does not give \(\sum_PH(P)^{-k+\eta}<\infty\) for any \(\eta>0\).

\begin{proof}
For \(k=1\) take \(d_n=m_n\), an integer with \(H(d_n)=d_n\).
For \(k>1\) let \(d_n\) be the real root above \(m_n\) of \(X^k-m_nX^{k-1}-2\).
It is unique there, lies below \(m_n+1\), and has degree \(k\) by Eisenstein's criterion at \(2\).
On the unit circle the middle term dominates, so by Rouch\'e's theorem the other \(k-1\) roots lie inside the unit disk.
The polynomial is monic and \(d_n\) is its only conjugate outside the unit disk, so the Mahler measure gives \(H(d_n)^k=d_n\).
In the construction of Proposition~\ref{pr:counter} replace \(\sin(\pi z)/(\pi z)\) by \(\prod_n(d_n-1-z)/(d_n-1+z)\).
The product converges normally off its poles, equals one at \(0\), is real on the positive axis and has modulus at most one on the right half-plane.
The choices of \(\mathcal B\) are unchanged, since the prefactor is still a unit with constant term one.
On the right half-plane \(z/(1+z)\) stays in a bounded disk, so \(\mathcal B(z/(1+z))\) is bounded.
Then \(\mathcal D_0-30=O(\eul^{-10\Re z})\) far out on the right half-plane, so the function is bounded on the logarithmic domain after enlarging its constant, and its formal expansion at infinity is the constant \(30\).
The values at the \(d_n\) are \(30\).
The points \(P=(d_n,30)\) have \(H(P)=\max(d_n^{1/k},30)\).
With \(m_n\asymp n\log^2(n+2)\) the points with \(H(P)\le H\) are those with \(d_n\le H^k\), up to finitely many, which gives the stated count.
For \(0<\eta<k\) the height sum is bounded below by a multiple of \(\sum_n(n\log^2(n+2))^{-1+\eta/k}\), which diverges.
For \(\eta\ge k\) each summand is at least one.
\end{proof}

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}